\documentclass[11pt]{article}

\usepackage[numbers]{natbib}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage{array}
\usepackage{booktabs}
\usepackage{tabularx}
\usepackage{hyperref}
\usepackage{algorithm}
\usepackage{algpseudocode}
\usepackage{mathrsfs}
\usepackage{enumitem}\usepackage[margin=1in]{geometry}

\hypersetup{colorlinks=true,citecolor=blue,linkcolor=blue,hypertexnames=false}
\allowdisplaybreaks

\newcommand{\paperTitle}{Faster Integer Linear Programming}
\newcommand{\paperAuthor}{Zhao Song\thanks{\texttt{magic.linuxkde@gmail.com}.} \\ Independent Researcher \and Xinzhi Zhang\thanks{\texttt{xinzhizhang@microsoft.com}.}\\ Microsoft Research}

\DeclareMathOperator{\rank}{rk}
\newcommand{\E}{\mathbb{E}}

\DeclareMathOperator{\tr}{tr}
 \DeclareMathOperator{\Var}{Var}

\renewcommand{\d}{\mathrm{d}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{definition}

\begin{document}

\date{November 27, 2026}
\title{\paperTitle}
\author{\paperAuthor}
\maketitle

\begin{abstract}
We solve integer linear programming with $n$ variables in $2^{O(n)}$ expected time up to near-linear factors in the input length.
Our algorithm and analysis combine ideas from a series of recent papers on the affine Banach--Mazur distance, the KLS conjecture, the log-rank conjecture, subspace flatness conjecture, and modified log-sobolev conjecture [Song and Zhang 2026 a-e].

\end{abstract}
 
\newpage

\section{Introduction}\label{sec:intro}

Integer linear programming (ILP) is a fundamental problem in combinatorial optimization. The goal is to maximize a linear function over the integer solutions of a system of linear inequalities. Allowing the variables to take arbitrary real values gives a linear program, whose optimal solution may have fractional coordinates. Rounding such a solution can violate the constraints. In 1958, Gomory~\cite{gom58} introduced a cutting-plane algorithm that adds inequalities to exclude fractional solutions while preserving all feasible integer points.

In 1972, Karp~\cite{kar72} established the NP-hardness of ILP by proving that even deciding whether a system of linear inequalities has a $0$--$1$ solution is NP-complete. In 1983, Lenstra~\cite{l83} proved that ILP can be solved in polynomial time for every fixed number of variables. Even in one dimension, enumerating the possible values of a variable need not give a polynomial-time algorithm. For example, the constraint $0\le x\le 2^b$ takes $O(b)$ bits to specify and permits $2^b+1$ integer values.

Let $m$ denote the number of variables and $N$ the total number of bits needed to encode the rational coefficients of the constraints and the objective. Lenstra's algorithm runs in time $f(m)\operatorname{poly}(N)$, where the degree of the polynomial is independent of $m$.

Kannan~\cite{k87} obtained a running time of $2^{O(m\log m)}\operatorname{poly}(N)$. Reis and Rothvoss~\cite{rr23} improved this bound to $2^{O(m\log\log m)}\operatorname{poly}(N)$ using a randomized algorithm. A well-known open question in integer programming (IP)~\cite{dad11,der22} is whether the dependence on the number of variables can be made singly exponential.

We answer this question in the affirmative. We give a zero-error randomized algorithm for integer linear programming that uses
\[
  2^{O(m)}\operatorname{poly}(N)
\]
bit operations in expectation. This removes the remaining $\log\log m$ factor from the exponent.

\subsection{Lattice Feasibility and Integer Linear Programming}\label{sec:result}

The ILP algorithm in Theorem~\ref{thm:main_informal} uses a sequence of integer feasibility tests to find an optimal solution. Each test either finds an integer point satisfying a given system of linear inequalities or reports that none exists. For example, to test whether some feasible integer point has objective value at least $t$, it suffices to add this requirement as one more linear inequality.

Let $P=\{\mathbf x\in\mathbb R^m:A\mathbf x\le\mathbf b\}$ be the region defined by the inequalities. Integer feasibility asks whether $P$ contains a point of the integer grid $\mathbb Z^m$. A change of coordinates can simplify the geometry of $P$. For instance, rescaling the axes can turn a long, thin rectangle into a square. The same change of coordinates must also be applied to the grid. Doubling the first coordinate sends $\mathbb Z^m$ to the set of integer vectors whose first coordinate is even. A point with an odd first coordinate would map back to a point with a fractional first coordinate.

In general, an invertible linear map $M$ sends $P$ to $MP$ and the integer grid to
\[
  L=M\mathbb Z^m=\{M\mathbf z:\mathbf z\in\mathbb Z^m\}.
\]
The set $L$ is a full-rank lattice. Finding a point $y\in MP\cap L$ solves the original feasibility problem, since $M^{-1}y$ is an integer point in $P$.

To search for a lattice point, the algorithm needs a way to test whether a candidate belongs to the feasible region. When $P$ is given by explicit inequalities, testing whether $z\in P$ amounts to checking each inequality. If one of them fails, its coefficients explain why $z$ lies outside $P$. For example, if $z$ violates the constraint $\langle a,\mathbf x\rangle\le b$, then
\[
  \langle a,z\rangle>b\ge \langle a,\mathbf x\rangle\qquad\text{for every }\mathbf x\in P.
\]
Thus the row vector $a$ separates $z$ from $P$.

The lattice feasibility algorithm of Theorem~\ref{thm:integer_programming} also works when the convex set is given implicitly. It suffices to have a procedure that performs the same check and returns a separating vector whenever the check fails. Such a procedure is called a \emph{strong separation oracle}. For a compact convex set $K$ and a rational query point $z$, the oracle either confirms that $z\in K$ or returns a rational vector $\mathbf c$ satisfying
\[
  \langle\mathbf c,z\rangle>\sup_{x\in K}\langle\mathbf c,x\rangle.
\]
As in Definition~\ref{def:oracle}, the bit length of each reply is polynomial in the input length and the bit length of the query. The running time counts both oracle calls and bit operations.

\begin{theorem}[Informal statement of Theorem~\ref{thm:integer_programming_formal}]\label{thm:integer_programming}
Let $L=M\mathbb Z^m$, where $M\in\mathbb Q^{m\times m}$ is nonsingular. Let $K\subseteq\mathbb R^m$ be a compact convex set given by a strong separation oracle. Suppose that $\|x\|_2\le R$ for every $x\in K$, where $R\ge1$ is a known integer. The set $K$ may be empty or lower-dimensional. No lower bound on the radius of a ball contained in $K$ is required.

The input length accounts for the dimension, the radius bound, and the matrix $M$. Writing $\operatorname{enc}\langle M\rangle$ for the binary encoding length of $M$, let
\[
  N_{\mathrm{lat}}=m+\lceil\log_2(2R)\rceil+\operatorname{enc}\langle M\rangle.
\]
A zero-error randomized algorithm finds a point in $K\cap L$ or reports that $K\cap L$ is empty. It uses $2^{O(m)}\operatorname{poly}(N_{\mathrm{lat}})$ oracle calls and bit operations in expectation.

For every $0<F<1/2$, a randomized algorithm solves the same problem with probability at least $1-F$. It uses at most $2^{O(m)}\operatorname{poly}(N_{\mathrm{lat}},\log(1/F))$ oracle calls and bit operations.
\end{theorem}

\paragraph{From lattice feasibility to optimization.}
For ILP, take $L=\mathbb Z^m$ and use the input inequalities to answer separation queries. There is one obstacle to applying Theorem~\ref{thm:integer_programming} directly. The theorem requires a compact set, but the polyhedron $P$ may be unbounded.

By the proof of Lemma~\ref{lem:ilp}, one can compute a box $[-B,B]^m$ such that the bit length of $B$ is polynomial in $N$. If $P$ contains an integer point, the box contains at least one such point. If the maximum is finite, the box also contains an optimal integer solution. Every point in this box has Euclidean norm at most $\sqrt m\,B$, so the algorithm can apply Theorem~\ref{thm:integer_programming} to $P\cap[-B,B]^m$. If the search finds no integer point, the original ILP is infeasible.

Once a feasible integer point $\mathbf x$ is known, the algorithm checks whether the objective can increase without bound. This check must use the original constraints, since the box itself bounds every linear objective. For an objective vector $v$, the algorithm solves the linear feasibility problem
\[
  Au\le0,\qquad \langle v,u\rangle\ge1.
\]
If there is a rational solution, clearing its denominators gives an integer vector $r$ with $Ar\le0$ and $\langle v,r\rangle>0$. Then $\mathbf x+kr$ is feasible for every integer $k\ge0$, and its objective value increases strictly with $k$. The point $\mathbf x$ and the direction $r$ together certify unboundedness.

If no such direction exists, linear programming duality gives a vector $y\ge0$ with $A^\top y=v$. Every point $\mathbf x\in P$ then satisfies $\langle v,\mathbf x\rangle=\langle y,A\mathbf x\rangle\le\langle y,\mathbf b\rangle$, so the objective is bounded above.

Multiplying $v$ by a positive common denominator gives an integer vector $w$ without changing which points are optimal. Now $\langle w,\mathbf x\rangle$ is an integer at every integer point. To determine whether this value can reach an integer threshold $t$, the algorithm tests the feasibility of
\[
  A\mathbf x\le\mathbf b,\qquad \mathbf x\in[-B,B]^m\cap\mathbb Z^m,\qquad \langle w,\mathbf x\rangle\ge t.
\]
A point feasible at $t$ is also feasible at every smaller threshold. Inside the box the absolute objective value is at most $B\sum_{i=1}^m|w_i|$, a number of polynomial bit length. Binary search therefore finds the largest feasible threshold using polynomially many calls to the zero-error algorithm of Theorem~\ref{thm:integer_programming}. Each call still has only $m$ variables and an input length polynomial in $N$. A point returned at the largest feasible threshold maximizes the original objective.

\begin{theorem}[Informal statement of Theorem~\ref{thm:integer_linear_optimization}]\label{thm:main_informal}
Let $A\in\mathbb Q^{q\times m}$, $\mathbf b\in\mathbb Q^q$, and $v\in\mathbb Q^m$ have total binary encoding length $N=\operatorname{enc}\langle A,\mathbf b,v\rangle$. There is a zero-error randomized algorithm for
\[
  \max\{\langle v,\mathbf x\rangle:A\mathbf x\le\mathbf b,\ \mathbf x\in\mathbb Z^m\}.
\]
It returns an optimal integer solution, reports infeasibility, or detects unboundedness. It terminates almost surely and uses $2^{O(m)}\operatorname{poly}(N)$ bit operations in expectation.
\end{theorem}

Setting $v=0$ gives integer feasibility, since every feasible point then has the same objective value.

\paragraph{Running time.}
Theorem~\ref{thm:main_informal} bounds the dependence on the number of variables but leaves the degree of the polynomial in $N$ unspecified. When the inequalities are given explicitly, Theorem~\ref{thm:bit_optimization} in Section~\ref{sec:faster} improves the dependence on $N$ to nearly linear. The zero-error algorithm there uses
\[
  2^{O(m)}(N+1)\bigl(\log_2(2+N)\bigr)^{3/2+o(1)}
\]
bit operations in expectation.

An expected running time allows some runs to take longer than the stated bound. If a fixed time limit is needed, the algorithm can instead report a timeout when it exhausts its budget. For any integer $p\ge1$, a budget of $2^{O(m)}\operatorname{poly}(N)\,p$ bit operations suffices to make the timeout probability at most $2^{-p}$.

To see this, run $p$ independent copies of the algorithm in Theorem~\ref{thm:main_informal}, each for at most twice its expected-time bound. By Markov's inequality, each copy times out with probability at most $1/2$. By independence, all $p$ copies time out with probability at most $2^{-p}$. If any copy finishes within its budget, its answer is correct.

Recent work on $3$-SAT~\cite{ope26,ant26} motivates the question of whether exact ILP can be solved in $2^{o(m)}\operatorname{poly}(N)$ time. The reduction from $3$-SAT to ILP preserves the number of variables. Represent each Boolean variable by an integer variable in $\{0,1\}$. A positive literal has value $x_i$ and a negated literal has value $1-x_i$. A clause is satisfied exactly when the sum of its three literal values is at least one. Thus each clause contributes one linear inequality, and a subexponential-time algorithm for ILP would yield one for $3$-SAT.

\subsection{Previous Approaches and Their Limitations}\label{sec:previous_approaches}

\paragraph{Geometric bounds and running time.}
Write a bounded, full-dimensional feasible region as $t+K$ with $0$ in the interior of $K$.
Feasibility asks whether $t+K$ meets a given lattice $L$. The covering radius~\cite{kl88} measures how much to scale $K$ so that every translate meets $L$.
For a full-rank lattice $L$, define
\[
 d_K(L,t):=\min\{r\ge0:(t+rK)\cap L\ne\emptyset\},
 \qquad
 \mu(K,L):=\sup_{t\in\mathbb R^m}d_K(L,t).
\]
The condition $d_K(L,t)\le1$ means that $t+K$ meets $L$. The condition $\mu(K,L)\le1$ requires this for every $t$.

The flatness theorem connects the covering radius to dimension reduction. The lattice width $w_L(K)$ is the minimum length of the interval $u(K)$ over all nonzero linear functionals $u$ taking integer values on $L$. The flatness theorem~\cite{kl88,blps99} gives a finite bound $F(m)$ on the product $\mu(K,L)w_L(K)$, uniform over all $K$ and $L$ in dimension $m$. If $t+K$ contains no lattice point, then $\mu(K,L)>1$ and hence $w_L(K)<F(m)$. For a minimizing $u$, at most $\lfloor F(m)\rfloor+1$ hyperplanes $H_s=\{x:u(x)=s\}$, $s\in\mathbb Z$, meet $t+K$. Each slice gives a problem in one fewer dimension.

Dadush, Peikert, and Vempala~\cite{dpv11} gave an IP algorithm with expected running time $(C F(m))^m\operatorname{poly}(\operatorname{enc}\langle A,\mathbf b,v\rangle)$ for an absolute constant $C$. Even a linear bound on $F(m)$ would leave a factor of $m^m$ in this estimate.

For approximate integer programming, Dadush~\cite{dad11} gave a singly exponential algorithm. Given a full-dimensional polytope $K$ with centroid $b(K)$, it finds an integer point in $b(K)+2(K-b(K))$ or correctly reports that $K\cap\mathbb Z^m$ is empty, with high probability. Dadush, Eisenbrand, and Rothvoss~\cite{der22} obtained a singly exponential algorithm for finding an integer point in $K$ given its coordinate residues modulo $5(m+1)$. Trying every residue vector costs an additional factor of $(5(m+1))^m$.

\paragraph{Subspace flatness.}
Dadush~\cite{d12} studied projections that eliminate several dimensions at once. Let $\pi_W$ be orthogonal projection onto a $k$-dimensional space $W$. Suppose $W^\perp$ is spanned by vectors of $L$, so $\pi_W(L)$ is a lattice. Each point of $\pi_W(t+K)\cap\pi_W(L)$ gives a subproblem in dimension $m-k$. A bound of $C^k$ children at each step would give at most $C^m$ leaves. The Kannan--Lov\'asz bound~\cite{kl88} relates the covering radius to the volumes of these projections. Taking the supremum over all such $\pi_W$ with $k=\rank(\pi_W)\ge1$ gives
\[
  J_4(K,L):=
  \sup_{\pi_W}(\frac{\det(\pi_W(L))}{\operatorname{vol}_k(\pi_W(K))})^{1/k}
  \le \mu(K,L).
\]
Indeed, if $L+rK$ covers $\mathbb R^m$, then $\pi_W(L)+r\pi_W(K)$ covers the image of $\pi_W$, so $r^k\operatorname{vol}_k(\pi_W(K))\ge\det(\pi_W(L))$.

Reis and Rothvoss~\cite{rr23} proved the converse inequality up to a polylogarithmic factor,
\[
  \mu(K,L)\le O(\log^3(2m))\,J_4(K,L).
\]
Their randomized algorithm finds a projection that witnesses this inequality with a factor of $O(\log^4(2m))$. Branching on such projections gives the $2^{O(m\log\log m)}$ dependence on the dimension.

The Kannan--Lov\'asz (KL) constant in dimension $m$ is the supremum of $\mu(K,L)/J_4(K,L)$ over convex bodies $K$ and full-rank lattices $L$ in $\mathbb R^m$. They proved a upper bound of $O(\log^{3/2}(2m))$ on the KL constant~\cite{lrr26a}, which is suboptimal by a factor of $\sqrt{\log(2m)}$. Song and Zhang~\cite{sz26_kl} resolved the Subspace Flatness Conjecture of Kannan and Lov\'asz~\cite{kl88} in Dadush's formulation~\cite[Conjecture~7.4.5]{d12}. They proved that, for an absolute constant $C$,
\[
  \mu(K,L)\le C\log(2m)\,J_4(K,L).
\]
This determines the KL constant up to a constant factor. The simplex of Kannan and Lov\'asz~\cite{kl88} attains a ratio of order $\log m$.

The logarithmic factor matters for branching. Suppose that $t+K$ contains no lattice point. Then $\mu(K,L)>1$, so the bound above gives a projection of some rank $k\ge 1$ for which
\[
  \frac{\operatorname{vol}_k(\pi_W(K))}{\det(\pi_W(L))} < (C\log(2m))^k.
\]
Choose $u$ uniformly in a fundamental domain of $\pi_W(L)$. The left-hand side is the expected cardinality of $(u+\pi_W(K))\cap\pi_W(L)$. Even this average can exceed $C_0^k$ for every projection and any fixed constant $C_0$ when $m$ is large.

\subsection{Technical Overview}\label{sec:technical_overview}

The algorithm in Section~\ref{sec:algorithm} uses the proof of subspace flatness~\cite{sz26_kl} to help decide when a subproblem can be solved without branching. When the algorithm does branch, the analysis bounds the total weight of the children. This allows a node to have many children when most of them have small weight.

\paragraph{The cost of branching.}
To understand how this logarithmic gap affects branching, consider the simplex $S=\operatorname{conv}\{0,\mathbf e_1,2\mathbf e_2,\ldots,m\mathbf e_m\}$ of Kannan and Lov\'asz~\cite{kl88}. For $j\in\{1,2\}$, let $q_j:=\sum_{i=1}^m\frac{1}{i}$ denote the $m$th harmonic number. By Lemma~\ref{lem:simplex}, we have
$
  \mu(S,\mathbb Z^m)=q_1.
$
Hence some translate of $(q_1/2)S$ contains no integer point. On the other hand, Lemma~\ref{lem:simplex_kl} gives $J_4(S,\mathbb Z^m)=1$. By Lemma~\ref{lem:simplex_count}, for every fixed admissible rank-$k$ projection $\pi_W$, the mean number of points of $\pi_W(\mathbb Z^m)$ in a translate of $\pi_W((q_1/2)S)$ is at least $(q_2/2)^k$. Consequently, for any absolute constant $C$ and all sufficiently large $m$, every such projection admits a translation with more than $C^k$ points of $\pi_W(\mathbb Z^m)$.

Sections of the same simplex can differ exponentially in volume. The section at $x_1=1/2$ has $2^{-(m-1)}$ times the $(m-1)$-dimensional volume of the section at $x_1=0$ (Lemma~\ref{lem:simplex_section}). To account for this variation, the analysis assigns a weight to each subproblem. Assume that the geometric estimates yield correct block selections and comparisons, as in Lemma~\ref{lem:tree}. Then each node's weight bounds the total weight of the children whose real sections are nonempty (Lemma~\ref{lem:children_weight}). The root weighs at most two. The weight of any nonempty node is bounded below by $2^{-O(m)}$. Thus each level contains at most $2^{O(m)}$ nonempty nodes. Combining this estimate with the polynomial bound on depth gives a singly exponential bound on the number of nonempty nodes in the recursion tree (Lemma~\ref{lem:tree_size}).

\paragraph{Certifying feasibility.}
At a node, let $\Gamma(x,y):=x$ be the projection onto the first factor. Let $V$ and $L^{(1)}$ be the images of the body and the lattice under $\Gamma$. For $x\in V$, let $F_x$ be the fiber over $x$, and let $L_0$ be the intersection of the lattice with $\operatorname{kern}(\Gamma)$. By Lemma~\ref{lem:join}, the algorithm can certify feasibility without further branching if $L^{(1)}+V/2$ covers the image of $\Gamma$ and $L_0+F_x/2$ covers $\operatorname{kern}(\Gamma)$ for some $x\in V$.

The first covering holds if $\mu(V,L^{(1)})\le 1/2$. To test for it, the algorithm first changes coordinates so that a log-concave distribution on $V$ has covariance between $\mathrm{Id}/2$ and $2\mathrm{Id}$. In these coordinates, it suffices that each rank-$r$ sublattice $M$ of the dual lattice $(L^{(1)})^*$ satisfy $\det M\ge c^r$ for an absolute constant $c$ (Lemma~\ref{lem:image_covering}). The algorithm applies Lemma~\ref{lem:block} to the dual lattice at this threshold. When the estimates are accurate and the returned subspace is zero, the determinant condition holds and the first covering follows. If the subspace is nonzero, the algorithm projects the affine lattice onto this subspace and branches over the candidate points in its image.

The dimension-free threshold comes from Lemma~\ref{lem:iso}, which bounds the covering radius in terms of the covariance and the covolumes of dual sublattices. Its proof uses two ingredients. The first is the dimension-free Poincar\'e inequality of Song and Zhang~\cite[Theorem~1.1]{sz26_kls} for isotropic log-concave laws (the KLS bound). The second is a covering estimate for Minkowski sums with equal weights (Lemma~\ref{lem:average}). One consequence is that $\mu(K,L)=O(1)$ for an isotropic body $K$ and a stable lattice $L$ (Lemma~\ref{lem:stable_covering}). Here $L$ is stable if $\det L=1$ and $\det M\geq1$ for each nonzero sublattice $M$ of $L$.

The proof of this covering estimate adapts the valuation and lifting arguments from the proof of subspace flatness~\cite{sz26_kl}. The key step is to count how many Laurent monomials remain linearly independent after restriction to a face of a local coordinate chart. Distinct monomials can agree on the face. For example, setting one coordinate equal to one makes all powers of that coordinate identical. Lemma~\ref{lem:characters} uses a valuation to construct a quotient of the exponent lattice. Monomials whose exponents have distinct images in this quotient remain linearly independent on the face. To obtain enough such monomials, Lemma~\ref{lem:restrict} counts points in the image of the exponent lattice under orthogonal projection and lifts them to exponents in the required region using Lemma~\ref{lem:projected_count}.

\paragraph{Changes of metric.}
For the second covering, the algorithm considers the fiber over the mean of the law on $V$. Lemma~\ref{lem:mean_fiber} gives sufficient conditions for this covering that we test at several scales. If a test fails, the algorithm expands the metric on $\operatorname{kern}(\Gamma)$ along a violating direction $u$. In metric coordinates the map multiplies lengths along $u$ by $e^f$ and fixes $u^\perp$ pointwise. The dimension stays the same. To measure progress, we adapt the rank-two determinant calculation of Song and Zhang~\cite[Lemma~3.13]{sz26_bm} for the affine Banach--Mazur diameter. Our rank-one calculation (Lemma~\ref{lem:rank_one_covolume}) shows that the induced dual contraction multiplies the covolume of every dual sublattice whose span contains $u$ by $e^{-f}$. The covolumes of the remaining dual sublattices cannot increase.

The relevant sublattices can change from one expansion to the next. To track progress along an entire path, we adapt the multiscale determinant potential of Song and Zhang~\cite[Lemmas~3.10 and~3.11]{sz26_cc} from their work on the log-rank conjecture. At each scale $j$, we maximize $L_j\rank(M)-\log\det M$ over dual sublattices $M$, where $L_j$ is the scale parameter. Our potential is a weighted sum of these maxima (Lemma~\ref{lem:tree}). If the test fails at scale $w$, then for every $j\geq w$ the span of each maximizing sublattice at scale $j$ contains $u$. Its log covolume drops by $f$, so the maximum at that scale increases by at least $f$ (Lemma~\ref{lem:expansion_gain}).

Each prescribed expansion increases the potential by at least an inverse polynomial, even after rounding (Lemma~\ref{lem:rounded_expansion}). The potential lies between zero and $O(m)$. Its decreases along a path sum to $O(m)$ because we can charge each decrease to a loss of rank. The total increase is therefore $O(m)$, which bounds the number of expansions and gives polynomial recursion depth (Lemma~\ref{lem:tree_depth}).

\paragraph{Reusing a lattice basis across objective thresholds.}
For ILP with explicit inequalities, Section~\ref{sec:faster} gives a nearly linear dependence on the input length $N$. One difficulty is that the algorithm tests several thresholds for the objective value. Each threshold cuts out a different part of the feasible region. The algorithm rescales each of these regions separately. In the original coordinates, this amounts to measuring the same lattice in a different norm at each step. A basis that is reduced in one norm may need further reduction in the next.

Jiang, Lee, Song, and Zhang~\cite{jlsz24} encounter a similar problem in convex minimization with integer minima. They start each round of lattice reduction with the basis returned by the previous round. To see why this saves work, consider the quantities that basis reduction controls. For each basis vector $b_i$, let $U_i$ be the span of the preceding vectors. The $i$th Gram--Schmidt length is the distance from $b_i$ to $U_i$, namely
\[
  s_i=\min_{y\in U_i}\|b_i-y\|.
\]
One condition for a basis to be reduced is that $s_i\leq R s_{i+1}$ for a prescribed factor $R$. Suppose the change of norm alters the length of every vector by at most a factor $F_0\geq 1$ in either direction. The same bound holds for each $s_i$, since it holds for every vector $b_i-y$ in the minimum. Thus each ratio $s_i/s_{i+1}$ can grow by at most $F_0^2$. The old basis therefore starts the next round with $s_i\leq F_0^2 R s_{i+1}$.

The analysis in~\cite{jlsz24} uses this observation to bound the number of arithmetic operations needed to reduce the basis again. To bound the bit cost, Lemma~\ref{lem:bit_change} also controls the precision of these operations. The algorithm splits the basis into blocks at large gaps between consecutive Gram--Schmidt lengths. It projects each block onto the orthogonal complement of the preceding blocks and rescales it. The inner products within the resulting block form its Gram matrix. For the reduction within the block, it suffices to round this matrix to $\operatorname{poly}(m)(1+\log_2 F_0)$ bits per entry. The algorithm applies the resulting integer change of basis to the original lattice and finishes with exact size reduction.

The search over objective thresholds limits how much the norm can change in total. Let $M_0$ be the maximum of the objective over the current bounded region after relaxing the integrality constraint. The algorithm tests thresholds $M_0-2^j$ by binary search on the integer $j$. Increasing $j$ by one doubles the allowed gap from $M_0$. Conversely, moving halfway from any point in the larger region toward a maximizer of the relaxation halves this gap and puts the point in the smaller region. Using this comparison, Lemma~\ref{lem:bit_cap} shows that for successive queries at indices $i$ and $j$, the two norms differ by a factor of at most $8m^{3/2}2^{|i-j|}$ in either direction. Thus the precision needed for each rounded entry grows at most linearly with $|i-j|$ for fixed $m$. Each bisection halves the search interval, so the sum of these distances is at most a constant times the initial interval length. This bounds the total cost of the reductions on rounded blocks. Lemma~\ref{lem:bit_cap} accounts separately for the operations that require full precision.
\section{Preliminaries}\label{sec:preliminaries}

\subsection{Notations}\label{sec:notations}

For integer $n$, we use $[n]:=\{1,2,\cdots,n\}$. We use $\E[]$ to denote the expectation. Let $\Var[]$ denote variance. We use $\mathbb C^*$ to denote the set of nonzero complex numbers.
For a subspace $W$, let $\mathrm{Id}_W$ denote the identity map on $W$. In dimension $d$ we use $\mathrm{Id}_d$, omitting the subscript when clear.
We use $\rank(A)$ and $\operatorname{diam}(S)$ to denote the rank of a matrix $A$ and the diameter of a set $S$, respectively.
 For a measure $\mu$, we use $X_2(\mu)$ to denote the space of square-integrable functions with respect to $\mu$.

Throughout this paper, we will use the standard notations following \cite{dad11,d12}.
We use $\mathbb Z$, $\mathbb Q$, $\mathbb R$ and $\mathbb C$ to denote the integers, rationals, reals and complex numbers, respectively.
We use $\mathbb R_+^d$, $\emptyset$ and $\{\mathbf 0\}$ to denote the nonnegative orthant, the empty set and the zero subspace, respectively.
Let $e:=\exp(1)$ and let $\pi$ denote the circle constant.
We use $\mathbf x^T$ and $A^T$ to denote the transposes of a vector $\mathbf x$ and a matrix $A$.
For $\mathbf x,\mathbf y\in\mathbb R^d$, define $\langle\mathbf x,\mathbf y\rangle:=\mathbf x^T\mathbf y$, $\|\mathbf x\|:=\sqrt{\langle\mathbf x,\mathbf x\rangle}$ and $\|\mathbf x\|_1:=\sum_{i=1}^d|x_i|$.
Let $\mathbf e_i$ denote the $i$th coordinate vector and $B_2^d$ the closed Euclidean unit ball in $\mathbb R^d$.
For $\mathbf v\in\mathbb R^d$, we use $\mathbf x\to\langle\mathbf x,\mathbf v\rangle$ to denote the linear functional determined by $\mathbf v$.
We use $T_x(f)$ to denote the differential of $f$ at $x$ whenever it exists. The directional derivative along $\mathbf v$ is $T_x(f)\mathbf v$ and the $i$th partial derivative is $T_x(f)\mathbf e_i$. For real-valued $f$, we use $T_x(f)^T$ to denote the gradient at $x$, $T_{\cdot}(f)^T$ the gradient field and $\pi_E T_x(f)^T$ the gradient along a subspace $E$. For a subspace $W$, let $W^\perp$ denote its orthogonal complement. We use $I_d$ to denote the $d\times d$ identity matrix.
For $A\in\mathbb R^{n\times m}$, let $\operatorname{kern}(A)$, $A(\mathbb R^m)$ and $\|A\|_2$ denote its kernel, range and Euclidean operator norm, respectively. For square $A$, let $\tr[A]$ and $\det(A)$ denote its trace and determinant.
We interpret vector inequalities coordinatewise. For real symmetric matrices of the same size, $A\preceq B$ means that $B-A$ is positive semidefinite.
For symmetric positive definite $A$, let $\|\mathbf x\|_A:=\sqrt{\mathbf x^T A\mathbf x}$. We use $E(A):=\{\mathbf x:\|\mathbf x\|_A\leq 1\}$ for the unit ellipsoid and $E(A)+\mathbf t$ for its translate centered at $\mathbf t$.
For $S\subseteq\mathbb R^d$, let $\operatorname{span}(S)$, $\operatorname{conv}(S)$ and $\mathbf 1_S$ denote its linear span, convex hull and indicator function. For measurable $S$, let $\operatorname{vol}_d(S)$ denote its $d$-dimensional volume.
We use $\mathrm d\operatorname{vol}_d$ or $\d\mathbf x$ for the Lebesgue volume element and $d(S,\mathbf x):=\inf_{\mathbf z\in S}\|\mathbf x-\mathbf z\|$ for the distance from $\mathbf x$ to $S$. We use $T(\mathbf x):=A\mathbf x+b$ for an affine map, $\mathbf a+h[0,1]^d$ for the closed cube with lower corner $\mathbf a$ and side length $h\geq0$, and $\epsilon$ for an additive error in distance.
We write convex combinations as $\alpha\mathbf x+(1-\alpha)\mathbf y$ with $\alpha\in[0,1]$. For a real-valued function $f$, let $f^+(x):=\max\{0,f(x)\}$.
We use $\Pr$, $\E$ and $\operatorname{cov}$ to denote probability, expectation and covariance, respectively.
For a probability density $f$ on $\mathbb R^n$ with finite second moments, let $\mathbf b(f)$, $\operatorname{cov}(f)$ and $\sup_{\mathbf x\in\mathbb R^n}f(\mathbf x)$ denote its mean, covariance matrix and peak value, respectively.
For a convex body $K$, let $\pi_K$, $f_K$ and $b(K)$ denote the uniform probability measure on $K$, its density and the centroid of $K$, respectively. Write $\operatorname{cov}(K):=\operatorname{cov}(f_K)$. We write $X_1,\ldots,X_N$ for independent samples from $\pi_K$. We use $b_1:=\frac{1}{N}\sum_{i=1}^N X_i$ and $b_2$ to denote the sample mean and the population mean, respectively.
In running times, $\operatorname{poly}$ denotes a polynomial in the indicated arguments.
We use $L$ to denote the input lattice. If the columns of $M$ form a basis of $L$, then $L=M\mathbb Z^m$.
For a sublattice $L'\subseteq L$ of rank $k>0$, we use $B=(\mathbf b_1,\ldots,\mathbf b_k)$ for a basis matrix of $L'$ and $\det(L')^{1/k}$ for its root determinant.
For $W:=\operatorname{span}(L')$, let $\pi_W$ denote orthogonal projection onto $W$. We write $\pi_W(L)$ and $\pi_W(K)$ for the projections of $L$ and $K$, respectively. In a rational splitting, we use $\bar{\mathbf x}$ for the first coordinate and $k$ for the second. We write $f_0(\bar{\mathbf x})$ for the Wills functional of the transformed fiber over $\bar{\mathbf x}$ (Definition~\ref{def:potential}).
For a full-rank lattice $L$ and a convex body $K$ in $\mathbb R^m$, the covering radius $\mu(K,L)$ is the infimum of $s\geq0$ for which $L+sK$ covers $\operatorname{span} L$. We write $G(K,L):=\max_{\mathbf x\in\mathbb R^m}|(K+\mathbf x)\cap L|$ for the largest number of lattice points in a translate of $K$.
When $\mathbf 0$ lies in the interior of $K$, write $d_K(L,\mathbf x):=\inf_{\mathbf y\in L}\|\mathbf y-\mathbf x\|_K$ for the distance to $L$ in the gauge of $K$.
For $E=E(A)$, let $V(E,L)$ denote the Voronoi cell of the origin in $L$ under $\|\cdot\|_A$. For $\mathbf x\in L$, choose $\mathbf v\in 2L$ closest to $\mathbf x$ in this norm. Then $\mathbf v-\mathbf x$ has minimum norm in $\mathbf x+2L$.
For a branching direction $\mathbf y\in L^*\setminus\{\mathbf 0\}$ and $s\in\mathbb Z$, let $H_s:=\{\mathbf x\in\mathbb R^m:\langle\mathbf x,\mathbf y\rangle=s\}$ denote the corresponding layer.
We use $n$ for the common denominator in simultaneous rational approximation and $\mathbf c$ for a separating normal.
For the integer program $\max\{\langle v,\mathbf x\rangle:A\mathbf x\leq\mathbf b,\ \mathbf x\in\mathbb Z^m\}$, we use $\operatorname{enc}\langle A,\mathbf b,v\rangle$ for the total binary encoding length of the data.
We use $F$ to denote the prescribed upper bound on the failure probability.

We write $\operatorname{enc}\langle M\rangle$ for the binary encoding length of a rational matrix $M$. For an $m\times m$ basis matrix $M$ and an integer radius bound $R\geq 1$, the oracle input length is
\[
 \operatorname{enc}\langle M,R\rangle:=m+\lceil\log_2(2R)\rceil+\operatorname{enc}\langle M\rangle.
\]

\subsection{Input and lattice notation}\label{sec:inputs}

\begin{definition}\label{def:oracle}
Let $B_2^{n}$ be the closed Euclidean unit ball, $\|\cdot\|$ the Euclidean norm and $\operatorname{enc}\langle\cdot\rangle$ the binary encoding length. At a rational query $z$, a strong separation oracle for $K$ confirms $z\in K$ or returns a rational vector $\mathbf c$ with $\langle \mathbf c,z\rangle>\sup_{x\in K}\langle \mathbf c,x\rangle$. An oracle running time counts calls and bit operations. Replies have length polynomial in the input length and query length. A zero-error algorithm returns only correct answers and terminates almost surely. Logarithms are natural unless a base is indicated.
\end{definition}

\begin{definition}\label{def:lattice}
For a lattice $L$, let $\det L$ be its covolume in its real span. Its dual lattice is
\[
 L^*:=\{y\in\operatorname{span} L:\langle y,x\rangle\in\mathbb Z\text{ for every }x\in L\}.
\]
An $L$-rational subspace is spanned by vectors of $L$. The saturation of a sublattice $M$ in $L$ is $L\cap\operatorname{span} M$. We call $M$ primitive if it equals its saturation. Let $\pi_W$ denote orthogonal projection onto $W$. For a primitive sublattice $M$ of $L$, define $W:=\operatorname{span} M$. We identify $L/M$ with the lattice $\pi_{W^\perp}(L)$. For $L\ne\{\mathbf 0\}$, the minimum root determinant of $L$ is
\[
 \min_{0\ne L'\subseteq L}\det(L')^{1/\rank(L')},
\]
where $L'$ ranges over the nonzero sublattices of $L$. For each rank, the corresponding exterior power of $L$ is discrete. Hence some sublattice attains the minimum. For the zero lattice $0=\{\mathbf 0\}$, we set $\det(0):=1$ and take the empty minimum to be $+\infty$. We call $L$ stable if $\det L=1$ and $\det M\geq1$ for every nonzero sublattice $M\subseteq L$.
\end{definition}

\begin{definition}\label{def:covering}
A convex body is a compact convex set with nonempty interior in its ambient space. Write $\operatorname{vol}_d(A)$ for the $d$-dimensional volume of $A$. A measurable set $F\subseteq\operatorname{span} L$ is $L$-covering if $L+F=\operatorname{span} L$. For $L$ of positive rank and a convex body $K$ in its span, define
\begin{align*}
 \mu(K,L)&:=\inf\{s\geq0:L+sK=\operatorname{span} L\},\\
 J_4(K,L)&:=\sup_{\pi_W}
  (\det(\pi_W(L))/\operatorname{vol}_{k}(\pi_W(K)))^{1/k} .
\end{align*}
For $j\in\{4,5\}$, $J_j(K,L)$ denotes this Kannan--Lov\'asz bound. The supremum ranges over orthogonal projections $\pi_W$ of rank $k\geq1$ onto subspaces $W$ with $L$-rational kernel in $\operatorname{span} L$. For numbers or matrices $X_1,\ldots,X_N$, the arithmetic mean is $\frac{1}{N}\sum_{i=1}^N X_i$. For convex bodies $K_1,\ldots,K_l$ and nonnegative weights $\lambda_i$ with $\sum_{i=1}^l\lambda_i=1$, we form $\sum_{i=1}^l\lambda_i K_i$ by Minkowski addition. For equal weights this gives $\frac{1}{l}\sum_{i=1}^l K_i$. A section of dimension zero has point volume one.
\end{definition}

\begin{definition}\label{def:isotropy}
A probability law is isotropic if it has mean zero and covariance $\mathrm{Id}$. For a convex body $K$, isotropy refers to $\pi_K$. The Poincar\'e constant of an isotropic log-concave random vector $X$ in $\mathbb R^n$ is the least $c$ for which the inequality
\[
 \Var[f(X)]\leq c\E[\|T_X(f)^T\|^2]
\]
holds for every locally Lipschitz function $f\colon\mathbb R^n\to\mathbb R$ with finite variance and finite energy under the law of $X$. Let $C_{\mathrm P}$ be the supremum of these Poincar\'e constants over all $n\geq1$ and all such $X$.
\end{definition}

\subsection{Fibers and their weights}\label{sec:fibers}

\begin{definition}\label{def:node}
A node is a section of the input set in a rational affine space. Let $C$ be the direction space. Relative to a rational origin, the section is $\Theta\subseteq C$ and the affine lattice is $\varsigma+G$, where $G:=C\cap\mathbb Z^{n}$ in integer coordinates. In a rational splitting of $C$, the projection $\Gamma(\bar{\mathbf x},k):=\bar{\mathbf x}$ onto the first factor has image $\Gamma(C)$ and kernel $\operatorname{kern}(\Gamma)$. Define
\[
 V:=\Gamma(\Theta),\quad
 \Theta_{\bar{\mathbf x}}:=\{k\in \operatorname{kern}(\Gamma):(\bar{\mathbf x},k)\in\Theta\},\quad
 L^{(1)}:=\Gamma(G),\quad
 \mathcal R:=G\cap \operatorname{kern}(\Gamma).
\]
Since $\operatorname{kern}(\Gamma)$ is $G$-rational, the image lattice $L^{(1)}$ has full rank in $\Gamma(C)$ and $\mathcal R$ has full rank in $\operatorname{kern}(\Gamma)$. An invertible linear map $\mathcal F$ on $\operatorname{kern}(\Gamma)$ specifies the metric by its Gram form. In these metric coordinates the lattice is $\mathcal F\mathcal R$ and its dual is $\mathcal T:=(\mathcal F\mathcal R)^*$.
\end{definition}

\begin{definition}\label{def:potential}
Let $d(X,\mathbf x):=\inf_{\mathbf z\in X}\|\mathbf x-\mathbf z\|$ denote the distance from $\mathbf x$ to $X$. For a nonempty compact set $X\subseteq\operatorname{kern}(\Gamma)$, define the Wills functional by the Gaussian distance integral
\[
 \varpi(X):=\int_{\operatorname{kern}(\Gamma)} e^{-\pi d(X,\mathbf x)^2}\d \mathbf x,\qquad
 \varpi(\emptyset):=0.
\]
Evaluating $\varpi$ on each transformed fiber gives the function $f_0$ used to define the node potential
\begin{equation}\label{eqn:node_potential_definition}
 f_0(\bar{\mathbf x}):=\varpi(\mathcal F\Theta_{\bar{\mathbf x}}),\qquad
 (N_1)_{L^{(1)}}(f_0):=\sup_{\Sigma,\theta}
 \frac{\int_{\theta+\Sigma} f_0}{\det(L^{(1)}\cap\Sigma)} .
\end{equation}
Here $\Sigma$ ranges over $L^{(1)}$-rational subspaces and $\theta$ over all shifts. When $\int_V f_0>0$, let $\operatorname{cov}(f_0)$ denote the covariance matrix of the probability density $f_0/\int_V f_0$ on $V$. For a compact convex set $X$ in $\operatorname{span} L^{(1)}$, let $(N_1)_{L^{(1)}}(\mathbf 1_X)$ be the corresponding supremum of normalized section volumes. For $1\leq j\leq 11$, $(N_j)_L$ denotes the same functional for the indicated lattice $L$. We write $N_j$ for its value at the current node when the lattice and the argument are clear. The recursion uses the potentials only in the analysis.
\end{definition}

\subsection{Linear programming and the ellipsoid method}\label{sec:gls}

\begin{lemma}\label{lem:gls}
The following guarantees hold in the bit model by the results of Gr\"otschel, Lov\'asz and Schrijver \cite{gls88}.

\textbf{(a)} Given a finite rational system $A\mathbf x\leq \mathbf b$, one can decide feasibility over $\mathbb R$ in polynomial time and, if feasible, return a rational solution of polynomial encoding length. The feasible region may be unbounded or lower dimensional.

\textbf{(b)} Let $K$ be a convex subset of a given rational affine space $E$ with a strong separation oracle as in Definition~\ref{def:oracle}. Suppose $K$ lies in a known ball in $E$ with rational center and radius $R$. Given a rational $0<r\leq R$, one can return a rational point of $K$ or certify that $K$ contains no ball of radius $r$ relative to $E$. The number of oracle calls, the query lengths and the bit complexity outside the oracle are polynomial in the dimension, the input length and $\log(2R/r)$.
\end{lemma}
\begin{proof}
\textbf{Proof of Part (a).}
Apply the rational linear programming theorem with objective zero. Whenever the system is feasible, the optimum is finite and the algorithm returns a rational optimizer of polynomial encoding length.

\textbf{Proof of Part (b).}
If $\dim E=0$, query its unique point. Otherwise use rational affine coordinates on $E$ obtained by elimination. Cramer's rule gives ratios of minors for the coefficients expressing the dependent coordinates in terms of the free ones. This gives a common rational bound $M\geq1$ of polynomial encoding length for the operator norms of the coordinate map $T\colon\mathbb R^{\dim E}\to E-E$ and its inverse. In these coordinates, $MR$ is an upper bound for the outer radius. A relative ball of radius $r$ contains the image of a ball of radius $r/M$. The finite-precision ellipsoid method either finds a feasible query or encloses the feasible set in an ellipsoid of volume smaller than that of a ball of the adjusted target radius. The latter excludes a relative ball of radius $r$ in the original coordinates. The adjusted radius ratio has logarithm polynomial in the stated parameters.
\end{proof}

\begin{lemma}\label{lem:distance}
Let $C_{10}:=2$ and $C_{12}:=5.1$. Let $K\subseteq\mathbb R^{n}$ be a convex body with a strong separation oracle as in Definition~\ref{def:oracle} and known rational inner and outer balls. Let $T(\mathbf x):=A\mathbf x+b$ be a rational affine map into $\mathbb R^d$ and let $\mathbf a\in\mathbb Q^d$ and $h\in\mathbb Q$ with $h\geq0$. The closed cube $\mathbf a+h[0,1]^d$ is a singleton when $h=0$. The following special case of ellipsoid optimization \cite[Theorem 2.5.9]{d12} holds. For rational $\epsilon>0$, one can deterministically estimate
\[
 D:=\inf_{z\in T(K)}d(\mathbf a+h[0,1]^d,z)=\min_{\mathbf x\in K}d(\mathbf a+h[0,1]^d,T(\mathbf x))
\]
to additive error $\epsilon$. The running time depends polynomially on the data length and on $\log(2+1/\epsilon)$. In particular, for rational $a\geq0$ and $g>0$, one can accept if $D\leq a$ and reject if $D>a+g$, with either answer allowed in the gap.
\end{lemma}
\begin{proof}
Let $x_0$ be the center of the given inner ball of radius $r$. Increase the given outer radius $R$ by the distance in $\|\cdot\|_1$ between the centers.
We have
\[
 x_0+rB_2^{n}\subseteq K\subseteq x_0+RB_2^{n},
\]
where the first step follows from the inner ball assumption, and the last step follows from the triangle inequality, since the distance between the centers is at most their distance in $\|\cdot\|_1$.

The function $f(\mathbf x):=d(\mathbf a+h[0,1]^d,T(\mathbf x))$ is convex and $L$-Lipschitz for $L:=1+\sum_{i,j}|A_{ij}|$. For rational $t\geq0$, the set
\[
 C_t:=\{\mathbf x\in K:f(\mathbf x)\leq t\}
\]
has a strong separation oracle. First test membership in $K$. For $\mathbf x\in K$, clip coordinate $i$ of $T(\mathbf x)$ to $[a_i,a_i+h]$ for each $i$, obtaining $q$. Compare $\|T(\mathbf x)-q\|^2$ with $t^2$ exactly. At a violation the gradient $2A^T(T(\mathbf x)-q)$ of the convex function $f^2$ strictly separates $\mathbf x$ from $C_t$ by the supporting hyperplane inequality. A zero gradient at a violation certifies emptiness.

Define $\alpha:=\min\{1,\epsilon/(C_{12}RL)\}$. If ${\mathbf x}_*$ minimizes $f$ on $K$, the ball
\[
 (1-\alpha){\mathbf x}_*+\alpha(x_0+rB_2^{n})
\]
lies in $K$ by convexity. Every point $y$ of this ball is within $2R\alpha$ of ${\mathbf x}_*$ because both ${\mathbf x}_*$ and the inner ball lie in the outer ball. We have
\[
 f(y)\leq D+2RL\alpha\leq D+\epsilon/C_{10},
\]
where the first step follows from the $L$-Lipschitz bound at ${\mathbf x}_*$, and the last step follows from $\alpha\leq \epsilon/(C_{12}RL)$ and $2/C_{12}<1/C_{10}$.

Run the ellipsoid method of Lemma~\ref{lem:gls}(b) on $C_t$ with radius $\alpha r$. A returned point implies $D\leq t$, while exclusion of such a ball implies $D>t-\epsilon/C_{10}$.

For a vertex $q_0$ of $\mathbf a+h[0,1]^d$, let $l:=0$ and $u:=\|T(x_0)-q_0\|_1$ initially. At each step, let $t:=(l+u)/C_{10}$. If the test at $t$ returns a feasible point, let $u:=t$. Otherwise let $l:=t$. We maintain the invariant
\[
 l-\epsilon/C_{10}\leq D\leq u,
\]
where the first step follows initially from $D\geq0$ and after each increase of $l$ from the exclusion of a ball of radius $\alpha r$, and the last step follows initially by testing $x_0,q_0$ and after each decrease of $u$ from the feasible point returned at $t$. Thus $u-D\leq u-l+\epsilon/C_{10}$, so $u-l\leq \epsilon/C_{10}$ suffices for error at most $\epsilon$. The number of halvings and all query lengths are polynomial in the stated parameters. For the claimed test, let $\epsilon:=g/C_{12}$ and accept when $u\leq a+g/C_{10}$.
\end{proof}

\begin{lemma}\label{lem:rounding}
Let $C_1:=37.1$, $C_2:=11.3$, and $C_3:=1.5$. Let $K\subseteq\mathbb R^m$, $m\geq1$, be a possibly empty compact convex set with a strong separation oracle as in Definition~\ref{def:oracle} and a known rational outer ball. Given a rational $v>0$, one can deterministically compute a rational center $\mathbf t$ and a nonsingular rational matrix $A$ such that $E:=AB_2^m=E((AA^T)^{-1})$ satisfies $K\subseteq \mathbf t+E$ and at least one of
\[
 \operatorname{vol}_m(E)\leq v,\qquad \mathbf t+(m+1)^{-2}E\subseteq K .
\]
The number of oracle calls, the query and output lengths and the bit complexity are polynomial in $m$ and the input length, including the encoding of $v$. If $K$ contains a ball of known rational radius $r>0$, let $v:=(r/m)^m$. This choice guarantees the inner inclusion. Both inclusions then persist under any affine map, with the same dilation factor.
\end{lemma}
\begin{proof}
We adapt Dadush's ellipsoidal rounding argument~\cite[Theorem~2.5.10]{d12} to obtain the inner ellipsoid $\mathbf t+(m+1)^{-2}E$ in the second alternative. Translate the outer ball to the origin and increase its radius $R$ to at least one. Initially, let $\mathbf t:=0$ and $A:=R\mathrm{Id}$. Stop if $2^m|\det A|\leq v$, since the unit ball lies in the cube of side two. Otherwise define $h:=1/(3m)$ and query $\mathbf t\pm hA\mathbf e_i$ for all coordinate vectors $\mathbf e_i$. If all queries are accepted, convexity gives the image under $z\to \mathbf t+Az$ of the ball $\{z:\|z\|_1\leq h\}$. This contains $\mathbf t+(h/\sqrt m)E$ by Cauchy--Schwarz. The arithmetic--geometric mean inequality applied to $m/3,m/3,m/3,1$ gives $(m+1)^2\geq3m^{C_3}$, proving the inner inclusion.

For a rejected query with nonzero separating normal $\mathbf c$, define $u:=A^T \mathbf c/\|A^T \mathbf c\|$. If the normal is zero, it certifies emptiness and we let $u:=\mathbf e_1$. In unit ball coordinates every feasible $z$ satisfies $u^T z\leq h$ by separation at the query. With $C_1,C_2$ from Definition~\ref{def:oracle}, define
\[
 s:=1/(C_1m),\qquad \eta:=s/(C_2m),\qquad M:=A(\mathrm{Id}-suu^T),\qquad \mathbf t_*:=\mathbf t-sAu .
\]
For $x:=\mathbf t+Az\in K$, let $t:=u^T z$ and $z_\perp:=z-tu$. The map $\mathrm{Id}-suu^T$ fixes $z_\perp$ and multiplies $u$ by $1-s$.
We have
\[
 \|M^{-1}(x-\mathbf t_*)\|^2=\|z_\perp\|^2+(t+s)^2/(1-s)^2
 \leq 1-t^2+(t+s)^2/(1-s)^2,
\]
where the first step follows from the orthogonal decomposition of $A^{-1}(x-\mathbf t_*)$ into $z_\perp$ and $(t+s)u$, and the last step follows from $\|z_\perp\|^2+t^2\leq1$, since $x\in \mathbf t+E$.

The bound is convex on $[-1,h]$ and equals one at $-1$. At $h$ we estimate its excess.
We have
\[
 \frac{(h+s)^2}{(1-s)^2}-h^2
 =\frac{s(2h+2h^2+s-sh^2)}{(1-s)^2}
 \leq\frac{s(2h+2h^2+s)}{(1-s)^2}
 \leq\frac{s}{m}\frac{8/9+1/C_1}{(1-1/C_1)^2}<\frac{s}{m},
\]
where the first step follows by expanding the common numerator $(h+s)^2-h^2(1-s)^2$, the second step follows by dropping $-sh^2$, the third step follows from $h=1/(3m)$ and $s=1/(C_1m)$ since $2mh+2mh^2\leq8/9$ and $1-s\geq1-1/C_1$, and the last step follows from $(8/9+1/C_1)/(1-1/C_1)^2<1$. Thus the squared norm is at most $1+C_2\eta$, so the norm is at most $1+C_2\eta/2\leq1+6\eta$ since $C_2<12$.

Choose rational $\mathbf t',A'$ with $\|M^{-1}(\mathbf t'-\mathbf t_*)\|\leq\eta$ and $\|M^{-1}A'-(1+8\eta)\mathrm{Id}\|_2\leq\eta$. Then $\|M^{-1}(x-\mathbf t')\|\leq1+7\eta$, while the singular values of $M^{-1}A'$ lie between $1+7\eta$ and $1+9\eta$. Hence $x\in \mathbf t'+A'B_2^m$. The map $\mathrm{Id}-suu^T$ has determinant $1-s$, so $\det M=(1-s)\det A$.
We have
\[
 \frac{|\det A'|}{|\det A|}=(1-s)|\det(M^{-1}A')|
 \leq(1-s)(1+9\eta)^m\leq e^{-s+9m\eta}\leq e^{-s/C_2},
\]
where the first step follows from multiplicativity of the determinant, the second step follows from the upper bound $1+9\eta$ on each of the $m$ singular values of $M^{-1}A'$, the third step follows from $1+y\leq e^y$ applied to $-s$ and $9\eta$, and the last step follows from $\eta=s/(C_2m)$ and $C_2-9>1$.

Replace $\mathbf t,A$ by $\mathbf t',A'$ and repeat. Let $H$ be the least nonnegative integer with $2^H v\geq(2R)^m$. The determinant bound forces termination within $N:=\lceil C_1C_2m(H+1)\rceil$ updates. The singular-value estimate for $M^{-1}A'$ and the inequality $1-s\geq 1/C_{10}$ show that each update retains at least half the previous lower bound on the least singular value of $A$. After $j$ updates this lower bound is $1/C_{10}^j$. Thus before each update $\|M^{-1}\|_2\leq2^N$. Round $\mathbf t_*$ and $(1+8\eta)M$ entrywise to a dyadic mesh of size at most $\eta/(C_{10}^Nm)$, taking the largest such power of two. Each Euclidean or operator norm error is at most $\eta/C_{10}^N$, as required. The matrix $uu^T$ is rational and rounding the center needs only comparisons with a square root of a rational number. Each step at most doubles the operator norm of $A$ and moves the center by at most $\|A\|_2+1$. These bounds and the mesh give polynomial bit lengths throughout.

Finally, a ball of radius $r$ contains a cube of side $2r/m$, whose volume exceeds $(r/m)^m$. This excludes the small-volume outcome. An affine map sends the common center to its image and acts on both centered ellipsoids by its linear part, proving the final assertion.
\end{proof}

\subsection{Basis reduction}\label{sec:lll}

\begin{lemma}\label{lem:lll}
Let $L$ be a lattice of rank $m\geq1$ given by a rational basis or by the positive definite rational Gram matrix of a basis. In deterministic polynomial bit time one can compute a unimodular change of basis giving a size-reduced LLL basis $\mathbf b_1,\ldots,\mathbf b_m$ with reduction parameter $3/4$. For the Gram--Schmidt vectors $\mathbf b_i^*$, set $d_i:=\|\mathbf b_i^*\|$. Then
\[
 \begin{gathered}
 d_{i+1}\geq d_{i}/\sqrt{2}\quad(1\leq i<m),\\
 \|\mathbf b_1\|\leq 2^{(m-1)/C_{12}}(\det L)^{1/m},\qquad d_m\geq 2^{-(m-1)/C_{12}}(\det L)^{1/m}.
 \end{gathered}
\]
\end{lemma}
\begin{proof}
We use the basis reduction algorithm of Lenstra, Lenstra and Lov\'asz~\cite{lll82} with parameter $7/8$, which also gives a $3/4$-reduced basis. The polynomial bit bound holds for this fixed parameter since size reduction preserves the product of the squared prefix covolumes and each swap multiplies it by a factor smaller than $7/8$. For a rational basis, clear all denominators by one common positive integer, apply the algorithm to the integral basis and undo the scaling. The product of the denominators has polynomial bit length. A common scaling preserves the Gram--Schmidt coefficients and the reduction conditions.

For a rational Gram matrix $G$, rational elimination gives $G=P_1\Delta P_1^T$ with $\Delta$ positive diagonal and all entries of polynomial bit length by the minor formulas. Each pivot $a/b>0$ with $a,b$ positive integers is a sum of polynomially many rational squares. Indeed, expand $ab$ in binary, express $2^{2j}$ as $(2^j)^2$ and $2^{2j+1}$ as two copies of $(2^j)^2$, and divide the square roots by $b$. Using disjoint coordinates for the pivots gives a rational matrix $S$ with $S^T S=\Delta$. The columns of $SP_1^T$ have Gram matrix $G$, so the same unimodular change of basis applies to the original lattice.

Let $\mu_{i+1,i}$ be the coefficient of $\mathbf b_{i}^*$ in the orthogonal expansion of $\mathbf b_{i+1}$. The Lov\'asz condition gives
\[
 d_{i+1}^2\geq(7/8-\mu_{i+1,i}^2)d_{i}^2,
\]
and size reduction gives $|\mu_{i+1,i}|\leq 1/C_{10}$. Since $(5/8)^4>1/8$ and $3/4<4/C_{12}$, we have $7/8-1/C_{10}^2=5/8>2^{-4/C_{12}}>1/C_{10}$. This proves the first bound and gives the stronger ratio $d_{i+1}/d_{i}\geq 2^{-2/C_{12}}$. Iterating this ratio forward gives $d_{i}\geq2^{-2(i-1)/C_{12}}d_1$, and iterating it backward gives $d_{i}\leq2^{2(m-i)/C_{12}}d_m$. Taking geometric means and using
\[
 \prod_{i=1}^m d_{i}=\det L
\]
and $d_1=\|\mathbf b_1\|$ proves the two endpoint bounds.
\end{proof}

\subsection{Closest vectors}\label{sec:cvp}

\begin{lemma}\label{lem:cvp}
Let $B$ be a rational $d\times k$ matrix of rank $k$, let $L:=B\mathbb Z^k$, and let $s,t\in\mathbb Q^d$. Let $A$ be a rational symmetric positive definite matrix and define $\|x\|_{A}^2:=x^T Ax$. Using the algorithm of Micciancio and Voulgaris~\cite{mv13} for the Euclidean closest vector problem ($\ell_2$-CVP), one can deterministically find a point of $s+L$ minimizing $\|x-t\|_{A}$ in $2^{O(k)}\operatorname{poly}(\operatorname{enc}\langle B,A,s,t\rangle)$ bit operations, where $\operatorname{enc}\langle B,A,s,t\rangle$ is the binary input length. Within the same bound one can find a vector of minimum $A$-norm in each coset of $2L$ in $L$.
\end{lemma}
\begin{proof}
For $k=0$ the outputs are $s$ and $0$. For $k>0$, let $G_A:=B^T AB$ and $y:=G_A^{-1}B^T A(t-s)$. Completing the square gives $\|s+Bz-t\|_{A}^2=(z-y)^T G_A(z-y)+c$ for a constant $c$ independent of $z$. Choose a common positive denominator $q$ for $G_A$ and $y$. Set $u:=qy$ and consider $\|qz-u\|_{qG_A}^2=(qz-u)^T(qG_A)(qz-u)$ for $z\in\mathbb Z^k$.
We have
\[
 \|qz-u\|_{qG_A}^2=q^2(z-y)^T(qG_A)(z-y)=q^3(z-y)^T G_A(z-y),
\]
where the first step follows from $qz-u=q(z-y)$, and the last step factors out $q$ from $qG_A$. Thus $\|qz-u\|_{qG_A}^2$ has the same minimizers as the original objective and takes integer values because $qG_A$ and $u$ are integral.

At $z=0$ the squared norm is $\|u\|_{qG_A}^2$. Set $\epsilon:=1/(C_{10}(\|u\|_{qG_A}^2+1))$. Factor $qG_A=TU_1T^T$ by rational elimination with $U_1$ positive diagonal. For $j=2,3$, let $U_j$ denote this same diagonal factor. For each $i$, bisect a dyadic interval containing $\sqrt{(U_1)_{ii}}$ until its width is at most $\epsilon/3$ times its positive lower endpoint. Let $a_i$ be the upper endpoint. We have
\[
 (U_2)_{ii}\leq a_i^2\leq(1+\epsilon)(U_2)_{ii},
\]
where the first step follows from the choice of the upper endpoint, and the last step follows from $a_i\leq(1+\epsilon/3)\sqrt{(U_2)_{ii}}$, since $(1+\epsilon/3)^2\leq1+\epsilon$ for $0<\epsilon\leq 1/C_{10}$. The minor formulas give polynomial bit lengths for the pivots, so bisection takes polynomial time in $\operatorname{enc}\langle B,A,s,t\rangle$.

Define $C:=\operatorname{diag}(a_1,\ldots,a_k)T^T$ and $P(z):=\|qCz-Cu\|^2$. For $w:=T^T(qz-u)$, the factorization gives $\|qz-u\|_{qG_A}^2=\sum_i (U_3)_{ii}w_i^2$, and the definition of $C$ gives $P(z)=\sum_i a_i^2w_i^2$.
We have
\[
 \|qz-u\|_{qG_A}^2\leq\|qCz-Cu\|^2\leq(1+\epsilon)\|qz-u\|_{qG_A}^2,
\]
where the first step follows from multiplying $(U_3)_{ii}\leq a_i^2$ by $w_i^2\geq0$ and summing over $i$, and the last step follows from summing $a_i^2w_i^2\leq(1+\epsilon)(U_3)_{ii}w_i^2$ over $i$.

Clearing denominators in $qC,Cu$ by one factor scales all distances equally. Thus the $\ell_2$-CVP algorithm of Micciancio and Voulgaris~\cite{mv13} returns a minimizer $z$ of $P$. Let $z_*$ minimize $\|qz-u\|_{qG_A}^2$ over $z\in\mathbb Z^k$.
We have
\[
 \begin{aligned}\|qz_*-u\|_{qG_A}^2&\leq \|qz-u\|_{qG_A}^2\leq P(z)\leq P(z_*)\leq(1+\epsilon)\|qz_*-u\|_{qG_A}^2\\ &\leq \|qz_*-u\|_{qG_A}^2+\epsilon \|u\|_{qG_A}^2<\|qz_*-u\|_{qG_A}^2+1,\end{aligned}
\]
where the first step follows from the minimality of $z_*$, the second step follows from the lower bound on $P(z)$, the third step follows from the minimality of $z$ for $P$, the fourth step follows from the upper bound on $P$ at $z_*$, the fifth step follows from $\|qz_*-u\|_{qG_A}^2\leq \|u\|_{qG_A}^2$ because $0$ is a candidate, and the last step follows from $\epsilon \|u\|_{qG_A}^2<1$, since the denominator $2(\|u\|_{qG_A}^2+1)$ exceeds $\|u\|_{qG_A}^2$.

Integrality gives $\|qz-u\|_{qG_A}^2=\|qz_*-u\|_{qG_A}^2$. The Euclidean instance has dimension $k$ and polynomial encoding length, giving the claimed time bound.

For each $\mathbf e\in\{0,1\}^k$ take target zero in the affine lattice $B\mathbf e+2B\mathbb Z^k$. These are exactly the $2^k$ cosets, so all calls together take $2^{O(k)}\operatorname{poly}(\operatorname{enc}\langle B,A,s,t\rangle)$ bit operations.
\end{proof}

\subsection{The Poincar\'e inequality for log-concave laws}\label{sec:kls}

\begin{lemma}[Dimension-free Poincar\'e inequality, Song and Zhang~{\cite[Theorem~1.1]{sz26_kls}}]\label{lem:kls}
The universal Poincar\'e constant in Definition~\ref{def:isotropy} satisfies $1\leq C_{\mathrm P}<\infty$. For every isotropic log-concave random vector $X$ in $\mathbb R^n$ and every locally Lipschitz $f\colon\mathbb R^n\to\mathbb R$ with $\E[\|T_X(f)^T\|^2]<\infty$, we have $f(X)\in X_2$ and
\[
 \Var[f(X)]\leq C_{\mathrm P}\E[\|T_X(f)^T\|^2].
\]
In particular, this inequality holds for $X:=\operatorname{cov}(Y)^{-1/C_{10}}(Y-\E[Y])$ whenever $Y$ is log-concave and $\operatorname{cov}(Y)$ is positive definite.
\end{lemma}
\begin{proof}
The cited theorem gives square integrability and a Poincar\'e bound independent of $n$ and the law of $X$. Taking the supremum in Definition~\ref{def:isotropy} gives $C_{\mathrm P}<\infty$. For $\|\mathbf v\|=1$, let $f(x):=\mathbf v^T x$. We have
\[
 \Var[f(X)]=1=\E[\|T_X(f)^T\|^2],
\]
where the first step follows from isotropy in Definition~\ref{def:isotropy}, since the variance in direction $\mathbf v$ is $\|\mathbf v\|^2$, and the last step follows from $T_x(f)^T=\mathbf v$ everywhere. Thus each such law has Poincar\'e constant at least one. The stated affine transformation preserves log-concavity and gives mean zero and covariance $\operatorname{cov}(Y)^{-1/C_{10}}\operatorname{cov}(Y)\operatorname{cov}(Y)^{-1/C_{10}}=\mathrm{Id}$.
\end{proof}

\subsection{Covolumes under rank-one contractions}\label{sec:rank_one_covolume}

\begin{lemma}[Sylvester's determinant identity, Lemma 2.6 in \cite{sz26_bm}]\label{lem:sylvester}
For $\mathscr{U}_{1},\mathscr{V}_{1}\in\mathbb R^{d\times k}$ one has
\[
 \det(I_d+\mathscr{U}_{1}\mathscr{V}_{1}^T)=\det(I_k+\mathscr{V}_{1}^T \mathscr{U}_{1}).
\]
\end{lemma}
\begin{proof}
As in Song and Zhang~\cite[Lemma~2.6]{sz26_bm}, consider the block matrix
\[
 \begin{pmatrix}I_d&\mathscr{U}_{1}\\-\mathscr{V}_{1}^T&I_k\end{pmatrix}.
\]
Adding $\mathscr{V}_{1}^T$ times the first block row to the second gives a block triangular matrix with determinant $\det(I_k+\mathscr{V}_{1}^T \mathscr{U}_{1})$. Starting from the original matrix and subtracting $\mathscr{U}_{1}$ times the second block row from the first gives determinant $\det(I_d+\mathscr{U}_{1}\mathscr{V}_{1}^T)$. Both operations preserve the determinant.
\end{proof}

\begin{lemma}[Lemma~3.13 of Song and Zhang~\cite{sz26_bm}]\label{lem:rank_one_covolume}
Let $L$ be a lattice in a Euclidean space, $W:=\operatorname{span} L$, $\mathscr{U}_{2}$ a unit vector and $f\geq0$. Define $T:=e^{-f\mathscr{U}_{2}\mathscr{U}_{2}^T}$. Then
\[
 \frac{\det(TL)}{\det L}=\sqrt{1-(1-e^{-2f})\|\pi_W\mathscr{U}_{2}\|^2}.
\]
This ratio is at most one and equals $e^{-f}$ if $\mathscr{U}_{2}\in W$. Composing $T$ with an injective linear contraction cannot increase the ratio.
\end{lemma}
\begin{proof}
For $L=\{\mathbf 0\}$ both covolumes are one. Otherwise let $B$ have orthonormal columns spanning $W$ and let $BH$ be a basis matrix of $L$, where $H$ is square and nonsingular. Since $B^T B=\mathrm{Id}$, the Gram matrix of $BH$ is $H^T H$ and $(\det L)^2=(\det H)^2$.
We have
\[
 (\det(TL))^2=\det(H^T B^T T^T TBH)=(\det H)^2\det(B^T T^T TB),
\]
where the first step follows from the Gram determinant formula for the basis $TBH$, and the last step follows from multiplicativity of the determinant for the three square factors $H^T$, $B^T T^T TB$ and $H$.

Dividing by $(\det L)^2$ cancels $(\det H)^2$ in the squared ratio.

We use the determinant reduction from the proof of Lemma~3.13 of Song and Zhang~\cite{sz26_bm} with a single column. Define $\beta:=1-e^{-2f}$ and $z:=B^T \mathscr{U}_{2}$. Since $\mathscr{U}_{2}\mathscr{U}_{2}^T$ is an orthogonal projection, $T^T T=\mathrm{Id}-\beta \mathscr{U}_{2}\mathscr{U}_{2}^T$.
We have
\[
 \det(B^T T^T TB)=\det(B^T B-\beta zz^T)
 =\det(\mathrm{Id}-\beta zz^T)=1-\beta\|z\|^2,
\]
where the first step follows from substituting the formula for $T^T T$ with $z=B^T \mathscr{U}_{2}$, the second step follows from orthonormality of the columns of $B$, and the last step follows from Lemma~\ref{lem:sylvester} with $\mathscr{U}_{1}:=-\beta z$ and $\mathscr{V}_{1}:=z$, since the resulting determinant has size one.

Now $\|z\|=\|\pi_W\mathscr{U}_{2}\|$. Taking the positive square root gives the formula and both stated bounds. Finally, the restriction of an injective linear contraction to $TW$ has all singular values in $(0,1]$. Their product is the additional covolume factor.
\end{proof}

\subsection{Integer bases and polyhedra}\label{sec:ip_integer_bases}

\begin{lemma}\label{lem:normal_forms}
Given rational linear equations in integer variables, one can decide solvability, return a particular solution when one exists and compute a basis of the integer kernel in polynomial bit time. The same bound holds for computing a basis of the image of a lattice, its intersection with a rational subspace and the saturation of a sublattice, in rational basis coordinates. A primitive sublattice basis extends to a basis of the lattice. A sublattice of index $I$ has a Hermite basis with entries of absolute value at most $I$ in the parent basis.
\end{lemma}
\begin{proof}
Clear denominators and use the polynomial-time Smith and Hermite normal form algorithms of Kannan and Bachem~\cite{kb79}, including their unimodular multipliers. For $A\mathbf x=\mathbf b$, choose unimodular $U,V$ so that $S:=UAV$ is in Smith normal form. With $y:=V^{-1}\mathbf x$, the equations $Sy=U\mathbf b$ require divisibility at the nonzero diagonal entries and zero right sides in the remaining rows. The free columns of $V$ give the integer kernel. The nonzero columns of $U^{-1}S$ give an image basis. To intersect with a rational subspace impose its defining equations on lattice coordinates. Taking the subspace to be the span of the given sublattice computes its saturation.

For a primitive inclusion all nonzero Smith factors equal one. Thus some basis of the sublattice extends, and a change of basis in this block extends by the identity on the complement. In full rank the positive Hermite pivots have product $I$ and each reduced entry is smaller than its pivot. Rational elimination and the common denominators have polynomial bit cost by the minor formulas.
\end{proof}

\begin{lemma}\label{lem:recession}
Let $P:=\{\mathbf x\in\mathbb R^d:\mathbf x\geq0,\ A\mathbf x\leq \mathbf b\}$ be nonempty, $d\geq1$. Every point of $P$ is a convex combination of vertices plus a nonnegative combination of at most $d$ extreme ray generators of $C:=\{v\geq0:Av\leq0\}$. Vertices and extreme rays have respectively $d$ and $d-1$ independent tight constraint normals. A linear objective is bounded above on $P$ exactly when it is nonpositive on $C$.
\end{lemma}
\begin{proof}
Slice the cone $\mathbf x\geq0$, $t\geq0$, $A\mathbf x\leq t\mathbf b$ by $t+\sum_i {\mathbf x}_i=1$. The slice is compact. A point whose tight equations, including the slice equation, do not have full rank is a convex combination of two endpoints obtained by moving in a common null direction. Each endpoint gains an independent tight equation. Iteration expresses the point as a convex combination of vertices. These vertices generate extreme rays of the cone since every nonzero cone vector has a unique positive rescaling in the slice. Rays with $t>0$ normalize at $t=1$ to vertices of $P$, and those with $t=0$ are extreme rays of $C$. Applying the decomposition to $(\mathbf x,1)$ gives the assertion about coefficients. A linear dependence among more than $d$ generators permits adjusting their positive coefficients until one vanishes. Repeat to obtain the stated count. The same null direction argument gives the two rank assertions. The objective criterion now follows from the decomposition and $P+C\subseteq P$.
\end{proof}

\begin{lemma}\label{lem:minima_product}
For a lattice $L$ of rank $k\geq1$, the $i$th successive minimum $\lambda_i:=\lambda_i(B_2^k,L)$ is the least radius of a closed Euclidean ball about zero containing $i$ independent vectors of $L$. Then
\[
 \operatorname{vol}_k(B_2^k)\prod_{i=1}^k\lambda_i\leq 2^k\det L.
\]
\end{lemma}
\begin{proof}
Choose each successive vector shortest outside the span of its predecessors. Its length is $\lambda_i$ by independence and monotonicity. Take orthonormal coordinates adapted to these successive spans. A nonzero lattice vector whose last nonzero coordinate is $j$ has length at least $\lambda_j$, so it lies outside the open ellipsoid with semiaxes $\lambda_i$. Translates by $L$ of this ellipsoid scaled by $1/C_{10}$ have disjoint interiors, since any overlap would give a nonzero lattice difference inside the original open ellipsoid. Integrating over a fundamental domain gives the bound.
\end{proof}

\subsection{Volume, conductance and sampling}\label{sec:ip_sampling_tools}

\begin{lemma}\label{lem:brunn}
Let $d\geq1$. For nonempty compact sets $A,B\subseteq\mathbb R^d$ and $0\leq t\leq1$,
\[
 \operatorname{vol}_d((1-t)A+tB)^{1/d}\geq (1-t)\operatorname{vol}_d(A)^{1/d}+t\operatorname{vol}_d(B)^{1/d}.
\]
\end{lemma}
\begin{proof}
First take finite unions of closed axis-parallel grid boxes of positive volume, with a separate grid for each set. By scaling each set to volume one and adjusting the weights proportionally to its original volume to the power $1/d$, it suffices to prove a lower bound of one for equal unit volumes. Induct on the total number of occupied cells. For one box on each side multiply the weighted arithmetic--geometric mean inequalities for the side lengths.

Otherwise split a multicell set along a grid hyperplane with positive volume on both sides. Split the other set by a parallel hyperplane in the same proportions, possible by continuity. For each pair of corresponding parts the first cell count decreases and the other does not increase. After common rescaling, induction bounds each weighted sum from below in volume by the common volume of its two parts. The two sums lie on opposite sides of the weighted intermediate hyperplane, so the bounds add. Finally approximate each compact set from outside by the decreasing unions of closed dyadic cells meeting it. The weighted sums decrease to the required sum by compactness, so continuity of volume from above proves the claim.
\end{proof}

\begin{lemma}\label{lem:cheeger}
Let $P$ be a symmetric stochastic matrix on $N\geq2$ states with diagonal entries at least $1/C_{10}$. Suppose $\sum_{i\in S,j\notin S}P_{ij}\geq\phi |S|$ whenever $|S|\leq N/C_{10}$, for $\phi>0$. From any state the total variation distance to uniform after $j$ steps is at most $(1/C_{10})\sqrt N e^{-j\phi^2/C_{10}}$.
\end{lemma}
\begin{proof}
Define $\mathcal E(g):=\tfrac{1}{C_{10}}\sum_{i,l}P_{il}(g_i-g_l)^2$. Let $g\geq0$ be supported on at most $N/C_{10}$ states. For $t\geq0$, let $S_t:=\{i:g_i^2>t\}$ and define $A:=\sum_{i,l}P_{il}(g_i+g_l)^2$.
We have
\[
 \phi\|g\|^2\leq \frac{1}{C_{10}}\sum_{i,l}P_{il}|g_i^2-g_l^2|
 \leq \frac{\sqrt{2\mathcal E(g)A}}{C_{10}}\leq\sqrt{2\mathcal E(g)}\|g\|,
\]
where the first step follows from integrating the cut bound for $S_t$ over $t\geq0$, the second step follows from Cauchy--Schwarz with weights $P_{il}$ after factoring the difference of squares, and the last step follows from $A\leq4\|g\|^2$, since $(g_i+g_l)^2\leq2g_i^2+2g_l^2$ and every row and column sums to one. Each state contributes $g_i^2$ to the integrated size. Each pair is separated for an interval of length $|g_i^2-g_l^2|$, and symmetry accounts for the factor $1/C_{10}$.

For mean-zero $f$, subtract a median and apply the estimate to the positive and negative parts. Their energies sum to at most $\mathcal E(f)$ and their squared norms sum to at least $\|f\|^2$. Thus $\mathcal E(f)\geq \phi^2\|f\|^2/C_{10}$. Since $2P-\mathrm{Id}$ is symmetric stochastic, $P$ has nonnegative spectrum. The initial Euclidean distance to uniform is at most one and is multiplied by at most $1-\phi^2/C_{10}$ per step. The norm $\|\cdot\|_1$ is at most $\sqrt N$ times the Euclidean norm, proving the claim.
\end{proof}

\begin{lemma}\label{lem:hoeffding}
Let $C_{11}:=4$. Let $X_1,\ldots,X_N$ be independent, each taking values in an interval of length at most $b>0$. Let $b_1:=N^{-1}\sum_iX_i$. For $t>0$,
\[
 \Pr[|b_1-\E[b_1]|\geq t]\leq 2\exp(-2Nt^2/b^2).
\]
\end{lemma}
\begin{proof}
The log moment generating function of $X_i-\E[X_i]$ and its derivative vanish at zero. Its second derivative is the variance under exponential tilting, at most $b^2/C_{11}$ by comparison with the interval midpoint. Thus its value at $s$ is at most $s^2b^2/(2C_{11})$. Multiplication of the moment generating functions and the exponential tail bound at $s:=4t/b^2$ give the upper tail. Negate all variables for the lower tail and add.
\end{proof}

\subsection{Log-concave marginals}\label{sec:ip_marginals}

\begin{lemma}[Lemma 2.7 in Song and Zhang \cite{sz26_bm}]\label{lem:prekopa}
Let $h\colon\mathbb R^p\times\mathbb R^q\to[0,\infty)$ be measurable and log-concave, and suppose $H(x):=\int_{\mathbb R^q}h(x,y)\d y$ is finite for every $x$. Then $H$ is log-concave for these pointwise values. For bounded $h$ with $h(x,y)=0$ whenever $y$ lies outside a fixed compact set independent of $x$.
\end{lemma}
\begin{proof}
For each positive integer $j$, define $h_j(x,y):=\min\{h(x,y),j\}$ when $\|y\|\leq j$ and $h_j(x,y):=0$ otherwise. Capping $\log h$ at $\log j$ preserves concavity on its domain, and restricting to the convex set $\|y\|\leq j$ preserves log-concavity. Thus $h_j$ is measurable, log-concave, bounded by $j$ and supported in the same compact $y$-ball for every $x$. Applying the cited theorem to $h_j$ gives, for $0<t<1$ and $H_j(x):=\int_{\mathbb R^q}h_j(x,y)\d y$,
\[
 H_j((1-t)x+tx')\geq H_j(x)^{1-t}H_j(x')^t.
\]
Since $h_j$ increases to $h$, monotone convergence at the three fixed arguments proves the claim, including when a fiber integral vanishes.
\end{proof}

\begin{lemma}[Lemmas 2.5 and 2.14 in Song and Zhang \cite{sz26_mls}]\label{lem:mls}
Let $C_5:=17.5$. Let $f$ be a bounded compactly supported log-concave probability density on $\mathbb R^{n}$, $n\geq1$, with positive definite covariance $\operatorname{cov}(f)$. Define $H(f):=-\int f\log f$, with $0\log0:=0$. There is an absolute $\mathscr{E}_{1}$ such that
\[
 e^{-H(f)/n}(\det\operatorname{cov}(f))^{1/(C_{10}n)}\leq \mathscr{E}_{1}.
\]
In particular, if a convex body $K$ satisfies $\operatorname{cov}(f_K)=a\mathrm{Id}$, then
\[
 \sqrt a\leq \mathscr{E}_{1}\operatorname{vol}_{n}(K)^{1/n}.
\]
\end{lemma}
\begin{proof}
For $X$ of density $f$, let $Y:=\operatorname{cov}(f)^{-1/C_{10}}(X-\mathbf b(f))$ have density $f_1$. Then $Y$ is isotropic and $H(f_1)=H(f)-(\log\det\operatorname{cov}(f))/C_{10}$. It suffices to bound $H(f_1)$ below by $-O(n)$.

For smooth $h$ let $h_0:=h-\E[h(Y)]$ and define $L_{\mathscr{T}_{2}}(T_{\cdot}(h)^T):=\E[\langle \mathscr{T}_{2},Y\rangle h(Y)]$.
We have
\[
 |L_{\mathscr{T}_{2}}(T_{\cdot}(h)^T)|=|\E[\langle \mathscr{T}_{2},Y\rangle h_0(Y)]|
 \leq\|\mathscr{T}_{2}\|\sqrt{\Var[h(Y)]}
 \leq\sqrt{C_{\mathrm P}}\|\mathscr{T}_{2}\|\sqrt{\E[\|T_Y(h)^T\|^2]},
\]
where the first step follows from $\E[Y]=0$, the second step follows from Cauchy--Schwarz and isotropy, and the last step follows from the Poincar\'e inequality in Lemma~\ref{lem:kls}. Here isotropy gives $\E[\langle \mathscr{T}_{2},Y\rangle^2]=\|\mathscr{T}_{2}\|^2$.

Thus $L_{\mathscr{T}_{2}}$ extends continuously to the $X_2(f_1)$ closure of smooth gradients. Lemma~\ref{lem:riesz} gives representatives $\mathscr{T}_{3}(Y)\mathscr{T}_{2}$ linear in $\mathscr{T}_{2}$ with
\[
 \E[\langle \mathscr{T}_{3}(Y)\mathscr{T}_{2},T_Y(h)^T\rangle]=\E[\langle \mathscr{T}_{2},Y\rangle h(Y)],
 \qquad \E[\|\mathscr{T}_{3}(Y)\mathscr{T}_{2}\|^2]\leq C_{\mathrm P}\|\mathscr{T}_{2}\|^2.
\]
Testing the representation with $h(y):=\langle w,y\rangle$ gives $\E[\mathscr{T}_{3}(Y)]=\mathrm{Id}$ by isotropy. Define $b:=(1-1/C_{12})/C_{\mathrm P}$, $s:=1-1/(C_{12}C_{\mathrm P})$ and $\lambda:=(1-1/C_{12}^2)/C_{\mathrm P}$. Isotropy and the Poincar\'e inequality for linear functions give $C_{\mathrm P}\geq1$, so $0<s<1$.
We have
\[
 \begin{aligned}
 \E[\|(\mathrm{Id}-b\mathscr{T}_{3}(Y))\mathscr{T}_{2}\|^2]
 &=(1-2b)\|\mathscr{T}_{2}\|^2+b^2\E[\|\mathscr{T}_{3}(Y)\mathscr{T}_{2}\|^2]\\
 &\leq(1-2b+b^2C_{\mathrm P})\|\mathscr{T}_{2}\|^2=(1-\lambda)\|\mathscr{T}_{2}\|^2,
 \end{aligned}
\]
where the first step follows from expanding the square, since the mean cross term is $-2b\|\mathscr{T}_{2}\|^2$, the second step follows from the squared norm bound for the representative $\mathscr{T}_{3}(Y)\mathscr{T}_{2}$, and the last step follows from $2b-b^2 C_{\mathrm P}=\lambda$.

Fix $\epsilon>0$ and define $V:=-\log f_1$ on the interior of the support of $f_1$. Among smooth probability densities $q$ compactly supported in this interior and satisfying $\int Vq\leq H(f_1)+\epsilon$, take the infimum $J_*$ of
\[
 J(q):=\sup_{\|\mathscr{T}_{2}\|=1}\int_{\{q>0\}}\frac{|T_x(q)\mathscr{T}_{2}|^2}{q(x)}\d x.
\]
This infimum is finite. Indeed $V$ is convex and continuous there, $\E[V(Y)]=H(f_1)$, and a normalized squared smooth bump near a point where $V<H(f_1)+\epsilon$ is admissible.

Fix an admissible $q$ with $J(q)<\infty$. Let $Z$ be independent of $Y$ with density $q$ and define $W:=(1-s)Y+sZ$. Its density $q'$ is smooth by convolution and has compact support in the same interior by convexity and compactness. Convexity of $V$ gives $\E[V(W)]\leq H(f_1)+s\epsilon$. Let $\mathscr{W}_{1}:=-T_Z(\log q)^T$. For smooth test functions $h$, split $\mathscr{T}_{2}=b\mathscr{T}_{3}(Y)\mathscr{T}_{2}+(\mathrm{Id}-b\mathscr{T}_{3}(Y))\mathscr{T}_{2}$. The representation above in $Y$ and integration by parts in $Z$ give
\[
 \E[T_W(h)\mathscr{T}_{2}]=\E[h(W)B_{\mathscr{T}_{2}}],\qquad
 B_{\mathscr{T}_{2}}:=\frac{b\langle \mathscr{T}_{2},Y\rangle}{1-s}+\frac{\langle(\mathrm{Id}-b\mathscr{T}_{3}(Y))\mathscr{T}_{2},\mathscr{W}_{1}\rangle}{s}.
\]
Integration by parts against $q'$ identifies $-T_W(\log q')\mathscr{T}_{2}$ with $\E[B_{\mathscr{T}_{2}}\mid W]$. Define $D_{\mathscr{T}_{2}}:=(\mathrm{Id}-b\mathscr{T}_{3}(Y))\mathscr{T}_{2}$. The two summands of $B_{\mathscr{T}_{2}}$ are orthogonal since $\mathscr{W}_{1}$ is independent of $Y$ and has mean zero. For unit $\mathscr{T}_{2}$ the first summand has second moment $(C_{12}-1)^2<C_5$ by isotropy and $b/(1-s)=C_{12}-1$.
We have
\[
 \begin{aligned}
 J(q')&\leq\sup_{\|\mathscr{T}_{2}\|=1}\E[B_{\mathscr{T}_{2}}^2]
 =(C_{12}-1)^2+s^{-2}\sup_{\|\mathscr{T}_{2}\|=1}\E[\langle D_{\mathscr{T}_{2}},\mathscr{W}_{1}\rangle^2]\\
 &\leq (C_{12}-1)^2+s^{-2}J(q)\sup_{\|\mathscr{T}_{2}\|=1}\E[\|D_{\mathscr{T}_{2}}\|^2]\\
 &\leq (C_{12}-1)^2+\frac{1-\lambda}{s^2}J(q)
 \leq C_5+\frac{1-\lambda}{s^2}J(q),
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:mom_bound} applied to $\E[B_{\mathscr{T}_{2}}\mid W]$, the second step follows from orthogonality of the summands of $B_{\mathscr{T}_{2}}$, the third step follows from the definition of $J(q)$ conditional on $Y$, the fourth step follows from $\E[\|D_{\mathscr{T}_{2}}\|^2]\leq1-\lambda$ for unit $\mathscr{T}_{2}$, and the last step follows from $(C_{12}-1)^2<C_5$ in Definition~\ref{def:oracle}. In the third step $D_{\mathscr{T}_{2}}$ is fixed given $Y$, and $Z$ still has density $q$, so the directional integral is at most $J(q)\|D_{\mathscr{T}_{2}}\|^2$.

Since $q'$ is admissible, taking the infimum over $q$ gives $(1-(1-\lambda)/s^2)J_*\leq C_5$. We have
\[
 s^2-(1-\lambda)=\frac{1-2/C_{12}-1/C_{12}^2}{C_{\mathrm P}}+\frac{1}{C_{12}^2C_{\mathrm P}^2}>\frac{1}{C_{10}C_{\mathrm P}},
\]
where the first step follows by expanding $s^2$ and substituting $\lambda$, and the last step follows from $1-2/C_{12}-1/C_{12}^2>1/C_{10}$ by Definition~\ref{def:oracle}.
We have
\[
 J_*\leq C_5 C_{10}C_{\mathrm P}<C_1 C_{\mathrm P},
\]
where the first step follows from $1-(1-\lambda)/s^2\geq 1/(C_{10}C_{\mathrm P})$ since $0<s<1$, and the last step follows from $C_5 C_{10}<C_1$ in Definition~\ref{def:oracle} since $C_{\mathrm P}>0$.

Let $\gamma$ be the standard Gaussian density. Apply Song and Zhang~\cite[Lemma~2.14]{sz26_mls} with $t:=1$, $U:=0$ and no convolution to $\sqrt{q/\gamma+\delta}-\sqrt\delta$. This is a smooth compactly supported test function. As $\delta\downarrow0$, dominated convergence for the entropy and monotone convergence for the gradient energy give
\[
 \int q\log(q/\gamma)\leq \frac{1}{C_{10}}\int_{\{q>0\}}q(x)\|T_x(\log q)^T+x\|^2\d x.
\]
Define $I(q):=\int_{\{q>0\}}q(x)\|T_x(\log q)^T\|^2\d x$. Expanding the Gaussian density on the left and the square on the right cancels $\tfrac{1}{C_{10}}\int q\|x\|^2$ from both sides.
We have
\[
 \begin{aligned}
 H(q)&\geq \frac{n}{C_{10}}\log(2\pi)-\int\langle x,T_x(q)^T\rangle\d x-\frac{I(q)}{C_{10}}\\
 &=n+\frac{n}{C_{10}}\log(2\pi)-\frac{I(q)}{C_{10}}
 \geq n+\frac{n}{C_{10}}\log(2\pi)-\frac{n J(q)}{C_{10}},
 \end{aligned}
\]
where the first step follows from rearranging the Gaussian entropy inequality after cancellation, the second step follows from integration by parts, since $q$ has compact support and $\int q=1$, and the last step follows from $I(q)\leq nJ(q)$, obtained by summing the $n$ directional integrals over an orthonormal basis.

On the other hand, we have
\[
 H(q)\leq\int Vq\leq H(f_1)+\epsilon,
\]
where the first step follows from nonnegativity of the relative entropy $\int q\log(q/f_1)$, which equals $\int Vq-H(q)$, and the last step follows from the admissibility of $q$.

Taking a minimizing sequence for $J_*$ gives $H(f_1)+\epsilon\geq n+(n/C_{10})\log(2\pi)-nJ_*/C_{10}$. Substituting $J_*\leq C_1C_{\mathrm P}$ and letting $\epsilon\downarrow0$ gives $H(f_1)\geq-C_1C_{\mathrm P}n/C_{10}$. Undoing the normalization proves the first bound with $\mathscr{E}_{1}:=e^{C_1C_{\mathrm P}/C_{10}}$. For the uniform law $H(f)=\log\operatorname{vol}_{n}(K)$ and $\det\operatorname{cov}(f_K)=a^{n}$.
\end{proof}

\subsection{Differentiation, representation and averaging}\label{sec:ip_analytic_tools}

\begin{lemma}\label{lem:differentiation}
A locally Lipschitz map between Euclidean spaces is differentiable almost everywhere and its derivative agrees almost everywhere with its weak derivative. For nearest-point projection $P$ onto a nonempty compact convex set $D$, the map $P$ is $1$-Lipschitz, $0\preceq DP\preceq\mathrm{Id}$ almost everywhere and $T_z(d(D,\cdot)^2)^T=2(z-Pz)$ everywhere.
\end{lemma}
\begin{proof}
The first assertion is Rademacher's theorem~\cite{eg15} together with integration by parts on coordinate lines, where Lipschitz functions are absolutely continuous on compact intervals. For the second assertion, strict convexity gives a unique minimizer. Differentiating squared distance along a segment from $Pz$ to $x\in D$ gives $\langle z-Pz,x-Pz\rangle\leq0$.
We have
\[
 \|Pz-Pw\|^2\leq\langle z-w,Pz-Pw\rangle\leq\|z-w\|\,\|Pz-Pw\|,
\]
where the first step follows by adding the projection inequalities at $z$ with $x=Pw$ and at $w$ with $x=Pz$, and the last step follows from Cauchy--Schwarz.

If $Pz\ne Pw$, division by $\|Pz-Pw\|$ gives the Lipschitz bound. If $Pz=Pw$, the bound is immediate. The convex function $p(z):=\sup_{x\in D}(\langle z,x\rangle-\|x\|^2/C_{10})$ has gradient $Pz$ since $p(z+h)-p(z)$ lies between $\langle h,Pz\rangle$ and $\langle h,P(z+h)\rangle$. Mixed weak derivatives of $p$ commute, so $DP$ is symmetric almost everywhere. The displayed inequality on difference quotients puts its eigenvalues in $[0,1]$. Finally $d(D,z)^2=\|z\|^2-2p(z)$.
\end{proof}

\begin{lemma}\label{lem:riesz}
For a bounded linear functional $L$ on a real Hilbert space there is a unique $u$ with $L(x)=\langle u,x\rangle$ for all $x$. The representative depends linearly on $L$ and $\|u\|=\|L\|$.
\end{lemma}
\begin{proof}
For $L=0$, let $u:=0$. Otherwise a minimizing sequence for the norm on $L(x)=1$ is Cauchy by the parallelogram identity applied to pairs and their midpoints. Its limit $y$ minimizes the norm on that closed affine space. Varying along $\operatorname{kern}(L)$ shows $y\perp\operatorname{kern}(L)$. Now $x-L(x)y\in\operatorname{kern}(L)$, so $u:=y/\|y\|^2$ works. Testing differences against themselves gives uniqueness, which implies linearity. Cauchy--Schwarz and testing on $u$ give the norm equality.
\end{proof}

\begin{lemma}\label{lem:empirical}
Let $X$ be an integrable random vector in $\mathbb R^d$ and let $A$ have probability one. Then $\E[X]$ is a limit of finite averages of values $X(\omega)$ with $\omega\in A$, allowing repetitions.
\end{lemma}
\begin{proof}
The expectation belongs to the closed convex hull of $X(A)$. Otherwise the direction from its nearest point in the hull to the expectation strictly separates them, contradicting linearity of expectation. Approximate by finite convex combinations, approximate their weights by nonnegative rational weights summing to one and clear the common denominator by repetition.
\end{proof}

\begin{lemma}\label{lem:mom_bound}
For a nonnegative integrable random variable $Y$ and $t>0$, one has $\Pr[Y\geq t]\leq\E[Y]/t$. In particular, for a random vector $X$ with covariance $\operatorname{cov}(X)$, the probability of $\|X-\E[X]\|\geq r$ is at most $\tr[\operatorname{cov}(X)]/r^2$ for $r>0$. For a real square-integrable $Z$ and any observation $W$,
\[
 \E[(\E[Z\mid W])^2]\leq\E[Z^2].
\]
\end{lemma}
\begin{proof}
Integrate $t\mathbf 1_{\{Y\geq t\}}\leq Y$. For the second bound, let $Y:=\|X-\E[X]\|^2$, whose expectation is $\tr[\operatorname{cov}(X)]$. For the last bound apply Cauchy--Schwarz in each conditional law and average.
\end{proof}

\begin{lemma}\label{lem:integrals}
Let $0\leq f_j\leq G$ be measurable with $G$ integrable. Then $\limsup_j\int f_j\leq\int\limsup_j f_j$. If $|f_j|\leq G$ and $f_j\to f$ almost everywhere, then $\int f_j\to\int f$.
\end{lemma}
\begin{proof}
Define $h_m:=\sup_{j\geq m}f_j$. These measurable functions decrease pointwise to $\limsup_j f_j$. For every $m$ we have $\int h_m\leq\int G$, so the decreasing sequence of their integrals has a finite limit. The nonnegative functions $G-h_m$ increase to $G-\limsup_j f_j$.
We have
\[
 \limsup_j\int f_j=\lim_m\sup_{j\geq m}\int f_j\leq\lim_m\int h_m=\int\limsup_j f_j,
\]
where the first step follows from the definition of the upper limit, the second step follows by integrating $f_j\leq h_m$ for $j\geq m$ before taking the supremum, and the last step follows from monotone convergence for $G-h_m$ after canceling the finite integral of $G$.

For signed functions apply this estimate to $G+f_j$ and $G-f_j$ to bound the upper and lower limits.
\end{proof}

\begin{lemma}\label{lem:cosets}
A surjective continuous homomorphism of tori sends uniform probability to uniform probability. For a full lattice $L$ and any positive definite quadratic metric, a closest residual of a uniform coset modulo $L$ is uniform on the closed Voronoi cell of zero. This cell has volume $\det L$, and its lattice translates cover the space with disjoint interiors.
\end{lemma}
\begin{proof}
For a basis matrix $B$ of $L$ with $n$ columns, let $F:=B[0,1)^n$ be its fundamental parallelepiped. Uniform measure on $F$ induces a translation-invariant probability on the quotient by cutting and translating the pieces modulo $L$. Such a probability is unique since integrating $f(x+y)$ for any continuous $f$ against two invariant probabilities in either order gives the same integral of $f$ against each. Surjectivity gives invariance of the image measure. The Voronoi cell is bounded by comparison with bounded representatives, and its translates cover by existence of nearest points. Ties lie on countably many bisector hyperplanes. Thus the cell is a fundamental domain up to a null set. Partition a parallelepiped by its intersections with the translated cells and translate each piece back to the cell to obtain both the volume and the residual law.
\end{proof}

\subsection{Valuations and lattice quotients}\label{sec:ip_valuations}

\begin{lemma}[Extension of valuations, Song and Zhang~{\cite[Lemma~2.10]{sz26_kl}}]\label{lem:extension}
Let $F_0\subseteq F$ be fields. A valuation of $F_0$ extends to $F$ after an order-preserving embedding of its value group.
\end{lemma}
\begin{proof}
For the valuation ring $A$ of $F_0$, choose a maximal local subring $(B,\mathfrak m)$ of $F$ dominating $A$, by taking unions of chains and applying Zorn's lemma. Domination means containment with contraction of the maximal ideal to the original maximal ideal. If $u\in F^\times\setminus B$, then $\mathfrak m B[u]=B[u]$, since otherwise localizing at a maximal ideal over it gives a larger dominating ring. Consequently $1=\sum_{j=0}^k a_j u^j$ with $a_j\in\mathfrak m$. After multiplying by $u^{-k}$ and dividing by the unit $1-a_0$, this makes $u^{-1}$ integral over $B$. Thus $B[u^{-1}]$ is a finite nonzero $B$-module and its extension of $\mathfrak m$ is proper. Indeed if the module equaled its product with $\mathfrak m$, the last element of a shortest generating list would be a linear combination of the list with coefficients in $\mathfrak m$. Moving its own coefficient to the left and dividing by a unit would shorten the list. Localizing again gives $u^{-1}\in B$ by maximality. Hence $B$ is a valuation ring. Its intersection with $F_0$ is $A$, since elements outside $A$ have inverses in the maximal ideal of $A$. The group $F^\times/B^\times$ ordered by divisibility in $B$ therefore gives a valuation extending the old one.
\end{proof}

\begin{lemma}[Separating characters by a lattice quotient, Song and Zhang~{\cite[Lemma~2.11]{sz26_kl}}]\label{lem:characters}
Let $\Lambda$ be a free abelian group of finite rank and let $\mathscr{B}_{1}\to f_{\mathscr{B}_{1}}$ be a homomorphism into the multiplicative group of a field $F$ containing $\mathbb C$. Suppose $\mathscr{T}_{4}$ of the $f_{\mathscr{B}_{1}}$ are algebraically independent over $\mathbb C$. Then there is a surjection $q\colon\Lambda\to\mathbb Z^{\mathscr{T}_{4}}$ such that characters $f_{\mathscr{B}_{1}}$ with distinct $q(\mathscr{B}_{1})$ are linearly independent over $\mathbb C$. Here the valuation argument uses only a lower bound on the transcendence degree.
\end{lemma}
\begin{proof}
Call the independent elements $f_1,\ldots,f_{\mathscr{T}_{4}}$. On $F_0:=\mathbb C(f_1,\ldots,f_{\mathscr{T}_{4}})$ take the lexicographically least exponent of a polynomial, subtracting the least exponent of the denominator for a rational function. Initial monomials multiply and addition cannot lower the minimum, so this defines a valuation. Extend it to $F$ by Lemma~\ref{lem:extension}. The values of the $f_{\mathscr{B}_{1}}$ form a torsion-free abelian group. This group is finitely generated because $\Lambda$ is free of finite rank. Its rank is at least $\mathscr{T}_{4}$ since the values of the $f_i$ remain independent. By integer basis reduction of the relation lattice as in Lemma~\ref{lem:normal_forms}, this group is free. Compose the value map with a surjection onto $\mathbb Z^{\mathscr{T}_{4}}$. Distinct images imply distinct values. In a nonzero linear relation one term would then have strictly least value, impossible since nonzero complex scalars have value zero.
\end{proof}

\begin{lemma}[Counting points in the image of a lattice]\label{lem:projected_count}
For a full lattice $L$, let $\pi_W$ denote orthogonal projection onto a $k$-dimensional subspace $W$, $k\geq1$. Suppose $W^\perp$ is $L$-rational. Write $L_1:=\pi_W(L)$ and let $R$ be the Euclidean covering radius of $L$. For $s\geq R$,
\[
 |L_1\cap sB_2^{k}|\det L_1\geq\operatorname{vol}_{k}((s-R)B_2^{k}).
\]
If every point of the kernel is within $b$ of $L\cap\operatorname{kern}(\pi_W)$, all points counted have lifts in $L\cap(s\pi_W(B_2^n)+bB_2^n)$, where $n:=\rank(L)$ and the projected space is identified with $\mathbb R^{k}$.
\end{lemma}
\begin{proof}
We use the lifting argument of Song and Zhang~\cite[Lemma~2.12]{sz26_kl} with explicit radii. By projection the covering radius of $L_1$ is at most $R$. The translates of the Voronoi cell $V(B_2^k,L_1)$ centered at the counted points therefore cover $(s-R)B_2^{k}$. Each has volume $\det L_1$ by Lemma~\ref{lem:cosets}. From any lift in $L$, subtract a point of $L\cap\operatorname{kern}(\pi_W)$ within distance $b$ of the lift's component in $\operatorname{kern}(\pi_W)$. The bounds therefore hold separately for every projection.
\end{proof}

\subsection{Holomorphic coordinates and resolution}\label{sec:ip_chart_tools}

\begin{lemma}\label{lem:holomorphic}
If the differentials of holomorphic functions are linearly independent at a point of a complex manifold, the functions extend to local holomorphic coordinates there. Let $\phi$ be a holomorphic map between open subsets of $\mathbb C^n$ with Jacobian determinant equal to a monomial times a nowhere vanishing function. For a Borel subset $A$ of its domain and a nonnegative measurable function $g$, let $N_A(z)$ count the points of $A\cap\phi^{-1}(z)$ at which $D\phi$ has full rank. Then the critical values have measure zero and
\[
 \int_A g(\phi(x))|\det_{\mathbb C}D\phi(x)|^2\d x=\int g(z)N_A(z)\d z.
\]
\end{lemma}
\begin{proof}
Complete the given differentials by coordinate differentials. The resulting coordinate map has invertible derivative at the given point. Apply the real inverse function theorem there. The derivative of the local inverse is complex linear, being the inverse of a complex linear map, so the local inverse is holomorphic. For the integral, the critical set lies in coordinate hyperplanes. Its image is null since $\phi$ is Lipschitz on each of countably many compact balls covering the domain. Cover the regular set by countably many inverse neighborhoods and subtract earlier neighborhoods to obtain a disjoint Borel partition. Apply real change of variables on each piece intersected with $A$. A complex linear map has real determinant equal to the squared modulus of its complex determinant, so summing gives the formula.
\end{proof}

\begin{lemma}\label{lem:resolution}
Let $X$ be a smooth complex algebraic variety and let $D$ be the zero divisor of a nonzero regular function on $X$, with no component of $X$ contained in $D$. There is a proper birational map $\mathscr{T}_{5}\colon Y\to X$ with $Y$ smooth, an isomorphism over $X\setminus D$, for which the reduced inverse image of $D$ has simple normal crossings. In adapted coordinates the pullbacks $F\circ\mathscr{T}_{5}$ of the factors $F$ of the defining function and the Jacobian determinant of $\mathscr{T}_{5}$ are monomials times units.
\end{lemma}
\begin{proof}
Apply Hironaka's embedded resolution theorem~\cite{h64} to the reduced divisor. In coordinates where its total transform is supported on coordinate hyperplanes, each pullback has zeros only on those hyperplanes. The same holds for the Jacobian since the map is an isomorphism elsewhere. Dividing out each hyperplane with its vanishing multiplicity leaves a unit, since the zero set of a nonzero holomorphic function, if nonempty, has pure codimension one.
\end{proof}

\begin{lemma}\label{lem:generic}
Let $Y$ and $S$ be smooth complex algebraic varieties with $S$ irreducible, let $Y\to S$ be a morphism and let $D$ be a simple normal crossing divisor on $Y$. Over a dense open subset of $S$ the morphism and its restrictions to all intersections of components of $D$ are smooth. Locally there, the crossing coordinates and pullbacks of local coordinates on $S$ extend together to a holomorphic coordinate system.
\end{lemma}
\begin{proof}
Apply generic smoothness in characteristic zero~\cite[Chapter~III, Corollary~10.7]{h77} to $Y\to S$ and to the restriction of this map to each component of a divisor intersection that dominates $S$. Remove the closures of the images of the nondominating components. The finite intersection of the resulting dense opens remains dense. On the intersection of all divisor components through a point, the parameter differentials are independent. The crossing differentials span its conormal space, so the combined list is independent. Apply Lemma~\ref{lem:holomorphic}.
\end{proof}

\subsection{Weighted estimates and holomorphic functions}\label{sec:ip_complex_analysis}

\begin{lemma}\label{lem:hormander}
Let $\Omega$ be a pseudoconvex domain in $\mathbb C^n$ and let $g$ be a smooth compactly supported $\bar\partial$-closed $(0,1)$-form. Let $\varphi_j$ be smooth strictly plurisubharmonic functions decreasing to $\varphi$, with complex Hessians at least $c\mathrm{Id}$ on $\operatorname{supp}g$ for a common $c>0$. If $A:=\int_\Omega\|g\|^2e^{-\varphi}\d \operatorname{vol}_{2n}<\infty$ for Euclidean volume $\d \operatorname{vol}_{2n}$, then H\"ormander's estimate~\cite{h65} yields a distributional solution of
\[
 \bar\partial \mathscr{R}_{2}=g,\qquad \int_\Omega |\mathscr{R}_{2}|^2 e^{-\varphi}\d \operatorname{vol}_{2n}\leq A/c.
\]
\end{lemma}
\begin{proof}
For each $j$ the smooth weighted estimate gives $\bar\partial (\mathscr{R}_{2})_j=g$ with squared $X_2(e^{-\varphi_j}\d \operatorname{vol}_{2n})$ norm bounded by the integral of the inverse complex Hessian applied to $g$ against $e^{-\varphi_j}\d \operatorname{vol}_{2n}$. On the support the inverse is bounded above by $c^{-1}\mathrm{Id}$, giving $A/c$ uniformly. On each relatively compact open set, $e^{-\varphi_1}$ has a positive lower bound. Thus we may pass to a diagonal subsequence converging weakly in $X_2$ on an exhaustion. Indeed, on each set take successive subsequences for the coefficients in a countable orthonormal basis. Finite sums of squared limiting coefficients are uniformly bounded, and approximation by finite sums gives weak convergence. The local limits agree and testing against smooth compactly supported forms passes the equation to the limit.

For fixed $i$ and $j\geq i$ the same bound holds with $e^{-\varphi_i}$. On each set of the exhaustion multiplication by $e^{-\varphi_i/C_{10}}$ preserves weak convergence. Bounding finite sums of squared coefficients and then taking their supremum gives the bound for $\mathscr{R}_{2}$. Exhaust $\Omega$ and then let $i$ increase by monotone convergence.
\end{proof}

\begin{lemma}\label{lem:angular}
A locally square-integrable function with distributional $\bar\partial \mathscr{R}_{2}=0$ on an open set has a holomorphic representative. For every holomorphic $\mathscr{N}_{1}\not\equiv0$ on $(\mathbb C^*)^n$, there are $k\in\mathbb Z^n$ and $a\ne0$ such that for every $x\in\mathbb R^n$,
\[
 \int |\mathscr{N}_{1}(e^{x+i\theta})|^2\d \sigma(\theta)\geq |a|^2e^{2\langle k,x\rangle},
\]
where exponentiation is coordinatewise and $\sigma$ is uniform probability on the angular torus.
\end{lemma}
\begin{proof}
On each relatively compact polydisk, the mollified functions satisfy the Cauchy--Riemann equations and converge in local $X_2$. The mean-value bound for their differences gives uniform convergence on smaller polydisks, hence a holomorphic limit. The representatives agree on overlaps by continuity.

Choose $x$ for which the angular function is nonzero. Some Fourier coefficient is nonzero since trigonometric polynomials are dense in continuous periodic functions. Indeed the products of the one-dimensional kernels $N^{-1}|\sum_{j=0}^{N-1}e^{ij\theta}|^2$ have integral one and mass tending to zero outside every neighborhood of zero by the geometric sum formula. Convolution with them therefore converges uniformly. For a nonzero coefficient of index $k$, differentiation and angular integration by parts using the Cauchy--Riemann equations give $T_x(c_k)\mathbf e_j=k_jc_k(x)$. Hence $c_k(x)=ae^{\langle k,x\rangle}$ everywhere. Cauchy--Schwarz yields the inequality.
\end{proof}
\section{Analysis of Our Algorithm}\label{sec:proof}

\subsection{Our algorithm}\label{sec:algorithm}

\begin{lemma}\label{lem:oracle}
Let $C_{15}:=4/3$. Let $K\subseteq R_1 B_2^{n}$ be compact convex, $R_1\geq1$ a known integer and $L:=M\mathbb Z^{n}$ for nonsingular rational $M$. On a rational query the oracle confirms membership or gives a rational functional strictly separating the query from $K$. Define $\operatorname{enc}\langle M,R_1\rangle:=n+\lceil\log_2(2R_1)\rceil+\operatorname{enc}\langle M\rangle$ as in Section~\ref{sec:notations}. Count oracle calls and bit operations, assuming reply lengths polynomial in $\operatorname{enc}\langle M,R_1\rangle$ and the query length. For $0<F<1/C_{10}$, a randomized algorithm succeeds with probability at least $1-F$. On success it returns a point in $K\cap L$ or correctly declares the intersection empty. Its running time is $2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle,\log(1/F))$.
The zero-error algorithm runs in expected time $2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle)$. Empty and lower-dimen\-sional instances are allowed.
\end{lemma}
\begin{proof}
Lemmas~\ref{lem:simplex_count} and~\ref{lem:simplex_section} explain why the argument controls the sum of weights over the children. Lemmas~\ref{lem:projection_chain_depth} and~\ref{lem:projection_chain_weight} give the corresponding depth and cost bounds for the alternative recursion along a chain of projections.

If $n=0$, test the origin directly. For $n\geq1$, work in coordinates $M^{-1}K$ with lattice $\mathbb Z^{n}$. Choose an integer $\mathscr{S}_0\geq R_1\max\{1,\|M^{-1}\|_2\}$ of polynomial bit length using the Frobenius norm bound $\|M^{-1}\|_2\leq\|M^{-1}\|_{\mathrm F}$. The separation normal pulls back by $M^T$.

Use the splitting and weights of Definitions~\ref{def:node} and~\ref{def:potential}. By Lemmas~\ref{lem:image_coordinate_invariance} and~\ref{lem:splitting_invariance}, the potential is independent of the basis of $\Gamma(C)$ and of the linear lift of $\bar{\mathbf x}$ to $C$. At the root $\Gamma=0$ and $\mathcal F:=\psi\mathrm{Id}$ with $\psi:=1/(10n\mathscr{S}_0)$. Use the thresholds of Lemma~\ref{lem:tree}, the step size of Lemma~\ref{lem:rounded_expansion} and the two quotient bounds of Lemma~\ref{lem:block}. The potential need never be evaluated.

Reject an affine space missing the original radius bound or the lattice, using orthogonal projection for the radius test and Lemma~\ref{lem:normal_forms} for the lattice test. Test the unique point directly in dimension zero. Otherwise use Lemma~\ref{lem:section_alternatives} to reject a certified empty section, obtain a relative ball, or pass to the intersection of the section with a proper hyperplane $H_s$ containing every remaining integral solution. Restrict $\Gamma$ to the new direction space $C$ and take $\Gamma(C)$ as its codomain. Restrict the metric to the new kernel. If the kernel shrinks, immediately extend $\Gamma$ using the new block at threshold $t_0$, as described below. Restart at the new node.

Given a relative ball, choose coordinates on $\Gamma(C)$ to put $\operatorname{cov}(f_0)$ between $\mathrm{Id}/C_{10}$ and $2\mathrm{Id}$ by Lemma~\ref{lem:moments}. Use Lemma~\ref{lem:block} on ${L^{(1)}}^*$ at the threshold $\mathscr{T}_{6}$ in Lemma~\ref{lem:image_covering}. If the returned span $W$ is nonzero, enumerate the projected affine lattice in $\pi_W(V)$ by Lemma~\ref{lem:grid}. For each candidate restrict to its exact layer $\pi_W \bar{\mathbf x}=\theta$ and recurse. Accept if any child accepts. Reject only after every candidate has been exhausted. If $W=\{\mathbf 0\}$, Eq.~\eqref{eqn:lattice_block_bounds} gives $\min_{0\ne L'\subseteq {L^{(1)}}^*}\det(L')^{1/\rank(L')}\geq \mathscr{T}_{6}$, so Lemma~\ref{lem:image_covering} gives $L^{(1)}+V/C_{10}=\Gamma(C)$. This case includes $\Gamma(C)=\{\mathbf 0\}$.

If $\operatorname{kern}(\Gamma)=\{\mathbf 0\}$, the covering of $\Gamma(C)$ and nonemptiness suffice by Lemma~\ref{lem:join}. Otherwise apply Lemma~\ref{lem:block} to $\mathcal T$ at threshold $t_0$. For nonzero returned span $P_0$, extend $\Gamma$ by the coordinates of $\pi_{P_0}\mathcal F k$ as in Lemma~\ref{lem:projection_extension} and restart. No value has been fixed by this operation.

For $P_0=\{\mathbf 0\}$ compute the remaining $P_w$ by Lemma~\ref{lem:block}. They are nested with $P_N=\operatorname{kern}(\Gamma)$ by the proof of Lemma~\ref{lem:tree}. Let $\widehat R$ estimate $R$ of Lemma~\ref{lem:residual_matrix_bounds} to operator error $h_N/C_2$ by Lemma~\ref{lem:moments}. Test $\widehat R$ against $C_3\widehat h_w\mathrm{Id}$ on each $P_w$, $1\leq w\leq N$, using the dyadic approximations $0.9h_w\leq\widehat h_w\leq h_w$ from the proof of Lemma~\ref{lem:encoding}. Since $h_N\leq h_w$ and $0.9C_3-1/C_2>1$, passing all tests gives the true lower bounds with $h_w$, and Lemma~\ref{lem:mean_fiber} and the scale sum in the proof of Lemma~\ref{lem:tree} give $\mathcal R+\Theta_{b_2}/C_{10}=\operatorname{kern}(\Gamma)$. Together with the covering of $\Gamma(C)$, Lemma~\ref{lem:join} gives a positive decision.

If a test fails, choose a violating unit vector $\mathscr{U}_{2}$ in $P_w$.
We have
\begin{align*}
 \mathscr{U}_{2}^T R\mathscr{U}_{2}
 &\leq\mathscr{U}_{2}^T \widehat R\mathscr{U}_{2}+h_N/C_2
 \leq C_3\widehat h_w+h_N/C_2\\
 &\leq C_3h_w+h_N/C_2\leq(C_3+1/C_2)h_w<2h_w,
\end{align*}
where the first step follows from the operator error bound since the vector has norm one, the second step follows from the failed test, the third step follows from $\widehat h_w\leq h_w$, the fourth step follows from $h_N\leq h_w$ since $w\leq N$, and the last step follows from $C_3+1/C_2<2$ in Definition~\ref{def:oracle} since $h_w>0$.

In metric coordinates, multiply lengths along $\mathscr{U}_{2}$ by $e^f$ and fix the orthogonal complement pointwise. Round the Gram matrix and restart as in Lemma~\ref{lem:encoding}.

Lemma~\ref{lem:caution} explains the role of the upper quotient bound and the prescribed step size. On accurate invocations all reductions preserve solutions and the positive decisions are sound. The proof of Lemma~\ref{lem:tree_size} bounds nonempty nodes by $2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle)$ and $(N_1)_{L^{(1)}}(f_0)$ by $2^{O(n)}$ at each such node. By Eq.~\eqref{eqn:branch_potential_sum} and the point sections, the maximum number of points of $\pi_W(L^{(1)})$ in a translate of $\pi_W(V)$ is at most $\mathcal U^{\dim W}(N_2)_{L^{(1)}}(f_0)$. The list from Lemma~\ref{lem:grid} has at most $2^{O(n)}$ entries. It contains every required affine lattice point in $\pi_W(V)$ and may include points outside this body. A candidate with empty section admits no relative ball. Its subproblem stops immediately or passes through at most $n$ successive intersections with hyperplanes $H_s$ without branching. When the kernel shrinks, this step also extends $\Gamma$ as above. This bounds all nodes, including for an empty root. Lemmas~\ref{lem:encoding}, \ref{lem:moments} and~\ref{lem:grid} and Lemma~\ref{lem:block} show that for fixed confidence the cost per node is single exponential in $n$ and polynomial in the input length. Multiplying the two bounds retains $2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle)$ apart from confidence factors.

Recover a point by Lemma~\ref{lem:search}, using independent randomness. Cap all counts, register sizes and work at the bounds on accurate runs, treating exhaustion as inconclusive. There are at most $\mathscr{B}_{2}:=2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle)$ calls requiring a failure bound during one search on an accurate history, including all coordinate queries. Conditional on success of all earlier calls, each such call fails with probability at most $1/(C_{12}\mathscr{B}_{2})$. Until the first bad invocation the hypotheses of each call hold, so a conditional union bound gives success at least $1-1/C_{12}$. The cost of $\log \mathscr{B}_{2}$ is polynomial. Every conclusive answer is correct by Lemma~\ref{lem:search}. By Lemma~\ref{lem:search_success}, stopping after $\lceil\log_{C_{12}}(1/F)\rceil$ independent attempts and declaring emptiness on exhaustion gives error at most $F$. Repeating until conclusive gives zero error with at most $C_{15}$ attempts in expectation by Lemma~\ref{lem:search_repetitions}. Return $M$ times the recovered vector.
\end{proof}

\begin{lemma}\label{lem:join}
Let $\Theta$ be a compact convex set in the split space $C$ above. If $L^{(1)}+V/C_{10}=\Gamma(C)$ and $\mathcal R+\Theta_{b_2}/C_{10}=\operatorname{kern}(\Gamma)$ for some $b_2\in V$, then $G+\Theta=C$ and $\Theta\cap(\varsigma+G)\ne\emptyset$.
\end{lemma}
\begin{proof}
For $\mathscr{Y}_{2}\in C$, decompose $\Gamma \mathscr{Y}_{2}-b_2/C_{10}=d+\bar{\mathbf x}_1/C_{10}$ with $d\in L^{(1)}$ and $\bar{\mathbf x}_1\in V$. Choose $g_1\in G$ projecting to $d$ and $x_1\in\Theta$ projecting to $\bar{\mathbf x}_1$. The residual $\mathscr{Y}_{2}-g_1-x_1/C_{10}$ has image under $\Gamma$ equal to $b_2/C_{10}$. Decompose its component in $\operatorname{kern}(\Gamma)$ as $r+\mathscr{J}_2/C_{10}$ with $r\in\mathcal R$, $\mathscr{J}_2\in\Theta_{b_2}$. Let $x_2:=(b_2,\mathscr{J}_2)$.
We have
\[
 \mathscr{Y}_{2}=g_1+(0,r)+(x_1+x_2)/C_{10}\in G+\Theta,
\]
where the first step follows from the two coordinates of $\mathscr{Y}_{2}-g_1-x_1/C_{10}$, which together give $(0,r)+x_2/C_{10}$, and the last step follows from convexity of $\Theta$ for the midpoint and from $(0,r)\in G$ by Definition~\ref{def:node}. At $\mathscr{Y}_{2}=\varsigma$ the body term is $\varsigma$ minus a vector of $G$, which proves the intersection.
\end{proof}

\subsection{Projected counts and Gaussian distance integrals on transformed fibers}\label{sec:weights}

\begin{lemma}\label{lem:simplex}
Let $\mathscr{C}_{1}:=\operatorname{conv}\{0,\mathbf e_1,2\mathbf e_2,\ldots,\mathscr{F}_{1}\mathbf e_{\mathscr{F}_{1}}\}$ and $\mathscr{S}_{\mathscr{F}_{1}}:=\sum_{\mathscr{T}_{7}=1}^{\mathscr{F}_{1}} 1/\mathscr{T}_{7}$.
Then $\mu(\mathscr{C}_{1},\mathbb Z^{\mathscr{F}_{1}})=\mathscr{S}_{\mathscr{F}_{1}}$.
\end{lemma}
\begin{proof}
The least $s$ with $\mathscr{Y}\in\mathbb Z^{\mathscr{F}_{1}}+s\mathscr{C}_{1}$ is $\sum_{\mathscr{T}_{7}}(\mathscr{Y}_{\mathscr{T}_{7}}-\lfloor \mathscr{Y}_{\mathscr{T}_{7}}\rfloor)/\mathscr{T}_{7}$ since the residual coordinates must be nonnegative. Its supremum is $\mathscr{S}_{\mathscr{F}_{1}}$. Indeed the fractional parts can approach one simultaneously.
\end{proof}

\begin{lemma}\label{lem:simplex_kl}
For the simplex $\mathscr{C}_{1}$ of Lemma~\ref{lem:simplex}, we have $J_5(\mathscr{C}_{1},\mathbb Z^{\mathscr{F}_{1}})=1$.
\end{lemma}
\begin{proof}
Fix a projection $\pi_W$ of rank $k$ in Definition~\ref{def:covering}. Choose $\mathscr{J}_1<\cdots<\mathscr{J}_{k}$ so that $\pi_W\mathbf e_{\mathscr{J}_j}$ are independent. Let $L$ be their integral span and let $S$ be the simplex with vertices $0$ and $\mathscr{J}_j \pi_W\mathbf e_{\mathscr{J}_j}$ for $1\leq j\leq k$. Define $a:=(\prod_{j=1}^{k} \mathscr{J}_j)/k!$.
We have
\[
 \operatorname{vol}_{k}(\pi_W(\mathscr{C}_{1}))\geq\operatorname{vol}_{k}(S)=a\det L
 \geq a\det(\pi_W(\mathbb Z^{\mathscr{F}_{1}}))\geq\det(\pi_W(\mathbb Z^{\mathscr{F}_{1}})),
\]
where the first step follows from $S\subseteq \pi_W(\mathscr{C}_{1})$, the second step follows from the simplex volume formula, since scaling the $j$th basis vector of $L$ by $\mathscr{J}_j$ multiplies the determinant by $\mathscr{J}_j$, the third step follows from the positive integer index of $L$ in $\pi_W(\mathbb Z^{\mathscr{F}_{1}})$, and the last step follows from $\mathscr{J}_j\geq j$, which gives $a\geq1$.

Taking the projection to be the identity gives equality. Thus every term in the supremum defining $J_5$ is at most one, and the identity projection attains one.
\end{proof}

\begin{lemma}\label{lem:simplex_count}
Let $\mathscr{C}_{1}$ and $\mathscr{S}_{\mathscr{F}_{1}}$ be as in Lemma~\ref{lem:simplex}. For every projection $\pi_W$ of rank $k$ in Definition~\ref{def:covering}, the mean number of points of a random translate of $\pi_W(\mathbb Z^{\mathscr{F}_{1}})$ in $\pi_W(\frac{\mathscr{S}_{\mathscr{F}_{1}}}{C_{10}}\mathscr{C}_{1})$ is at least $(\mathscr{S}_{\mathscr{F}_{1}}/C_{10})^{k}$.
\end{lemma}
\begin{proof}
Let $X$ count the points of the random translate in $\pi_W((\mathscr{S}_{\mathscr{F}_{1}}/C_{10})\mathscr{C}_{1})$.
We have
\[
 \begin{aligned}
 \E[X]&=\frac{\operatorname{vol}_{k}(\pi_W((\mathscr{S}_{\mathscr{F}_{1}}/C_{10})\mathscr{C}_{1}))}{\det(\pi_W(\mathbb Z^{\mathscr{F}_{1}}))}\\
 &=(\mathscr{S}_{\mathscr{F}_{1}}/C_{10})^{k}\frac{\operatorname{vol}_{k}(\pi_W(\mathscr{C}_{1}))}{\det(\pi_W(\mathbb Z^{\mathscr{F}_{1}}))}\\
 &\geq(\mathscr{S}_{\mathscr{F}_{1}}/C_{10})^{k},
 \end{aligned}
\]
where the first step follows by averaging the sum of translated indicators over a fundamental domain of $\pi_W(\mathbb Z^{\mathscr{F}_{1}})$, the second step follows from scaling volume in the $k$-dimensional image of the linear map $\pi_W$, and the last step follows from Lemma~\ref{lem:simplex_kl}, since the term for this projection in Definition~\ref{def:covering} is at most one. The translates of the fundamental domain tile the image space up to null sets, and its volume is $\det(\pi_W(\mathbb Z^{\mathscr{F}_{1}}))$. Thus $\det(\pi_W(\mathbb Z^{\mathscr{F}_{1}}))\leq\operatorname{vol}_{k}(\pi_W(\mathscr{C}_{1}))$.

The shift attaining at least the mean can depend on $\pi_W$.
\end{proof}

\begin{lemma}\label{lem:simplex_section}
In the simplex $\mathscr{C}_{1}$ of Lemma~\ref{lem:simplex}, the section $\mathscr{Y}_1=1/C_{10}$ has $1/C_{10}^{\mathscr{F}_{1}-1}$ times the volume of the section $\mathscr{Y}_1=0$.
\end{lemma}
\begin{proof}
In the remaining coordinates the section at $\mathscr{Y}_1=\mathscr{S}_{1}$ is the section at zero scaled by $1-\mathscr{S}_{1}$ for $0\leq \mathscr{S}_{1}\leq1$. Its volume fraction is $(1-\mathscr{S}_{1})^{\mathscr{F}_{1}-1}$, which is $1/C_{10}^{\mathscr{F}_{1}-1}$ at $\mathscr{S}_{1}=1/C_{10}$. This dependence on the fixed value motivates summing the weights of the children in Lemma~\ref{lem:branch}.
\end{proof}

\begin{lemma}\label{lem:normalization}
For the potential in Definition~\ref{def:potential}, every nonempty fiber has weight at least one, even when its volume vanishes.
\end{lemma}
\begin{proof}
Choose a point of the fiber. Its weight is one by Lemma~\ref{lem:singleton_weight}. Enlarging the set decreases the distance pointwise and hence can only increase the integral in Definition~\ref{def:potential}.
\end{proof}

\begin{lemma}\label{lem:singleton_weight}
A singleton fiber has weight one in Definition~\ref{def:potential}.
\end{lemma}
\begin{proof}
The integral for a singleton is the integral of a translated Gaussian, equal to one. In dimension zero the integral is one by the point-volume convention.
\end{proof}

\begin{lemma}\label{lem:interval_weight}
In Definition~\ref{def:potential}, an interval of length $\mathscr{S}_{2}$ in $\operatorname{kern}(\Gamma)$ with metric $x\to \mathscr{R}_{3}x$, $\mathscr{R}_{3}>0$, has weight $1+\mathscr{R}_{3}\mathscr{S}_{2}$.
\end{lemma}
\begin{proof}
On the transformed interval the integrand is one, giving $\mathscr{R}_{3}\mathscr{S}_{2}$. Each complementary ray contributes $\int_0^\infty e^{-\pi z^2}\d z=1/C_{10}$. Adding the three contributions proves the formula.
\end{proof}

\begin{lemma}\label{lem:splitting_invariance}
The potential in Definition~\ref{def:potential} is invariant under a change of splitting preserving the coordinates in $\operatorname{kern}(\Gamma)$ up to translation on each fiber.
\end{lemma}
\begin{proof}
On each fiber translate the integration variable by the corresponding transformed displacement. Translation preserves distance and volume, so $f_0(\bar{\mathbf x})$ is unchanged. Every term of Eq.~\eqref{eqn:node_potential_definition} is therefore unchanged.
\end{proof}

\begin{lemma}\label{lem:image_coordinate_invariance}
The potential in Definition~\ref{def:potential} is invariant under invertible changes of coordinates on $\Gamma(C)$ applied also to the lattice.
\end{lemma}
\begin{proof}
An invertible map on $\Gamma(C)$ sends rational directions and their translates bijectively to the corresponding directions and translates for the new lattice. It multiplies the integral and the covolume on each direction by the same Jacobian. Their ratio is preserved, so taking the supremum proves invariance.
\end{proof}

\subsection{Thin sections and rational coordinates}\label{sec:thin}

\begin{lemma}\label{lem:section_alternatives}
In positive dimension, the procedure uses the exact section oracle to certify that the section is empty, find a ball of radius $\rho_0$ that lies in the section and has full dimension in the current affine space, or pass to a proper layer $H_s=\{\mathbf x:\langle\mathbf x,\mathbf y\rangle=s\}$ containing every integral solution. In original integer coordinates one may take
\begin{gather*}
 \mathscr{B}_{3}:=(C_1\cdot 2^{n}\mathscr{S}_0)^{n+1},\qquad \delta:=1/(C_{10}C_2\mathscr{B}_{3}),\qquad
 \rho_0:=\delta/(n+1)^2,\\
 \mathbf y\in\mathbb Z^{n},\quad \|\mathbf y\|\leq3\mathscr{B}_{3},\quad s\in\mathbb Z .
\end{gather*}
The procedure uses polynomial time and oracle calls in the current encoding.
\end{lemma}
\begin{proof}
Take the orthogonal projection of zero onto the affine space as the origin. Apply Gram--Schmidt to a rational basis of its direction $C$ and rescale each resulting vector by a power of two so that its length lies in $[1,2]$. Restrict the separating normal to the section, certifying emptiness if its restriction is constant and separates. Apply Lemma~\ref{lem:rounding} in dimension $k:=\dim C$ with outer radius $\mathscr{S}_0$ and volume cutoff $(\delta/(C_{10}n))^{k}$ in these coordinates. This gives a containing ellipsoid $\mathbf t+E$. If its coordinate volume exceeds the cutoff, then $\mathbf t+(n+1)^{-2}E$ lies in the section since $k\leq n$.

If $E$ contains the Euclidean $\delta$ ball in $C$, its coordinate image contains the ball of radius $\delta/C_{10}$, hence a cube of side $\delta/\sqrt {k}$. Thus the small-volume case is impossible and the inner ball follows. Otherwise the squared support form of $E$ minus $\delta^2\mathrm{Id}_C$ has a negative direction. Find such a vector by rational elimination and multiply it by a power of two so that its norm lies in $[1,2]$. The resulting $\mathbf y_1\in C$ satisfies $|\langle \mathbf y_1,x-\mathbf t\rangle|\leq2\delta$ throughout the section, with $\mathbf t$ in original coordinates.

Consider the lattice with basis matrix
\[
 \begin{pmatrix}
 I_n & -\mathbf y_1\\
 0 & 1/\mathscr{B}_{3}
 \end{pmatrix}.
\]
The first $n$ columns are the coordinate vectors with last coordinate zero. The last column has nonzero last coordinate, so the lattice has rank $n+1$. Its determinant is $1/\mathscr{B}_{3}$ by block triangularity.

Use Lemma~\ref{lem:lll} to compute a size-reduced LLL basis of this lattice with reduction parameter $3/4$. Let $\mathbf y\in\mathbb Z^{n}$ and $n_1\in\mathbb Z$ be the coefficients of the first reduced vector in the given basis. Let $\ell$ be the norm of this vector
\[
 (\mathbf y-n_1\mathbf y_1,n_1/\mathscr{B}_{3}).
\]
We have
\[
 \ell\leq 2^{n/C_{12}}\mathscr{B}_{3}^{-1/(n+1)}
 =\frac{2^{n/C_{12}}}{C_1\cdot2^{n}\mathscr{S}_0}
 =\frac{2^{-(1-1/C_{12})n}}{C_1\mathscr{S}_0}
 \leq\frac{1}{C_1\mathscr{S}_0},
\]
where the first step follows from the first-vector bound in Lemma~\ref{lem:lll} with rank $n+1$ and determinant $1/\mathscr{B}_{3}$, the second step follows by substituting the definition of $\mathscr{B}_{3}$, the third step follows by subtracting the exponents of two, and the last step follows since $1/C_{12}<1$ by Definition~\ref{def:oracle}, so the exponent is nonpositive.

If $n_1=0$, the nonzero integer vector $\mathbf y$ would have norm at least one, contradicting $\ell<1$. After a sign change if needed, we have
\[
 1\leq n_1\leq\mathscr{B}_{3},
\]
where the first step follows from integrality of the positive $n_1$, and the last step follows because the last coordinate $n_1/\mathscr{B}_{3}$ is at most $\ell$.

Hence $\|\mathbf y\|\leq3\mathscr{B}_{3}$ since $\|\mathbf y_1\|\leq2$, and $\mathbf y$ is nonconstant on this affine space since it is within $1/C_1$ of $n_1\mathbf y_1$.

For each $x$ in the section, define $A_x:=\langle \mathbf y-n_1\mathbf y_1,x\rangle$ and $B_x:=\langle \mathbf y_1,x-\mathbf t\rangle$. Cauchy--Schwarz gives $|A_x|\leq \mathscr{S}_0\|\mathbf y-n_1\mathbf y_1\|$, so $|A_x|\leq1/C_1$.
We have
\[
 n_1|B_x|\leq 2n_1\delta\leq 2\mathscr{B}_{3}\delta=1/C_2,
\]
where the first step follows from the width bound $|B_x|\leq2\delta$ since $n_1>0$, the second step follows from $n_1\leq\mathscr{B}_{3}$ since $\delta>0$, and the last step follows by substituting $\delta=1/(C_{10}C_2\mathscr{B}_{3})$ with $C_{10}=2$.

We have
\[
 |\langle \mathbf y,x\rangle-n_1\langle \mathbf y_1,\mathbf t\rangle|
 =|A_x+n_1B_x|\leq |A_x|+n_1|B_x|\leq 1/C_1+1/C_2<1/C_{10},
\]
where the first step follows from bilinearity of the inner product, the second step follows from the triangle inequality, the third step follows from the two component bounds, and the last step follows from $C_1>4$ and $C_2>4$.

The nearest integer to $n_1\langle \mathbf y_1,\mathbf t\rangle$ gives the layer. No uniqueness issue occurs if the section contains an integer point.
\end{proof}

\begin{lemma}\label{lem:encoding}
Let $C_{13}:=23$ and $C_{14}:=3$. On accurate histories all persistent lattice, affine and metric data have polynomial bit length in the root input. Let $\mathscr{S}_{3}:=h_N/C_1$ and $f:=\log(1+\mathscr{S}_{3})$. After the expansion, one can round the Gram matrix so that the rounded form dominates the exact form on $\operatorname{kern}(\Gamma)$. The additional log determinant cost on lengths is at most $\mathscr{S}_{3}^2/C_{10}$.
\end{lemma}
\begin{proof}
Store $G$ and $\mathcal R$ as primitive sublattices of $\mathbb Z^{n}$ and the metric on $\operatorname{kern}(\Gamma)$ as a rational Gram matrix $B:=\mathcal F^T\mathcal F$, extended by zero on $\operatorname{kern}(\Gamma)^\perp$. In a branch of rank $k$, let $C'$ be the new direction space and $G':=G\cap C'$ its lattice. Use the orthogonal projection in $C$ off $\operatorname{span} G'$ for this calculation, which differs from the branch map by an invertible change of output coordinates. For $W:=C\cap(\operatorname{span} G')^\perp$, let $K_1:=\pi_W(\Theta)$ and $L_2:=\pi_W(G)$. Lemma~\ref{lem:identities} gives $\det L_2=\det G/\det G'$. Lemma~\ref{lem:section_alternatives} gives a ball of radius $\rho_0$ inside $K_1$, so $\operatorname{vol}_{k}(K_1)\geq(\rho_0/\sqrt {n})^{k}$ by inscribing a cube. For a shift chosen uniformly in a fundamental domain, sum the indicators of the shifted lattice points lying in $K_1$. Integration of this sum counts the volume of $K_1$ because the lattice translates of the domain tile the projected space up to null sets. Thus the ratio $\operatorname{vol}_{k}(K_1)/\det L_2$ is the expected number of occupied layers. For each shift this count is bounded by the sum of child potentials, since every occupied layer contributes at least one by Lemma~\ref{lem:normalization}.
We have
\[
 \frac{\det G'}{\det G}=\frac{1}{\det L_2}
 \leq (\sqrt {n}/\rho_0)^{k}\frac{\operatorname{vol}_{k}(K_1)}{\det L_2}
 \leq (\sqrt {n}/\rho_0)^{k}\mathcal U^{k}(N_2)_{L^{(1)}}(f_0),
\]
where the first step follows from the determinant formula for $L_2$, the second step follows from the volume lower bound, and the last step follows from the uniform bound on the sum of child potentials in Lemma~\ref{lem:branch}. Multiplying by $\det G$ gives the bound on $\det G'$.

For a proper layer let $G_0:=G\cap\mathbf y^\perp$ and let $s$ be the layer spacing. We have
\[
 \det G_0=\det G/s\leq\|\mathbf y\|\det G,
\]
where the first step follows from Lemma~\ref{lem:identities} since the lattice $\pi_{C\cap(\operatorname{span} G_0)^\perp}(G)$ has spacing $s$, and the last step follows from $s\geq1/\|\mathbf y\|$ by Cauchy--Schwarz, since the integer layer values differ by at least one.

At most $n$ dimension drops occur. At each completed node $\min_{0\ne L'\subseteq \mathcal T}\det(L')^{1/\rank(L')}\geq1$ by Lemma~\ref{lem:tree} and its proof.
We have
\[
 1\geq\frac{1}{\det\mathcal T}=\det(\mathcal F\mathcal R)=|\det_{\operatorname{kern}(\Gamma)}\mathcal F|\det\mathcal R,
\]
where the first step follows from $\det\mathcal T\geq1$ by Definition~\ref{def:lattice}, with determinant one in rank zero, the second step follows from duality since $\mathcal T=(\mathcal F\mathcal R)^*$ by Definition~\ref{def:node}, and the last step follows from the volume scaling factor of $\mathcal F$ on $\operatorname{kern}(\Gamma)$.

The least singular value is at least $\psi$ by expansion and restriction. Hence $\det\mathcal R,\|\mathcal F\|_2\leq\psi^{-n}$ since $\det\mathcal R\geq1$. On the intermediate layer, before extending $\Gamma$, the same spacing bound costs at most $3\mathscr{B}_{3}$ in $\det\mathcal R$.

Orthogonal coordinate projection cannot increase volume, so the covolume bounds the absolute value of each maximal minor of an integral basis. Choose a nonsingular block of rows. Use unimodular column operations to put this block in column Hermite normal form. Ratios of maximal minors then give the coordinates of the other rows in this basis. Thus all reduced bases have polynomial bit size. Recompute intersections, representatives and projections from the original coordinates by rational elimination and Lemma~\ref{lem:normal_forms}. For an affine space meeting the outer ball, reduce an integral representative along the direction basis to bound its norm by $\mathscr{S}_0$ plus the sum of the basis lengths. A new candidate has polynomial encoding before this check by Lemma~\ref{lem:grid}. Represent $\Gamma(C)$ by $C\cap\operatorname{kern}(\Gamma)^\perp$ so that temporary changes of coordinates on the image do not accumulate.

Use the rational inner product specified by $B$ for all calculations in $\operatorname{kern}(\Gamma)$. The preimages of lattice subspaces and comparison directions are rational by duality and elimination. For $\mathscr{U}_{2}:=\mathcal F \mathscr{Y}_{3}/\|\mathcal F \mathscr{Y}_{3}\|$ with $\mathscr{Y}_{3}$ rational, implement the expansion by
\[
 B_1:=B+((1+\mathscr{S}_{3})^2-1)\frac{B\mathscr{Y}_{3}\mathscr{Y}_{3}^T B}{\mathscr{Y}_{3}^T B\mathscr{Y}_{3}}.
\]
By Lemma~\ref{lem:tree}, $h_w^{10}=(w+1)^{-C_{13}}$ and $h_w\geq(w+1)^{-C_{14}}$. Bisect $[0,1]$ using exact comparisons of tenth powers. After $O(\log(w+1))$ bisections the interval has length at most $1/(10(w+1)^{C_{14}})$. Let $\widehat h_w$ be its lower endpoint. Then $0.9h_w\leq\widehat h_w\leq h_w$, where the first step follows because the interval length is at most $h_w/10$, and the last step follows because the interval contains $h_w$.

Choose the largest power-of-two mesh $\mathscr{E}_{2}\leq \mathscr{S}_{3}^2\psi^2/(C_{12}n^2)$ by comparing fifth powers exactly. Each entry of $B_1$ is quadratic in $h_N$ with rational coefficients of polynomial bit length. Since the mesh also has polynomial bit length, further bisection gives symmetric entrywise approximations within half the mesh in polynomial time. Round these to the nearest mesh points symmetrically, add $n\mathscr{E}_{2}\mathrm{Id}$ and project onto $\operatorname{kern}(\Gamma)$. On $\operatorname{kern}(\Gamma)$ the result is between $B_1$ and $(1+\mathscr{S}_{3}^2/n)B_1$. The additional expansion has log determinant at most $\mathscr{S}_{3}^2/C_{10}$. It is a contraction on the dual up to isometry. Consecutive restrictions of the metric collapse to one projection onto the last kernel. All bounds thus follow inductively without iterating polynomial bit bounds.
\end{proof}

\subsection{Sampling and enumeration}\label{sec:sampling}

\begin{lemma}\label{lem:tilt}
Let $0<\delta,\alpha<1/C_{10}$. Let $T$ be a full-row-rank rational affine map. Assume that $K$ has a strong separation oracle and that both an inscribed ball and a containing ball are given with polynomial encoding length. On $T(K)$ with density proportional to $e^{\mathscr{W}_{2}}$ for a rational affine functional satisfying $|\mathscr{W}_{2}|\leq A$ with $A\geq1$, one can estimate the covariance within relative error $\delta$ in positive semidefinite order and the mean to $\delta$ standard deviations in every direction. For failure probability $\alpha$, a polynomial in $A$, $1/\delta$, $\log(1/\alpha)$ and the input length bounds the cost.
\end{lemma}
\begin{proof}
We reduce the tilted law to the uniform law on a rounded projection.

For the tilt append variables $u_i\geq0$ with $\sum_{i=1}^{\mathscr{M}_{1}} u_i\leq1+\mathscr{W}_{2}(T(\mathbf x))/\mathscr{M}_{1}$, where $\mathscr{M}_{1}:=\lceil2A+100A^2/\delta\rceil+\dim K+3$, and project to $(T(\mathbf x),u)$. Integrating out the auxiliary simplex coordinates $u_i$ gives a marginal density on $T(K)$ proportional to the simplex volume, hence to $(1+\mathscr{W}_{2}/\mathscr{M}_{1})^{\mathscr{M}_{1}}$. It differs from $e^{\mathscr{W}_{2}}$ by a pointwise factor $e^{O(\delta)}$ by the logarithm expansion. Upon normalization this gives $O(\delta)$ relative covariance error by minimizing the second moment about a variable center. Centering a linear functional at its true mean and using Cauchy--Schwarz bounds the mean error by $O(\delta)$ standard deviations. Use a smaller constant multiple of $\delta$ throughout.

The lifted domain before projection has exact separation and explicit inner and outer radii since the simplex height lies between $1/C_{10}$ and $C_3$. Apply Lemma~\ref{lem:rounding} in dimension $m:=\dim K+\mathscr{M}_{1}$ with the known inner radius. After projection the two concentric ellipsoids have dilation factor $(m+1)^2\leq4\mathscr{M}_{1}^2$ since $\mathscr{M}_{1}\geq\dim K+3$. This is polynomial in the output dimension. Rational $\mathscr{U}_{3}\mathscr{W}_{3}\mathscr{U}_{3}^T$ elimination and constant-relative-error square roots give the required rounded coordinates. Translate the inner ellipsoid to the origin and round conservatively to contain the unit ball and lie inside a ball of polynomial radius. For a rational center $z$, apply Lemma~\ref{lem:distance} to this rational affine image of the lifted domain with the singleton cube $\{z\}$ given by $\mathbf a:=z$ and $h:=0$, gap $g:=\epsilon$ and lower threshold $a$. This supplies the distance test required by Lemma~\ref{lem:walk} in the rounded coordinates. Undoing the change and projecting to the desired coordinates preserves the guarantees on all linear functionals.
\end{proof}

\begin{lemma}\label{lem:walk}
Let $C_9:=1009.3$. Let $K\subseteq\mathbb R^{d}$, $d\geq1$, be compact convex with $B_2^{d}\subseteq K\subseteq R B_2^{d}$ for a known integer $R$. Suppose for rational centers and all positive rational $a,\epsilon$ one can distinguish distance at most $a$ from distance greater than $a+\epsilon$ to $K$ in time polynomial in the encoding and in $\log(2+1/\epsilon)$. Answers in the gap may be arbitrary. For $0<\delta,\alpha<1/C_{10}$, consider a point drawn from $\pi_K$. With probability at least $1-\alpha$, one can estimate its mean to within $\delta$ standard deviations in every direction and its covariance to relative error $\delta$ in semidefinite order. The time is polynomial in the data length, $R$, $1/\delta$ and $\log(1/\alpha)$.
\end{lemma}
\begin{proof}
For a small absolute rational $\mathscr{F}_{2}>0$, let $a_0$ and $h$ be the largest powers of two bounded by $\mathscr{F}_{2}\delta/(R^2d^3)$ and $a_0/(C_9d^2)$, respectively.
We have
\[
 a_0/(2C_9d^2)<h\leq a_0/(C_9d^2),
\]
where the first step follows because $2h$ exceeds $a_0/(C_9d^2)$, and the last step follows from the choice of $h$.

Let $M$ be the least power of two at least $C_{12}(1+4R/h)^{d}/\alpha$. Choose $j$ uniformly in $\{0,\ldots,M-1\}$ and define $a:=a_0(1+j/M)$ and $\epsilon:=\min\{h/(C_{12}d),a_0/(C_{10}M)\}$. These parameters have polynomial bit length. For any center, its distance lies in at most one of the $M$ disjoint gaps $(a,a+\epsilon]$. All centers that could be accepted lie in $[-2R,2R]^{d}$. Thus with probability at least $1-\alpha/C_{12}$ no grid center is ambiguous, by a union bound. Condition on any such choice of $j$. The walk below then has a fixed state space, even if the oracle chooses different separating vectors on repeated queries.

Let $S$ be the set of centers in $h\mathbb Z^{d}$ accepted by the distance test. Each cell is a cube of side $h$ centered at its grid point. Define $L:=K+(a-2\sqrt {d} h)B_2^{d}$. Every cell meeting $L$ has its center in $S$, and the union of the accepted cells lies in $K+2aB_2^{d}\subseteq(1+2a)K$.

Call a center deep if its cell is contained in $L$. Every $z\in S$ can be joined to a deep center by at most $10d$ steps along a single coordinate, staying in $S$. In fact, if $r:=d(K,z)\leq a-3\sqrt {d} h$, it is already deep. Otherwise let $p$ be the nearest point of $K$ to $z$ and let $z_i$ be the center after $i$ steps toward $p$ in a coordinate of largest discrepancy. For $1\leq i\leq10d$, the mesh bound gives $ih\leq r/\sqrt {d}$, since $r>a-3\sqrt {d} h$ and $h\leq a/(C_9d^2)$.
We have
\[
 d(K,z_i)^2\leq\|z_i-p\|^2
 \leq r^2-2ihr/\sqrt {d}+i^2h^2\leq(r-ih/(C_{10}\sqrt {d}))^2,
\]
where the first step follows from $p\in K$, the second step follows from expanding the square in the chosen coordinate, whose initial discrepancy is at least $r/\sqrt {d}$, and the last step follows from $i^2h^2\leq ihr/\sqrt {d}$, leaving a nonnegative term $i^2h^2/(C_{11}d)$ on the right.

The first move reaches distance at most $a$ and the last reaches distance at most $a-3\sqrt {d} h$. Fix one path per center. A center or edge belongs to $O(d^2)$ paths since the starting center lies on one of $d$ coordinate lines within $10d$ steps.

Color $S$ in two colors, both nonempty, with $s$ centers of the less frequent color and $e$ crossing face edges. Either $e\geq c_{\mathrm{cut}}s/d^2$ for a sufficiently small absolute $c_{\mathrm{cut}}>0$ or at most $s/C_{10}$ starts have paths crossing a color boundary. In the latter case both colors have at least $c_{\mathrm{deep}}s/d^2$ distinct deep endpoints for an absolute $c_{\mathrm{deep}}>0$. Color $L$ by its cells, ignoring null boundaries. Choose the color occupying less volume in $L$, breaking ties arbitrarily. Let $A$ be the closure of the intersection of the union of its open cells with the interior of $L$. Its volume is at least $c_{\mathrm{deep}}sh^{d}/d^2$. The interface in the interior of $L$ has area at most $eh^{d-1}$.

Let $|\cdot|$ denote volume. For $0<t<1$, the set $(1-t)A+tL$ lies in the relative $t\operatorname{diam}(L)$ neighborhood of $A$ in $L$. Its volume is at least
\[
 |A|(1+t((|L|/|A|)^{1/d}-1))^{d}
\]
by Lemma~\ref{lem:brunn}. Every added interior point is within $t\operatorname{diam}(L)$ of a crossing face by following the segment from $A$, approximating its endpoints by interior points to avoid grid edges. The volume outside $A$ is at most $2t\operatorname{diam}(L)eh^{d-1}+O(t^2)$ by bounding the tubes around the finitely many closed crossing faces. Subtract $|A|$ from both bounds, divide by $t$ and let $t$ decrease to zero, using $d((|L|/|A|)^{1/d}-1)\geq\log 2$. In both cases this gives $e/s\geq c_3h/(Rd^2)$ for an absolute $c_3>0$.

From zero run the walk proposing each signed coordinate step with probability $2^{-\lceil\log_2(4d)\rceil}$ and otherwise staying put. Reject proposals outside $S$. It is lazy and symmetric with uniform stationary law. Here conductance is the minimum ratio of stationary flow crossing a cut to the stationary mass of its smaller side. The cut bound gives conductance at least $\phi:=c_4 h/(Rd^3)$ for an absolute $c_4>0$. By Lemma~\ref{lem:cheeger} the total variation distance after $j$ steps is at most $(1/C_{10})\sqrt{|S|}e^{-j\phi^2/C_{10}}$. Since $|S|\leq(1+4R/h)^{d}$, a polynomial number of steps makes this at most $a$. All proposals use finitely many unbiased bits. Each coordinate takes $O(\log(2R/h))$ bits. Empirical first and second moments can be accumulated as integer multiples of $h^2$ before dividing by the sample count. Only visited centers and their neighbors are tested.

For the comparison of laws only, adding independent uniform cell noise to a uniform center gives the uniform law on the union of the cells. The displacement is at most $\sqrt {d} h$ and the relative volume excess over $K$ is at most $(1+2a)^{d}-1=O(da)$. Hence the mean and raw second moment of a walk endpoint differ from those on $K$ by $O(Rda)$ in norm and $O(R^2da)$ in operator norm. For any unit $v$, both copies
$(1-1/(C_{10}d))K\pm v/(C_{10}d)$ lie in $K$ with volume fraction at least $1/C_{10}$ each. Integrating the squared deviation in direction $v$ about any scalar center over the two copies and averaging gives variance at least $1/(C_2d^2)$ on $K$.

Use independent walks from zero. Their coordinates are bounded by $2R$. Lemma~\ref{lem:hoeffding} and a union bound give entry errors at most $\mathscr{F}_{2}\delta/(Rd^3)$ for first moments and $\mathscr{F}_{2}\delta/d^3$ for raw second moments with conditional failure probability at most $\alpha/C_{10}$, using polynomially many samples. The Euclidean error of the mean is then $O(\mathscr{F}_{2}\delta/(Rd^2))$. Subtracting the outer product of the estimated mean gives covariance error $O(\mathscr{F}_{2}\delta/d^2)$ in operator norm. The variance lower bound proves the stated relative accuracies by choosing $\mathscr{F}_{2}$ small enough. Adding the failure probability for the random threshold gives total error probability below $\alpha$.
\end{proof}

\begin{lemma}\label{lem:moments}
Given the ball of radius $\rho_0$ contained in the current section as in Lemma~\ref{lem:section_alternatives}, one can choose coordinates on $\Gamma(C)$ so that the eigenvalues of $\operatorname{cov}(f_0)$ lie in $[1/C_{10},2]$ and estimate the form $R$ of Lemma~\ref{lem:residual_matrix_bounds} within $h_N/C_2$ in operator norm. The running time is polynomial in the root length and $\log(1/\alpha)$, and the error probability is at most $\alpha$.
\end{lemma}
\begin{proof}
Define $D_{\bar{\mathbf x}}:=\mathcal F\Theta_{\bar{\mathbf x}}$ and fix a unit vector $\mathscr{U}_{2}$ in metric coordinates. For $0\leq \mathscr{P}\leq \mathscr{T}_{8}\leq 1/C_{10}$ define
\begin{align*}
 \mathscr{B}_{\mathscr{P}}(\bar{\mathbf x},\mathscr{V}^{(1)})&:=\pi\min_{\mathscr{Z}\in D_{\bar{\mathbf x}}}(\mathscr{V}^{(1)}-\mathscr{Z})^T(\mathrm{Id}-\mathscr{P}\mathscr{U}_{2}\mathscr{U}_{2}^T)^{-1}(\mathscr{V}^{(1)}-\mathscr{Z}),\\
 \mathscr{Z}_{1}(\mathscr{P})&:=\int e^{-\mathscr{B}_{\mathscr{P}}(\bar{\mathbf x},\mathscr{V}^{(1)})}\d \bar{\mathbf x} \d \mathscr{V}^{(1)} .
\end{align*}
Under the density $e^{-\mathscr{B}_0}/\mathscr{Z}_{1}(0)$, let $\mathscr{V}_{2}$ be the nearest point in $D_{\bar{\mathbf x}}$ to $\mathscr{V}^{(1)}$, let $Y:=\mathscr{V}^{(1)}-\mathscr{V}_{2}$ and let $\rho:=\langle \mathscr{U}_{2},Y\rangle$. Define $\Delta_{\mathscr{P}}:=\mathscr{B}_{\mathscr{P}}-\mathscr{B}_0$. The inverse metric multiplies the quadratic form in direction $\mathscr{U}_{2}$ by $1/(1-\mathscr{P})$ and leaves the orthogonal directions unchanged.
We have
\[
 \E[e^{-\pi \mathscr{P}\rho^2/(1-\mathscr{P})}]\leq\E[e^{-\Delta_{\mathscr{P}}}]=\mathscr{Z}_{1}(\mathscr{P})/\mathscr{Z}_{1}(0)
 \leq \E[e^{-\pi \mathscr{P}\rho^2}],
\]
where the first step follows from testing $\mathscr{V}_{2}$ in the minimum defining $\mathscr{B}_{\mathscr{P}}$, which gives $\Delta_{\mathscr{P}}\leq\pi \mathscr{P}\rho^2/(1-\mathscr{P})$, the second step follows from integrating against $e^{-\mathscr{B}_0}/\mathscr{Z}_{1}(0)$, and the last step follows from $\Delta_{\mathscr{P}}\geq\pi \mathscr{P}\rho^2$ by the scalar quadratic bound in the proof of Lemma~\ref{lem:finite_expansion} with $f:=-\log(1-\mathscr{P})/C_{10}$.

Define $\gamma:=(1-\mathscr{U}_{2}^T R\mathscr{U}_{2})/C_{10}$. By the definition of $R$ in Lemma~\ref{lem:residual_matrix_bounds}, $\pi\E[\rho^2]=\gamma$. For $x\geq0$, the absolute error in approximating $e^{-x}$ by $1-x$ is at most $x^2/C_{10}$. The fourth moment bound of Lemma~\ref{lem:residual_fourth} thus bounds the error in each expectation by $O(\mathscr{P}^2)$, since $\mathscr{P}/(1-\mathscr{P})\leq2\mathscr{P}$. As $\mathscr{P}/(1-\mathscr{P})-\mathscr{P}=\mathscr{P}^2/(1-\mathscr{P})$, both bounds give $\mathscr{Z}_{1}(\mathscr{P})/\mathscr{Z}_{1}(0)=1-\gamma \mathscr{P}+O(\mathscr{P}^2)$.

Under the joint density proportional to $e^{-\mathscr{B}_{\mathscr{P}}}$ for $0\leq \mathscr{P}\leq \mathscr{T}_{8}$, integrating over $\bar{\mathbf x}$ and $\mathscr{V}^{(1)}$ gives a marginal density for $\mathscr{P}$ proportional to $\mathscr{Z}_{1}(\mathscr{P})$. Define $q(u):=\mathscr{Z}_{1}(u\mathscr{T}_{8})/\mathscr{Z}_{1}(0)$ for $0\leq u\leq1$. Its expansion $q(u)=1-\gamma u\mathscr{T}_{8}+O(\mathscr{T}_{8}^2)$ is uniform on this interval. The denominator below is positive since $q$ is positive.
We have
\begin{equation}\label{eqn:probe_mean_expansion}
 \begin{aligned}[b]
 \E[\mathscr{P}/\mathscr{T}_{8}]&=\frac{\int_0^{\mathscr{T}_{8}}(\mathscr{P}/\mathscr{T}_{8})\mathscr{Z}_{1}(\mathscr{P})\d \mathscr{P}}{\int_0^{\mathscr{T}_{8}} \mathscr{Z}_{1}(\mathscr{P})\d \mathscr{P}}\\
 &=\frac{\int_0^1 u q(u)\d u}{\int_0^1 q(u)\d u}
 =\frac{1/C_{10}-\gamma \mathscr{T}_{8}/3+O(\mathscr{T}_{8}^2)}{1-\gamma \mathscr{T}_{8}/C_{10}+O(\mathscr{T}_{8}^2)}\\
 &=1/C_{10}-\gamma \mathscr{T}_{8}/12+O(\mathscr{T}_{8}^2)=1/C_{10}-\mathscr{T}_{8}(1-\mathscr{U}_{2}^T R\mathscr{U}_{2})/24+O(\mathscr{T}_{8}^2),
 \end{aligned}
\end{equation}
where the first step follows from normalizing the marginal density, the second step follows by substituting $\mathscr{P}=u\mathscr{T}_{8}$ and canceling the common factor $\mathscr{T}_{8}\mathscr{Z}_{1}(0)$, the third step follows by integrating the expansion of $q$ against $u$ and $1$, the fourth step follows by multiplying the numerator by $1+\gamma\mathscr{T}_{8}/C_{10}+O(\mathscr{T}_{8}^2)$, the reciprocal of the denominator, and the last step follows from the definition of $\gamma$.

Let $\mathscr{T}_{8}:=c\widehat h_N/n$ and $\delta:=c'\mathscr{T}_{8}^2$, where $c,c'>0$ are small rational constants and the dyadic approximation $0.9h_N\leq\widehat h_N\leq h_N$ is chosen by the construction in Lemma~\ref{lem:encoding}. We implement the joint density to the required moment accuracy. Use an orthogonal rational metric basis of squared lengths $\mathscr{W}_i\in[1,4]$ starting in direction $\mathscr{U}_{2}$ before normalization. Let $M_0:=\lceil C n/\delta\rceil$ and choose a rational $\pi'\in[(1-\delta/(C_{10}M_0))\pi,\pi]$. Impose
\[
 \mathscr{Z}\in D_{\bar{\mathbf x}},\quad 0\leq \mathscr{P}\leq \mathscr{T}_{8},\qquad
 \pi'(\frac{\mathscr{W}_1(\mathscr{V}_1^{(1)}-(\mathscr{Z})_1)^2}{1-\mathscr{P}}+\sum_{i>1}\mathscr{W}_i(\mathscr{V}_i^{(1)}-(\mathscr{Z})_i)^2)\leq \mathscr{H}_{1}\leq M_0.
\]
The first condition is the original section in rational coordinates. The quadratic perspective is convex and has a rational separating tangent at a violated rational point with admissible $\mathscr{P}$. An inner point uses the transformed inner center $(\bar{\mathbf x},\mathscr{Z})$, $\mathscr{V}^{(1)}:=\mathscr{Z}$, $\mathscr{P}:=\mathscr{T}_{8}/C_{10}$, $\mathscr{H}_{1}:=1$. For an inner radius, take the smallest of three quantities, namely the inner radius after transformation, $\mathscr{T}_{8}/C_{12}$ and $1/C_1$. The original bound and the displayed inequality give an outer radius of polynomial encoding. For the law on $V$ with density proportional to $f_0$, use the same domain at $\mathscr{P}=0$ with that variable omitted. If $\dim\operatorname{kern}(\Gamma)=0$, use the moments of the uniform law on $V$ directly.

Project out $\mathscr{Z}$ and use Lemma~\ref{lem:tilt} with tilt $-\mathscr{H}_{1}$. Integrating $\mathscr{H}_{1}$ gives the marginal
\[
 (e^{-(\pi'/\pi)\mathscr{B}_{\mathscr{P}}}-e^{-M_0})^+.
\]
This is at most $e^\delta e^{-\mathscr{B}_{\mathscr{P}}}$ everywhere and at least $(1-e^{-M_0/C_{10}})e^{-\mathscr{B}_{\mathscr{P}}}$ for $\mathscr{B}_{\mathscr{P}}\leq M_0/C_{10}$. Conditionally on any admissible $\bar{\mathbf x},\mathscr{P}$ the exact law in $\mathscr{V}^{(1)}$ has $\E[\mathscr{B}_{\mathscr{P}}]\leq n/C_{10}$, by changing variables by $(\mathrm{Id}-\mathscr{P}\mathscr{U}_{2}\mathscr{U}_{2}^T)^{-1/C_{10}}$ and taking the trace of $\E[\mathscr{J}_{2}]=\mathrm{Id}-2\pi\E[YY^T]$ in Lemma~\ref{lem:projection_expectation}. Lemma~\ref{lem:mom_bound} bounds the conditional mass of $\mathscr{B}_{\mathscr{P}}>M_0/C_{10}$ by $n/M_0$, giving relative error $O(\delta)$ after integration over $\mathscr{V}^{(1)}$, uniformly in $\bar{\mathbf x},\mathscr{P}$. This suffices for the bounded mean in Eq.~\eqref{eqn:probe_mean_expansion} and for a relative estimate of $\operatorname{cov}(f_0)$ by the variance minimization argument of Lemma~\ref{lem:tilt}.

We obtain each tested quadratic value to $O(\mathscr{T}_{8})$ error. Probe an orthogonal rational basis of lengths in $[1,2]$ and all pair sums, normalizing in the analysis and multiplying results by squared lengths. Polarization gives entry errors $O(\mathscr{T}_{8})$, hence operator error $O(n\mathscr{T}_{8})\leq h_N/C_2$. For $\operatorname{cov}(f_0)$, use relative accuracy $1/10$, rational $\mathscr{U}_{3}\mathscr{W}_{3}\mathscr{U}_{3}^T$ factorization and approximate inverse square roots of pivots to relative error $1/10$. These changes put the true covariance in the stated interval. Divide $\alpha$ among all calls. All reciprocal accuracies are polynomial and semidefinite comparisons on the test spaces use rational symmetric elimination.
\end{proof}

\begin{lemma}\label{lem:grid}
At a branch, let $\pi_W$ be orthogonal projection onto $W$ and set $K_1:=\pi_W(V)$. Since $W^\perp$ is $L^{(1)}$-rational, $L_2:=\pi_W(L^{(1)})$ is a lattice of rank $k:=\dim W$. With
$G(K_1,L_2)=\max_{\mathbf x}|(K_1+\mathbf x)\cap L_2|$,
one can list a set containing all points of the required affine lattice in $K_1$ in
$2^{O(k)}(1+G(K_1,L_2))\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle,\log(1/\alpha))$ operations with probability at least $1-\alpha$. Additional candidates are allowed. Every completed enumeration is exhaustive even if the covariance estimate is inaccurate.
\end{lemma}
\begin{proof}
At zero tilt, Lemma~\ref{lem:tilt} gives a single rational invertible map that transforms both the body and its lattice. In these coordinates $\mathrm{Id}/C_{10}\preceq\operatorname{cov}(f_{K_1})\preceq 2\mathrm{Id}$. Define $A:=K_1\cap(b(K_1)+2\sqrt k B_2^k)$. Then $A$ has at least $1/C_{10}$ times the volume of $K_1$ by Lemma~\ref{lem:mom_bound} since the covariance trace is at most $2k$, and volume at least $c^k$ by Lemma~\ref{lem:density}.

Tile the space by grid cubes of side length one. Start in any tile containing the projection of the given interior point. Search neighbors across faces, continuing only from cubes kept by the deterministic distance test of Lemma~\ref{lem:distance} with $a:=0$ and $g:=1$. The test accepts every cube that meets $K_1$ and discards a cube whenever its distance from $K_1$ exceeds one. To reach any cube meeting $K_1$, follow a segment in $K_1$ from the projected inner point to a point in that cube. If the segment crosses several grid faces at once, change one coordinate per step. Each intermediate cube contains the point where the segment meets the boundary of the tile. The number kept is $C^k$ at most. Indeed a maximal $4\sqrt k$-separated set of centers in $K_1$ has size at most $2^{k+1}$ since their translates of $A-b(K_1)$ have disjoint interiors in $2K_1-b(K_1)$. Every kept cube fits in one of the balls of radius $6\sqrt k$ about these centers. Their total volume is at most $C^k$.

In the circumball of each retained cube, list the points of the shifted lattice. Discard duplicates. For each lattice point $\mathbf y$ in such a ball the shifts $\mathbf x$ with $\mathbf y\in \mathbf x+(A-b(K_1))$ have volume at least $c^k$. All are within $3\sqrt k$ of the cube center. At each shift at most $G(K_1,L_2)$ points are counted. Integrating shows that each list has size at most $C^k G(K_1,L_2)$.

Use Lemma~\ref{lem:cvp} in the Euclidean metric to find the affine lattice point nearest the center. For each coset of $2L_2$ in $L_2$, use the same lemma to choose a representative of minimum norm. If the closest point lies outside the ball, the ball contains no point of the affine lattice. Otherwise start there and search inside the ball using both signs of the nonzero representatives. For distinct $\mathscr{U}_{4},\mathscr{V}_{3}$ in the ball, define $\mathbf x:=\mathscr{U}_{4}-\mathscr{V}_{3}$ and let $\mathbf v$ be a closest point of $2L_2$ to $\mathbf x$ for which $\mathbf v-\mathbf x$ is the chosen representative of $\mathbf x+2L_2$. Unless $\mathbf v-\mathbf x=\pm(\mathscr{U}_{4}-\mathscr{V}_{3})$, the lattice points $(\mathscr{U}_{4}+\mathscr{V}_{3}\pm (\mathbf v-\mathbf x))/C_{10}$ are strictly closer to each endpoint than $\|\mathscr{U}_{4}-\mathscr{V}_{3}\|$ since $\|\mathbf v-\mathbf x\|\leq\|\mathscr{U}_{4}-\mathscr{V}_{3}\|$. At least one lies in the ball by summing the two squared distances to its center. Induction on the finite set of pairwise distances proves connectivity. The search tests at most $2^{k+1}$ neighbors per visited point.

All candidate coordinates have polynomial bit length since the centers are near the bounded transformed body and lattice points share the denominator of the affine basis data. Return inconclusive on an invalid transformation or budget overrun. Correctness of the completed covering search only uses invertibility and the deterministic cube test. We use the estimate of the covariance matrix to bound the size of the search.
\end{proof}

\subsection{Witness recovery and integer optimization}\label{sec:search}

\begin{lemma}\label{lem:search}
A capped search using the decisions in the proof of Lemma~\ref{lem:oracle} can be implemented so that every conclusive answer is correct.
\end{lemma}
\begin{proof}
An empty decision results only from exact tests, intersection with a hyperplane $H_s$ that retains all integral solutions, or exhaustion of a complete list of exact affine layers. Check affine lattice bases by Lemma~\ref{lem:normal_forms} and check subspaces, projection ranks and metric positivity by rational elimination. For any valid rational choice of the block and metric, the enumeration in Lemma~\ref{lem:grid} remains exhaustive. Expanding the metric or extending $\Gamma$ leaves integer feasibility unchanged. Use the positive coverage test only as a tentative positive reply. A failed check or interrupted call always makes the attempt inconclusive. Induction from the leaves therefore certifies every empty decision regardless of the estimates.

Return emptiness only on an initial empty decision. On a positive decision search each integer coordinate in $[-\mathscr{S}_0,\mathscr{S}_0]$ by bisection for its least feasible upper bound, using the tentative decisions. Fix it at that value and continue. The added inequalities and equations have exact separation. Check the resulting point by the original oracle and discard the attempt on a failed check or inconclusive decision. Thus any reported point is feasible, and the initial emptiness certificate is the only way to return emptiness.
\end{proof}

\begin{lemma}\label{lem:search_success}
With the call budgets and error allowances in the proof of Lemma~\ref{lem:oracle}, a single attempt of the search in Lemma~\ref{lem:search} is conclusive with probability at least $1-1/C_{12}$.
\end{lemma}
\begin{proof}
On accurate calls the decision procedure in the proof of Lemma~\ref{lem:oracle} finishes within its caps. If it accepts, the smallest feasible integer upper bound in each bisection is attained, so each fixing retains a solution and the final point passes verification. An accurate initial rejection is already conclusive. The $O(n\log(2\mathscr{S}_0))$ bisection calls are included in the budget. Conditioning on accuracy up to each call, a union bound over at most $\mathscr{B}_{2}$ invocations, each with failure allowance $1/(C_{12}\mathscr{B}_{2})$, gives the claim.
\end{proof}

\begin{lemma}\label{lem:search_repetitions}
The expected number of independent attempts of Lemma~\ref{lem:search_success} until a conclusive answer is at most $C_{15}$.
\end{lemma}
\begin{proof}
Let $J$ be the number of attempts through the first conclusive answer.
We have
\[
 \E[J]=\sum_{j\geq0}\Pr[J>j]\leq\sum_{j\geq0}\frac{1}{C_{12}^j}=\frac{C_{12}}{C_{12}-1}<C_{15},
\]
where the first step follows by taking expectations in $J=\sum_{j\geq0}\mathbf 1_{\{J>j\}}$ using monotone convergence, the second step follows from independence, since $J>j$ requires $j$ inconclusive attempts, each of probability at most $1/C_{12}$ by Lemma~\ref{lem:search_success}, the third step follows by summing the geometric series with ratio $1/C_{12}$, and the last step follows from choice of $C_{12}$.
\end{proof}

\begin{lemma}\label{lem:ilp}
For rational $A,\mathbf b,v$ of total binary length $\operatorname{enc}\langle A,\mathbf b,v\rangle$, maximizing $\langle v,\mathbf x\rangle$ subject to $A\mathbf x\leq \mathbf b$ and $\mathbf x\in\mathbb Z^{n}$, including infeasibility and unboundedness, has a zero-error algorithm of expected time $2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle A,\mathbf b,v\rangle)$.
\end{lemma}
\begin{proof}
Clear denominators in the rows and objective. Let $\mathscr{B}_{4}\geq1$ bound all absolute constraint data. Express each variable as a difference of nonnegative variables for the following argument. When the lifted polyhedron is nonempty, Lemma~\ref{lem:recession} gives its Minkowski decomposition into the recession cone and the convex hull of the vertices. By Cramer's rule each vertex coordinate is a ratio of minors with nonzero integer denominator. Its absolute value is at most $D_0:=(2n)!\mathscr{B}_{4}^{2n}$. Signed maximal minors of $2n-1$ independent active homogeneous equations give integral ray generators with the same bound. Lift an integer point by its positive and negative parts, and express its ray part as in Lemma~\ref{lem:recession} using at most $2n$ generators. Subtract the integral part of each ray coefficient times its generator. This preserves feasibility and integrality, and leaves all lifted coordinates between zero and $B:=(2n+1)D_0$. For a finite maximum, all ray values are nonpositive, so the operation cannot decrease the objective. Thus the box $[-B,B]^{n}$ preserves feasibility and any bounded optimum.

Use Lemma~\ref{lem:oracle} in the box with the identity lattice and exact row separation. Once a witness is found, apply Lemma~\ref{lem:gls}(a) to the rational system $Au\leq0$, $\langle v,u\rangle\geq1$ without the box constraints. Clearing denominators in a rational solution produces an improving ray with integral direction. Otherwise the linear relaxation is bounded above in that objective direction. Binary search over integral thresholds in $[-B\|v\|_1,B\|v\|_1]$ by appending one objective inequality, retaining a best witness. All query lengths and their number are polynomial in $\operatorname{enc}\langle A,\mathbf b,v\rangle$. Return the original objective value at the optimizing point. For $n=0$ the empty vector is checked directly.
\end{proof}

\subsection{The determinant potential and the size of the recursion tree}\label{sec:tree}

\begin{lemma}\label{lem:tree}
Let $C_4:=2.3$, $C_6:=5003.7$, $C_7:=131.9$, $C_8:=17.1$, $C_{16}:=3.45$, $C_{17}:=3.5$, $C_{18}:=9/8$, $C_{19}:=24$, and $C_{22}:=1.9$. Use the recursion of Lemma~\ref{lem:oracle} with the node data of Definitions~\ref{def:node} and~\ref{def:potential}. Let $N_2:=(N_3)_{L^{(1)}}(f_0)$ and $t_0:=C_6$. Choose an absolute integer $\mathcal B>\max\{C_7,2\mathscr{B}_{5}\}$ and define
\[
 t_w:=t_0\mathcal B^w,\qquad h_w:=1/(w+1)^{C_4},\qquad
 N:=\min\{w\geq1:t_w>1/\psi\},\qquad \psi:=1/(10n\mathscr{S}_0).
\]
Keep $N$ and the scales fixed throughout the recursion. For $1\leq w\leq N$ define $L_w:=\log(C_{22}\mathscr{B}_{5}t_w)$. Define $\beta_w:=h_w-h_{w+1}$ for $1\leq w<N$ and $\beta_N:=h_N$.

Use the root radius $\mathscr{S}_0$ from the proof of Lemma~\ref{lem:oracle} and the block constant $\mathscr{B}_{5}$ of Lemma~\ref{lem:block}. Let $P_w$ be the span selected by that lemma in $\mathcal T$ at threshold $t_w$, including $w=0$. For a metric expansion the block $W$ selected in $(L^{(1)})^*$ and the block $P_0$ are both zero. To extend $\Gamma$, adjoin the coordinates of $\pi_{P_0}\mathcal F k$. If intersecting the section with $H_s$ shrinks the kernel $\operatorname{kern}(\Gamma)$, extend $\Gamma$ in the same step using the new block at threshold $t_0$, which may be zero. Assume successful block selections and comparisons throughout. Define the node weight $\mathscr{X}$ by
\begin{align}
 K_w(\mathcal T)&:=\max_{\mathcal M\subseteq\mathcal T}
  \{\rank(\mathcal M)L_w-\log\det\mathcal M\},\nonumber\\
 \mathsf k(\mathcal T)&:=\sum_{w=1}^N \beta_w K_w(\mathcal T),\qquad
 \mathscr{X}:=N_3 e^{-\mathcal U_2\mathsf k(\mathcal T)}
 \mathcal U_3^{-(a+\lambda)},\label{eqn:recursion_node_weight}
\end{align}
including $\mathcal M=\{\mathbf 0\}$ and using $a:=n-\dim \operatorname{kern}(\Gamma)$, $\lambda:=n-\dim C$ for the current affine space of direction $C$. Choose $\mathcal U$ at least the constant of Lemma~\ref{lem:branch} and $\mathscr{B}_{5} t_0$. Let $\mathcal U_2:=4$, $C_{\mathrm{det}}:=h_1 L_1+(\log\mathcal B)/C_{10}$ and fix $\mathcal U_3\geq\max\{1,\mathcal U\}e^{4C_{\mathrm{det}}}$. Then $0\leq\mathsf k(\mathcal T)\leq n C_{\mathrm{det}}$ at every node.
\end{lemma}
\begin{proof}
In their work on the log-rank conjecture, Song and Zhang~\cite[Lemmas~3.10 and~3.11]{sz26_cc} use a multiscale determinant potential. We adapt this idea in Eq.~\eqref{eqn:recursion_node_weight} to track how expansions of the metric change the covolumes of sublattices of $\mathcal T$.

For $w\geq1$ let $a_w:=C_8/(t_{w-1}h_w^{C_3})$ as in Lemma~\ref{lem:mean_fiber}. By Definition~\ref{def:oracle}, $C_4C_3=C_{16}$, so $h_w^{-C_3}=(w+1)^{C_{16}}$.
We have
\[
 a_1=2^{C_{16}}C_8/C_6<2^{C_{17}}C_8/C_6<12C_8/C_6<1/C_{19},
\]
where the first step follows by taking $w=1$ and $t_0=C_6$, the second step follows from $C_{16}<C_{17}$ since $C_8/C_6>0$, the third step follows by comparing the squares $2^7$ and $12^2$, and the last step follows from $12C_8C_{19}<C_6$ by Definition~\ref{def:oracle}.

We have
\[
 \begin{aligned}
 \frac{a_{w+1}}{a_w}
 &=\frac{t_{w-1}}{t_w}(\frac{h_w}{h_{w+1}})^{C_3}
 =\frac1{\mathcal B}(\frac{h_w}{h_{w+1}})^{C_3}\\
 &=\frac{(w+2)^{C_{16}}}{\mathcal B(w+1)^{C_{16}}}
 \leq\frac{C_3^{C_{16}}}{\mathcal B}<\frac1{C_2},
 \end{aligned}
\]
where the first step follows by canceling $C_8$ in the quotient, the second step follows from $t_w=\mathcal B t_{w-1}$, the third step follows from $h_w^{-C_3}=(w+1)^{C_{16}}$, the fourth step follows from $(w+2)/(w+1)\leq C_3$ for $w\geq1$, and the last step follows from $\mathcal B>C_7$ since $C_7>C_3^{C_{16}} C_2$ by Definition~\ref{def:oracle}.

Iterating the ratio bound gives $a_w\leq a_1 C_2^{1-w}$. Since $C_2>1$, these upper bounds form a summable geometric series. The covering sum in Lemma~\ref{lem:mean_fiber} uses only the indices at which the subspace changes.
We have
\[
 \sum_{w\geq1}a_w\leq\frac{C_2a_1}{C_2-1}<C_{18}a_1<\frac{C_{18}}{C_{19}}<\frac1{C_{10}},
\]
where the first step follows by summing the geometric series with ratio $1/C_2$, the second step follows from $C_2>9$ since $x/(x-1)$ decreases for $x>1$ and equals $C_{18}$ at $x=9$, the third step follows from $a_1<1/C_{19}$, and the last step follows from $C_{10}C_{18}<C_{19}$ by Definition~\ref{def:oracle}.

The positive coefficients $\beta_j$ telescope to $\sum_{j=w}^N\beta_j=h_w$ since $\beta_N=h_N$.
We have
\[
 \sum_{j=2}^N h_j\leq\sum_{j=2}^N\frac1{(j+1)^2}\leq\sum_{j=2}^N\frac1{j(j+1)}=\frac12-\frac1{N+1}\leq\frac1{C_{10}},
\]
where the first step follows from $h_j=(j+1)^{-C_4}$ with $C_4=2.3$ by Definition~\ref{def:oracle}, the second step follows from $(j+1)^2\geq j(j+1)$, the third step follows by telescoping $1/j-1/(j+1)$, and the last step follows by dropping the negative term since $C_{10}=2$.

We have
\[
 \sum_{j=1}^N\beta_j L_j
 =h_1L_1+\sum_{j=2}^N h_j(L_j-L_{j-1})
 =h_1L_1+\log\mathcal B\sum_{j=2}^N h_j
 \leq C_{\mathrm{det}},
\]
where the first step follows by summation by parts using $\sum_{i=j}^N\beta_i=h_j$, the second step follows from $L_j-L_{j-1}=\log\mathcal B$ since $t_j=\mathcal B t_{j-1}$, and the last step follows from $\sum_{j=2}^N h_j\leq1/C_{10}$ since $\log\mathcal B>0$.

Thus $C_{\mathrm{det}}$ is independent of $N$.

At the root $\mathcal T=\psi^{-1}\mathbb Z^{n}$, so $\min_{0\ne L'\subseteq \mathcal T}\det(L')^{1/\rank(L')}\geq1$. We maintain this inequality at each completed node. A branch fixing projected coordinates leaves $\mathcal T$ unchanged, as does intersection with $H_s$ when it preserves $\operatorname{kern}(\Gamma)$. After extending $\Gamma$, even immediately after intersecting the section with $H_s$, the minimum root determinant of the quotient is at least $t_0$ by Eq.~\eqref{eqn:lattice_block_bounds}. Before expanding the metric we have the same bound because $P_0=\{\mathbf 0\}$. After expanding the metric and rounding the Gram matrix to a dominating form, every dual length remains at least half its original value, since $f\leq h_N/C_5$ and the rounding rule of Lemma~\ref{lem:encoding} bounds the total logarithmic expansion by $f+(h_N/C_1)^2/C_{10}<\log 2$. Thus every root determinant remains at least $t_0/2\geq1$ after the expansion and rounding.

For each rank, the corresponding exterior power of $\mathcal T$ is discrete. Hence the maxima in Eq.~\eqref{eqn:recursion_node_weight} are attained. The zero sublattice gives $K_j(\mathcal T)\geq0$, and every candidate has determinant at least one and rank at most $n$. Therefore $K_j(\mathcal T)\leq nL_j$. Multiplying by $\beta_j$ and summing gives the stated bound on $\mathsf k$.

We also record why the blocks used in the recursion form a flag. For $0\leq w<N$, a nonzero projection $\pi_{P_{w+1}^\perp}(\mathcal T\cap P_w)$ would have root determinant at most $\mathscr{B}_{5}t_w$ by Eq.~\eqref{eqn:lattice_block_bounds}. Indeed, we first project within $P_w$ onto the orthogonal complement of $P_w\cap P_{w+1}$ and then apply an injective contraction. This contradicts the lower bound $t_{w+1}>\mathscr{B}_{5}t_w$ there. Hence $P_w\subseteq P_{w+1}$. We next show that $P_N=\operatorname{kern}(\Gamma)$. Before applying $\mathcal F$, the lattice in the kernel is $\mathcal R=\mathbb Z^{n}\cap\operatorname{kern}(\Gamma)$, a primitive sublattice of $\mathbb Z^{n}$. Projecting the coordinate unit vectors gives generators for its dual. Since the smallest singular value of $\mathcal F$ is bounded below by $\psi$, the lattice $\mathcal T$ admits a generating set whose elements all have norm at most $1/\psi$. Any nonzero projection of a generator into $P_N^\perp$ would contradict $t_N>1/\psi$.
\end{proof}

\begin{lemma}\label{lem:extension_growth}
Under the hypotheses of Lemma~\ref{lem:tree}, adjoining $\kappa$ coordinates to $\Gamma$ multiplies $N_3$ by at most $\mathcal U^\kappa$.
\end{lemma}
\begin{proof}
The added coordinates are those of $\pi_{P_0}\mathcal F k$. Lemma~\ref{lem:extension_potential} bounds the factor by $(\mathscr{B}_{5}t_0)^\kappa$, and $\mathcal U\geq\mathscr{B}_{5}t_0$ by the choice in Lemma~\ref{lem:tree}.
\end{proof}

\begin{lemma}\label{lem:extension_loss}
Under the hypotheses of Lemma~\ref{lem:tree}, adjoining $\kappa$ coordinates to $\Gamma$ decreases $\mathsf k$ by at most $C_{\mathrm{det}}\kappa$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:projection_extension}, the new dual is $\mathcal T'=\pi_{P_0^\perp}(\mathcal T)$. For each $j$, project a maximizer for $K_j(\mathcal T)$ onto $P_0^\perp$. The projection reduces the rank of the maximizing sublattice by at most $\kappa$. The invariant from the proof of Lemma~\ref{lem:tree} bounds the determinant of its intersection with the kernel from below by one. Lemma~\ref{lem:sublattice_det} therefore shows that projection cannot increase the determinant. The image of the maximizer under $\pi_{P_0^\perp}$ is a candidate for $K_j(\mathcal T')$, so $K_j(\mathcal T)-K_j(\mathcal T')\leq\kappa L_j$.
We have
\[
 \mathsf k(\mathcal T)-\mathsf k(\mathcal T')
 \leq\kappa\sum_{j=1}^N\beta_j L_j\leq\kappa C_{\mathrm{det}},
\]
where the first step follows by summing the bounds on $K_j(\mathcal T)-K_j(\mathcal T')$ with the same positive weights $\beta_j$ at both nodes in Eq.~\eqref{eqn:recursion_node_weight}, and the last step follows from the bound on $\sum_{j=1}^N\beta_jL_j$ in the proof of Lemma~\ref{lem:tree} since $\kappa\geq0$.

The same argument applies to $\pi_{W^\perp}(\mathcal T)$ whenever $W$ is a $\mathcal T$-rational subspace of dimension $\kappa$ and the minimum root determinant of $\mathcal T$ is at least one.
\end{proof}

\begin{lemma}\label{lem:expansion_gain}
In the setting of Lemma~\ref{lem:tree}, suppose $1\leq w\leq N$ and $\mathscr{U}_{2}\in P_w$ is a unit vector with $\mathscr{U}_{2}^T R\mathscr{U}_{2}\leq2h_w$ for the matrix of Lemma~\ref{lem:residual_matrix_bounds}. Expanding the metric by $e^{f\mathscr{U}_{2}\mathscr{U}_{2}^T}$ with $0<f\leq h_N/C_5$ increases $\mathsf k$ by at least $fh_w$.
\end{lemma}
\begin{proof}
Fix $w\leq j\leq N$ and a sublattice $\mathcal M_j$ attaining $K_j(\mathcal T)$. Define $W:=\operatorname{span}\mathcal M_j$. The sublattice $\mathcal M_j$ is primitive, since otherwise its saturation $\mathcal T\cap W$ has the same rank and strictly smaller determinant. Every nonzero sublattice of $\pi_{W^\perp}(\mathcal T)$ has root determinant at least $C_{22}\mathscr{B}_{5}t_j$. Indeed, if such a sublattice $\mathcal S$ of rank $r$ had smaller root determinant, its preimage in $\mathcal T$ would have rank $\rank(\mathcal M_j)+r$ and determinant $\det\mathcal M_j\det\mathcal S$ by Lemma~\ref{lem:identities}. This would increase the objective in Eq.~\eqref{eqn:recursion_node_weight} by $rL_j-\log\det\mathcal S>0$.

A nonzero image of $\mathcal T\cap P_j$ under $\pi_{W^\perp}$ would have root determinant at most $\mathscr{B}_{5}t_j$ by Lemma~\ref{lem:block}, since on $P_j$ this map is the orthogonal projection off $P_j\cap W$ followed by an injective contraction. Thus $\mathcal T\cap P_j\subseteq\mathcal M_j$.
We have
\[
 \mathscr{U}_{2}\in P_w\subseteq P_j\subseteq\operatorname{span}\mathcal M_j,
\]
where the first step follows from the choice of $\mathscr{U}_{2}$, the second step follows from the nesting in Lemma~\ref{lem:tree} since $w\leq j$, and the last step follows because $\mathcal T\cap P_j$ spans the rational subspace $P_j$ and lies in $\mathcal M_j$.

Let $\mathcal T'$ be the dual after the expansion. By Lemma~\ref{lem:rank_one_covolume}, the dual contraction multiplies $\det\mathcal M_j$ by $e^{-f}=\exp(-f)$. Evaluating $K_j(\mathcal T')$ on the image of $\mathcal M_j$ gives a gain of at least $f$ for each $j\geq w$. For $j<w$ no covolume increases, so $K_j$ cannot decrease.
We have
\[
 \mathsf k(\mathcal T')-\mathsf k(\mathcal T)
 \geq f\sum_{j=w}^N\beta_j=fh_w,
\]
where the first step follows by summing the gains in Eq.~\eqref{eqn:recursion_node_weight} with positive weights $\beta_j$, using zero as a lower bound for $j<w$ and $f$ for $j\geq w$, and the last step follows by telescoping $\beta_j$ with $\beta_N=h_N$ as in Lemma~\ref{lem:tree}.
\end{proof}

\begin{lemma}\label{lem:expansion_potential}
The expansion in Lemma~\ref{lem:expansion_gain} multiplies $N_4$ by at most $e^{\mathcal U_2 f h_w}$.
\end{lemma}
\begin{proof}
Before expanding the metric we have $W=\{\mathbf 0\}$, so $\min_{0\ne L'\subseteq {L^{(1)}}^*}\det(L')^{1/\rank(L')}\geq \mathscr{T}_{6}$ by Eq.~\eqref{eqn:lattice_block_bounds}. Lemma~\ref{lem:full_potential} shows that the integral over $\Gamma(C)$ normalized by $\det L^{(1)}$ attains $N_4$. Lemma~\ref{lem:proper_section} bounds the contribution of each proper section by $N_4/C_{12}$. If $\Gamma(C)=\{\mathbf 0\}$, there are no proper sections. By Lemma~\ref{lem:pointwise_expansion}, each weight increases by a factor between one and $e^f\leq2$. Thus no proper section overtakes the full integral. Let $L$ be the logarithm of the ratio of the new potential to the old one. Since $w\leq N$, the definition $h_w:=1/(w+1)^{C_4}$ in Lemma~\ref{lem:tree} gives $h_N\leq h_w$.
We have
\[
 L\leq f \mathscr{U}_{2}^T R\mathscr{U}_{2}+C_{14}f^2\leq 2fh_w+C_{14}f^2\leq (2+C_{14}/C_5)fh_w\leq4fh_w,
\]
where the first step follows from Eq.~\eqref{eqn:expansion_integral_growth} because the full integral attains the potential before and after the expansion and the image lattice $L^{(1)}$ is unchanged, the second step follows from $\mathscr{U}_{2}^T R\mathscr{U}_{2}\leq2h_w$ in Lemma~\ref{lem:expansion_gain} and $f>0$, the third step follows by multiplying $f\leq h_w/C_5$ by $C_{14}f$, and the last step follows from $2+C_{14}/C_5<4$.
\end{proof}

\begin{lemma}\label{lem:rounded_expansion}
Let $C_{20}:=32$. For $f:=\log(1+h_N/C_1)$, the bounds in Lemmas~\ref{lem:expansion_gain} and~\ref{lem:expansion_potential} remain valid when the Gram matrix is rounded as in Lemma~\ref{lem:encoding}.
\end{lemma}
\begin{proof}
Let $\mathscr{S}_{3}:=h_N/C_1$. Since $C_1>C_{20}$ and $h_N\leq1$, we have $\mathscr{S}_{3}\leq1/C_{20}$.
We have
\[
 \mathscr{S}_{3}/C_{10}\leq f\leq \mathscr{S}_{3},
\]
where the first step follows by integrating $1/(1+x)\geq 1/C_{10}$ over $[0,\mathscr{S}_{3}]$ since $f=\log(1+\mathscr{S}_{3})$, and the last step follows by integrating $1/(1+x)\leq1$ on the same interval.

Rounding contracts the dual further, so it cannot decrease any $K_j$. Since $\beta_j\geq0$, the gain in Lemma~\ref{lem:expansion_gain} persists. Rounding multiplies the Wills functional of each transformed fiber by at most $e^{\mathscr{S}_{3}^2/C_{10}}$ by the determinant cost in Lemma~\ref{lem:encoding} and the upper bound in Lemma~\ref{lem:basic_expansion}. The lower bound in the latter lemma shows that no weight decreases. Including the expansion of Lemma~\ref{lem:pointwise_expansion} gives a factor at most $e^{f+\mathscr{S}_{3}^2/C_{10}}$. This is less than two since $f\leq \mathscr{S}_{3}$ and $\mathscr{S}_{3}\leq1/C_{20}$. Hence the full integral still attains the potential as in Lemma~\ref{lem:expansion_potential}.

Let $L$ be the logarithmic increase of the potential including rounding. Since $h_N\leq h_w$ by Lemma~\ref{lem:tree}, we have $f\leq h_w/C_5$.
We have
\[
 L\leq 2fh_w+3f^2+\mathscr{S}_{3}^2/C_{10}\leq2fh_w+5f^2\leq(2+5/C_5)fh_w\leq4fh_w,
\]
where the first step follows by adding the rounding cost $\mathscr{S}_{3}^2/C_{10}$ to the bound $2fh_w+3f^2$ before rounding in the proof of Lemma~\ref{lem:expansion_potential}, the second step follows from $\mathscr{S}_{3}\leq2f$, so $\mathscr{S}_{3}^2/C_{10}\leq2f^2$, the third step follows by multiplying $f\leq h_w/C_5$ by $5f$, and the last step follows from $2+5/C_5<4$.
\end{proof}

\begin{lemma}\label{lem:children_weight}
Under the hypotheses of Lemma~\ref{lem:tree}, a node's weight bounds the combined weight of its children with nonempty real sections.
\end{lemma}
\begin{proof}
A branch fixing $\kappa$ coordinates in $\Gamma(C)$ increases $\lambda$ by $\kappa$ and leaves $\mathsf k$ unchanged. Lemma~\ref{lem:branch} bounds the sum of the child potentials by $\mathcal U^\kappa N_5$. Extending $\Gamma$ by $\kappa$ coordinates increases $a$ by $\kappa$, and Lemmas~\ref{lem:extension_growth} and~\ref{lem:extension_loss} bound the factor on $N_5 e^{-\mathcal U_2\mathsf k}$ by $(\mathcal U e^{4C_{\mathrm{det}}})^\kappa$. Both factors are absorbed by $\mathcal U_3^\kappa$ in Eq.~\eqref{eqn:recursion_node_weight}. For a metric expansion, Lemmas~\ref{lem:expansion_gain} and~\ref{lem:expansion_potential} give a factor at most one, also after rounding by Lemma~\ref{lem:rounded_expansion}.

Intersecting the section with $H_s$ raises $\lambda$ by one. By Lemma~\ref{lem:hyperplane_potential}, $N_5$ cannot increase before we extend $\Gamma$. If the kernel $\operatorname{kern}(\Gamma)$ is unchanged, so is $\mathcal T$. Otherwise, by Lemmas~\ref{lem:hyperplane_dual} and~\ref{lem:projection_extension}, the intersection and the addition of $\kappa$ coordinates to $\Gamma$ together give a dual quotient of rank loss $1+\kappa$. Apply the projection argument of Lemma~\ref{lem:extension_loss} once from the original dual. This bounds the loss by $C_{\mathrm{det}}(1+\kappa)$ even if the intermediate dual is very dense. By Lemma~\ref{lem:extension_potential}, extending $\Gamma$ multiplies the potential by at most $\mathcal U^\kappa$. Since $a$ increases by $1+\kappa$, the choice of $\mathcal U_3$ absorbs both costs.
\end{proof}

\begin{lemma}\label{lem:tree_depth}
Under the hypotheses of Lemma~\ref{lem:tree}, with $f:=\log(1+h_N/C_1)$ the depth is $O(n(N+1)^{4.6})$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:extension_loss} and the combined quotient argument in Lemma~\ref{lem:children_weight}, the total decrease of $\mathsf k$ along a path is at most $n C_{\mathrm{det}}$, since each lost rank is charged to an increase of $a$. Lemma~\ref{lem:tree} therefore bounds the total gain from metric expansions by $2n C_{\mathrm{det}}$. Each prescribed expansion contributes at least $fh_w\geq h_N^2/(C_{10}C_1)$ by Lemma~\ref{lem:rounded_expansion} and $\log(1+h_N/C_1)\geq h_N/(C_{10}C_1)$. There are at most $4C_1n C_{\mathrm{det}}/h_N^2$ expansions. Every other step increases $a+\lambda$, which is at most $2n$.
We have
\[
 \frac{1}{h_N^2}=(N+1)^{2C_4}=(N+1)^{4.6},
\]
where the first step follows by squaring the reciprocal of $h_N$ in Lemma~\ref{lem:tree}, and the last step follows from $C_4=2.3$ in Definition~\ref{def:oracle}.

Adding the two step counts gives depth $O(n(N+1)^{4.6})$.
\end{proof}

\begin{lemma}\label{lem:tree_size}
Let $C_{21}:=5$. Under the hypotheses of Lemma~\ref{lem:tree}, with $f:=\log(1+h_N/C_1)$ there are at most $2^{O(n)}\operatorname{poly}(\operatorname{enc}\langle M,R_1\rangle)$ nonempty nodes.
\end{lemma}
\begin{proof}
At the root the transformed body lies in $[-\psi \mathscr{S}_0,\psi \mathscr{S}_0]^{n}$.
We have
\[
 N_6\leq(1+2\psi \mathscr{S}_0)^{n}\leq e^{2n\psi \mathscr{S}_0}\leq2,
\]
where the first step follows from the product integral for the enclosing cube, with each interval contributing $1+2\psi \mathscr{S}_0$ by Lemma~\ref{lem:interval_weight}, the second step follows from $1+x\leq e^x$, and the last step follows from $2n\psi \mathscr{S}_0=1/C_{21}$, since $e^{1/C_{21}}<2$.

Induction using Lemma~\ref{lem:children_weight} shows that the root weight bounds the total weight of nonempty nodes at any fixed depth. The root weighs at most two. By Lemma~\ref{lem:tree} and $a+\lambda\leq2n$, each weight is at least $2^{-O(n)}N_6$. Thus the sum of $N_6$ at each depth is $2^{O(n)}$. At every nonempty node a point section gives $N_7\geq1$ by Lemma~\ref{lem:normalization}. The number of nodes at that depth is therefore bounded by this same sum. The constants in this bound are independent of $N$ by Lemma~\ref{lem:tree}. By the choice of $N$, we have $N=O(1+\log(1/\psi))$, which is polynomial in $\operatorname{enc}\langle M,R_1\rangle$. Multiplying by one plus the depth in Lemma~\ref{lem:tree_depth} therefore gives the result.
\end{proof}

\begin{lemma}\label{lem:caution}
For arbitrary subspaces, the residual determinant bounds of Lemma~\ref{lem:mean_fiber} alone do not imply the gain in Lemma~\ref{lem:expansion_gain}. An upper bound on $f$ alone does not imply the depth bound in Lemma~\ref{lem:tree_depth}.
\end{lemma}
\begin{proof}
Take $\dim\operatorname{kern}(\Gamma)=1$, $\Gamma(C)=\{\mathbf 0\}$, $\mathcal R:=\mathbb Z$ and $\mathcal F:=\psi$ at the root with $1/\psi>4\mathscr{B}_{5}t_1$. Then $N\geq2$. Let $P_0:=\{\mathbf 0\}$ and $P_j:=\mathbb R$ for $1\leq j\leq N$. The first residual lattice has period $1/\psi>t_0$ and all subsequent residual lattices are zero, so the required lower bounds hold. The upper quotient bound of Lemma~\ref{lem:block} fails at $j=1$.

For a transformed interval of length $\mathscr{S}_{2}>0$, the normalizing integral is $1+\mathscr{S}_{2}$ by Lemma~\ref{lem:interval_weight}. The derivative of the nearest-point projection is one inside the interval and zero outside, apart from the endpoints. Thus Lemma~\ref{lem:projection_expectation} gives $R=\mathscr{S}_{2}/(1+\mathscr{S}_{2})$. Choose the interval short enough to fail the comparison at $w=1$.

For a dual lattice of period $p$, Eq.~\eqref{eqn:recursion_node_weight} gives $K_j=\max\{0,L_j-\log p\}$, since every nonzero sublattice has period at least $p$. Expanding lengths by $e^f$ replaces $p$ by $pe^{-f}$, so each $K_j$ increases by at most $f$. Choose $0<f\leq h_N/C_5$ small enough that the new period still exceeds $C_{22}\mathscr{B}_{5}t_1$. Then $K_1$ stays zero. Let $\Delta$ be the increase in $\mathsf k$.
We have
\[
 \Delta\leq f\sum_{j=2}^N\beta_j=fh_2<fh_1,
\]
where the first step follows by weighting the gains by $\beta_j$ in Eq.~\eqref{eqn:recursion_node_weight}, with zero gain at $j=1$, the second step follows by telescoping $\beta_j$ from $j=2$ to $N$, and the last step follows from $f>0$ and $h_2<h_1$ by Lemma~\ref{lem:tree}.

This proves the first assertion.

For the depth issue take instead a dual period strictly between $\mathscr{B}_{5}t_0$ and $t_1$, chosen also to exceed $2t_0$, and a very short transformed interval. Then $P_0=\{\mathbf 0\}$ and $P_1=\mathbb R$ satisfy both block bounds and are forced while the period stays in this interval. The strict comparisons and the small derivative persist for arbitrarily many expansions if the sum of their positive parameters $f$ is sufficiently small. Bounding each step from above permits all of them. The implemented choice of $f$ gives the lower bound used in Lemma~\ref{lem:tree_depth}.
\end{proof}

\subsection{Covariance and the covering radius}\label{sec:covariance}

\begin{lemma}\label{lem:iso}
Let $g\geq1$ and let $K\subseteq\mathbb R^g$ be a convex body supporting a random vector $Y$ with a log-concave law and covariance $\Sigma:=\operatorname{cov}(Y)\succeq q^2\mathrm{Id}$, $q>0$. Let $\rho(M):=\min_{0\ne M'\subseteq M}\det(M')^{1/\rank(M')}$ and $c_*:=\sqrt{2e/\pi}$. For $P\geq1$ let $h_P\in[0,1)$ and $D(P)$ be given by
\[
 h_P^3=(P-1)(1-h_P)(1+h_P)^2,\qquad D(P):=\frac{1+h_P}{2\sqrt{1-h_P}}.
\]
For any full lattice $L$ in $\mathbb R^g$,
\begin{equation}\label{eqn:covariance_covering_bound}
 \mu(K,L)\leq\frac{c_*D(C_{\mathrm P})}{\rho(\Sigma^{1/2}L^*)}
 \leq\frac{c_*\sqrt{4C_{\mathrm P}-3}}{\rho(\Sigma^{1/2}L^*)}
 \leq\frac{c_*\sqrt{4C_{\mathrm P}-3}}{q\rho(L^*)}.
\end{equation}
\end{lemma}
\begin{proof}
Define $X:=\operatorname{cov}(Y)^{-1/C_{10}}(Y-\E[Y])$ and $K_1:=\operatorname{cov}(Y)^{-1/C_{10}}(K-\E[Y])$. By Lemma~\ref{lem:kls}, $X$ is isotropic and log-concave and satisfies the Poincar\'e inequality with constant $C_{\mathrm P}$. The new lattice is $L_1:=\operatorname{cov}(Y)^{-1/C_{10}}L$, so $L_1^*=\operatorname{cov}(Y)^{1/C_{10}}L^*$. Volume expansion gives \[ \min_{0\ne L'\subseteq L_1^*}\det(L')^{1/\rank(L')}\geq q\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}. \] Translating a body does not affect its covering radius.
Indeed, $L+t(K+\mathbf b)$ is a translate of $L+tK$ for each $t\geq0$, and an invertible linear map preserves the covering condition when applied to both the lattice and the body. Thus $\mu(K,L)=\mu(K_1,L_1)$. For a basis matrix $A$ of a rank-$k$ sublattice of $L^*$, conjugating $A^T\Sigma A\succeq q^2 A^TA$ by $(A^TA)^{-1/2}$ gives
$\det(A^T\Sigma A)\geq q^{2k}\det(A^TA)$. Taking square roots and then $k$th roots proves the claimed expansion, since every sublattice of $L_1^*$ arises this way.

Let $P$ be any finite upper bound on the Poincar\'e constant of $X$. Linear test functions give $P\geq1$. The ratio $h^3/((1-h)(1+h)^2)$ is the product of $h/(1-h)$ and $(h/(1+h))^2$. It increases continuously from zero to infinity for $0\leq h<1$. This proves existence and uniqueness of $h_P$, including $h_1=0$.

For $\mathbf u\in\mathbb R^g$ consider the functional on gradients of smooth real functions given by $T_{\cdot}(f)^T\mapsto\E[\langle\mathbf u,X\rangle f(X)]$. We have
\[
 \begin{aligned}
 |\E[\langle\mathbf u,X\rangle f(X)]|
 &=|\E[\langle\mathbf u,X\rangle(f(X)-\E[f(X)])]|\\
 &\leq \|\mathbf u\|\sqrt{\Var[f(X)]}
 \leq \sqrt P\|\mathbf u\|\sqrt{\E[\|T_X(f)^T\|^2]},
 \end{aligned}
\]
where the first step uses centering, the second uses Cauchy--Schwarz and isotropy, and the last uses the Poincar\'e inequality. In particular the functional depends only on the gradient up to almost sure equality. It extends to the closure of these gradients in the Hilbert space of square-integrable vector fields for the law of $X$. By Lemma~\ref{lem:riesz} the representing field depends linearly on $\mathbf u$. Choosing representatives for the coordinate vectors as columns gives a random matrix $T=T(X)$ with
\[
 \E[\langle T\mathbf u,T_X(f)^T\rangle]=\E[\langle\mathbf u,X\rangle f(X)],
 \qquad \E[\|T\mathbf u\|^2]\leq P\|\mathbf u\|^2.
\]
Testing on $f(\mathbf x)=\langle\mathbf v,\mathbf x\rangle$ for each $\mathbf v$ gives $\E[T]=\mathrm{Id}$.

Suppose first that $P>1$. Define $h:=h_P$ and $a:=1-h^2$. We have
\[
 \begin{aligned}
 \E[\|(\mathrm{Id}-aT)\mathbf u\|^2]
 &=(1-2a)\|\mathbf u\|^2+a^2\E[\|T\mathbf u\|^2]\\
 &\leq (1-2a+Pa^2)\|\mathbf u\|^2\\
 &= (h^4+(P-1)(1-h^2)^2)\|\mathbf u\|^2
 =h^3\|\mathbf u\|^2,
 \end{aligned}
\]
where the first step uses $\E[T]=\mathrm{Id}$, the second uses the norm estimate, the third expands $(1-a)^2+(P-1)a^2$, and the last uses $(P-1)(1-h^2)^2=h^3(1-h)$ by the defining equation for $h$. Also $\E[\langle\mathbf u,aX\rangle^2]=a^2\|\mathbf u\|^2$. The mean $\mathbf 0$ is interior to $K_1$ since a supporting hyperplane through it would give a nonzero linear functional of $X$ with constant sign and mean zero, contradicting isotropy.

Apply Lemma~\ref{lem:smooth} to $X$ in $K_1$ with $F=E=\mathbb R^g$, $E_0=\{\mathbf 0\}$, operator $aT$, vector $aX$ and bounds $h,a$. The integration identity follows by multiplying the representation above by $a$. We obtain
\[
 \mu(K_1,L_1)\leq \frac{c_*a}{2(1-h)^{3/2}\rho(L_1^*)}
 =\frac{c_*D(P)}{\rho(L_1^*)},
\]
where the equality uses $a=(1-h)(1+h)$. If $P=1$, apply the bound with $P'>1$ decreasing to one. Then $h_{P'}\to0$ by the defining equation. For all $P\geq1$, substituting $P-1=h_P^3/((1-h_P)(1+h_P)^2)$ and collecting terms gives
\[
 4P-3-D(P)^2=\frac{(1-h_P)(3+6h_P-h_P^2)}{4(1+h_P)^2}\geq0.
\]
Taking $P=C_{\mathrm P}$ and using the root determinant comparison proves Eq.~\eqref{eqn:covariance_covering_bound}.
\end{proof}

\begin{lemma}\label{lem:stable_covering}
Let $g\geq1$ and let $K\subseteq\mathbb R^g$ be a convex body in isotropic position, so $b(K)=\mathbf 0$ and $\operatorname{cov}(K)=\mathrm{Id}$. Suppose $L\subseteq\mathbb R^g$ has full rank and is stable in the sense of Definition~\ref{def:lattice}. For $c_*$ and $D$ as in Lemma~\ref{lem:iso}, both dilates of $K$ below are $L$-covering.
\[
 L+c_*D(C_{\mathrm P})K=\mathbb R^g,\qquad
 L+c_*\sqrt{4C_{\mathrm P}-3}K=\mathbb R^g.
\]
\end{lemma}
\begin{proof}
Let $L'$ be a nonzero primitive sublattice of $L^*$ with span $E$. Then $L'=L^*\cap E$ by primitivity, and $E^\perp$ is $L$-rational.
We have
\[
 \det L'=\det((\pi_E(L))^*)
 =\frac{1}{\det(\pi_E(L))}
 =\frac{\det(L\cap E^\perp)}{\det L}
 =\det(L\cap E^\perp),
\]
where the first step follows from Lemma~\ref{lem:projection_dual} with $W:=E^\perp$, the second step follows from the reciprocal covolumes of a lattice and its dual, the third step follows from the determinant factorization in Lemma~\ref{lem:identities} for $L$ and $E^\perp$, and the last step follows from $\det L=1$ by stability.

Stability gives $\det(L\cap E^\perp)\geq1$, including the zero lattice by convention. Passing to a sublattice of finite index multiplies the determinant by its index, so every nonzero sublattice of $L^*$ has determinant at least one. Since $L^*$ itself has determinant one, $\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}=1$.
Apply Lemma~\ref{lem:iso} to $\pi_K$ with $q:=1$. The uniform law is log-concave by convexity, and isotropy gives $\Sigma=\mathrm{Id}$. The limiting covering scale is attained by compactness of $K$ and discreteness of $L$. Indeed, for a fixed target and a sequence of covering scales tending to the infimum, only finitely many lattice points are possible. Pass to a constant subsequence and use compactness of $K$. Since $\mathbf 0\in K$, the dilates are nested, which proves both assertions. The covering of the zero space is immediate.
\end{proof}

\begin{lemma}\label{lem:law_covering}
In Lemmas~\ref{lem:iso} and~\ref{lem:stable_covering}, one may replace $C_{\mathrm P}$ by the Poincar\'e constant of the corresponding law after whitening.
For $P>1$, the factor $D(P)$ is the minimum of $a/(2(1-h)^{3/2})$ over $a>0$ and $0<h<1$ satisfying $1-2a+Pa^2\leq h^3$.
\end{lemma}
\begin{proof}
The proof of Lemma~\ref{lem:iso} uses the universal bound only to choose $P$. All preceding inequalities hold with the least Poincar\'e constant of the whitened law. The argument of Lemma~\ref{lem:stable_covering} uses the uniform law, which is already isotropic.

For completeness, finiteness for this individual uniform law also follows directly. Take independent $\mathbf x,\mathbf y$ uniform on $K$. For $0\leq t\leq1$, the density of $\mathbf z_t:=(1-t)\mathbf x+t\mathbf y$ is at most $2^g/\operatorname{vol}_g(K)$ on $K$, by conditioning on the variable with the smaller coefficient. For locally Lipschitz $f$, almost surely the restriction to the segment is absolutely continuous and the ambient gradient exists for almost every $t$ by Lemma~\ref{lem:differentiation}, the density bound and Fubini's theorem. Hence
\[
 \Var[f(\mathbf x)]=\tfrac12\E[(f(\mathbf x)-f(\mathbf y))^2]
 \leq 2^{g-1}\operatorname{diam}(K)^2\E[\|T_{\mathbf x}(f)^T\|^2],
\]
where the equality uses independence and the inequality integrates the derivative along the segment, applies Cauchy--Schwarz and uses the density bound. Only the actual Poincar\'e constant enters the covering estimate.

For $P>1$ the quadratic $1-2a+Pa^2$ is positive, and feasibility is equivalent to $0<a<2/P$ with $h\geq(1-2a+Pa^2)^{1/3}$ and $h<1$. For fixed $a$ take the smallest feasible $h=h(a)$. The objective diverges at both endpoints since
$1-h=a(2-Pa)/(1+h+h^2)$. Differentiating $h^3=1-2a+Pa^2$ gives
\[
 \frac{\d}{\d a}\log\frac{a}{2(1-h)^{3/2}}
 =\frac1a+\frac{Pa-1}{h^2(1-h)}
 =\frac{h^2+a-1}{a h^2(1-h)},
\]
where the last step substitutes for $h^3$. At the minimum $a=1-h^2$. Substituting into the constraint gives the equation for $h_P$ in Lemma~\ref{lem:iso} after cancellation of $1-h>0$. Its unique solution gives the claimed value.
\end{proof}

\begin{lemma}\label{lem:smooth}
Let $Y$ take values in a convex body $K\subset E_0\dotplus E$ with interior mean $a_*$. Here $\dotplus$ denotes a direct sum of real vector spaces in a Euclidean space. Let $T$ be a random linear operator on $E$ and $R'$ a random vector in $E$, possibly dependent on $Y$. Suppose that for every smooth $\psi$ and $\mathbf u\in E$,
\begin{align*}
 \E[\langle T\mathbf u,\pi_E T_Y(\psi)^T\rangle]&=\E[\psi(Y)\langle\mathbf u,R'\rangle],\\
 \E[\|(\mathrm{Id}-T)\mathbf u\|^2]&\leq h^3\|\mathbf u\|^2,\qquad
 \E[\langle\mathbf u,R'\rangle^2]\leq b^2\|\mathbf u\|^2,
\end{align*}
where $0<h<1$ and $b>0$. For every nonzero subspace $F\subseteq E$ and every full lattice $L$ in $F$, with $c_*:=\sqrt{2e/\pi}$,
\[
 \mu((K-a_*)\cap F,L)
 \leq \frac{c_* b}{2(1-h)^{3/2}\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}}.
\]
\end{lemma}
\begin{proof}
Let $m:=\dim(E_0\dotplus E)$. Among smooth probability densities $f$ on this space supported on $K$ and of mean $a_*$, define
\[
 J(f):=\sup_{\mathbf u\in E,\ \|\mathbf u\|=1}
 \int_{\{f>0\}}\frac{|T_{\mathbf z}(f)\mathbf u|^2}{f(\mathbf z)}\d\mathbf z,\qquad
 J_*:=\inf_f J(f).
\]
Take a nonzero smooth radial bump centered at $a_*$ in a ball contained in $K$. Its normalized square has finite $J$, since on the positive set the integrand is four times the squared directional derivative of the bump divided by its squared integral. Thus $J_*<\infty$.

Fix such a density $f$ with finite $J(f)$ and draw $Y'$ of density $f$ independently of $(Y,T,R')$. Define $Q:=-\pi_E T_{Y'}(\log f)^T$. The gradient of $f$ vanishes on its zero set, so integration of its partial derivatives gives $\E[Q]=\mathbf 0$. The vector $Z:=(1-h)Y+hY'$ has density
\[
 f_1(\mathbf z)=h^{-m}\E[f((\mathbf z-(1-h)Y)/h)].
\]
It is smooth by differentiation under the expectation, since each derivative of $f$ is bounded. Convexity gives support in $K$ and linearity preserves the mean $a_*$.

For a unit vector $\mathbf u\in E$, set $\mathbf v:=(\mathrm{Id}-T)\mathbf u$,
$L_1:=\langle\mathbf u,R'\rangle/(1-h)$ and $L_2:=\langle\mathbf v,Q\rangle/h$. For any smooth compactly supported $\psi$, we have
\[
 \begin{aligned}
 \E[T_Z(\psi)\mathbf u]
 &=\E[T_Z(\psi)(T\mathbf u)]+\E[T_Z(\psi)\mathbf v]\\
 &=\E[\psi(Z)L_1]+\E[T_Z(\psi)\mathbf v]\\
 &=\E[\psi(Z)(L_1+L_2)],
 \end{aligned}
\]
where the first step uses $\mathbf u=T\mathbf u+\mathbf v$, the second applies the assumed identity conditionally on $Y'$ to $\mathbf y\mapsto\psi((1-h)\mathbf y+hY')$, and the last integrates by parts in $Y'$ conditionally on $(Y,T,R')$. The chain rule gives the respective divisors $1-h$ and $h$.

Integrating against $f_1$ by parts on the left identifies
$-T_Z(\log f_1)\mathbf u=\E[L_1+L_2\mid Z]$ almost surely, since the corresponding densities agree against every test function. Independence and $\E[Q]=\mathbf 0$ give $\E[L_2\mid Y,T,R']=0$. Conditionally on $(Y,T,R')$, the direction $\mathbf v$ is fixed, so the definition of $J(f)$ gives
$\E[L_2^2\mid Y,T,R']\leq h^{-2}J(f)\|\mathbf v\|^2$, also when $\mathbf v=\mathbf 0$. We have
\[
 \begin{aligned}
 \E[|T_Z(\log f_1)\mathbf u|^2]
 &\leq \E[(L_1+L_2)^2]=\E[L_1^2]+\E[L_2^2]\\
 &\leq b^2/(1-h)^2+hJ(f),
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:mom_bound}, the second uses the vanishing conditional mean, and the last uses the hypotheses on $R'$ and $\mathbf v$. Taking the supremum gives $J_*\leq J(f_1)\leq b^2/(1-h)^2+hJ(f)$. Taking the infimum over $f$ and rearranging the finite inequality yields $J_*\leq b^2/(1-h)^3$.

Fix $\lambda>b/(2(1-h)^{3/2})$ and choose $f$ of the prescribed mean with $J(f)<4\lambda^2$. Let $d:=\dim F$. In the ambient space use orthogonal coordinates $\mathbf y\in F^\perp$, $\mathbf x\in F$. Define
\[
 m_F(\mathbf y):=\int_F f(\mathbf y+\mathbf x)\d\mathbf x,\quad
 K_{\mathbf y}:=\{\mathbf x\in F:\mathbf y+\mathbf x\in K\},\quad
 H_{\mathbf y}(\mathbf x):=\sqrt{f(\mathbf y+\mathbf x)/m_F(\mathbf y)}
\]
when $m_F(\mathbf y)>0$. Then $K_{\mathbf y}$ has interior in $F$ by continuity, and $H_{\mathbf y}$ is supported there with squared integral one. Let $M>0$ bound the Hessian norm of $f$. For each unit vector $\mathbf u$, Taylor's inequality and nonnegativity give
$0\leq f(\mathbf z)+t T_{\mathbf z}(f)\mathbf u+Mt^2/2$ for every real $t$. Minimizing in $t$ gives $|T_{\mathbf z}(f)\mathbf u|^2\leq2Mf(\mathbf z)$. Thus $\sqrt{f+\epsilon}$ has Lipschitz constant at most $\sqrt{M/2}$ for all $\epsilon>0$. Passing to the limit gives Lipschitz continuity of $\sqrt f$ and hence of each $H_{\mathbf y}$.

Draw $\mathbf y$ with density $m_F$, using point mass at zero if $F^\perp=\{\mathbf 0\}$. By Lemma~\ref{lem:differentiation} the gradient of $H_{\mathbf y}$ exists almost everywhere, and it vanishes at every differentiable zero. For any unit $\mathbf u\in F$ the chain rule and Fubini's theorem give
\[
 \E_{\mathbf y}[\int_F |T_{\mathbf x}(H_{\mathbf y})\mathbf u|^2\d\mathbf x]
 =\frac14\int_{\{f>0\}}\frac{|T_{\mathbf z}(f)\mathbf u|^2}{f(\mathbf z)}\d\mathbf z
 \leq\frac{J(f)}4<\lambda^2 .
\]
Indeed the marginal factor cancels the normalization on each fiber. For $m_F(\mathbf y)>0$, form the matrix of gradient integrals $A_{\mathbf y}:=\int_F T_{\mathbf x}(H_{\mathbf y})^T T_{\mathbf x}(H_{\mathbf y})\d\mathbf x$. Its entries are integrable in $\mathbf y$ by the diagonal bounds and Cauchy--Schwarz.

By Lemma~\ref{lem:empirical}, choose finite lists of such $\mathbf y$ for which the averages of $(\mathbf y,A_{\mathbf y})$ converge to $(\pi_{F^\perp}a_*,\E_{\mathbf y}[A_{\mathbf y}])$. Let $\overline{\mathbf y}_i$ be the average of the sampled points in list $i$. Let $\overline K_i$ be the Minkowski sum of the corresponding fibers $K_{\mathbf y}$ with equal weights summing to one. For sufficiently large $i$ the average of the matrices $A_{\mathbf y}$ is bounded by $\lambda^2\mathrm{Id}_F$ by the strict uniform bound above. Define $\rho:=\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}$. The dual of $\rho L$ has minimum root determinant one. The functions $\lambda^{-d/2}H_{\mathbf y}(\mathbf x/\lambda)$ on $\lambda K_{\mathbf y}$ have squared integral one and matrices of gradient integrals $A_{\mathbf y}/\lambda^2$. Lemma~\ref{lem:average} gives
\[
 \rho L+c_*\lambda\overline K_i=F,\qquad
 \overline K_i\subseteq K_{\overline{\mathbf y}_i},
\]
where the inclusion follows by averaging points in the convex body $K$.

For fixed $\mathbf z\in F$ write $\rho\mathbf z=\rho\mathbf l_i+c_*\lambda\mathbf x_i$ with $\mathbf l_i\in L$ and $\overline{\mathbf y}_i+\mathbf x_i\in K$. Compactness bounds $\mathbf x_i$, so a subsequence has constant $\mathbf l_i$ and hence constant $\mathbf x_i=\mathbf x$. Closedness gives $\pi_{F^\perp}a_*+\mathbf x\in K$. This limiting fiber is $\pi_F a_*+((K-a_*)\cap F)$. Translating a covering in $F$ preserves it, so division by $\rho$ gives $\mu((K-a_*)\cap F,L)\leq c_*\lambda/\rho$. Letting $\lambda$ decrease to $b/(2(1-h)^{3/2})$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:constants}
The universal Poincar\'e constant satisfies $C_{\mathrm P}\geq4$. For a full-rank lattice $L\subseteq\mathbb R^m$ with $\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}\geq1$,
\[
 L+[-\pi,\pi]^m=\mathbb R^m .
\]
\end{lemma}
\begin{proof}
Let $Y$ have density $e^{-y}$ on $y\geq0$. Then $Y-1$ is isotropic and log-concave. For $0<t<1/C_{10}$, let $f(y):=e^{ty}$. Integrating $e^{-(1-s)y}$ on the positive half-line gives $\E[e^{sY}]=1/(1-s)$ for $s<1$.
In particular $\E[f(Y)]=1/(1-t)$ and $\E[f(Y)^2]=1/(1-2t)$ by taking $s=t$ and $s=2t$, respectively.
We have
\[
 \begin{aligned}
 \frac{\Var[f(Y)]}{\E[|f'(Y)|^2]}
 &=\frac{\E[f(Y)^2]-\E[f(Y)]^2}{\E[|f'(Y)|^2]}
 =\frac{\E[f(Y)^2]-\E[f(Y)]^2}{t^2\E[f(Y)^2]}\\
 &=\frac{(1-2t)^{-1}-(1-t)^{-2}}{t^2/(1-2t)}
 =\frac{1}{(1-t)^2},
 \end{aligned}
\]
where the first step follows from the definition of variance, the second step follows from $f'=tf$, the third step follows by substituting the exponential moments at $t$ and $2t$, and the last step follows by canceling $(1-t)^2-(1-2t)=t^2$ against the factor $t^2$.

Applying the inequality in Lemma~\ref{lem:kls} to $x\to f(x+1)$ under the law of $Y-1$ gives $C_{\mathrm P}\geq 1/(1-t)^2$. Letting $t$ increase to $1/C_{10}$ proves the lower bound.

On $[-\pi/C_{10},\pi/C_{10}]^m$, define $\mathscr{H}_{2}(\mathscr{T}):=(2/\pi)^{m/C_{10}}\prod_i\cos \mathscr{T}_i$, extended by zero. It is nonnegative and Lipschitz with squared integral one. The mixed derivative integrals vanish by parity, and the squared derivative integral along each coordinate is one since the integrals of $\sin^2$ and $\cos^2$ on this interval coincide. Apply Lemma~\ref{lem:average} with this one function. Since $\sqrt{2e/\pi}<2$ and the cube contains the origin, the resulting dilate lies in $[-\pi,\pi]^m$.
\end{proof}

\subsection{Branching and extending the projection}\label{sec:branch}

\begin{lemma}\label{lem:density}
For every compactly supported upper semicontinuous log-concave density of covariance at least $\mathrm{Id}/C_{10}$, every rank-$n$ orthogonal marginal has height at most $\mathscr{B}_{6}^{n}$ with an absolute $\mathscr{B}_{6}$, using the actual fiber integrals including at the boundary. For a lattice $L$ with $\min_{0\ne L'\subseteq L}\allowbreak\det(L')^{1/\rank(L')}\geq \mathscr{Q}_{1}>0$ in dimension $k$, each ball of radius $2\sqrt k$ contains at most $\mathscr{B}_{\mathscr{Q}_{1}}^k$ points of any translate of $L$.
\end{lemma}
\begin{proof}
The marginal is log-concave by Lemma~\ref{lem:prekopa}, has the same covariance lower bound and is upper semicontinuous by Lemma~\ref{lem:integrals} applied on the common compact support. Lemma~\ref{lem:mls} gives
\[
 e^{-H/n}\det(\operatorname{cov}(f))^{1/(C_{10}n)}\leq \mathscr{E}_{1}
\]
where $f$ is the density of the orthogonal marginal and $H:=-\int f\log f$ is its entropy for $n>0$. To control the actual maximum $\sup_{\mathbf x}f(\mathbf x)=f(\mathscr{Y}_{4})$, integrate
$f((x+\mathscr{S}_{4}\mathscr{Y}_{4})/(1+\mathscr{S}_{4}))^{1+\mathscr{S}_{4}}\geq f(x)f(\mathscr{Y}_{4})^{\mathscr{S}_{4}}$ for $\mathscr{S}_{4}>0$. This gives $\int f^{1+\mathscr{S}_{4}}\geq f(\mathscr{Y}_{4})^{\mathscr{S}_{4}}/(1+\mathscr{S}_{4})^{n}$. Right differentiation at zero yields $\log f(\mathscr{Y}_{4})\leq n-H$. The rank-zero assertion is immediate.

For the lattice assertion, first scale $L$ by $1/\mathscr{Q}_{1}$. We construct an injective contraction onto a stable lattice. At each step divide the current lattice by its minimum root determinant, which is at least one. Denote the rescaled lattice by $A$. Choose a nonzero $A$-rational subspace $W$ such that $A\cap W$ minimizes the root determinant among nonzero sublattices of $A$. Then $A\cap W$ is primitive and stable. For each nonzero sublattice of $\pi_{W^\perp}(A)$, its preimage in $A$ has the same determinant since $\det(A\cap W)=1$. Thus $\pi_{W^\perp}(A)$ has minimum root determinant at least one. Apply induction on $W^\perp$ and fix $W$ pointwise. Lemmas~\ref{lem:identities} and~\ref{lem:sublattice_det} show that the resulting determinant is one and all subdeterminants are at least one. A ball of radius $2\sqrt k/\mathscr{Q}_{1}$ contains all the points after transformation. Apply Lemma~\ref{lem:stable_covering} to the isotropic ball $\sqrt{k+2}B_2^k$ to see that the Voronoi cell at zero in the stable lattice and all its lattice translates have radius $O(\sqrt k)$. Lemma~\ref{lem:cosets} gives unit volume for each cell, and distinct cells overlap only on their boundaries. A single ball of volume $\mathscr{B}_{\mathscr{Q}_{1}}^k$ contains the cells centered at the points in question. Comparing volumes proves the bound.
\end{proof}

\begin{lemma}\label{lem:image_covering}
Suppose $\int_V f_0>0$ and $\operatorname{cov}(f_0)$ lies between $\mathrm{Id}/C_{10}$ and $2\mathrm{Id}$. Fix an absolute integer $\mathscr{T}_{6}\geq\max\{C_{12}\mathscr{B}_{6},C_2\sqrt{2C_{\mathrm P}}\}$, where $\mathscr{B}_{6}$ is the constant in Lemma~\ref{lem:density}. Assume $\min_{0\ne L'\subseteq {L^{(1)}}^*}\allowbreak\det(L')^{1/\rank(L')}\geq \mathscr{T}_{6}$. Then $V/C_{10}$ is $\Gamma(G)$-covering in $\Gamma(C)$, that is, $L^{(1)}+V/C_{10}=\Gamma(C)$.
\end{lemma}
\begin{proof}
The squared distance from $\mathbf x$ to $\mathcal F\Theta_{\bar{\mathbf x}}$ is jointly convex in $(\bar{\mathbf x},\mathbf x)$, with infinity outside the projected support, by mixing minimizing points. The exponential of $-\pi$ times this squared distance is jointly log-concave. Compactness of $\Theta$ gives a common integrable Gaussian tail bound in $\mathbf x$, so Lemma~\ref{lem:prekopa} shows that its integral $f_0(\bar{\mathbf x})$ is log-concave. Thus $f_0/\int_V f_0$ is a log-concave probability density on $V$. Compactness also gives lower semicontinuity of the distance by subsequences. Lemma~\ref{lem:integrals} with the same bound gives upper semicontinuity of $f_0$. It is at least one on $V$ by comparison with a point.

If $\dim\Gamma(C)=0$, then $V=\{\mathbf 0\}$ and the covering is immediate. Otherwise $V$ is a convex body since $\operatorname{cov}(f_0)$ is positive definite.
We have
\[
 \mu(V,L^{(1)})\leq
 \frac{c_*\sqrt{2(4C_{\mathrm P}-3)}}{\mathscr{T}_{6}}
 \leq\frac{4\sqrt{2C_{\mathrm P}}}{\mathscr{T}_{6}}\leq 1/C_{10},
\]
where the first step uses Lemma~\ref{lem:iso} with $q:=1/\sqrt2$ and the assumed lower bound on the dual root determinants, the second step uses $c_*=\sqrt{2e/\pi}<2$, and the last step follows from $\mathscr{T}_{6}\geq C_2\sqrt{2C_{\mathrm P}}$. Translate $V$ to contain the origin so that its dilates are nested. Compactness of $V$ and discreteness of $L^{(1)}$ give covering at the limiting scale. Translating back preserves the covering.
\end{proof}

\begin{lemma}\label{lem:full_potential}
Under the hypotheses of Lemma~\ref{lem:image_covering}, the choice $\Sigma=\Gamma(C)$ attains the supremum in Eq.~\eqref{eqn:node_potential_definition}. In particular,
\[
 (N_7)_{L^{(1)}}(f_0)=\frac{\int_V f_0(\bar{\mathbf x})\d \bar{\mathbf x}}{\det L^{(1)}}.
\]
\end{lemma}
\begin{proof}
Taking $\Sigma:=\operatorname{span}L^{(1)}$ in Definition~\ref{def:potential} gives the displayed right-hand side, since $f_0$ vanishes outside $V$. Lemma~\ref{lem:proper_section} bounds the contribution from any proper section by $1/C_{12}$ times this value. In dimension zero the full space is the only choice. Thus the supremum equals the contribution of the full space.
\end{proof}

\begin{lemma}\label{lem:proper_section}
Under the hypotheses of Lemma~\ref{lem:image_covering}, for every proper $L^{(1)}$-rational subspace $\Sigma$ of $\Gamma(C)$ and every shift $\theta$,
\[
 \frac{\int_{\theta+\Sigma} f_0}{\det(L^{(1)}\cap\Sigma)}
 \leq \frac{\int_V f_0}{C_{12}\det L^{(1)}}
 \leq \frac{(N_7)_{L^{(1)}}(f_0)}{C_{12}}.
\]
\end{lemma}
\begin{proof}
Let $E:=\Sigma^\perp$, $\mathscr{K}_{4}:=\dim E\geq1$ and $\mathscr{H}_{3}:=\int_V f_0$. Define
\[
 f_E(\mathscr{Y}_{5}):=\mathscr{H}_{3}^{-1}\int_{\mathscr{Y}_{5}+\Sigma} f_0
\]
for $\mathscr{Y}_{5}\in E$. Integrating the density $f_0/\mathscr{H}_{3}$ along the translates of $\Sigma$ gives this marginal density on $E$. We have
\[
 \frac{\int_{\theta+\Sigma} f_0}{\det(L^{(1)}\cap\Sigma)}
 =\frac{\mathscr{H}_{3}}{\det L^{(1)}}f_E(\pi_E\theta)\det(\pi_E(L^{(1)})).
\]
This follows from $\theta+\Sigma=\pi_E\theta+\Sigma$ and the factorization $\det L^{(1)}=\det(L^{(1)}\cap\Sigma)\det(\pi_E(L^{(1)}))$ in Lemma~\ref{lem:identities}.

By Lemma~\ref{lem:projection_dual}, $(\pi_E(L^{(1)}))^*={L^{(1)}}^*\cap E$. Since $\min_{0\ne L'\subseteq {L^{(1)}}^*}\det(L')^{1/\rank(L')}\geq \mathscr{T}_{6}$, the latter lattice has determinant at least $\mathscr{T}_{6}^{\mathscr{K}_{4}}$, so $\det(\pi_E(L^{(1)}))\leq \mathscr{T}_{6}^{-\mathscr{K}_{4}}$. The proof of Lemma~\ref{lem:image_covering} gives log-concavity and upper semicontinuity of $f_0$. 
We have
\[
 f_E(\pi_E\theta)\det(\pi_E(L^{(1)}))\leq \mathscr{B}_{6}^{\mathscr{K}_{4}}\det(\pi_E(L^{(1)}))\leq(\mathscr{B}_{6}/\mathscr{T}_{6})^{\mathscr{K}_{4}}\leq 1/C_{12},
\]
where the first step follows from Lemma~\ref{lem:density} for the marginal on $E$, which inherits the covariance bounds, the second step follows from the upper bound $\mathscr{T}_{6}^{-\mathscr{K}_{4}}$ on the determinant, and the last step follows from $\mathscr{T}_{6}\geq C_{12}\mathscr{B}_{6}$ and $\mathscr{K}_{4}\geq1$.

Finally, $\mathscr{H}_{3}/\det L^{(1)}\leq(N_8)_{L^{(1)}}(f_0)$ by taking the full space in Definition~\ref{def:potential}.
\end{proof}

\begin{lemma}\label{lem:branch}
Suppose $\int_V f_0>0$ and $\operatorname{cov}(f_0)$ lies between $\mathrm{Id}/C_{10}$ and $2\mathrm{Id}$. Fix an absolute integer $\mathscr{T}_{6}\geq\max\{C_{12}\mathscr{B}_{6},C_2\sqrt{2C_{\mathrm P}}\}$, where $\mathscr{B}_{6}$ is the constant in Lemma~\ref{lem:density}. Let a primitive sublattice $\mathcal M\subseteq {L^{(1)}}^*$ span $W$ with $\kappa:=\dim W>0$. Suppose $\min_{0\ne L'\subseteq \pi_{W^\perp}({L^{(1)}}^*)}\det(L')^{1/\rank(L')}\geq \mathscr{T}_{6}$ and every nonzero quotient of $\mathcal M$ has root determinant at most $\mathscr{B}_{5} \mathscr{T}_{6}$, where $\mathscr{B}_{5}$ is from Lemma~\ref{lem:block}. Define $A:=W^\perp$, $\Upsilon:=\pi_W(L^{(1)})$, $L_0:=L^{(1)}\cap A$ and $f_{0,\theta}(r):=f_0(\theta+r)$ for $r\in A$. There is an absolute constant $\mathcal U$ depending only on the fixed $\mathscr{T}_{6}$ and $\mathscr{B}_{5}$ such that for every $u\in W$,
\begin{equation}\label{eqn:branch_potential_sum}
 \sum_{\theta\in u+\Upsilon}(N_8)_{L_0}(f_{0,\theta})\leq \mathcal U^\kappa(N_8)_{L^{(1)}}(f_0).
\end{equation}
\end{lemma}
\begin{proof}
The first paragraph of the proof of Lemma~\ref{lem:image_covering} gives log-concavity and upper semicontinuity of $f_0$ independently of the lattice. Since $\mathcal M$ is primitive in ${L^{(1)}}^*$, we have ${L^{(1)}}^*\cap W=\mathcal M$ and $A$ is $L^{(1)}$-rational.

Let $F(\mathscr{U}):=\int_A f_{0,\mathscr{U}}/\det L_0$ and $\mathscr{M}_{2}:=\int_{W} F(\mathscr{U})\d \mathscr{U}$. A ball $\mathscr{K}_{5}$ about the mean of $F/\mathscr{M}_{2}$ of radius $2\sqrt\kappa$ has mass at least $1/C_{10}$ by Lemma~\ref{lem:mom_bound} since the covariance trace is at most $2\kappa$.
Since $A$ is $L^{(1)}$-rational, Definition~\ref{def:potential} gives $F(\mathscr{U})\leq(N_9)_{L^{(1)}}(f_0)$ for every $\mathscr{U}$. On the centered ball of radius $2\sqrt\kappa$, the function $e^{-\|x\|^2/C_2}$ is at least $e^{-\kappa/C_{10}}$ since $C_2\geq4C_{10}$. Its integral over the whole space is $(C_2\pi)^{\kappa/C_{10}}$. Thus $\operatorname{vol}_\kappa(\mathscr{K}_{5})\leq(C_2\pi e)^{\kappa/C_{10}}$.
We have
\[
 \begin{aligned}
 \mathscr{M}_{2}&\leq2\int_{\mathscr{K}_{5}} F\leq2\operatorname{vol}_\kappa(\mathscr{K}_{5})\sup F\\
 &\leq2\operatorname{vol}_\kappa(\mathscr{K}_{5})(N_9)_{L^{(1)}}(f_0)
 \leq C^\kappa(N_9)_{L^{(1)}}(f_0),
 \end{aligned}
\]
where the first step follows from the mass bound for $\mathscr{K}_{5}$ under $F/\mathscr{M}_{2}$, the second step follows by bounding the integrand by its supremum, the third step follows from the pointwise bound on $F$, and the last step follows from the volume bound with $C\geq2(C_2\pi e)^{1/C_{10}}$ since $\kappa\geq1$.

For each $\theta$ define $I_\theta:=\int_{(\theta+\mathscr{K}_{5})/C_{10}}F$.

Fix an $L_0$-rational direction $\mathscr{V}_{4}\subseteq A$ of codimension $\mathscr{K}_{4}$ in $A$ and let $E:=A\cap \mathscr{V}_{4}^\perp$. Let $\d \mathscr{M}_{3}(\mathscr{Y}_{5}):=\d \mathscr{Y}_{5}/\det(\pi_E(L_0))$ and define
\[
 \mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5}):=\frac{\int_{\mathscr{Y}_{5}+\mathscr{V}_{4}} f_{0,\mathscr{U}}}{\det(L_0\cap \mathscr{V}_{4})},\qquad
 F(\mathscr{U})=\int_E \mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})\d \mathscr{M}_{3}(\mathscr{Y}_{5}).
\]
The equality follows from Fubini's theorem and the factorization
\[
 \det L_0=\det(L_0\cap \mathscr{V}_{4})\det(\pi_E(L_0))
\]
in Lemma~\ref{lem:identities}. Integrating along $\mathscr{V}_{4}$ gives the density $\mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})/(\mathscr{M}_{2}\det(\pi_E(L_0)))$ on $W\dotplus E$.
We have
\[
 \mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})\leq \mathscr{B}_{6}^{\kappa+\mathscr{K}_{4}}\mathscr{M}_{2}\det(\pi_E(L_0))
 \leq \mathscr{B}_{6}^{\kappa+\mathscr{K}_{4}}\mathscr{T}_{6}^{-\mathscr{K}_{4}}\mathscr{M}_{2}\leq \mathscr{B}_{6}^\kappa \frac{1}{C_{12}^{\mathscr{K}_{4}}}\mathscr{M}_{2},
\]
where the first step follows from Lemma~\ref{lem:density} in dimension $\kappa+\mathscr{K}_{4}$ since orthogonal projection preserves the covariance bounds, the second step follows from lattice duality, and the last step follows from $\mathscr{B}_{6}/\mathscr{T}_{6}\leq 1/C_{12}$. For the second step, Lemma~\ref{lem:projection_dual} gives $(\pi_E(L_0))^*=E\cap \pi_A({L^{(1)}}^*)$, of determinant at least $\mathscr{T}_{6}^{\mathscr{K}_{4}}$ by the bound on $\min_{0\ne L'\subseteq \pi_A({L^{(1)}}^*)}\det(L')^{1/\rank(L')}$.

Fix $\mathscr{Y}_{6}\in E$.
We have
\[
 \begin{aligned}
 F((\theta+\mathscr{U})/C_{10})&=\frac{1}{C_{10}^{\mathscr{K}_{4}}}\int_E \mathscr{A}_{(\theta+\mathscr{U})/C_{10}}((\mathscr{Y}_{6}+\mathscr{Y}_{5})/C_{10})\d \mathscr{M}_{3}(\mathscr{Y}_{5})\\
 &\geq \frac{1}{C_{10}^{\mathscr{K}_{4}}}\sqrt{\mathscr{A}_\theta(\mathscr{Y}_{6})}\int_E\sqrt{\mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})}\d \mathscr{M}_{3}(\mathscr{Y}_{5})\\
 &\geq \mathscr{B}_{6}^{-\kappa/C_{10}}\sqrt{\mathscr{A}_\theta(\mathscr{Y}_{6})/\mathscr{M}_{2}}F(\mathscr{U}),
 \end{aligned}
\]
where the first step follows from the change of variables $\mathscr{Y}_{5}\to (\mathscr{Y}_{6}+\mathscr{Y}_{5})/C_{10}$ on $E$, the second step follows from joint log-concavity of $\mathscr{A}$ by Lemma~\ref{lem:prekopa}, and the last step follows from $\sqrt{\mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})}\geq 2^{\mathscr{K}_{4}} \mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})/\sqrt{\mathscr{B}_{6}^\kappa \mathscr{M}_{2}}$ by the upper bound on $\mathscr{A}_{\mathscr{U}}(\mathscr{Y}_{5})$ and $\sqrt{C_{12}}>2$. The factor $2^{\mathscr{K}_{4}}$ cancels the Jacobian and the integral of $\mathscr{A}_{\mathscr{U}}$ is $F(\mathscr{U})$.

Integrating over $\mathscr{U}\in \mathscr{K}_{5}$ gives $I_\theta\geq \tfrac{1}{C_{10}^{\kappa+1}} \mathscr{B}_{6}^{-\kappa/C_{10}}\sqrt{\mathscr{M}_{2} \mathscr{A}_\theta(\mathscr{Y}_{6})}$. Here $1/C_{10}^\kappa$ is the Jacobian of $\mathscr{U}\to (\theta+\mathscr{U})/C_{10}$ and $\int_{\mathscr{K}_{5}} F\geq \mathscr{M}_{2}/C_{10}$.
We have
\[
 \mathscr{A}_\theta(\mathscr{Y}_{6})\leq C^\kappa I_\theta^2/\mathscr{M}_{2}\leq C^\kappa I_\theta,
\]
where the first step follows from squaring the lower bound for $I_\theta$ and absorbing $2^{2\kappa+2}\mathscr{B}_{6}^\kappa$ into $C^\kappa$, and the last step follows from $I_\theta\leq \mathscr{M}_{2}$ since $F$ is nonnegative. The bound is uniform in $\mathscr{V}_{4},\mathscr{Y}_{6}$.

Finally $\Upsilon^*=\mathcal M$, so $\min_{0\ne L'\subseteq \Upsilon}\det(L')^{1/\rank(L')}\geq1/(\mathscr{B}_{5} \mathscr{T}_{6})$. Each $x$ is covered by at most $C^\kappa$ of the sets $(\theta+\mathscr{K}_{5})/C_{10}$, since then $\theta\in 2x-\mathscr{K}_{5}$ and Lemma~\ref{lem:density} applies. Thus $\sum_\theta I_\theta\leq C^\kappa \mathscr{M}_{2}$. Taking the section supremum before summing proves Eq.~\eqref{eqn:branch_potential_sum}.
\end{proof}

\begin{lemma}\label{lem:projection_extension}
At a node of Lemma~\ref{lem:oracle}, extend $\Gamma$ by adjoining the coordinates of $\mathscr{Y}_{7}:=\pi_{\mathscr{V}}\mathcal F k$ for $\mathscr{V}:=P_0$ of rank $\kappa$, and restrict the metric to the new kernel. Then the dual of the lattice in the new metric coordinates is $\pi_{\mathscr{V}^\perp}(\mathcal T)$.
\end{lemma}
\begin{proof}
Let $L_3:=\mathcal F\mathcal R$ and $\mathscr{V}_{5}:=\mathscr{V}^\perp$. In metric coordinates the lattice in the new kernel is $L_3\cap \mathscr{V}_{5}$. The space $\mathscr{V}$ is $L_3^*$-rational by Lemma~\ref{lem:block}, so $\mathscr{V}_{5}$ is $L_3$-rational.
We have
\[
 (L_3\cap \mathscr{V}_{5})^*=\pi_{\mathscr{V}_{5}}(L_3^*)=\pi_{\mathscr{V}^\perp}(\mathcal T),
\]
where the first step follows from Lemma~\ref{lem:intersection_dual} applied to $L_3$ and $\mathscr{V}_{5}$, and the last step follows from $\mathscr{V}_{5}=\mathscr{V}^\perp$ and $L_3^*=\mathcal T$ by Definition~\ref{def:node}.
\end{proof}

\begin{lemma}\label{lem:extension_potential}
The extension of $\Gamma$ in Lemma~\ref{lem:projection_extension} multiplies $N_{10}$ by at most $(\mathscr{B}_{5} t_0)^\kappa$.
\end{lemma}
\begin{proof}
Define $\mathscr{V}_{5}:=\mathscr{V}^\perp$, $L_3:=\mathcal F\mathcal R$, $L_4:=\pi_{\mathscr{V}}(L_3)$. The image lattice of the enlarged projection maps onto $L^{(1)}$ with kernel $L_4$ in the added coordinates. Its new weight is
\[
 f_0'(\bar{\mathbf x},\mathscr{Y}_{7}):=\int_{\mathscr{V}_{5}} e^{-\pi d((\mathcal F\Theta_{\bar{\mathbf x}}-\mathscr{Y}_{7})\cap \mathscr{V}_{5},\mathscr{Y}_{8})^2}\d \mathscr{Y}_{8} .
\]
For any affine plane $\mathscr{Y}_{9}+\mathscr{V}_{4}$ in $\mathscr{V}$ one has
\begin{equation}\label{eqn:extension_integral_bound}
 \int_{\mathscr{Y}_{9}+\mathscr{V}_{4}} f_0'(\bar{\mathbf x},\mathscr{Y}_{7})\d \mathscr{Y}_{7}\leq f_0(\bar{\mathbf x}).
\end{equation}
In the old integral decompose the variable as $\mathscr{Y}_{7}+\mathscr{Y}_{8}+\mathscr{Z}_{2}$ with $\mathscr{Y}_{7}\in \mathscr{Y}_{9}+\mathscr{V}_{4}$, $\mathscr{Y}_{8}\in \mathscr{V}_{5}$ and $\mathscr{Z}_{2}\in \mathscr{V}\cap \mathscr{V}_{4}^\perp$. Compete only with points whose $\mathscr{V}$ coordinate is $\mathscr{Y}_{7}$. The extra squared distance is $\|\mathscr{Z}_{2}\|^2$, whose Gaussian integrates to one. This proves Eq.~\eqref{eqn:extension_integral_bound} even when $\mathscr{V}_{4}=\{\mathbf 0\}$.

Project a rational section of the enlarged lattice onto the original coordinates $\bar{\mathbf x}$. The lattice of differences in each fiber is $L_4\cap \mathscr{V}_{4}$ for an $L_4$-rational $\mathscr{V}_{4}$. By Lemmas~\ref{lem:projection_dual} and~\ref{lem:intersection_dual}, $L_4^*=\mathcal T\cap \mathscr{V}$ and $(L_4\cap \mathscr{V}_{4})^*=\pi_{\mathscr{V}_{4}}(L_4^*)$. The reciprocal determinant is at most $(\mathscr{B}_{5}t_0)^{\dim \mathscr{V}_{4}}$ by the quotient bound in Lemma~\ref{lem:block}, with value one if $\mathscr{V}_{4}=\{\mathbf 0\}$. Extend a basis of $L_4\cap\mathscr{V}_{4}$ to a basis of the lattice of differences of the section. The remaining basis vectors project to a basis of the image lattice. In these coordinates the normalized measure is the product of the normalized measures on the image and the kernel, since the same Jacobian occurs in the volume and the covolume. This image lattice lies in the intersection of $L^{(1)}$ with the projected span. Apply Eq.~\eqref{eqn:extension_integral_bound} inside the normalized integral and take the supremum. This bounds the increase in $N_{10}$ when we extend $\Gamma$.
\end{proof}

\begin{lemma}\label{lem:hyperplane_potential}
At a node of Lemma~\ref{lem:oracle}, intersecting the section with $H_s=\{\mathbf x:\langle\mathbf x,\mathbf y\rangle=s\}$ for one integer $s$ and restricting the projection and metric cannot increase $N_{10}$ before the subsequent extension of $\Gamma$.
\end{lemma}
\begin{proof}
After restriction to an affine layer, the new image lattice is a subgroup of $L^{(1)}$ in the projected span. Intersect each surviving old fiber with the affine layer. The intersection inherits its metric up to translation. Its integral cannot increase by the Gaussian integration in Eq.~\eqref{eqn:extension_integral_bound} with $\mathscr{V}_{4}=\{\mathbf 0\}$ in the removed directions. For each rational subspace $\Sigma$ of the new image, the new lattice intersects $\Sigma$ in a subgroup of $L^{(1)}\cap\Sigma$ of the same rank. Its determinant can therefore only increase. Thus each new normalized integral is at most the corresponding old one. Taking the supremum gives the claim.
\end{proof}

\begin{lemma}\label{lem:hyperplane_dual}
If the intersection with $H_s$ in Lemma~\ref{lem:hyperplane_potential} reduces $\dim\operatorname{kern}(\Gamma)$ by one, the intermediate dual is a rank-one quotient of the old dual.
\end{lemma}
\begin{proof}
Let $L_3:=\mathcal F\mathcal R$ and let $\mathscr{V}_{5}$ be the new kernel in the original metric coordinates. The layer equation cuts out an $L_3$-rational hyperplane $\mathscr{V}_{5}$. Before extending $\Gamma$, the lattice is $L_3\cap \mathscr{V}_{5}$ with the inherited metric. Lemma~\ref{lem:intersection_dual} identifies its dual as $\pi_{\mathscr{V}_{5}}(\mathcal T)$, which removes exactly one rank.
\end{proof}

\subsection{Expanding the metric along one direction and covering the mean fiber}\label{sec:metric}

\begin{lemma}\label{lem:residual_matrix_bounds}
At a node with $\int f_0>0$ draw $(\bar{\mathbf x},S)$ with joint density $e^{-\pi d(\mathcal F\Theta_{\bar{\mathbf x}},S)^2}/\int f_0$ on $\Gamma(C)\times\operatorname{kern}(\Gamma)$. Let $\mathscr{V}_{2}$ be the nearest point of $\mathcal F\Theta_{\bar{\mathbf x}}$ to $S$. Define $Y:=S-\mathscr{V}_{2}$ and $R:=\mathrm{Id}-2\pi\E[YY^T]$. Then $0\preceq R\preceq\mathrm{Id}$.
\end{lemma}
\begin{proof}
Let $\mathscr{J}_{2}$ be the derivative of the projection onto $\mathcal F\Theta_{\bar{\mathbf x}}$ at $S$. Averaging Lemma~\ref{lem:projection_expectation} over $\bar{\mathbf x}$ gives $R=\E[\mathscr{J}_{2}]$.
We have
\[
 0\preceq R\preceq\mathrm{Id},
\]
where the first step follows by averaging $\mathscr{J}_{2}\succeq0$ and the last step follows by averaging $\mathrm{Id}-\mathscr{J}_{2}\succeq0$, both from Lemma~\ref{lem:projection_derivative}.
\end{proof}

\begin{lemma}\label{lem:pointwise_expansion}
In the setting of Lemma~\ref{lem:residual_matrix_bounds}, let $\mathscr{U}_{2}\in \operatorname{kern}(\Gamma)$ be a unit vector and let $f_0'$ correspond to $\mathcal F':=e^{f\mathscr{U}_{2}\mathscr{U}_{2}^T}\mathcal F$ with $0<f<1/10$. Then $f_0\leq f_0'\leq e^f f_0$ pointwise.
\end{lemma}
\begin{proof}
For a nonempty fiber let $D:=\mathcal F\Theta_{\bar{\mathbf x}}$ and $U_1:=\mathcal F'\mathcal F^{-1}$. By Definition~\ref{def:potential}, empty fibers have zero weight in both metrics.
We have
\[
 f_0(\bar{\mathbf x})\leq f_0'(\bar{\mathbf x})\leq|\det U_1|f_0(\bar{\mathbf x})=e^f f_0(\bar{\mathbf x}),
\]
where the first step follows from Lemma~\ref{lem:basic_expansion} applied to $D$ since $U_1$ expands only along $\mathscr{U}_{2}$, the second step follows from its upper bound on $\varpi(U_1D)$, and the last step follows from the eigenvalues $e^f$ and $1$ on the direction and its orthogonal complement, respectively.
\end{proof}

\begin{lemma}\label{lem:integrated_expansion}
For the expansion of Lemma~\ref{lem:pointwise_expansion} and the matrix $R$ of Lemma~\ref{lem:residual_matrix_bounds},
\begin{equation}\label{eqn:expansion_integral_growth}
 \log\frac{\int f_0'}{\int f_0}\leq f \mathscr{U}_{2}^T R\mathscr{U}_{2}+C_{14}f^2 .
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathscr{P}:=1-e^{-2f}$, $\rho:=\langle \mathscr{U}_{2},Y\rangle$ and $L:=\log((\int f_0')/(\int f_0))$. For each nonempty fiber, Lemma~\ref{lem:finite_expansion} bounds $f_0'(\bar{\mathbf x})/f_0(\bar{\mathbf x})$ by $e^f\E[e^{-\pi \mathscr{P}\rho^2}\mid \bar{\mathbf x}]$. Integrating the joint density in Lemma~\ref{lem:residual_matrix_bounds} over $S$ gives the marginal density of $\bar{\mathbf x}$, namely $f_0/\int f_0$.
We have
\[
 \frac{\int f_0'}{\int f_0}
 =\E[f_0'(\bar{\mathbf x})/f_0(\bar{\mathbf x})]
 \leq e^f\E[\E[e^{-\pi \mathscr{P}\rho^2}\mid \bar{\mathbf x}]]
 =e^f\E[e^{-\pi \mathscr{P}\rho^2}],
\]
where the first step follows by canceling $f_0(\bar{\mathbf x})$ against the marginal density on nonempty fibers, the second step follows by averaging the conditional bound, and the last step follows from the law of total expectation. Empty fibers contribute zero to both integrals.

We have
\[
 \begin{aligned}
 L&\leq f+\log\E[e^{-\pi \mathscr{P}\rho^2}]\\
 &\leq f+\E[e^{-\pi \mathscr{P}\rho^2}]-1\\
 &\leq f-\pi \mathscr{P}\E[\rho^2]+\frac{\pi^2\mathscr{P}^2\E[\rho^4]}{C_{10}},
 \end{aligned}
\]
where the first step follows by taking logarithms of the integral ratio bound and using $\log(e^f)=f$, the second step follows from $\log x\leq x-1$ for $x>0$, and the last step follows from Taylor's inequality $e^{-x}\leq1-x+x^2/C_{10}$ at $x=\pi \mathscr{P}\rho^2\geq0$.

Let $a:=1-\mathscr{U}_{2}^T R\mathscr{U}_{2}$. Then $2\pi\E[\rho^2]=a$ by the definition of $R$ and $\E[\rho^4]\leq3/(4\pi^2)$ by averaging the conditional fourth moment bound in Lemma~\ref{lem:residual_fourth}.
We have
\begin{align*}
 L&\leq f-a\mathscr{P}/C_{10}+\pi^2\mathscr{P}^2\E[\rho^4]/C_{10}
 \leq f-a\mathscr{P}/C_{10}+3\mathscr{P}^2/(4C_{10})\\
 &\leq f-a(f-f^2)+3\mathscr{P}^2/(4C_{10})
 \leq f-a(f-f^2)+3f^2/C_{10}\\
 &=f\mathscr{U}_{2}^T R\mathscr{U}_{2}+(a+C_3)f^2
 \leq f\mathscr{U}_{2}^T R\mathscr{U}_{2}+C_{14}f^2,
\end{align*}
where the first step follows by substituting $2\pi\E[\rho^2]=a$, the second step follows from the fourth moment bound since its coefficient is nonnegative, the third step follows from $\mathscr{P}\geq2f-2f^2$ by Taylor's inequality since $a\geq0$, the fourth step follows from $\mathscr{P}\leq2f$ by convexity of the exponential, the fifth step follows by collecting terms with $1-a=\mathscr{U}_{2}^T R\mathscr{U}_{2}$ and $3/C_{10}=C_3$, and the last step follows from $a\leq1$ by Lemma~\ref{lem:residual_matrix_bounds} since $1+C_3<C_{14}$.
\end{proof}

\begin{lemma}\label{lem:mean_fiber}
In the setting of Lemma~\ref{lem:residual_matrix_bounds}, for any nested $\mathcal T$-rational spaces $\{\mathbf 0\}=P_0\subseteq\cdots\subseteq P_p=\operatorname{kern}(\Gamma)$ let $\pi_{P_w}$ denote orthogonal projection onto $P_w$. If $\min_{0\ne L'\subseteq \pi_{P_{w-1}^\perp}(\mathcal T)}\det(L')^{1/\rank(L')}\geq t_{w-1}>0$ and $\pi_{P_w} R \pi_{P_w}\succeq h_w \pi_{P_w}$ for $0<h_w<1$, then at $b_2:=\E[\bar{\mathbf x}]$,
\[
 \mu(\Theta_{b_2},\mathcal R)\leq
 \sum_{w:P_w\ne P_{w-1}}\frac{C_8}{t_{w-1}h_w^{C_3}} .
\]
\end{lemma}
\begin{proof}
If $\operatorname{kern}(\Gamma)=\{\mathbf 0\}$ the conclusion holds directly. Let $\mathscr{J}_{2}$ denote the derivative at $S$ of the nearest-point projection onto $\mathcal F\Theta_{\bar{\mathbf x}}$. By Lemma~\ref{lem:projection_derivative} on each fiber, $\mathscr{J}_{2}$ is symmetric with eigenvalues in $[0,1]$ almost surely. Averaging the conditional identity of Lemma~\ref{lem:projection_expectation} gives $\E[\mathscr{J}_{2}]=R$. The hypotheses imply full dimension of the joint body. Indeed $V$ has positive volume. Any nontrivial affine relation on the transformed body would therefore have a normal whose component $b$ in $\operatorname{kern}(\Gamma)$ is nonzero. For each fixed $\bar{\mathbf x}$, projection into its fiber would have derivative with range in $b^\perp$. Symmetry would give $\mathscr{J}_{2}b=0$ almost surely, contradicting $R\succeq h_p\mathrm{Id}$.

Let $L_3:=\mathcal F\mathcal R$ and $D_*:=\mathcal F\Theta_{b_2}-\E[\mathscr{V}_{2}]$. In a strict step, define $W:=P_w$, $U_0:=P_{w-1}$, $F:=W\cap U_0^\perp$ and $L_5:=\pi_F(L_3\cap U_0^\perp)$. By Lemmas~\ref{lem:intersection_dual} and~\ref{lem:projection_dual}, its dual is $F\cap \pi_{U_0^\perp}(\mathcal T)$, so $\min_{0\ne L'\subseteq L_5^*}\det(L')^{1/\rank(L')}\geq t_{w-1}$.

Project the transformed body to $K:=\{(\bar{\mathbf x},\pi_{P_w} x):x\in\mathcal F\Theta_{\bar{\mathbf x}}\}$. The point $(\bar{\mathbf x},\pi_{P_w} \mathscr{V}_{2})$ has interior mean there, since the original joint density is positive throughout the transformed body and $\mathscr{V}_{2}=S$ on that body. Apply Eq.~\eqref{eqn:integration_by_parts} conditionally on $\bar{\mathbf x}$ to functions of $(\bar{\mathbf x},\pi_{P_w} \mathscr{V}_{2})$. This gives the identity in Lemma~\ref{lem:smooth} on $E:=W$ with $\mathscr{J}_{2}':=\pi_{P_w} \mathscr{J}_{2}|_{W}$ and $R':=2\pi \pi_{P_w} Y$.
We have
\[
 \E[(\mathrm{Id}-\mathscr{J}_{2}')^2]\preceq\mathrm{Id}-\E[\mathscr{J}_{2}']\preceq(1-h_w)\mathrm{Id},
\]
where the first step follows by applying $x^2\leq x$ to the eigenvalues of $\mathrm{Id}-\mathscr{J}_{2}'$, which lie in $[0,1]$ by compression, and the last step follows from $\E[\mathscr{J}_{2}']=\pi_{P_w} R|_{W}$ and the lower bound on $\pi_{P_w} R \pi_{P_w}$.

We have
\[
 \begin{aligned}
 \E[R'R'^T]&=4\pi^2 \pi_{P_w}\E[YY^T]|_{W}
 =2\pi(\mathrm{Id}_{W}-\pi_{P_w}R|_{W})\\
 &=2\pi(\mathrm{Id}_{W}-\E[\mathscr{J}_{2}'])\preceq2\pi\mathrm{Id}_{W},
 \end{aligned}
\]
where the first step follows from $R'=2\pi\pi_{P_w}Y$, the second step follows by compressing
\[
 2\pi\E[YY^T]=\mathrm{Id}-R
\]
to $W$, the third step follows from $\E[\mathscr{J}_{2}']=\pi_{P_w}R|_{W}$, and the last step follows from $\mathscr{J}_{2}'\succeq0$ almost surely.

Let $\mathscr{H}_{4}:=(1-h_w)^{1/3}$. The tangent bound for the cube root at one gives $1-\mathscr{H}_{4}\geq h_w/3$. The centered section of $K$ in $F$ is exactly $\pi_F(D_*\cap U_0^\perp)$. Lemma~\ref{lem:smooth} covers $F$ by $L_5$ plus this section multiplied by $c_w:=C_8/(t_{w-1}h_w^{C_3})$, since $c_*/2=\sqrt{2e/\pi}/2<1$, $\sqrt{2\pi} 3^{C_3}<C_8$ and the section contains zero.

Starting with any target in $\operatorname{kern}(\Gamma)$, process the strict steps in increasing order. Decompose the remaining $F$ coordinate according to this covering, lift the two terms to $L_3\cap U_0^\perp$ and $c_w(D_*\cap U_0^\perp)$, and subtract them. This preserves zero residual on $U_0$ and makes the residual zero on $W$. At termination the body vectors sum to a point of $(\sum_w c_w)D_*$ by convexity, with the sum over strict steps only. Translate back and undo $\mathcal F$. The same mean occurs at every step, as required.
\end{proof}

\begin{lemma}\label{lem:projection_derivative}
For a nonempty compact convex set $D$, let $P$ denote nearest-point projection, $S$ have density proportional to $e^{-\pi d(D,S)^2}$, $\mathscr{V}_{2}:=PS$, $Y:=S-\mathscr{V}_{2}$ and $\mathscr{J}_{2}:=DP(S)$. Then $0\preceq \mathscr{J}_{2}\preceq\mathrm{Id}$ almost surely.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:differentiation}, $P$ is the gradient of a convex function and is $1$-Lipschitz. The derivative $DP$ exists almost everywhere and is symmetric there. The law of $S$ is absolutely continuous, so $\mathscr{J}_{2}=DP(S)$ exists almost surely.
We have
\[
 0\preceq \mathscr{J}_{2}\preceq\mathrm{Id},
\]
where the first step follows from monotonicity of the gradient of a convex function, and the last step follows from the Lipschitz bound, which gives $\|\mathscr{J}_{2}v\|\leq\|v\|$ and hence bounds every eigenvalue of $\mathscr{J}_{2}$ above by one. For the first step, dividing $\langle P(S+tv)-P(S),tv\rangle\geq0$ by $t^2$ and letting $t$ tend to zero gives $v^T \mathscr{J}_{2}v\geq0$ for every $v$.
\end{proof}

\begin{lemma}\label{lem:projection_expectation}
In the setting of Lemma~\ref{lem:projection_derivative}, $\E[\mathscr{J}_{2}]=\mathrm{Id}-2\pi\E[YY^T]$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:differentiation}, the log density at $z$ has gradient $-2\pi(z-Pz)$. Integrate the derivative in coordinate $j$ of $(z-Pz)_i$ against this density. Integration by parts on lines yields
\[
 \E[(\mathrm{Id}-\mathscr{J}_{2})_{ij}]=2\pi\E[Y_iY_j].
\]
The residual is Lipschitz with at most linear growth and the Gaussian tail removes the boundary terms. Rearranging the matrix identity proves the claim.
\end{proof}

\begin{lemma}\label{lem:projection_ibp}
In the setting of Lemma~\ref{lem:projection_derivative}, for smooth $g$ and a unit vector $\mathscr{Q}_{2}$,
\begin{equation}\label{eqn:integration_by_parts}
 \E[\langle \mathscr{J}_{2}\mathscr{Q}_{2},T_{\mathscr{V}_{2}}(g)^T\rangle]=2\pi\E[g(\mathscr{V}_{2})\langle \mathscr{Q}_{2},Y\rangle].
\end{equation}
\end{lemma}
\begin{proof}
The directional derivative of $g(Pz)$ along $\mathscr{Q}_{2}$ is $\langle DP(z)\mathscr{Q}_{2},T_{Pz}(g)^T\rangle$ almost everywhere. Integrate by parts on lines parallel to $\mathscr{Q}_{2}$. The logarithmic derivative of the density is $-2\pi\langle \mathscr{Q}_{2},z-Pz\rangle$ by Lemma~\ref{lem:differentiation}. Compactness of $D$ bounds $g$ and its gradient on $D$, and the density has Gaussian tails. This gives Eq.~\eqref{eqn:integration_by_parts}.
\end{proof}

\begin{lemma}\label{lem:residual_fourth}
In the setting of Lemma~\ref{lem:projection_derivative}, for every unit vector $\mathscr{Q}_{2}$,
\[
 \E[\langle \mathscr{Q}_{2},Y\rangle^4]\leq3/(4\pi^2).
\]
\end{lemma}
\begin{proof}
Let $\rho:=\langle \mathscr{Q}_{2},Y\rangle$.
We have
\[
 2\pi\E[\rho^4]=3\E[\rho^2 \mathscr{Q}_{2}^T(\mathrm{Id}-\mathscr{J}_{2})\mathscr{Q}_{2}]\leq3\E[\rho^2]\leq C_3/\pi,
\]
where the first step follows by integrating the directional derivative of $\langle \mathscr{Q}_{2},z-Pz\rangle^3$ against the density and using its logarithmic derivative in direction $\mathscr{Q}_{2}$, the second step follows from $\mathscr{J}_{2}\succeq0$ and $\|\mathscr{Q}_{2}\|=1$, and the last step follows from $2\pi\E[\rho^2]=1-\mathscr{Q}_{2}^T\E[\mathscr{J}_{2}]\mathscr{Q}_{2}$ by Lemma~\ref{lem:projection_expectation} and positivity of $\E[\mathscr{J}_{2}]$ by Lemma~\ref{lem:projection_derivative}. Gaussian decay removes the boundary term in the first step. Dividing by $2\pi$ gives the bound.
\end{proof}

\begin{lemma}\label{lem:basic_expansion}
For a nonempty compact convex set $D$ and any expansion $U_1$ with all singular values at least one,
\[
 \varpi(D)\leq\varpi(U_1D)\leq|\det U_1|\varpi(D).
\]
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:projection_derivative}. For a unit vector $\mathscr{U}_{2}$ let $U_1:=e^{f\mathscr{U}_{2}\mathscr{U}_{2}^T}$ and $\rho:=\langle \mathscr{U}_{2},Y\rangle$. For this rank-one expansion, change the variable to $U_1 \mathscr{M}_{4}$. At zero the derivative with respect to $f$ of $\min_{\mathscr{R}_{4}\in D}\|U_1(\mathscr{M}_{4}-\mathscr{R}_{4})\|^2$ is $2\langle \mathscr{U}_{2},\mathscr{M}_{4}-P\mathscr{M}_{4}\rangle^2$. This derivative formula follows because the minimizer is unique and varies continuously. For $|f|\leq1$ the least singular value of $U_1$ is at least $e^{-1}$. Since $D$ is bounded, the differentiated integrand is dominated by a quadratic polynomial in $\|\mathscr{M}_{4}\|$ times a decaying Gaussian. This justifies differentiation under the integral by Lemma~\ref{lem:integrals}. Define $g(f):=\log\varpi(e^{f\mathscr{U}_{2}\mathscr{U}_{2}^T}D)$.
We have
\[
 g'(0)
 =1-2\pi\E[\rho^2]
 =\mathscr{U}_{2}^T(\mathrm{Id}-2\pi\E[YY^T])\mathscr{U}_{2}=\mathscr{U}_{2}^T\E[\mathscr{J}_{2}]\mathscr{U}_{2},
\]
where the first step follows from differentiating the Jacobian $e^f$ and the exponential weight under the integral, the second step follows from the definition of $\rho$ since $\|\mathscr{U}_{2}\|=1$, and the last step follows from Lemma~\ref{lem:projection_expectation}.

At each intermediate body Lemma~\ref{lem:projection_derivative} shows that the derivative is nonnegative since $\mathscr{J}_{2}\succeq0$ and at most one since $\mathscr{J}_{2}\preceq\mathrm{Id}$. Integrating up to $\log\sigma$ for a singular value $\sigma\geq1$ shows that the new integral lies between the original integral and $\sigma$ times that integral. Orthogonal maps preserve the integral. Multiplying the upper factors in a singular value decomposition gives $|\det U_1|$.
\end{proof}

\begin{lemma}\label{lem:finite_expansion}
In the setting of Lemma~\ref{lem:projection_derivative}, let $\mathscr{U}_{2}$ be a unit vector, $U_1:=e^{f\mathscr{U}_{2}\mathscr{U}_{2}^T}$ and $\mathscr{P}:=1-e^{-2f}$. Then
\begin{equation}\label{eqn:finite_expansion_bound}
 \frac{\varpi(U_1D)}{\varpi(D)}
 \leq e^f\E[e^{-\pi \mathscr{P}\langle \mathscr{U}_{2},Y\rangle^2}].
\end{equation}
\end{lemma}
\begin{proof}
For $\mathscr{R}_{4}\in D$ let $a:=e^{2f}-1$, $\mathscr{S}_{5}:=\langle \mathscr{U}_{2},\mathscr{R}_{4}-P\mathscr{M}_{4}\rangle$ and $\rho_{\mathscr{M}_{4}}:=\langle \mathscr{U}_{2},\mathscr{M}_{4}-P\mathscr{M}_{4}\rangle$.
We have
\[
 \begin{aligned}
 \|U_1(\mathscr{M}_{4}-\mathscr{R}_{4})\|^2&=\|\mathscr{M}_{4}-\mathscr{R}_{4}\|^2+a(\rho_{\mathscr{M}_{4}}-\mathscr{S}_{5})^2\\
 &\geq\|\mathscr{M}_{4}-P\mathscr{M}_{4}\|^2+\|\mathscr{R}_{4}-P\mathscr{M}_{4}\|^2+a(\rho_{\mathscr{M}_{4}}-\mathscr{S}_{5})^2\\
 &\geq\|\mathscr{M}_{4}-P\mathscr{M}_{4}\|^2+\mathscr{S}_{5}^2+a(\rho_{\mathscr{M}_{4}}-\mathscr{S}_{5})^2\\
 &\geq\|\mathscr{M}_{4}-P\mathscr{M}_{4}\|^2+\mathscr{P}\rho_{\mathscr{M}_{4}}^2,
 \end{aligned}
\]
where the first step follows because $U_1$ scales only the component along $\mathscr{U}_{2}$ by $e^f$, the second step follows by expanding the square and using $\langle \mathscr{M}_{4}-P\mathscr{M}_{4},\mathscr{R}_{4}-P\mathscr{M}_{4}\rangle\leq0$ from nearest-point projection, the third step follows from Cauchy--Schwarz and $\|\mathscr{U}_{2}\|=1$, and the last step follows by completing the square, since $\mathscr{S}_{5}^2+a(\rho_{\mathscr{M}_{4}}-\mathscr{S}_{5})^2=(1+a)(\mathscr{S}_{5}-\mathscr{P}\rho_{\mathscr{M}_{4}})^2+\mathscr{P}\rho_{\mathscr{M}_{4}}^2$ with $\mathscr{P}=a/(1+a)$.

Minimize over $\mathscr{R}_{4}\in D$ and exponentiate after multiplying by $-\pi$. Changing variables to $U_1\mathscr{M}_{4}$ contributes $e^f$, and dividing the integral by $\varpi(D)$ gives Eq.~\eqref{eqn:finite_expansion_bound}.
\end{proof}

\subsection{Selecting a lattice block}\label{sec:block}

\begin{lemma}\label{lem:block}
Let $0<\alpha<1/C_{10}$. Let $L$ be a lattice of rank $k$ with a rational basis in rational metric coordinates. Call a subspace rational for $L$ if it is spanned by vectors of $L$. Given a rational $\mathscr{T}_{6}\geq1$, in $2^{O(k)}\operatorname{poly}(\operatorname{enc}\langle L,\mathscr{T}_{6}\rangle,\log(1/\alpha))$ bit operations one can find an $L$-rational space $W$, possibly zero, with probability at least $1-\alpha$, satisfying
\begin{equation}\label{eqn:lattice_block_bounds}
 \min_{0\ne L'\subseteq \pi_{W^\perp}(L)}\det(L')^{1/\rank(L')}\geq \mathscr{T}_{6},\qquad
 \min_{0\ne L'\subseteq (L\cap W)^*}\det(L')^{1/\rank(L')}\geq1/(\mathscr{B}_{5} \mathscr{T}_{6}).
\end{equation}
Here $\mathscr{B}_{5}:=C_{12}\mathscr{B}_{7}^2$ is absolute for the integer factor $\mathscr{B}_{7}$ of Lemma~\ref{lem:extract}, $\operatorname{enc}\langle L,\mathscr{T}_{6}\rangle$ includes the input metric and $\mathscr{T}_{6}$, and the running time is capped on all tapes. Equivalently, for each proper $(L\cap W)$-rational subspace $U$ of $W$, the lattice $\pi_{U^\perp}(L\cap W)$ has root determinant at most $\mathscr{B}_{5} \mathscr{T}_{6}$.
\end{lemma}
\begin{proof}
 Use the approximation factor $\mathscr{B}_{7}\geq1$ of Lemma~\ref{lem:extract} rounded up to an integer. Initially, let $L':=\{\mathbf 0\}$. At the start of each pass, let $W:=\operatorname{span} L'$ and perform these tests in order, skipping zero search spaces.

First apply Lemma~\ref{lem:extract} to $\pi_{W^\perp}(L)$. If it finds a lattice of root determinant at most $\mathscr{B}_{7} \mathscr{T}_{6}$, replace $L'$ by the full preimage of this lattice in $L$ and restart. Otherwise apply Lemma~\ref{lem:extract} to ${L'}^*$ in its span. If it finds a lattice of root determinant at most $1/(C_{12}\mathscr{B}_{7} \mathscr{T}_{6})$, replace $L'$ by its annihilator in $L'$ and restart. In the remaining case return $W$. All determinant comparisons can be made by taking even powers.

Preimages of primitive sublattices and annihilators are primitive. By Lemmas~\ref{lem:identities} and~\ref{lem:projection_dual}, each move increases
\[
 \rank(L')\log(2\mathscr{B}_{7} \mathscr{T}_{6})-\log\det L'
\]
by at least $\log 2$ per dimension changed. In the deletion move the removed quotient is dual to the primitive sublattice found in ${L'}^*$ by Lemma~\ref{lem:projection_dual}, so its root determinant is at least $C_{12}\mathscr{B}_{7} \mathscr{T}_{6}$. Thus the gain per deleted dimension is at least $\log(C_{12}/2)>\log 2$. More generally, let $M:=L\cap W$. As $U$ ranges over the proper $M$-rational subspaces of $W$, the duals of $\pi_{U^\perp}(M)$ are precisely the nonzero primitive sublattices of $M^*$ by Lemma~\ref{lem:projection_dual}. Saturation cannot increase determinant, which proves the equivalent quotient description in the statement. The objective is bounded above by
\[
 k\max\{0,\log(2\mathscr{B}_{7}\mathscr{T}_{6}/\bigl(\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}\bigr))\},
\]
which is polynomially bounded. Indeed, in the given metric $2^{-\operatorname{poly}(\operatorname{enc}\langle L,\mathscr{T}_{6}\rangle)}$ is a lower bound for the smallest singular value of the input basis. At termination successful calls give Eq.~\eqref{eqn:lattice_block_bounds} with $\mathscr{B}_{5}:=C_{12}\mathscr{B}_{7}^2$.

The determinant of every accepted $L'$ is at most $(2\mathscr{B}_{7}\mathscr{T}_{6})^{k}$. Let $\sigma_{\min}$ denote the smallest singular value of the initial basis map. In the original basis coordinates, each covolume is at most $\max\{1,\sigma_{\min}^{-1}\}^{k}$ times its value before the change. Thus the Hermite and minor bound of Lemma~\ref{lem:encoding} supplies polynomial-bit bases in the initial coordinates. Recompute the projected and dual data from these bases at every pass. Divide $\alpha$ among the tests using the polynomial bound on their number. Use independent randomness for each test. Check each primitive output by saturation using Lemma~\ref{lem:normal_forms} and cap all work at the accurate-run bounds.
\end{proof}

\begin{lemma}\label{lem:identities}
Let $L$ be a lattice and $W$ an $L$-rational subspace of its span. Then
\[
 \det L=\det(L\cap W)\det(\pi_{W^\perp}(L)).
\]
\end{lemma}
\begin{proof}
Extend a basis of the primitive intersection to a lattice basis by Lemma~\ref{lem:normal_forms}. Its matrix is block triangular in orthogonal coordinates adapted to $W$. The diagonal blocks give the intersection and projected bases. Taking absolute determinants gives the formula.
\end{proof}

\begin{lemma}\label{lem:projection_dual}
Let $L$ be a lattice and $W$ an $L$-rational subspace of its span. Then $(\pi_{W^\perp}(L))^*=L^*\cap W^\perp$.
\end{lemma}
\begin{proof}
The projected vectors form a lattice in $W^\perp$ by the basis construction in Lemma~\ref{lem:identities}. For $y\in W^\perp$ and $x\in L$, $\langle y,\pi_{W^\perp}x\rangle=\langle y,x\rangle$. Thus $y$ pairs integrally with $\pi_{W^\perp}(L)$ exactly when $y\in L^*$.
\end{proof}

\begin{lemma}\label{lem:intersection_dual}
Let $L$ be a lattice and $W$ an $L$-rational subspace of its span. Then $(L\cap W)^*=\pi_W(L^*)$.
\end{lemma}
\begin{proof}
Every vector of $\pi_W(L^*)$ pairs integrally with $L\cap W$. Conversely, an integral functional on $L\cap W$ extends to one on $L$ by assigning zero on the extra basis vectors in the basis extension of Lemma~\ref{lem:identities}. Its representing vector lies in $L^*$, and orthogonal projection to $W$ represents the original functional.
\end{proof}

\begin{lemma}\label{lem:sublattice_det}
Let $L$ be a lattice and $W$ an $L$-rational subspace of its span. For any sublattice $L'\subseteq L$,
\[
 \det L'\geq\det(L'\cap W)\det(\pi_{W^\perp}(L')).
\]
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:identities} to $L'$ in its span with the rational space $\operatorname{span}(L'\cap W)$. The further projection off $W$ on the remaining span is injective and contractive. Injectivity follows from rationality of both spaces in lattice coordinates, which implies $\operatorname{span}(L'\cap W)=\operatorname{span} L'\cap W$. Thus the final projection onto $W^\perp$ gives a lattice $\pi_{W^\perp}(L')$ of no larger covolume. Substitution in the determinant factorization gives the inequality.
\end{proof}

\begin{lemma}\label{lem:f_monotonicity}
For a nonzero lattice $L$, define $U:=\operatorname{span} L$, $M_0:=L^*$ and use Haar probability measure on the quotient $U/M_0$. Define, for positive semidefinite operators $\mathscr{M}$ on $U$,
\[
 v_1(L,\mathscr{M}):=\int_{U/M_0}\inf_{z\in M_0}(\mathscr{Y}_{10}-z)^T \mathscr{M}(\mathscr{Y}_{10}-z)\d \mathscr{Y}_{10},\qquad
 \mathscr{J}(L):=\max_{\mathscr{M}\succeq0,\ \tr[\mathscr{M}]=1}v_1(L,\mathscr{M}).
\]
For $1\leq j\leq7$, $v_j(L,\cdot)$ denotes the same mean squared distance functional on $U/M_0$. Then $\mathscr{J}(L')\leq \mathscr{J}(L)$ for every nonzero sublattice $L'\subseteq L$.
\end{lemma}
\begin{proof}
For fixed $\mathscr{Y}_{10}$ the integrand is an infimum of linear functions of $\mathscr{M}$, so it is concave and upper semicontinuous. On a bounded fundamental parallelepiped it lies between zero and $\|\mathscr{Y}_{10}\|^2$ for every feasible $\mathscr{M}$, by taking $z=0$ for the upper bound. Lemma~\ref{lem:integrals} gives upper semicontinuity of $v_1(L,\cdot)$. The feasible set is compact, so the maximum is attained. The form $\mathrm{Id}_U/\dim U$ gives a positive value since its integrand vanishes only at the zero coset.

Let $W:=\operatorname{span} L'$. For $z\in L^*$ and $y\in L'$, orthogonality gives $\langle \pi_{W}z,y\rangle=\langle z,y\rangle$. This is integral since $y\in L$. Thus $\pi_W(L^*)\subseteq {L'}^*$, and $\pi_{W}$ induces a continuous surjection from $U/L^*$ onto $W/{L'}^*$ that preserves Haar probability by Lemma~\ref{lem:cosets}. Extend a maximizing form $\mathscr{M}$ for $L'$ by zero on $W^\perp$ to obtain a feasible form $\widetilde {\mathscr{M}}$ for $L$. For $\mathscr{Y}_{10}\in U$, choosing $y:=\pi_{W}z$ for each $z\in L^*$ gives
\[
 \inf_{y\in {L'}^*}(\pi_{W}\mathscr{Y}_{10}-y)^T \mathscr{M}(\pi_{W}\mathscr{Y}_{10}-y)
 \leq \inf_{z\in L^*}(\mathscr{Y}_{10}-z)^T\widetilde {\mathscr{M}}(\mathscr{Y}_{10}-z).
\]
We have
\[
 \mathscr{J}(L')=v_2(L',\mathscr{M})\leq v_2(L,\widetilde {\mathscr{M}})\leq \mathscr{J}(L),
\]
where the first step follows from optimality of $\mathscr{M}$ for $L'$, the second step follows by integrating the pointwise comparison and using preservation of Haar probability under projection, and the last step follows from feasibility of $\widetilde {\mathscr{M}}$ for $L$.
\end{proof}

\begin{lemma}\label{lem:f_lower_bound}
For every nonzero lattice $L$, the quantity $\mathscr{J}(L)$ of Lemma~\ref{lem:f_monotonicity} satisfies
\[
 \mathscr{J}(L)\geq \mathscr{B}_{8}/\bigl(\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}\bigr)^2
\]
for an absolute constant $\mathscr{B}_{8}>0$.
\end{lemma}
\begin{proof}
Choose a nonzero sublattice $L'\subseteq L$ attaining the minimum in Definition~\ref{def:lattice} and let $k:=\rank(L')$. Let $V(B_2^k,{L'}^*)$ be the Euclidean Voronoi cell of ${L'}^*$ in $\operatorname{span} L'$.
We have
\[
 \operatorname{vol}_{k}(V(B_2^k,{L'}^*))=\det {L'}^*
 =\frac{1}{\det L'}=\bigl(\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}\bigr)^{-k},
\]
where the first step follows from Lemma~\ref{lem:cosets} for the Voronoi cell of ${L'}^*$, the second step follows from the reciprocal determinants of dual lattices, and the last step follows from the minimizing choice of $L'$, whose root determinant is $\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}$.

Let $B$ be the centered ball of the same volume and let $\rho$ be its radius. The sets $V(B_2^k,{L'}^*)\setminus B$ and $B\setminus V(B_2^k,{L'}^*)$ have equal volume and $\|\mathscr{Y}_{10}\|^2$ is at least $\rho^2$ on the former and at most $\rho^2$ on the latter. Thus replacing the cell by $B$ can only decrease the integral of the squared norm. For a uniform point of $B$, the probability of lying within radius $r$ is $(r/\rho)^{k}$ for $0\leq r\leq\rho$ by scaling.
We have
\[
 \begin{aligned}
 \mathscr{J}(L)&\geq \mathscr{J}(L')\geq v_2(L',\mathrm{Id}/k)\\
 &=\frac{\int_{V(B_2^k,{L'}^*)}\|\mathscr{Y}_{10}\|^2\d \mathscr{Y}_{10}}{k\operatorname{vol}_{k}(V(B_2^k,{L'}^*))}
 \geq\frac{\int_B\|\mathscr{Y}_{10}\|^2\d \mathscr{Y}_{10}}{k\operatorname{vol}_{k}(B)}
 =\frac{\rho^2}{k+2},
 \end{aligned}
\]
where the first step follows from Lemma~\ref{lem:f_monotonicity} since $L'\subseteq L$, the second step follows from feasibility of $\mathrm{Id}/k$, the third step follows from Lemma~\ref{lem:cosets} since the closest residual is uniform on $V(B_2^k,{L'}^*)$, the fourth step follows by comparing the Voronoi cell with the ball of equal volume, and the last step follows by integrating $r^2$ against the radial density $kr^{k-1}/\rho^{k}$ on $[0,\rho]$ and dividing by $k$.

To bound $\rho$ from below, we compare the volume of $B_2^k$ with the integral of $\exp(-k\|\mathscr{Y}_{10}\|^2/C_{10})$ over $\mathbb R^k$.
We have
\[
 \begin{aligned}
 e^{-k/C_{10}}\operatorname{vol}_{k}(B_2^{k})
 &\leq\int_{B_2^{k}}e^{-k\|\mathscr{Y}_{10}\|^2/C_{10}}\d \mathscr{Y}_{10}
 \leq\int_{\mathbb R^{k}}e^{-k\|\mathscr{Y}_{10}\|^2/C_{10}}\d \mathscr{Y}_{10}\\
 &=(\int_{\mathbb R}e^{-kt^2/C_{10}}\d t)^{k}
 =(2\pi/k)^{k/C_{10}},
 \end{aligned}
\]
where the first step follows from $\|\mathscr{Y}_{10}\|\leq1$ on the unit ball, the second step follows from nonnegativity of the integrand, the third step follows from Tonelli's theorem for the product of the coordinate factors, and the last step follows from the one-dimensional Gaussian integral with $C_{10}=2$.

Substituting this volume bound into $\rho^{k}\operatorname{vol}_{k}(B_2^{k})=\bigl(\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}\bigr)^{-k}$ gives
\[
 \rho^2\geq k/(C_{10}\pi e\bigl(\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}\bigr)^2).
\]
The claim follows from $k/(k+2)\geq1/3$.
\end{proof}

\begin{lemma}\label{lem:range}
Let $L$ be a nonzero lattice and let $\mathscr{M}$ be any maximizer in the definition of $\mathscr{J}(L)$ in Lemma~\ref{lem:f_monotonicity}. Then $E:=\mathscr{M}(\operatorname{span} L)$ is $L$-rational.
\end{lemma}
\begin{proof}
Let $\mathscr{S}_{6}:=\mathscr{M}^{1/C_{10}}$ and $G:=\overline{\mathscr{S}_{6}L^*}$ in $E$. Since $\mathscr{S}_{6}(\operatorname{span} L)=E$, the integrand defining $v_3(L,\mathscr{M})$ is $d(G,\mathscr{S}_{6}\mathscr{Y}_{10})^2$. Suppose that $G$ is nondiscrete. Choose nonzero $g_j\in G$ tending to zero and pass to a subsequence with $g_j/\|g_j\|\to v$ for a unit vector $v\in E$. For each $t\in\mathbb R$, let $m_j$ be a nearest integer to $t/\|g_j\|$. Since $|m_j\|g_j\|-t|\leq\|g_j\|/2$, the scalars $m_j\|g_j\|$ tend to $t$. Multiplying by $g_j/\|g_j\|$ gives $m_jg_j\to tv$. Each $m_jg_j$ lies in the closed subgroup $G$, so $\mathbb Rv\subseteq G$.

Let $\mathscr{M}':=\mathscr{S}_{6}\pi_{v^\perp}\mathscr{S}_{6}$. 
We have
\[
 \inf_{z\in L^*}\|\pi_{v^\perp}\mathscr{S}_{6}(\mathscr{Y}_{10}-z)\|^2
 =\inf_{g\in G}\|\pi_{v^\perp}(\mathscr{S}_{6}\mathscr{Y}_{10}-g)\|^2
 =d(G,\mathscr{S}_{6}\mathscr{Y}_{10})^2,
\]
where the first step follows from continuity of the projected norm and density of $\mathscr{S}_{6}L^*$ in $G$, and the last step follows from $G+\mathbb R v=G$. Projection cannot increase distance, and each $g\in G$ can be translated along $v$ to match the $v$ component of $\mathscr{S}_{6}\mathscr{Y}_{10}$ without changing $\pi_{v^\perp}g$.

Integration gives $v_3(L,\mathscr{M}')=\mathscr{J}(L)$. This value is positive by Lemma~\ref{lem:f_lower_bound}, whereas the zero form gives value zero. Hence $\mathscr{M}'$ is nonzero. For every $x$ its quadratic form is $\|\pi_{v^\perp}\mathscr{S}_{6}x\|^2$, so $\mathscr{M}'$ is positive semidefinite. Since $v$ is a unit vector, $\pi_{v^\perp}=\mathrm{Id}-vv^T$. Multiplying on both sides by the symmetric square root $\mathscr{S}_{6}$ gives
\[
 \mathscr{M}'=\mathscr{M}-(\mathscr{S}_{6}v)(\mathscr{S}_{6}v)^T.
\]
We have
\[
 0<\tr[\mathscr{M}']=\tr[\mathscr{M}]-\tr[(\mathscr{S}_{6}v)(\mathscr{S}_{6}v)^T]=1-\|\mathscr{S}_{6}v\|^2<1,
\]
where the first step follows from the positive eigenvalue of the nonzero positive semidefinite form, the second step follows by linearity of the trace in this rank-one subtraction, the third step follows from the trace of a rank-one matrix since $\tr[\mathscr{M}]=1$, and the last step follows from invertibility of $\mathscr{S}_{6}$ on $E$ since $v\ne0$.

The feasible form $\mathscr{M}'/\tr[\mathscr{M}']$ has value $\mathscr{J}(L)/\tr[\mathscr{M}']>\mathscr{J}(L)$ by homogeneity, a contradiction.

Consequently $G$ is discrete, so $\mathscr{S}_{6}L^*=G$. It spans $E$, and applying the inverse of $\mathscr{S}_{6}$ on $E$ shows that $\pi_E(L^*)$ is a full lattice in $E$. For $y\in E$ and $z\in L^*$ we have $\langle y,\pi_Ez\rangle=\langle y,z\rangle$. We have
\[
 (\pi_E(L^*))^*=(L^*)^*\cap E=L\cap E,
\]
where the first step follows from the pairing identity, which tests integrality against every $z\in L^*$, and the last step follows from lattice biduality. This dual lattice spans $E$, proving rationality.
\end{proof}

\begin{lemma}\label{lem:range_value}
Let $L$ be a nonzero lattice and let $\mathscr{M}$ be any maximizer for $\mathscr{J}(L)$ in Lemma~\ref{lem:f_monotonicity}. For $E:=\mathscr{M}(U)$ we have
\[
 v_3(L\cap E,\mathscr{M}|_E)=\mathscr{J}(L\cap E)=\mathscr{J}(L).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:range}, $E$ is $L$-rational. Thus $L':=L\cap E$ spans $E$ and ${L'}^*=\pi_E(L^*)$ by Lemma~\ref{lem:intersection_dual}. By the spectral decomposition, $\mathscr{M}|_E$ is positive definite of trace one and $\mathscr{M}$ vanishes on $E^\perp$. Thus
\[
 \inf_{z\in L^*}(\mathscr{Y}_{10}-z)^T \mathscr{M}(\mathscr{Y}_{10}-z)
 =\inf_{y\in {L'}^*}(\pi_E\mathscr{Y}_{10}-y)^T (\mathscr{M}|_E)(\pi_E\mathscr{Y}_{10}-y).
\]
By Lemma~\ref{lem:cosets}, projection onto $E$ preserves Haar probability.
We have
\[
 \mathscr{J}(L)=v_4(L,\mathscr{M})=v_4(L',\mathscr{M}|_E)\leq \mathscr{J}(L')\leq \mathscr{J}(L),
\]
where the first step follows from optimality of $\mathscr{M}$, the second step follows by integrating the preceding equality of infima under the projected Haar law, the third step follows from feasibility of $\mathscr{M}|_E$ for $L'$, and the last step follows from Lemma~\ref{lem:f_monotonicity} since $L'\subseteq L$.
\end{proof}

\begin{lemma}\label{lem:range_determinant}
Let $L$ be a nonzero lattice and let $\mathscr{M}$ be any maximizer for $\mathscr{J}(L)$ in Lemma~\ref{lem:f_monotonicity}. Let $E:=\mathscr{M}(\operatorname{span} L)$. Then for an absolute constant $\mathscr{B}_{9}>0$,
\begin{equation}\label{eqn:range_determinant_bound}
 \det(L\cap E)^{1/\dim E}\leq \mathscr{B}_{9}/\sqrt{\mathscr{J}(L)}.
\end{equation}
\end{lemma}
\begin{proof}
Let $L':=L\cap E$, $k:=\dim E$ and $H:=\mathscr{M}|_E$. By Lemmas~\ref{lem:range} and~\ref{lem:range_value}, $L'$ spans $E$ and $H$ is a positive definite maximizer for $\mathscr{J}(L')=\mathscr{J}(L)$. Let $B:=V(E(H),{L'}^*)$ be the Voronoi cell of zero for ${L'}^*$ in the metric $H$, in the original Euclidean coordinates on $E$. The cell is a centrally symmetric convex body. By Lemma~\ref{lem:cosets}, the closest residual $X$ of a uniform coset modulo ${L'}^*$ is uniform on $B$. In particular $\E[X]=0$.

Fix a symmetric operator $W$ on $E$ with $\tr[W]=0$ and define $g(t):=v_4(L',H+tW)$. For sufficiently small $|t|$, the form $H+tW$ has trace one and lies between $H/C_{10}$ and $2H$. On a bounded fundamental parallelepiped, comparison with the candidate $z=0$ therefore restricts all minimizers to a fixed finite subset of ${L'}^*$. For almost every representative $\mathscr{Y}_{10}$ the minimizer at $t=0$ is unique, since ties between distinct candidates lie on affine hyperplanes. At such an $\mathscr{Y}_{10}$ the minimizer is locally constant in $t$, so the derivative of the minimum is $X^T W X$ for the corresponding residual $X$. The difference quotients are uniformly bounded by the largest absolute slope of the finitely many affine functions of $t$ on this bounded set. 
We have
\[
 0=g'(0)=\E[X^T W X]=\tr[W\operatorname{cov}(X)],
\]
where the first step follows from optimality at the interior point $t=0$ of the feasible interval, the second step follows by passing the derivative through the integral using the uniform bound and Lemma~\ref{lem:integrals}, and the last step follows from $X^T W X=\tr[WXX^T]$ and $\E[X]=0$.

Since this holds for every symmetric matrix $W$ with $\tr[W]=0$, the covariance is a scalar multiple of $\mathrm{Id}_E$. Its scalar equals $\tr[H\operatorname{cov}(X)]$ since $\tr[H]=1$. This trace is $v_5(L',H)$ by the residual formula, and Lemma~\ref{lem:range_value} gives $v_5(L',H)=\mathscr{J}(L)$.
We have
\[
 \sqrt{\mathscr{J}(L)}\leq \mathscr{B}_{9}\operatorname{vol}_{k}(B)^{1/k}
 =\mathscr{B}_{9}(\det {L'}^*)^{1/k}=\mathscr{B}_{9}/(\det L')^{1/k},
\]
where the first step follows from Lemma~\ref{lem:mls} for $\pi_B$ with covariance $\mathscr{J}(L)\mathrm{Id}_E$, the second step follows from Lemma~\ref{lem:cosets} since $B$ is a fundamental region of ${L'}^*$, and the last step follows from $\det {L'}^*=1/\det L'$. This proves Eq.~\eqref{eqn:range_determinant_bound}.
\end{proof}

\begin{lemma}\label{lem:estimate}
For a nonzero rational lattice $L$ of rank $k$, $0<\epsilon,\alpha<1/C_{10}$, a relative $\epsilon$ estimate of $\mathscr{J}(L)$ is available with probability at least $1-\alpha$ in $2^{O(k)}\operatorname{poly}(\operatorname{enc}\langle L\rangle,1/\epsilon,\log(1/\alpha))$ bit operations.
\end{lemma}
\begin{proof}
Use the notation of Lemma~\ref{lem:f_monotonicity}. Let $\mathscr{S}_{7}:=\mathscr{E}_{3}\epsilon$ for small absolute $\mathscr{E}_{3}>0$. For $0<\mathscr{S}_{7}<1$, use the forms $\mathscr{M}=(1-\mathscr{S}_{7})A+\mathscr{S}_{7}\mathrm{Id}/k$ with $A\succeq0$ and $\tr[A]=1$. These are exactly the forms of trace one satisfying $\mathscr{M}\succeq \mathscr{S}_{7}\mathrm{Id}/k$. Mixing an optimum with $\mathrm{Id}/k$ in proportion $\mathscr{S}_{7}$ retains a fraction $1-\mathscr{S}_{7}$ by concavity. Let $E$ be the unit ellipsoid of $\mathscr{M}$. Let $d_E(M_0,\mathscr{Y}_{10})$ be the distance from $\mathscr{Y}_{10}$ to $M_0$ in this metric and let $\mu(E,M_0)$ be its supremum over $\mathscr{Y}_{10}$. Let $Y$ be uniform on $U/M_0$. Fix $\mathscr{Y}_{10}\in U$.
We have
\begin{align*}
 d_E(M_0,\mathscr{Y}_{10})&\leq\E[d_E(M_0,Y)]+\E[d_E(M_0,\mathscr{Y}_{10}-Y)]\\
 &=2\E[d_E(M_0,Y)]
 \leq2\sqrt{\E[d_E(M_0,Y)^2]}=2\sqrt{v_5(L,\mathscr{M})},
\end{align*}
where the first step follows by averaging the triangle inequality on the quotient, the second step follows because translation and inversion preserve Haar probability, so $\mathscr{Y}_{10}-Y$ has the same law as $Y$, the third step follows from Cauchy--Schwarz applied to $d_E(M_0,Y)$ and the constant one, and the last step follows from the integral defining $v_6(L,\cdot)$ in Lemma~\ref{lem:f_monotonicity}.

Taking the supremum over $\mathscr{Y}_{10}$ gives $\mu(E,M_0)\leq2\sqrt{v_6(L,\mathscr{M})}$.

Choose a power of two $\mathscr{M}_{5}$ between $20/\mathscr{S}_{7}$ and $40/\mathscr{S}_{7}$. Sample uniformly from
\[
 (M_0/\mathscr{M}_{5})/M_0
\]
by independent uniform coefficients modulo $\mathscr{M}_{5}$. For each fixed $\mathscr{M}$ a uniform continuous point rounded to the closest grid coset has this law by translation invariance and the null tie sets in Lemma~\ref{lem:cosets}, with error at most $\mu(E,M_0)/\mathscr{M}_{5}$. Thus the root mean square distance changes by at most $2\sqrt{v_6(L,\mathscr{M})}/\mathscr{M}_{5}$. The squared distances lie in $[0,4v_7(L,\mathscr{M})]$. Lemma~\ref{lem:hoeffding} with interval length $4v_7(L,\mathscr{M})$ gives relative error $O(\mathscr{S}_{7})$ simultaneously for all such forms using
\[
 O(\mathscr{S}_{7}^{-2}(k^2\log(k/\mathscr{S}_{7})+\log(1/\alpha)))
\]
samples. Indeed, take a net of these forms with operator norm mesh $\mathscr{S}_{7}^2/(C_{12}k)$ and cardinality at most $(Ck/\mathscr{S}_{7}^2)^{O(k^2)}$, by packing. Nearby forms compare within a factor $1\pm \mathscr{S}_{7}$ in the semidefinite order, as do both empirical and true values. The net only enters the probability estimate.

Apply Lemma~\ref{lem:gls}(b) to the superlevel sets of the sample average $\widehat{\mathscr{J}}$ in the affine space of symmetric operators of trace one. First check the domain constraints. At an admissible rational query $\mathscr{M}$, apply Lemma~\ref{lem:cvp} to $M_0$ in the metric $\mathscr{M}$ with the sample points as targets. Let $z_i$ be the residual for the $i$th sample. Let $H$ be the average of $z_i z_i^T$ over the samples. The average cost of these fixed residuals at a form $A$ is $\langle H,A\rangle$. This linear function equals $\widehat{\mathscr{J}}(\mathscr{M})$ at $\mathscr{M}$ and bounds $\widehat{\mathscr{J}}(A)$ from above at every other form, since minimizing over the lattice can only lower each cost. Thus the convex function $-\widehat{\mathscr{J}}$ has subgradient $-H$ at $\mathscr{M}$. Suppose $\widehat{\mathscr{J}}(\mathscr{M})<\lambda$ and let $\mathscr{M}'$ be any form at level at least $\lambda$.
We have
\[
 \langle H,\mathscr{M}'-\mathscr{M}\rangle\geq\widehat{\mathscr{J}}(\mathscr{M}')-\widehat{\mathscr{J}}(\mathscr{M})\geq\lambda-\widehat{\mathscr{J}}(\mathscr{M})>0,
\]
where the first step follows from the subgradient inequality for $-\widehat{\mathscr{J}}$ at $\mathscr{M}$ after rearranging, the second step follows from $\widehat{\mathscr{J}}(\mathscr{M}')\geq\lambda$, and the last step follows from the failed level test at $\mathscr{M}$. Thus $H$ gives the required separation.

Since $M_0$ has rank $k$, each sample costs $2^{O(k)}$ times a factor polynomial in the input encoding length. In basis coordinates with Gram matrix $G_0$, work in the affine hyperplane of symmetric matrices $\mathscr{M}_0$ satisfying $\tr[G_0^{-1}\mathscr{M}_0]=1$. Symmetric elimination gives exact separation for the constraint $\mathscr{M}_0\succeq \mathscr{S}_{7}G_0/k$. In this hyperplane a Frobenius ball of radius $(1-\mathscr{S}_{7})\mathscr{E}_{4}(G_0)/(C_{10}k)$ about $G_0/k$ is admissible. All forms have norm at most $\tr[G_0]$. Rational lower and upper bounds for these radii have polynomial bit length. The residuals have lengths at most $\sqrt{k/\mathscr{S}_{7}}$ times the diameter of the input dual fundamental parallelepiped by comparison with its representatives. The residual coefficients and the entries of the subgradient $-H$ have polynomial bit length.

For clarity let $\mathscr{Y}_{11}:=\widehat{\mathscr{J}}(\mathrm{Id}/k)$. A zero value signals failure. Otherwise $\mathscr{Y}_{11}$ is rational of polynomial encoding length, and the maximum is between $\mathscr{Y}_{11}$ and $k\mathscr{Y}_{11}$ by form comparison. Additive error $\mathscr{S}_{7}\mathscr{Y}_{11}$ suffices. The image of the regularized domain under contraction toward a maximizer by factor $\mathscr{S}_{7}/(C_{12}k)$ lies within $\mathscr{S}_{7}\mathscr{Y}_{11}/C_{12}$ of the maximum by concavity. Use $\mathscr{S}_{7}/(C_{12}k)$ times the rational lower bound on the domain's inner radius as the target radius. A certificate excluding such a ball at level $\lambda$ therefore implies that the maximum is less than $\lambda+\mathscr{S}_{7}\mathscr{Y}_{11}/C_{12}$. Bisect $[\mathscr{Y}_{11},k\mathscr{Y}_{11}]$ at $\lambda$. On receiving a feasible form, raise the lower endpoint to $\lambda$ and retain this form. On receiving a certificate, lower the upper endpoint to $\lambda$. The maximum stays at most $\mathscr{S}_{7}\mathscr{Y}_{11}/C_{12}$ above the upper endpoint, so at width $\mathscr{S}_{7}\mathscr{Y}_{11}/C_{10}$ or less the retained form is within $\mathscr{S}_{7}\mathscr{Y}_{11}$ of the maximum. For $k=1$ evaluate the only form. Reducing $\mathscr{E}_{3}$ absorbs all relative errors. All sampling and optimization costs can be capped at the bounds above.
\end{proof}

\begin{lemma}\label{lem:extract}
For a nonzero lattice $L$ as in Lemma~\ref{lem:block}, a randomized algorithm returns a primitive nonzero $L'\subseteq L$ with $(\det L')^{1/\rank(L')}\leq \mathscr{B}_{7}\min_{0\ne L''\subseteq L}\det(L'')^{1/\rank(L'')}$ for an absolute constant $\mathscr{B}_{7}$, within the same time and error bounds.
\end{lemma}
\begin{proof}
Choose a common denominator for the entries of the Gram matrix. Multiplying each basis vector by this integer gives a lattice $L_0$ whose Gram matrix is integral. All positive-rank sublattices have integral squared determinant at least one. Set $\mathscr{J}_0:=\mathscr{J}(L_0)$. We seek a nonzero sublattice of $L_0$ whose root determinant is at most $\mathscr{B}_{9}\sqrt{2/\mathscr{J}_0}$, with $\mathscr{B}_{9}$ as in Eq.~\eqref{eqn:range_determinant_bound}. By Lemma~\ref{lem:f_lower_bound}, this threshold is at most $\mathscr{B}_{9}\sqrt{2/\mathscr{B}_{8}}\min_{0\ne L''\subseteq L_0}\det(L'')^{1/\rank(L'')}$. Add one to the largest norm among the scaled basis vectors, multiply by a sufficiently large absolute constant and take the ceiling. Since each scaled basis vector spans a rank-one sublattice, the resulting integer $\mathscr{B}_{10}$ bounds the threshold from above. Choose the absolute integer $\mathscr{A}_{1}$ large enough, independently of the lattice and its rank. Then every sublattice of rank $k_1\geq1$ whose root determinant meets this threshold contains $k_1$ independent vectors of lengths at most $\mathscr{B}_{11}:=(\mathscr{A}_{1}k\mathscr{B}_{10})^{k}$. Indeed, for any such sublattice $M$ the successive minima $\lambda_i(B_2^{k_1},M)$ are at least one and their product is at most $2^{k_1} \mathscr{B}_{10}^{k_1}/\operatorname{vol}_{k_1}(B_2^{k_1})$ by Lemma~\ref{lem:minima_product}.

Define
\[
 \mathscr{V}_{6}:=(2^{k+2}\mathscr{B}_{11})^{k},\qquad
 J_0:=k(2+\lceil\log_2 \mathscr{V}_{6}\rceil),\qquad
 \epsilon:=1/(2C_{21}(J_0+1)).
\]
Initially, let $U:=\operatorname{span} L_0$. While $U\ne\{\mathbf 0\}$, save the intersection $L_0\cap U$ and initialize $L_2:=L_0\cap U$. While $\det L_2\leq \mathscr{V}_{6}$, estimate $\mathscr{J}$ by Lemma~\ref{lem:estimate} to relative accuracy $\epsilon$ on each sublattice of $L_2$ of index two. To enumerate these sublattices, lift the kernel of each nonzero binary linear form on $L_2/2L_2$ to $L_2$. Replace $L_2$ by the candidate with largest estimate. After the loop compute a size-reduced LLL basis of $L_2$ with reduction parameter $3/4$ by Lemma~\ref{lem:lll}. Find the largest index whose Gram--Schmidt length does not exceed $\mathscr{B}_{11}$. Set $U$ equal to the span of the basis vectors through that index. Set $U$ to zero if no index qualifies. Among the saved intersections, select one with least root determinant. Reverse the initial scaling and return the resulting lattice.

Each inner step doubles the determinant. Let $s_{k_1}$ be the last Gram--Schmidt length at a prefix step of rank $k_1$. We have
\[
 s_{k_1}\geq2^{-(k_1-1)/C_{10}}(\det L_2)^{1/k_1}>\mathscr{B}_{11},
\]
where the first step follows because every length is at most $2^{(k_1-1)/C_{10}}s_{k_1}$ by Lemma~\ref{lem:lll} and their product is $\det L_2$, and the last step follows from $\det L_2>\mathscr{V}_{6}$, $k_1\leq k$ and the choice of $\mathscr{V}_{6}$. Thus the dimension drops strictly. All vectors of length at most $\mathscr{B}_{11}$ belong to the retained span by their last nonzero basis coefficient. The algorithm performs at most $J_0$ index-two steps in total.

Assume accurate estimates. Suppose that every saved intersection has root determinant greater than $\mathscr{B}_{9}\sqrt{2/\mathscr{J}_0}$ and $\mathscr{J}(L_2)\geq \mathscr{J}_0/C_{10}$. Let $E$ be the range of a maximizer for $\mathscr{J}(L_2)$ and let $L':=L_2\cap E$. Lemma~\ref{lem:range} shows that $L'$ is a nonzero primitive sublattice spanning $E$.
We have
\[
 (\det L')^{1/\rank(L')}\leq \mathscr{B}_{9}/\sqrt{\mathscr{J}(L_2)}\leq\mathscr{B}_{9}\sqrt{2/\mathscr{J}_0},
\]
where the first step follows from Lemma~\ref{lem:range_determinant} for the maximizing form on $L_2$, and the last step follows from $\mathscr{J}(L_2)\geq \mathscr{J}_0/C_{10}$ by taking inverse square roots.

If $E$ were the whole span of $L_2$, this bound would apply to $L_2$ and hence to the intersection $L_0\cap U$ saved at the start of the iteration, a contradiction. Thus $E$ is proper. Extend a basis of $L'$ to a basis of $L_2$ by Lemma~\ref{lem:normal_forms}. Taking one of the added coordinates modulo two gives an index-two kernel $J$ containing $L'$.
We have
\[
 \mathscr{J}(L_2)=\mathscr{J}(L')\leq \mathscr{J}(J)\leq \mathscr{J}(L_2),
\]
where the first step follows from Lemma~\ref{lem:range_value}, the second step follows from Lemma~\ref{lem:f_monotonicity} applied to $L'\subseteq J$, and the last step follows from the same lemma applied to $J\subseteq L_2$.

Let $J_*$ be the chosen kernel and let $\widehat{\mathscr{J}}$ denote the estimate from Lemma~\ref{lem:estimate}.
We have
\[
 (1+\epsilon)\mathscr{J}(J_*)\geq\widehat{\mathscr{J}}(J_*)\geq\widehat{\mathscr{J}}(J)\geq(1-\epsilon)\mathscr{J}(J)=(1-\epsilon)\mathscr{J}(L_2),
\]
where the first step follows from the upper error bound for $J_*$, the second step follows from the choice of the largest estimate, the third step follows from the lower error bound for $J$, and the last step follows from $\mathscr{J}(J)=\mathscr{J}(L_2)$ proved above.

Dividing by $1+\epsilon$ gives the retained fraction at a kernel step. At a prefix step the short independent vectors of $L'$ span $E$, so the next saved intersection contains $L'$ and retains at least $\mathscr{J}(L')$ by Lemma~\ref{lem:f_monotonicity}. Thus after $j$ kernel steps the retained fraction is at least $((1-\epsilon)/(1+\epsilon))^j$. Since the base lies in $(0,1)$, the power is smallest at $j=J_0$ among $j\leq J_0$.
We have
\[
 (\frac{1-\epsilon}{1+\epsilon})^{J_0}
 =(1-\frac{2\epsilon}{1+\epsilon})^{J_0}
 \geq(1-2\epsilon)^{J_0}\geq1-2J_0\epsilon>1/C_{10},
\]
where the first step follows from simple algebra, the second step follows from $1+\epsilon>1$ since $1-2\epsilon>0$, the third step follows from Bernoulli's inequality, and the last step follows from $\epsilon=1/(2C_{21}(J_0+1))$, which gives $2J_0\epsilon<1/5$.

Since at most $J_0$ steps incur a loss, the lower bound $\mathscr{J}_0/C_{10}$ persists by induction. If every saved intersection had root determinant above the threshold, the last prefix would contain a nonzero optimizing range, a contradiction. The bound $\mathscr{B}_{9}\sqrt{2/\mathscr{B}_{8}}\min_{0\ne L''\subseteq L_0}\det(L'')^{1/\rank(L'')}$ from Lemma~\ref{lem:f_lower_bound} gives the desired absolute approximation after undoing the scaling.

For bit bounds, the retained basis vectors have lengths at most $2^{O(k)}\mathscr{B}_{11}$ by size reduction and the successive Gram--Schmidt inequalities. Compute $L_0\cap U$ in the original basis by Lemma~\ref{lem:normal_forms}. Throughout the iteration the index of $L_2$ in $L_0\cap U$ is at most $2\mathscr{V}_{6}$ and a Hermite basis relative to this intersection has entries bounded by the index. These estimates give uniform polynomial bit bounds. There are fewer than $2^{k}(J_0+1)$ estimates. Use error at most $\alpha/(2^{k}(J_0+1))$ in each and add the conditional probabilities. Multiplying the two exponential factors gives $2^{O(k)}$.
\end{proof}

\subsection{Minkowski sums with equal weights and minimization over bases}\label{sec:rank}

\begin{lemma}\label{lem:average}
Let $L$ have full rank in $\mathbb R^{n}$, $n\geq1$, and $\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}\geq1$. For $i=1,\ldots,l$ let $K_{i}$ be convex bodies and $\mathscr{H}_{i}$ nonnegative Lipschitz functions supported on $K_{i}$ with $\int \mathscr{H}_{i}^2=1$. We use Minkowski addition for sets as in Definition~\ref{def:covering}. Define $c_*:=\sqrt{2e/\pi}$. If
\[
 \frac{1}{l}\sum_{i=1}^l\int_{\mathbb R^{n}}T_x(\mathscr{H}_{i})^T T_x(\mathscr{H}_{i}) \d x\preceq\mathrm{Id},
 \qquad\text{then}\qquad L+\frac{c_*}{l}\sum_{i=1}^l K_{i}=\mathbb R^{n}.
\]
\end{lemma}
\begin{proof}
Fix $s:=\mathscr{S}_{8}>c_*$ and a basis of $L$. We use the shift estimate of Lemma~\ref{lem:minima} on Cartesian powers to retain the full volume factor in Lemma~\ref{lem:growth}. On the complex torus $(\mathbb C^*)^{n}$ let $\mathscr{Y}_{12}^{\mathscr{V}_{7}}$ denote the Laurent monomial whose exponents are the integral coordinates of $\mathscr{V}_{7}\in L$ in this basis. We index the exponents of Laurent polynomials by this frequency lattice $L$. For finite $\mathscr{J}_{3}\subset L$, define $\mathscr{S}_{9}(\mathscr{J}_{3}):=\operatorname{span}_{\mathbb C}\{\mathscr{Y}_{12}^{\mathscr{V}_{7}}:\mathscr{V}_{7}\in \mathscr{J}_{3}\}$.

A test $\nu$ uses a holomorphic map $\phi$ of a polydisk about zero in $\mathbb C^{n}$ into the torus and weights $\mathscr{W}_{4}\in\mathbb R_+^{n}$. We require a uniform bound, depending only on $\phi$, on the number of points in each fiber where $D\phi$ has full rank. Require the complex Jacobian determinant $\det_{\mathbb C}D\phi$ to be $\mathscr{Z}_{3}^\kappa$ times a nowhere zero holomorphic function for some $\kappa\in\mathbb Z_{\geq0}^{n}$. Define
\begin{align*}
 \mathscr{C}_{2}(\nu)&:=\sum_j(1+\kappa_j)(\mathscr{W}_{4})_j,\\
 \nu(\mathscr{G}_{1})&:=\min\{\langle\mathscr{W}_{4},\mathscr{X}_{1}\rangle:[\mathscr{Z}_{3}^{\mathscr{X}_{1}}](\mathscr{G}_{1}\circ\phi)\ne0\},\\
 \nu(0)&:=+\infty ,
\end{align*}
where the brackets take a Taylor coefficient. Set $(\mathscr{Z}_{3})_j=0$ whenever $(\mathscr{W}_{4})_j>0$. The coordinates of weight zero may vary on this coordinate face. The dimension of the test is the maximum rank of $\phi$ restricted to the face. A zero-cost test has dimension $n$. Nonzero Laurent polynomials have nonzero pullback since $\phi$ has regular points. Only finitely many choices of exponents on the variables of strictly positive weight satisfy a given weight bound, so the minimum exists. At minimum weight the terms form a polynomial in the variables of positive weight. Its coefficients depend holomorphically on the remaining variables. Thus orders add under multiplication. For a sum, the smallest summand order is a lower bound. Characters have order zero.

For each sufficiently large integer $\mathscr{N}$, define
\[
 \mathscr{S}_{i}:=\{\mathscr{V}_{7}\in L:\mathscr{H}_{i}(\mathscr{V}_{7}/\mathscr{N})>0\},\qquad
 \pi_{i\mathscr{V}_{7}}:=\frac{\mathscr{H}_{i}(\mathscr{V}_{7}/\mathscr{N})^2}{\sum_{v\in L}\mathscr{H}_{i}(v/\mathscr{N})^2}.
\]
Each $\mathscr{S}_{i}$ is finite by compactness and nonempty for large $\mathscr N$ since the corresponding squared function has integral one and its lattice Riemann sums converge. Extend every array by zero off its support. For a fixed test $\nu$, define $r_\nu$ by minimizing over bases of the character space $\mathscr{S}_{9}(\mathscr{J}_{3})$ as follows.
\[
 r_\nu(\mathscr{J}_{3}):=\min_{\mathscr{A}\text{ basis of }\mathscr{S}_{9}(\mathscr{J}_{3})}
           \sum_{\mathscr{G}_{1}\in\mathscr{A}}e^{-\mathscr{S}_{8}\nu(\mathscr{G}_{1})/\mathscr{N}}.
\]
For a finitely supported family $\mathscr{T}=(\mathscr{T}_v)_{v\in L}$ with $\mathscr{T}_v\geq0$, define
\[
 (\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}):=\{\mathscr{V}_{7}:\mathscr{T}_{\mathscr{V}_{7}}\geq \mathscr{T}_{9}\}\quad(\mathscr{T}_{9}>0),\qquad
 (\mathscr{J}_{4})_\nu(\mathscr{T}):=\int_0^\infty r_\nu((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}))\d \mathscr{T}_{9}.
\]
Minimize over a common test and arrays $\mathscr{T}_{i}$ positive precisely on $\mathscr{S}_{i}$ the quantity
\begin{equation}\label{eqn:test_array_objective}
 \mathscr{C}_{2}(\nu)+\frac{1}{l}\sum_{i=1}^l\left(\log (\mathscr{J}_{4})_\nu(\mathscr{T}_{i})-\sum_{\mathscr{V}_{7}\in \mathscr{S}_{i}}\pi_{i\mathscr{V}_{7}}\log \mathscr{T}_{i\mathscr{V}_{7}}\right).
\end{equation}
Lemmas~\ref{lem:rank} and~\ref{lem:compact} give attainment. Suppose that for arbitrarily large $\mathscr N$ a test of positive dimension and a choice of arrays attain the minimum in Eq.~\eqref{eqn:test_array_objective}. Pass to a sequence with fixed test dimension $r>0$. Fix a positive integer $p$ independently of $\mathscr N$ and define $D:=pr$. We use the product lattice $L^p$ in dimension $pn$. For $\eta=(j_1,\ldots,j_p)\in\{1,\ldots,l\}^p$ take
\[
 K_\eta:=\prod_{i=1}^p K_{j_i},\qquad
 H_\eta(\mathbf x_1,\ldots,\mathbf x_p):=\prod_{i=1}^p\mathscr H_{j_i}(\mathbf x_i).
\]
We verify the lattice and energy conditions in this dimension.

Project a sublattice $S$ of $(L^*)^p$ to the first block. Its image $S_1$ is discrete in $L^*$, and the kernel $S_0$ lies in the remaining blocks. A basis of $S_0$ and lifts of a basis of $S_1$ form a basis of $S$. Projecting the lifts orthogonally off the span of $S_0$ gives volume $\det S/\det S_0$. Their further projection to the first block gives volume $\det S_1$ and cannot increase volume. Thus $\det S\geq\det S_0\det S_1\geq1$ by induction on $p$, with determinant one in rank zero. Since $(L^p)^*=(L^*)^p$, the required minimum root determinant bound follows.

Each $H_\eta$ is Lipschitz by boundedness of the factors, has support in $K_\eta$ and has squared integral one by Fubini's theorem. Its gradient energy has diagonal blocks given by the energies of its factors. All mixed blocks vanish since $\int\mathscr H_j(x)T_x(\mathscr H_j)^T\d x=\mathbf 0$, by integrating the partial derivatives of the compactly supported Lipschitz function $\mathscr H_j^2/2$ on coordinate lines. Averaging over all ordered $\eta$ therefore gives energy bounded by $\mathrm{Id}_{pn}$, including in directions that mix blocks.

Lemma~\ref{lem:initial_moment} supplies product tests of dimension $D$ and arrays satisfying the balance identity and the first moment bound. These are the only consequences of minimality required for Lemmas~\ref{lem:upper} and~\ref{lem:growth}. Apply Lemma~\ref{lem:restrict} to the product tests. The resulting count involves a single ball in $D$ dimensions. For its subsequence and projection, compare the two bounds on the loss, first taking limits in $\mathscr N$ and then in the shift size. For every $\epsilon>0$, we have
\[
 Ds\frac{(D!\mathscr W_D)^{1/D}}{D+1}
 \leq 2D+2\epsilon\sqrt{pn},
 \qquad \mathscr W_D:=\operatorname{vol}_D(\sqrt D B_2^D).
\]
The left side is a lower bound on the iterated lower limit by Lemma~\ref{lem:growth}, and the right side bounds the iterated upper limit by Lemma~\ref{lem:upper}. Sending $\epsilon$ to zero at fixed $p$ gives
\[
 s\leq\frac{2(D+1)}{(D!\mathscr W_D)^{1/D}}
 \leq\frac{2(D+1)}{D\sqrt{2\pi/e}}=c_*(1+1/(pr)),
\]
where the second step uses the volume estimate in Lemma~\ref{lem:growth} and the last uses $D=pr$. This holds for each fixed $p$ even though the subsequence may depend on $p$. Taking any integer $p>c_* /(s-c_*)$ contradicts $r\geq1$. Thus once $\mathscr{N}$ is sufficiently large, no test of positive dimension can attain the minimum.

Fix such an $\mathscr{N}$ and minimizer $(\nu_*,(\mathscr{T}_{i})_{i})$. For each $i$, list every nonempty level set once, even if several thresholds yield it. For each set choose a basis attaining the minimum at $\nu_*$. Assign to each occurrence $\mathscr{G}_{1}$ the coefficient $c_{i\mathscr{G}_{1}}>0$ given by the length of its interval of levels. Define
\[
 \mathscr{U}^{(1)}_{i}(\nu):=\sum_{\mathscr{G}_{1}} c_{i\mathscr{G}_{1}} e^{-\mathscr{S}_{8}\nu(\mathscr{G}_{1})/\mathscr{N}}.
\]
We have $\mathscr{U}^{(1)}_{i}(\nu)\geq (\mathscr{J}_{4})_\nu(\mathscr{T}_{i})$ with equality at $\nu_*$. Each list spans a character since it includes a basis of $\mathscr{S}_{9}(\mathscr{S}_{i})$. All products with one entry from each list span a character and have supports in $\mathscr{N}lK$, where $K:=\frac{1}{l}\sum_{i=1}^l K_{i}$. Let $L_2(\nu)$ be the logarithm of the objective of Lemma~\ref{lem:vanish} for these products with product coefficients at scale $\mathscr{N}l$. Let $\nu/l$ denote the test with all weights divided by $l$.
We have
\[
 L_2(\nu)=\mathscr{C}_{2}(\nu)+\sum_{i=1}^l\log \mathscr{U}^{(1)}_{i}(\nu/l)
 =l\left(\mathscr{C}_{2}(\nu/l)+\frac{1}{l}\sum_{i=1}^l \log \mathscr{U}^{(1)}_{i}(\nu/l)\right),
\]
where the first step follows from additivity of orders on products, and the last step follows from linearity of $\mathscr{C}_{2}$ in the weights and the definition of the average. In the first step, factoring out $e^{\mathscr{C}_{2}(\nu)}$ leaves a product of the $l$ sums $\mathscr{U}^{(1)}_{i}(\nu/l)$ since $(\nu/l)(\mathscr{G}_{1})=\nu(\mathscr{G}_{1})/l$.

Dividing by $l$ bounds the test-dependent part of Eq.~\eqref{eqn:test_array_objective} at $\nu/l$ from above, with equality when $\nu/l=\nu_*$. The omitted logarithms of the array entries are fixed. The minimum is therefore attained at $l\nu_*$, and any minimizer divided by $l$ minimizes Eq.~\eqref{eqn:test_array_objective} with the fixed arrays. Scaling preserves dimension, so Lemma~\ref{lem:vanish} gives $L+\mathscr{S}_{8}K=\mathbb R^{n}$. For each target let $s\downarrow c_*$. Compactness of $K$ bounds the possible lattice points. Discreteness gives a constant subsequence and closedness of $K$ yields the claimed covering at $c_*$.
\end{proof}

\begin{lemma}\label{lem:rank}
For each finite $\mathscr{J}_{3}\subseteq L$ the minimum defining $r_\nu(\mathscr{J}_{3})$ in the proof of Lemma~\ref{lem:average} is attained.
\end{lemma}
\begin{proof}
The subspaces of order greater than $\mathscr{U}_{5}$ in $\mathscr{S}_{9}(\mathscr{J}_{3})$ form a nested chain with finitely many distinct members. A basis adapted to this filtration by order of vanishing minimizes the number of elements of order at most $\mathscr{U}_{5}$ simultaneously for all $\mathscr{U}_{5}\geq0$. That number is the rank $\mathscr{Y}_{\mathscr{U}_{5}}(\mathscr{J}_{3})$ of the characters of $\mathscr{J}_{3}$ in the quotient by the subspace of Laurent polynomials whose order exceeds $\mathscr{U}_{5}$. Integrating it against $(\mathscr{S}_{8}/\mathscr{N})e^{-\mathscr{S}_{8}\mathscr{U}_{5}/\mathscr{N}}\d \mathscr{U}_{5}$ gives the basis sum defining $r_\nu$. Indeed a basis member of order $a$ contributes $\int_a^\infty (\mathscr{S}_{8}/\mathscr{N})e^{-\mathscr{S}_{8}\mathscr{U}_{5}/\mathscr{N}}\d \mathscr{U}_{5}=e^{-\mathscr{S}_{8}a/\mathscr{N}}$. Every basis must have at least $\mathscr{Y}_{\mathscr{U}_{5}}(\mathscr{J}_{3})$ members of order at most $\mathscr{U}_{5}$, so the basis chosen along the filtration attains the minimum.
\end{proof}

\begin{lemma}\label{lem:rank_monotone}
For the minimum $r_\nu$ over bases in the proof of Lemma~\ref{lem:average}, if $\mathscr{J}_{3}\subseteq \mathscr{J}_{3}'$ are finite then $r_\nu(\mathscr{J}_{3})\leq r_\nu(\mathscr{J}_{3}')$.
\end{lemma}
\begin{proof}
The images of the characters of $\mathscr{J}_{3}$ in the quotient at level $\mathscr{U}_{5}$ in the proof of Lemma~\ref{lem:rank} span a subspace of the one for $\mathscr{J}_{3}'$. Integrating
\[
 \mathscr{Y}_{\mathscr{U}_{5}}(\mathscr{J}_{3})\leq \mathscr{Y}_{\mathscr{U}_{5}}(\mathscr{J}_{3}')
\]
against $(\mathscr{S}_{8}/\mathscr{N})e^{-\mathscr{S}_{8}\mathscr{U}_{5}/\mathscr{N}}\d \mathscr{U}_{5}$ gives the assertion.
\end{proof}

\begin{lemma}\label{lem:rank_translate}
For the minimum $r_\nu$ over bases in the proof of Lemma~\ref{lem:average}, $r_\nu(\mathscr{J}_{3}+\mathscr{V}_{7})=r_\nu(\mathscr{J}_{3})$ for every finite $\mathscr{J}_{3}\subseteq L$ and $\mathscr{V}_{7}\in L$.
\end{lemma}
\begin{proof}
Multiplication by the character $\mathscr{Y}_{12}^{\mathscr{V}_{7}}$ maps bases of $\mathscr{S}_{9}(\mathscr{J}_{3})$ bijectively to bases of $\mathscr{S}_{9}(\mathscr{J}_{3}+\mathscr{V}_{7})$. Characters have order zero and orders add on products, so the basis sums are preserved. Taking minima gives equality.
\end{proof}

\begin{lemma}\label{lem:rank_submodular}
For the minimum $r_\nu$ over bases in the proof of Lemma~\ref{lem:average}, for all finite $\mathscr{J}_{3},\allowbreak \mathscr{J}_{3}'\subseteq L$,
\[
 r_\nu(\mathscr{J}_{3})+r_\nu(\mathscr{J}_{3}')\geq r_\nu(\mathscr{J}_{3}\cup \mathscr{J}_{3}')+r_\nu(\mathscr{J}_{3}\cap \mathscr{J}_{3}').
\]
\end{lemma}
\begin{proof}
At each level $\mathscr{U}_{5}$ in the proof of Lemma~\ref{lem:rank}, the two quotient spans sum to the span for $\mathscr{J}_{3}\cup \mathscr{J}_{3}'$ and their intersection contains the span for $\mathscr{J}_{3}\cap \mathscr{J}_{3}'$. The dimension formula gives the inequality for $\mathscr{Y}_{\mathscr{U}_{5}}$. Integrate against $(\mathscr{S}_{8}/\mathscr{N})e^{-\mathscr{S}_{8}\mathscr{U}_{5}/\mathscr{N}}\d \mathscr{U}_{5}$.
\end{proof}

\begin{lemma}\label{lem:rank_empty}
For the minimum $r_\nu$ over bases in the proof of Lemma~\ref{lem:average}, $r_\nu(\emptyset)=0$.
\end{lemma}
\begin{proof}
The empty family is a basis of $\mathscr{S}_{9}(\emptyset)=\{\mathbf 0\}$. Its basis sum is the empty sum, which is zero.
\end{proof}

\begin{lemma}\label{lem:rank_singleton}
For the minimum $r_\nu$ over bases in the proof of Lemma~\ref{lem:average}, $r_\nu(\{\mathscr{V}_{7}\})=1$ for every $\mathscr{V}_{7}\in L$.
\end{lemma}
\begin{proof}
Every basis of $\mathscr{S}_{9}(\{\mathscr{V}_{7}\})$ consists of a nonzero multiple of $\mathscr{Y}_{12}^{\mathscr{V}_{7}}$. Its order is zero, so its contribution is $e^0=1$.
\end{proof}

\begin{lemma}\label{lem:rank_greedy}
For a nonnegative finitely supported array $\mathscr{T}$ order its support by decreasing weight with any tie order. Let $P_{\mathscr{V}_{7}}$ be the set of predecessors of $\mathscr{V}_{7}$ and define $a_{\mathscr{V}_{7}}:=r_\nu(P_{\mathscr{V}_{7}}\cup\{\mathscr{V}_{7}\})-r_\nu(P_{\mathscr{V}_{7}})$ on the support and zero elsewhere. For every convex combination $a$ of these vectors and every finite $\mathscr{J}_{3}\subseteq L$,
\[
 \sum_{\mathscr{V}_{7}\in \mathscr{J}_{3}}a_{\mathscr{V}_{7}}\leq r_\nu(\mathscr{J}_{3}).
\]
\end{lemma}
\begin{proof}
Fix a tie order. Deleting predecessors outside $\mathscr{J}_{3}$ can only increase the increment of each element of $\mathscr{J}_{3}$ by Lemma~\ref{lem:rank_submodular}. The new increments telescope to $r_\nu(\mathscr{J}_{3}\cap\operatorname{supp}\mathscr{T})$ since $r_\nu(\emptyset)=0$ by Lemma~\ref{lem:rank_empty}. Lemma~\ref{lem:rank_monotone} bounds this by $r_\nu(\mathscr{J}_{3})$. The inequality is preserved by convex combinations.
\end{proof}

\begin{lemma}\label{lem:rank_tight}
For $\mathscr{T}$ and $a$ as in Lemma~\ref{lem:rank_greedy}, every positive level set satisfies
\begin{equation}\label{eqn:level_set_tightness}
 \sum_{\mathscr{V}_{7}\in (\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T})} a_{\mathscr{V}_{7}}=r_\nu((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}))\quad(\mathscr{T}_{9}>0).
\end{equation}
\end{lemma}
\begin{proof}
For each allowed order, $(\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T})$ is an initial segment containing all ties at its last weight. The increments along this segment sum to $r_\nu((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}))-r_\nu(\emptyset)$ by telescoping. Apply Lemma~\ref{lem:rank_empty} and take the convex combination.
\end{proof}

\begin{lemma}\label{lem:rank_balance}
At a minimizer of Eq.~\eqref{eqn:test_array_objective}, fix $i$ and define $\mathscr{T}:=\mathscr{T}_{i}$. Then $\mathscr{T}$ admits a convex combination $a$ as in Lemma~\ref{lem:rank_greedy} satisfying
\begin{equation}\label{eqn:minimizer_balance}
 a_{\mathscr{V}_{7}} \mathscr{T}_{\mathscr{V}_{7}}=(\mathscr{J}_{4})_\nu(\mathscr{T})\pi_{i\mathscr{V}_{7}}\quad(\mathscr{V}_{7}\in L).
\end{equation}
\end{lemma}
\begin{proof}
Fix $i$ and let $\mathscr{T}:=\mathscr{T}_{i}$. Integrating Eq.~\eqref{eqn:level_set_tightness} over $\mathscr{T}_{9}>0$ gives $a\cdot \mathscr{T}=(\mathscr{J}_{4})_\nu(\mathscr{T})$, and integrating Lemma~\ref{lem:rank_greedy} over the levels of any finitely supported family $\mathscr{T}'=(\mathscr{T}'_v)_{v\in L}$ with $\mathscr{T}'_v\geq0$ gives $a\cdot \mathscr{T}'\leq (\mathscr{J}_{4})_\nu(\mathscr{T}')$.

Vary $\mathscr{T}$ to $\mathscr{T}_{\mathscr{V}_{7}} e^{\mathscr{S}_{10} \mathscr{A}_{\mathscr{V}_{7}}}$ for arbitrary real $\mathscr{A}_{\mathscr{V}_{7}}$ on its support. The right derivative at zero of the logarithm of its integral is the maximum of $\sum_{\mathscr{V}_{7}} a_{\mathscr{V}_{7}} \mathscr{T}_{\mathscr{V}_{7}} \mathscr{A}_{\mathscr{V}_{7}}/(\mathscr{J}_{4})_\nu(\mathscr{T})$ over the tie orders. Indeed every order gives a supporting lower bound and refining ties by decreasing $\mathscr{A}_{\mathscr{V}_{7}}$ attains the value for small positive $\mathscr{S}_{10}$. By minimality this maximum is at least $\sum_{\mathscr{V}_{7}}\pi_{i\mathscr{V}_{7}}\mathscr{A}_{\mathscr{V}_{7}}$ for all $\mathscr{A}$. Thus $(\pi_{i\mathscr{V}_{7}})_{\mathscr{V}_{7}}$ lies in the convex hull of the vectors $(a_{\mathscr{V}_{7}} \mathscr{T}_{\mathscr{V}_{7}}/(\mathscr{J}_{4})_\nu(\mathscr{T}))_{\mathscr{V}_{7}}$ over the tie orders, since a separating functional would violate this inequality. The corresponding convex combination gives Eq.~\eqref{eqn:minimizer_balance}.
\end{proof}

\begin{lemma}\label{lem:minima}
Fix any test and arrays on the supports in Eq.~\eqref{eqn:test_array_objective}. Assume that for each index a convex combination as in Lemma~\ref{lem:rank_greedy} satisfies Eq.~\eqref{eqn:minimizer_balance}. For any $i$ and any finite $H\subset L$ containing zero, let $\mathscr{T}:=\mathscr{T}_{i}$ and $\mathscr{T}^-_{\mathscr{V}_{7}}:=\min_{h\in H}\mathscr{T}_{\mathscr{V}_{7}+h}$. Then
\begin{equation}\label{eqn:shifted_minima_bound}
 \frac{(\mathscr{J}_{4})_\nu(\mathscr{T}^-)}{(\mathscr{J}_{4})_\nu(\mathscr{T})}
 \geq\sum_{\mathscr{V}_{7}\in L}\min_{h\in H}\pi_{i,\mathscr{V}_{7}+h}.
\end{equation}
\end{lemma}
\begin{proof}
Choose positive $c_h$ arbitrarily close to one so that $p_{\mathscr{V}_{7}}:=\min_h \mathscr{T}^h_{\mathscr{V}_{7}}$ with $\mathscr{T}^h_{\mathscr{V}_{7}}:=c_h \mathscr{T}_{\mathscr{V}_{7}+h}$ has a unique minimizing shift wherever positive. There are only finitely many equalities to avoid. Translate the vector in Eq.~\eqref{eqn:minimizer_balance} to $a^h_{\mathscr{V}_{7}}:=a_{\mathscr{V}_{7}+h}$. By translation invariance in Lemma~\ref{lem:rank_translate}, it is a convex combination as in Lemma~\ref{lem:rank_greedy} for $\mathscr{T}^h$, since multiplying by $c_h>0$ preserves order. Let $a^-$ be any such vector for $p$.

For a positive value $\mathscr{T}_{9}$ of $p$ and $h\in H$ let
\[
 B:=\{\mathscr{V}_{7}:p_{\mathscr{V}_{7}}=\mathscr{T}_{9}=\mathscr{T}^h_{\mathscr{V}_{7}}\},\quad \mathscr{S}_{11}:=\{\mathscr{V}_{7}:p_{\mathscr{V}_{7}}\geq \mathscr{T}_{9}\},\quad Q:=\{\mathscr{V}_{7}:\mathscr{T}^h_{\mathscr{V}_{7}}>\mathscr{T}_{9}\}.
\]
For $\mathscr{V}_{7}\in \mathscr{S}_{11}\setminus B$, the definition of $p_{\mathscr{V}_{7}}$ gives $\mathscr{T}^h_{\mathscr{V}_{7}}\geq \mathscr{T}_{9}$. Equality would force $p_{\mathscr{V}_{7}}=\mathscr{T}_{9}$ and hence $\mathscr{V}_{7}\in B$. Hence $\mathscr{S}_{11}\cap Q=\mathscr{S}_{11}\setminus B$ and $\mathscr{S}_{11}\cup Q=Q\cup B$. In particular $Q$ and $B$ are disjoint. By Lemma~\ref{lem:rank_submodular},
\[
 r_\nu(\mathscr{S}_{11})+r_\nu(Q)\geq r_\nu(\mathscr{S}_{11}\setminus B)+r_\nu(Q\cup B).
\]
Define $a(\mathscr{J}_{3}):=\sum_{\mathscr{V}_{7}\in \mathscr{J}_{3}}a_{\mathscr{V}_{7}}$.
We have
\[
 \begin{aligned}
 a^-(B)&=a^-(\mathscr{S}_{11})-a^-(\mathscr{S}_{11}\setminus B)\\
 &=r_\nu(\mathscr{S}_{11})-a^-(\mathscr{S}_{11}\setminus B)\\
 &\geq r_\nu(\mathscr{S}_{11})-r_\nu(\mathscr{S}_{11}\setminus B)\\
 &\geq r_\nu(Q\cup B)-r_\nu(Q),
 \end{aligned}
\]
where the first step follows by splitting $\mathscr{S}_{11}$ into $B$ and $\mathscr{S}_{11}\setminus B$, the second step follows from Lemma~\ref{lem:rank_tight} since $\mathscr{S}_{11}$ is a level set of $p$, the third step follows by subtracting the bound of Lemma~\ref{lem:rank_greedy} on $\mathscr{S}_{11}\setminus B$, and the last step follows by subtracting $r_\nu(Q)+r_\nu(\mathscr{S}_{11}\setminus B)$ from both sides of the submodularity inequality.

For $\mathscr{T}^h$, the strict level set $Q$ is a weak level set at a slightly larger threshold because its positive support is finite.
We have
\[
 r_\nu(Q\cup B)-r_\nu(Q)\geq a^h(Q\cup B)-r_\nu(Q)=a^h(Q\cup B)-a^h(Q)=a^h(B),
\]
where the first step follows from Lemma~\ref{lem:rank_greedy} on $Q\cup B$ for $a^h$, the second step follows from Lemma~\ref{lem:rank_tight} on $Q$ for $\mathscr{T}^h$, and the last step follows from $Q\cap B=\emptyset$.

Thus $a^-(B)\geq a^h(B)$.

Multiply by $\mathscr{T}_{9}$ and sum over $\mathscr{T}_{9},h$. Integrating Eq.~\eqref{eqn:level_set_tightness} for $a^-$ gives $a^-\cdot p=(\mathscr{J}_{4})_\nu(p)$. The sets $B$ partition the positive support. On each of them
\[
 \mathscr{T}_{9} a^h_{\mathscr{V}_{7}}=c_h (\mathscr{J}_{4})_\nu(\mathscr{T})\pi_{i,\mathscr{V}_{7}+h},
\]
and outside the support some translated probability vanishes. Thus
\[
 (\mathscr{J}_{4})_\nu(p)\geq (\mathscr{J}_{4})_\nu(\mathscr{T})\sum_{\mathscr{V}_{7}}\min_h c_h\pi_{i,\mathscr{V}_{7}+h}.
\]
Let all $c_h$ tend to one. On fixed finite support $(\mathscr{J}_{4})_\nu$ is continuous, since it is linear on each closed ordering region with agreement at ties.
\end{proof}

\begin{lemma}\label{lem:upper}
For a fixed rank-$k$ orthogonal projection $\pi_W$ and $\epsilon>0$, define
\begin{align*}
 \mathscr{K}_{6}&:=\sqrt {k} \pi_W(B_2^{n})+\epsilon B_2^{n},\quad H:=L\cap \mathscr{N}\mathscr{S}_{12}\mathscr{K}_{6},\\
 \mathscr{T}^-_{i\mathscr{V}_{7}}&:=\min_{h\in H} \mathscr{T}_{i,\mathscr{V}_{7}+h},\\
 \mathscr{A}_{2}&:=\frac{1}{l}\sum_{i=1}^l\frac{(\mathscr{J}_{4})_\nu(\mathscr{T}_{i}^-)}{(\mathscr{J}_{4})_\nu(\mathscr{T}_{i})}
\end{align*}
for $\mathscr{S}_{12}>0$, with $B_2^{n}$ the Euclidean unit ball. For any sequence of tests and arrays satisfying the hypotheses of Lemma~\ref{lem:minima} along $\mathscr{N}\to\infty$, with the functions and energy bound of Lemma~\ref{lem:average},
\[
 \limsup_{\mathscr{S}_{12}\downarrow0}\limsup_{\mathscr{N}\to\infty}\frac{1-\mathscr{A}_{2}}{\mathscr{S}_{12}}
 \leq2k+2\epsilon\sqrt {n} .
\]
\end{lemma}
\begin{proof}
By Eq.~\eqref{eqn:shifted_minima_bound} the loss for body $i$ is at most
\[
 \frac{\sum_{\mathscr{V}_{7}\in L}(\mathscr{H}_{i}(\mathscr{V}_{7}/\mathscr{N})^2-\min_{y\in \mathscr{S}_{12}\mathscr{K}_{6}}\mathscr{H}_{i}(\mathscr{V}_{7}/\mathscr{N}+y)^2)}
 {\sum_{\mathscr{V}_{7}\in L}\mathscr{H}_{i}(\mathscr{V}_{7}/\mathscr{N})^2}.
\]
Minimizing over all allowed translations gives at most the minimum over translations by vectors in $(1/\mathscr{N})L$ in the same region. All summands are continuous, and one compact set contains their supports. At fixed $\mathscr{S}_{12}$ Riemann sums give the integral of the numerator summand, using $\int \mathscr{H}_{i}^2=1$. Divide by $\mathscr{S}_{12}$. By Lemma~\ref{lem:differentiation}, $\mathscr{H}_{i}$ is differentiable almost everywhere. At each such $x$, the limit is
$2\mathscr{H}_{i}(x)(\sqrt {k}\|\pi_W T_x(\mathscr{H}_{i})^T\|+\epsilon\|T_x(\mathscr{H}_{i})^T\|)$ by maximizing the negative linear term over $\mathscr{K}_{6}$. Lipschitz continuity bounds all difference quotients on the fixed support. Average and apply Lemma~\ref{lem:integrals} and Cauchy--Schwarz over $i$ and space. The average integrals of $\|\pi_W T_x(\mathscr{H}_{i})^T\|^2$ and $\|T_x(\mathscr{H}_{i})^T\|^2$ are at most $k$ and $n$ by the energy hypothesis. This gives the assertion.
\end{proof}

\subsection{Growth of initial terms}\label{sec:growth}

\begin{lemma}\label{lem:initial}
For any test of dimension $\mathscr{R}_{5}>0$, there is a common choice of Taylor coordinates and term order as below for which the sets of exponents of the least Taylor terms $G(\mathscr{J}_{3})\subseteq\mathbb Z_{\geq0}^{n-\mathscr{R}_{5}}\times\mathbb Z_{\geq0}^{\mathscr{R}_{5}}$ are finite and satisfy $G(\mathscr{J}_{3})\subseteq G(\mathscr{J}_{3}')$ whenever $\mathscr{J}_{3}\subseteq \mathscr{J}_{3}'\subseteq L$ are finite.
\end{lemma}
\begin{proof}
On the coordinate face choose a point of rank $\mathscr{R}_{5}$ at which all coordinates of weight zero are nonzero. This is possible because the locus of maximal rank is open. Recenter the chart there. Each Taylor coefficient in the variables of strictly positive weight depends holomorphically on the coordinates of weight zero. It vanishes identically precisely when its germ at the chosen point is zero, so recentering preserves every order. Among the characters indexed by the fixed basis of $L$, select $\mathscr{R}_{5}$ so that the differentials of their restrictions to the face are linearly independent at this point. Center each pullback by subtracting its value at the chosen point. The resulting functions give the coordinates $(\mathscr{T}_{10})_1,\ldots,(\mathscr{T}_{10})_{\mathscr{R}_{5}}$. Keep the variables of strictly positive weight and complete the system with recentered coordinates of weight zero. Lemma~\ref{lem:holomorphic} gives these coordinates after shrinking. Substitution in either direction cannot decrease the old order since the variables of positive weight are unchanged and the other variables have nonnegative weight. The factors from the remaining original variables are nonzero and can be absorbed into a unit. The positive-weight factors retain their original Jacobian exponents. On this face the selected characters have derivative matrix $(\mathrm{Id}\ \ 0)$ in these coordinates. The rank bound forces every other component to have zero derivatives in the remaining coordinates of weight zero. Thus the restriction depends only on $\mathscr{T}_{10}$. The bound on the number of regular points in each fiber is unchanged.

Let $\mathscr{V}_{8}$ record powers of $\mathscr{T}_{10}$ and $\mathscr{U}_{6}$ all other powers, with $h(\mathscr{U}_{6})$ the original weight. Order Taylor terms lexicographically by
\[
 (h(\mathscr{U}_{6}),\|\mathscr{V}_{8}\|_1,\|\mathscr{U}_{6}\|_1+\|\mathscr{V}_{8}\|_1,\mathscr{U}_{6},\mathscr{V}_{8}).
\]
Only finitely many choices of the positive-weight powers lie under a fixed weight bound. Total degree then resolves any remaining infinitude after taking the minimum $\mathscr{T}_{10}$ degree. This additive order admits least terms, which multiply on products. Let $G(\mathscr{J}_{3})$ consist of the exponents of the least Taylor terms of the nonzero pullbacks $F\circ\phi$ with $F\in\mathscr{S}_{9}(\mathscr{J}_{3})$. Choose a polynomial whose pullback has the earliest such term and continue in the kernel of its coefficient functional. The resulting basis works simultaneously for every order threshold. The least terms of its members have distinct exponents. In any nonzero linear combination, the earliest of the contributing terms therefore survives. Hence the basis realizes exactly the exponents in $G(\mathscr{J}_{3})$. If $\mathscr{J}_{3}\subseteq \mathscr{J}_{3}'$, then $\mathscr{S}_{9}(\mathscr{J}_{3})\subseteq \mathscr{S}_{9}(\mathscr{J}_{3}')$, so every exponent of a least term for $\mathscr{J}_{3}$ also occurs for $\mathscr{J}_{3}'$.
\end{proof}

\begin{lemma}\label{lem:initial_rank}
For the construction in the proof of Lemma~\ref{lem:initial}, let $h(\mathscr{U}_{6})$ be the common nonnegative linear weight of the variables outside $\mathscr{T}_{10}$. For every finite $\mathscr{J}_{3}\subseteq L$,
\[
 r_\nu(\mathscr{J}_{3})=\sum_{(\mathscr{U}_{6},\mathscr{V}_{8})\in G(\mathscr{J}_{3})}e^{-\mathscr{S}_{8}h(\mathscr{U}_{6})/\mathscr{N}}.
\]
\end{lemma}
\begin{proof}
The basis obtained by elimination in Lemma~\ref{lem:initial} has least Taylor terms with distinct exponents, ordered first by $h(\mathscr{U}_{6})$. A linear combination has order equal to the least such weight among its participating basis members, since the earliest term cannot cancel. The basis is therefore adapted to all order thresholds, so it realizes the minimum by the proof of Lemma~\ref{lem:rank}. Summing its contributions gives the formula.
\end{proof}

\begin{lemma}\label{lem:initial_sum}
The sets constructed in Lemma~\ref{lem:initial} satisfy $G(\mathscr{J}_{3})+G(\mathscr{J}_{3}')\subseteq G(\mathscr{J}_{3}+\mathscr{J}_{3}')$ for all finite $\mathscr{J}_{3},\mathscr{J}_{3}'\subseteq L$.
\end{lemma}
\begin{proof}
For each of the two given exponents, choose a polynomial whose least Taylor term has that exponent. Their product belongs to $\mathscr{S}_{9}(\mathscr{J}_{3}+\mathscr{J}_{3}')$, since character exponents add. The term order of Lemma~\ref{lem:initial} is additive, so the product of the two least terms is the least term of the product and has nonzero coefficient. Its exponent is the required sum.
\end{proof}

\begin{lemma}\label{lem:initial_face}
For the sets in Lemma~\ref{lem:initial}, the number of pairs in $G(\mathscr{J}_{3})$ with $\mathscr{U}_{6}=0$ is at least the dimension of $\mathscr{S}_{9}(\mathscr{J}_{3})$ restricted to the coordinate face.
\end{lemma}
\begin{proof}
In the coordinates of Lemma~\ref{lem:initial}, the restriction to the coordinate face depends only on $\mathscr{T}_{10}$. Eliminate on this restricted space to obtain a basis with distinct least $\mathscr{T}_{10}$ exponents. Lift the basis members to $\mathscr{S}_{9}(\mathscr{J}_{3})$. Their terms of weight zero are exactly the restrictions, and every positive-weight term comes later. The least terms of the lifts therefore have distinct exponents $(0,\mathscr{V}_{8})$ in $G(\mathscr{J}_{3})$.
\end{proof}

\begin{lemma}\label{lem:initial_generators}
In the construction of Lemma~\ref{lem:initial} there are $\mathscr{R}_{5}$ members $\mathbf b_j$ of the fixed lattice basis with $(0,\mathbf e_j)\in G(\{0,\mathbf b_j\})$.
\end{lemma}
\begin{proof}
At the chosen point the restriction of $\phi$ to the coordinate face has rank $\mathscr{R}_{5}$. The characters indexed by the fixed basis of $L$ give coordinates on the torus. Hence the differentials of $\mathscr{R}_{5}$ of the restricted characters are linearly independent there. These are the characters used in Lemma~\ref{lem:initial}. Subtracting the value at the point from $\mathscr{Y}_{12}^{\mathbf b_j}$ gives an element of $\mathscr{S}_{9}(\{0,\mathbf b_j\})$ whose pullback is the coordinate $(\mathscr{T}_{10})_j$, with exponent $(0,\mathbf e_j)$.
\end{proof}

\begin{lemma}\label{lem:initial_moment}
Fix a minimizing tuple in Eq.~\eqref{eqn:test_array_objective} of dimension $r>0$. Write $s:=\mathscr S_{8}$, $N:=\mathscr N$, $T_j:=\mathscr T_j$, $A_t(T):=\{\mathbf x:T_{\mathbf x}\geq t\}$ and $J_\nu(T):=(\mathscr J_{4})_\nu(T)$. Use the coordinates of Lemma~\ref{lem:initial}, with $(\alpha,\beta)$ denoting the exponents $(\mathscr U_{6},\mathscr V_{8})$ and $h(\alpha)$ their weight. For each $j$, choose $t>0$ and $(\alpha,\beta)\in G(A_t(T_j))$ with density
\[
 \frac{\exp(-sh(\alpha)/N)}{J_\nu(T_j)}\d t
 \qquad\text{per pair of exponents}.
\]
For any integer $p\geq1$, take the product of $p$ copies of the chart with concatenated weights. Denote the test by $\widetilde\nu$. For $\eta=(j_1,\ldots,j_p)\in\{1,\ldots,l\}^p$ and $\xi=(\mathbf x_1,\ldots,\mathbf x_p)\in L^p$, define
\[
 \widetilde T_{\eta,\xi}:=\prod_{i=1}^p T_{j_i,\mathbf x_i},\qquad
 \widetilde\pi_{\eta,\xi}:=\prod_{i=1}^p \pi_{j_i,\mathbf x_i}.
\]
Use the same $s,N$ and the same definitions of levels, ranks and exponent probabilities in the product.

\textbf{(a)} Each product array admits a convex combination $\widetilde a$ of the increments of Lemma~\ref{lem:rank_greedy} satisfying
$\widetilde a_\xi\widetilde T_{\eta,\xi}=J_{\widetilde\nu}(\widetilde T_\eta)\widetilde\pi_{\eta,\xi}$ for every $\xi$.

\textbf{(b)} For uniformly chosen $\eta$ and the corresponding product exponent law, the exponent vector $\widetilde\beta$ in the $\mathscr{T}_{10}$ coordinates satisfies $\E[\|\widetilde\beta\|_1]\leq Npr/s$.
\end{lemma}
\begin{proof}
The product map is a test of dimension $pr$. Its Jacobian is the product of the block Jacobians. The bounds on the number of regular points in each fiber multiply, and the differential on the coordinate face is block diagonal. The selected coordinates in the factors give $pr$ independent coordinates. The normalized squared grid values of $H_\eta$ in Lemma~\ref{lem:average} are precisely $\widetilde\pi_{\eta,\xi}$, since the normalizing sum factors.

\textbf{Proof of Part (a).}
Order Taylor terms as in Lemma~\ref{lem:initial}, using total weight, total degree in the $\mathscr{T}_{10}$ coordinates, total degree and finally the exponent vectors in a fixed order restricting to the given order in each block. For a product in separate blocks, the exponent of its least Taylor term is the tuple of the corresponding exponents of the factors. Indeed, replacing a least term in any block by a later term strictly increases the combined order, by additivity. The coefficient of the least term is the product of the nonzero coefficients of the least terms in the blocks.

Fix in each block an order of the support by decreasing entries, resolving ties arbitrarily. In one block process its characters in this order. Starting with the character at $\mathbf x$, cancel its current least Taylor term whenever its exponent matches that of the least term of a previously processed polynomial. Subtract the unique scalar multiple of that polynomial which cancels the term. Each cancellation strictly increases the exponent of the least term, so an earlier pivot is used at most once. The resulting polynomial is nonzero since it is the character at $\mathbf x$ plus a linear combination of earlier characters. The least terms of these polynomials have distinct exponents, and each prefix has a triangular basis given by the corresponding polynomials. Denote the exponent in block $i$ at $\mathbf x$ by $(\alpha_{i,\mathbf x},\beta_{i,\mathbf x})$. By Lemma~\ref{lem:initial_rank} its increment is $d_{i,\mathbf x}:=\exp(-sh(\alpha_{i,\mathbf x})/N)$.

Order the product support by decreasing product value, breaking ties lexicographically by the positions in the chosen factor orders. For $\xi$ multiply the processed polynomials of its components. The coefficient of the character at $\xi$ is one. Each other character is weakly earlier in every block and strictly earlier in at least one. Its product entry is larger or, in case of equality, its position is lexicographically earlier. Thus these products form a triangular basis of every product prefix, even one ending inside a tie. The exponents of their least terms are distinct tuples. The increment at $\xi$ is therefore $\prod_i d_{i,\mathbf x_i}$. Integrating over the single common level, we have
\[
 J_{\widetilde\nu}(\widetilde T_\eta)
 =\sum_\xi\prod_{i=1}^p T_{j_i,\mathbf x_i}d_{i,\mathbf x_i}
 =\prod_{i=1}^p\sum_{\mathbf x_i}T_{j_i,\mathbf x_i}d_{i,\mathbf x_i}
 =\prod_{i=1}^p J_\nu(T_{j_i}),
\]
where the first step integrates the prefix increments, the second factors the finite sum, and the last uses Lemma~\ref{lem:rank_tight} in each block. This argument allows arbitrary shapes of the product level sets.

Draw the factor orders independently from the combinations in Lemma~\ref{lem:rank_balance}, including when two indices coincide. Each outcome gives an allowed product order. The average increment at $\xi$ is the product of the average increments of the factors. Multiplying Eq.~\eqref{eqn:minimizer_balance} over the blocks and using the displayed identity proves Part~(a), with both sides zero off the support.

\textbf{Proof of Part (b).}
First take $p=1$ and choose the index uniformly, so $\mathscr R_{5}=r$.
By Lemma~\ref{lem:initial_rank}, summing over pairs and integrating over $\mathscr{T}_{9}$ gives total mass one for each $i$. Give the $\mathscr{T}_{10}$ variables an additional weight $u>0$. The cost increases by $\mathscr{R}_{5}u$. At fixed $\mathscr{N}$, evaluate the objective using the original bases at all nonempty levels. For sufficiently small $u$ each basis member now has order $h(\mathscr{U}_{6})+u\|\mathscr{V}_{8}\|_1$, since the old weights have a gap above each attained value and the tie rule minimizes $\mathscr{T}_{10}$ degree. There are only finitely many such basis elements. For the same arrays the value computed with the original bases bounds the minimum over bases at the new weights from above, with equality at $u=0$. This minimum is at least the original one. The right derivative of this upper bound at zero must be nonnegative. Differentiating the logarithms yields $\mathscr{R}_{5}-(\mathscr{S}_{8}/\mathscr{N})\E[\|\mathscr{V}_{8}\|_1]\geq0$. Thus the mean degree in $\mathscr{T}_{10}$ for one block is at most $Nr/s$.

Now fix $\eta$ and any of the chosen orders. The exponent of the least term in the product indexed by $\xi$ occurs in the level basis exactly for $0<t\leq\widetilde T_{\eta,\xi}$. Integrating its density over this interval and using the factorization above gives its probability
\[
 \frac{\widetilde T_{\eta,\xi}\prod_i d_{i,\mathbf x_i}}{J_{\widetilde\nu}(\widetilde T_\eta)}
 =\prod_{i=1}^p\frac{T_{j_i,\mathbf x_i}d_{i,\mathbf x_i}}{J_\nu(T_{j_i})}.
\]
Each factor is the corresponding probability after integrating out the level in one block. The degrees in the $\mathscr{T}_{10}$ coordinates add, so averaging over the uniform tuple gives the sum of $p$ one-block expectations, at most $pNr/s$. This uses minimality only for the original tuple.
\end{proof}

\begin{lemma}\label{lem:restrict}
Along any sequence of tests of dimension $k>0$ with $\mathscr{N}\to\infty$ there is a subsequence and a rank-$k$ projection $\pi_W$ such that, for every fixed $\mathscr{S}_{12},\epsilon>0$, the characters from
\[
 \mathscr{J}_{3}:=L\cap \mathscr{N}\mathscr{S}_{12}(\sqrt {k} \pi_W(B_2^{n})+(\epsilon/C_{10}) B_2^{n})
\]
span, on the corresponding coordinate face, a space whose dimension is at least $(\mathscr{N}\mathscr{S}_{12})^{k} \mathscr{W}_{k}(1-o(1))$, where $\mathscr{W}_{k}:=\operatorname{vol}_{k}(\sqrt {k} B_2^{k})$.
\end{lemma}
\begin{proof}
On each coordinate face fix a point of rank $k$ and consider the field of meromorphic germs there. Choose $k$ characters indexed by the fixed basis of $L$ so that the differentials of the restricted characters are linearly independent there. By Lemma~\ref{lem:holomorphic}, the image of the combined map has nonempty interior. Any polynomial relation would vanish on an open set and hence identically, so the restricted characters are algebraically independent. Applying Lemma~\ref{lem:characters} to the restricted characters gives a surjection $L\to\mathbb Z^{k}$ with linearly independent representatives of distinct images. The rank of this quotient is $k$ even if the Zariski closure of the face image has larger dimension. Its kernel is primitive because the quotient is torsion-free, so its real span intersects $L$ in exactly the kernel.

For each $\mathscr{N}$ let $W_{\mathscr{N}}$ be the orthogonal complement of the real kernel of this surjection from $L$. Pass to a subsequence with $\pi_{W_{\mathscr{N}}}\to \pi_W$. Since the quotient can vary with $\mathscr{N}$, the estimate must hold independently of its choice. Fix $\mathscr{S}_{12},\epsilon>0$. For sufficiently large $\mathscr{N}$, $\sqrt {k}\|\pi_{W_{\mathscr{N}}}-\pi_W\|_2\leq \epsilon/C_{12}$ by convergence. Thus each $\sqrt {k} \pi_{W_{\mathscr{N}}} x$ for $\|x\|\leq1$ lies within $\epsilon/C_{12}$ of $\sqrt {k} \pi_W x$. Since $2/C_{12}<1/C_{10}$, the triangle inequality gives
\[
 \mathscr{J}_{3}':=L\cap \mathscr{N}\mathscr{S}_{12}(\sqrt {k} \pi_{W_{\mathscr{N}}}(B_2^{n})+(\epsilon/C_{12}) B_2^{n})\subseteq \mathscr{J}_{3}.
\]
Let $L_1:=\pi_{W_{\mathscr{N}}}(L)$. By Lemma~\ref{lem:projection_dual}, the dual is $L^*\cap W_{\mathscr{N}}$.
We have
\[
 \det L_1
 =\frac{1}{\det(L^*\cap W_{\mathscr{N}})}
 \leq1,
\]
where the first step follows from the reciprocal determinants of dual lattices, and the last step follows from $\min_{0\ne L'\subseteq L^*}\det(L')^{1/\rank(L')}\geq1$ by Definition~\ref{def:lattice}, since the intersection is a nonzero sublattice of $L^*$.

Let $R$ be the Euclidean covering radius of $L$.

Define $\mathscr{K}_{7}:=n-k$, $b:=\mathscr{N}\mathscr{S}_{12}\epsilon/(C_{12}n)$ and $s:=\mathscr{N}\mathscr{S}_{12}\sqrt {k}$. Suppose $L\cap\operatorname{kern}(\pi_{W_{\mathscr{N}}})$ contains $\mathscr{K}_{7}$ independent vectors of norm at most $b$. Rounding the coefficients in this basis of the kernel gives error at most $\mathscr{K}_{7}b$ by the triangle inequality, which is at most $\mathscr{N}\mathscr{S}_{12}\epsilon/C_{12}$ since $\mathscr{K}_{7}\leq n$.
We have
\[
 \begin{aligned}
 |\pi_{W_{\mathscr{N}}}(\mathscr{J}_{3}')|&\geq |L_1\cap sB_2^{k}|\\
 &\geq \frac{\operatorname{vol}_{k}((s-R)B_2^{k})}{\det L_1}\\
 &\geq \operatorname{vol}_{k}((s-R)B_2^{k})\\
 &=(\mathscr{N}\mathscr{S}_{12})^{k} \mathscr{W}_{k}(1-o(1)),
 \end{aligned}
\]
where the first step follows from the lifting assertion of Lemma~\ref{lem:projected_count} with kernel error $\mathscr{N}\mathscr{S}_{12}\epsilon/C_{12}$, the second step follows from the counting assertion of that lemma since $s\geq R$ for large $\mathscr{N}$, the third step follows from $\det L_1\leq1$, and the last step follows by scaling $\sqrt {k} B_2^{k}$ by $\mathscr{N}\mathscr{S}_{12}(1-R/s)$, since $R/s$ tends to zero.

This also covers $\mathscr{K}_{7}=0$. Distinct projected points correspond to distinct quotient values since the two maps have the same kernel on $L$.

Otherwise $\mathscr{K}_{7}>0$. Each fiber in $\mathscr{J}_{3}'$ has diameter $O(\mathscr{N})$ and can be covered by $O(1)$ balls of diameter $b$, with constants depending only on $n,\mathscr{S}_{12},\epsilon$. In each such ball the points lie in an affine space of dimension at most $\mathscr{K}_{7}-1$ by taking differences. Packing with the fixed minimum separation of $L$ gives $O(\mathscr{N}^{\mathscr{K}_{7}-1})$ points per fiber. Yet $\mathscr{J}_{3}'$ contains $\Omega(\mathscr{N}^{n})$ points in its inner ball of radius $\mathscr{N}\mathscr{S}_{12}\epsilon/C_{12}$, by the fixed covering radius and determinant. This gives $\Omega(\mathscr{N}^{k+1})$ distinct images. The subsequence used for $\pi_W$ was independent of $\mathscr{S}_{12},\epsilon$, as required.
\end{proof}

\begin{lemma}\label{lem:growth}
Consider a sequence of tests of fixed dimension $k>0$ and arrays on the supports of Eq.~\eqref{eqn:test_array_objective} as $\mathscr N\to\infty$. Assume that the exponent law of Lemma~\ref{lem:initial_moment}, with uniform choice of the array, satisfies $\E[\|\mathscr V_{8}\|_1]\leq\mathscr N k/\mathscr S_{8}$. Take the subsequence and projection of Lemma~\ref{lem:restrict}. With the notation of Lemma~\ref{lem:upper} one has for every $\epsilon>0$
\[
 \liminf_{\mathscr{S}_{12}\downarrow0}\liminf_{\mathscr{N}\to\infty}\frac{1-\mathscr{A}_{2}}{\mathscr{S}_{12}}
 \geq k\mathscr{S}_{8}\frac{(k! \mathscr{W}_{k})^{1/k}}{k+1}\geq k\mathscr{S}_{8}\frac{k\sqrt{2\pi/e}}{k+1}.
\]
\end{lemma}
\begin{proof}
Under the probability law of Lemma~\ref{lem:initial_moment}, condition on $i,\mathscr{T}_{9},\mathscr{U}_{6}$. Let $B$ be the set of $\mathscr{V}_{8}$ with $(\mathscr{U}_{6},\mathscr{V}_{8})\in G((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i}))$ and let $B^-$ be the corresponding set with $\mathscr{T}_{i}^-$. Then $B^-\subseteq B$ by Lemma~\ref{lem:initial}. The conditional distribution is uniform on $B$ since the density depends on $\mathscr{U}_{6}$ but not on $\mathscr{V}_{8}$. Averaging $|B^-|/|B|$ cancels the multiplicity $|B|$ at each $(i,\mathscr{T}_{9},\mathscr{U}_{6})$. Summing over $\mathscr{U}_{6}$ and integrating over $\mathscr{T}_{9}$ gives
\[
 (\mathscr{J}_{4})_\nu(\mathscr{T}_{i}^-)/(\mathscr{J}_{4})_\nu(\mathscr{T}_{i})
\]
by Lemma~\ref{lem:initial_rank}. Thus $\mathscr{A}_{2}=\E[|B^-|/|B|]$.

Let $C:=\{\mathscr{V}_{8}:(0,\mathscr{V}_{8})\in G(\mathscr{J}_{3})\}$ for $\mathscr{J}_{3}$ of Lemma~\ref{lem:restrict}. Let $\mathbf b_1,\ldots,\mathbf b_{k}$ be the basis vectors in Lemma~\ref{lem:initial_generators} and define $U:=\sum_{j=1}^{k}\{0,\mathbf b_j\}$. Every element of $U$ has norm at most the sum of the lengths of the fixed lattice basis, so $U\subseteq (\mathscr{N}\mathscr{S}_{12}\epsilon/C_{10}) B_2^{n}$ for large $\mathscr{N}$. Thus $\mathscr{J}_{3}+U\subseteq H$ by the radii in Lemmas~\ref{lem:restrict} and~\ref{lem:upper}.

For $\mathscr{V}_{8}\in B^-$, $c\in C$ and $\mathbf e\in\{0,1\}^{k}$, adding the exponents of the least Taylor terms from the $k$ pairs $\{0,\mathbf b_j\}$ gives $(0,\mathbf e)\in G(U)$ by Lemmas~\ref{lem:initial_generators} and~\ref{lem:initial_sum}.
We have
\begin{align*}
 (\mathscr{U}_{6},\mathscr{V}_{8}+c+\mathbf e)&\in G((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i}^-)+\mathscr{J}_{3}+U)\\
 &\subseteq G((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i}^-)+H)\subseteq G((\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i})),
\end{align*}
where the first step follows from the addition rule in Lemma~\ref{lem:initial_sum} for $(\mathscr{U}_{6},\mathscr{V}_{8})$, $(0,c)$ and $(0,e)$, the second step follows from $\mathscr{J}_{3}+U\subseteq H$ and monotonicity of $G$ in Lemma~\ref{lem:initial}, and the last step follows from $(\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i}^-)+H\subseteq (\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i})$, since the minimum over all shifts in $H$ is at least $\mathscr{T}_{9}$ on $(\mathscr{J}_{3})_{\mathscr{T}_{9}}(\mathscr{T}_{i}^-)$. Thus $B^-+C+\{0,1\}^{k}\subseteq B$.

Let $\mathscr{K}_{8}^{k}:=[0,1]^{k}$, $h:=|B|^{1/k}$ and $\mathscr{S}_{13}:=|C|^{1/k}$. Since $\mathscr{K}_{8}^{k}+\mathscr{K}_{8}^{k}=\{0,1\}^{k}+\mathscr{K}_{8}^{k}$, we obtain $(B^-+\mathscr{K}_{8}^{k})+(C+\mathscr{K}_{8}^{k})\subseteq B+\mathscr{K}_{8}^{k}$. For nonempty $B^-$, Lemma~\ref{lem:brunn} at $1/C_{10}$ and dilation by two give $h\geq |B^-|^{1/k}+\mathscr{S}_{13}$, since distinct integer translates of $\mathscr{K}_{8}^{k}$ have disjoint interiors and unit volume.

Let $N_{\mathscr{J}_{3}}$ be the dimension of $\mathscr{S}_{9}(\mathscr{J}_{3})$ on the coordinate face. We have
\[
 \mathscr{S}_{13}\geq N_{\mathscr{J}_{3}}^{1/k}\geq \mathscr{N}\mathscr{S}_{12} \mathscr{W}_{k}^{1/k}(1-o(1)),
\]
where the first step follows from $|C|\geq N_{\mathscr{J}_{3}}$ by Lemma~\ref{lem:initial_face}, and the last step follows by taking the $k$th root of the dimension bound in Lemma~\ref{lem:restrict}.

The value $\mathscr{S}_{13}$ is common to all conditional sets, and $h>0$ almost surely.
We have
\[
 \frac{|B^-|}{|B|}\leq ((1-\mathscr{S}_{13}/h)^+)^{k}\leq (1+\mathscr{S}_{13}/h)^{-k}\leq\frac{h}{h+k\mathscr{S}_{13}},
\]
where the first step follows by subtracting $\mathscr{S}_{13}$ from the bound on $h$, dividing by $h$ and raising to the power $k$ when $B^-$ is nonempty, the second step follows from $(1-x)^+(1+x)\leq1$ for $x\geq0$, and the last step follows from $(1+\mathscr{S}_{13}/h)^{k}\geq1+k\mathscr{S}_{13}/h$ by the binomial theorem. If $B^-$ is empty, the left side is zero.

Taking expectations, we have
\[
 \mathscr{A}_{2}\leq\E[h/(h+k\mathscr{S}_{13})]\leq\E[h]/(\E[h]+k\mathscr{S}_{13}),
\]
where the first step follows from $\mathscr{A}_{2}=\E[|B^-|/|B|]$ and the conditional bound, and the last step follows from Jensen's inequality since $x/(x+k\mathscr{S}_{13})$ is concave on $x>0$. Subtracting from one gives $1-\mathscr{A}_{2}\geq k\mathscr{S}_{13}/(\E[h]+k\mathscr{S}_{13})$.

Let $u:=(k!)^{1/k}h$ and $S_u:=\{\mathscr{G}_{2}\geq0:\|\mathscr{G}_{2}\|_1\leq u\}$. The vertices of $S_u$ are the origin and $u$ times the standard basis vectors. The determinant of the edge matrix at the origin is therefore $u^{k}$.
We have
\[
 \operatorname{vol}_{k}(S_u)=u^{k}/k!=h^{k},
\]
where the first step follows from the simplex volume formula, and the last step follows by substituting $u=(k!)^{1/k}h$.

Among sets of this volume in the nonnegative orthant, $S_u$ minimizes the mean $\ell_1$ norm. Indeed, the part removed from $S_u$ has norm at most $u$ and the part added has equal volume and norm at least $u$.

For a uniform point in $S_u$, the probability that its norm is at most $s$ is $(s/u)^{k}$ for $0\leq s\leq u$ by scaling. Integrating $1-(s/u)^{k}$ over this interval gives the mean norm $ku/(k+1)$.
We have
\[
 \frac{k}{k+1}(k!)^{1/k}\E[h]\leq \E[\|\mathscr{V}_{8}\|_1]+k/C_{10}\leq k(\mathscr{N}/\mathscr{S}_{8}+1/C_{10}),
\]
where the first step follows by comparing the simplex with $B+\mathscr{K}_{8}^{k}$ conditionally and averaging, and the last step follows from the assumed first moment bound. Adding an independent uniform point of $\mathscr{K}_{8}^{k}$ to $\mathscr{V}_{8}$ gives the uniform law on $B+\mathscr{K}_{8}^{k}$ and adds $k/C_{10}$ to the mean norm.

Fix $\mathscr{S}_{12}>0$. Define $x_{\mathscr{N}}:=\mathscr{S}_{13}/\mathscr{N}$, $y_{\mathscr{N}}:=\E[h]/\mathscr{N}$, $v_{k}:=\mathscr{W}_{k}^{1/k}$ and $c_{k}:=(k+1)/((k!)^{1/k}\mathscr{S}_{8})$. For any $0<\delta<v_{k}$, the dimension bound gives $x_{\mathscr{N}}\geq \mathscr{S}_{12}(v_{k}-\delta)$ for all sufficiently large $\mathscr{N}$. The simplex estimate gives $y_{\mathscr{N}}\leq c_{k}(1+\mathscr{S}_{8}/(C_{10}\mathscr{N}))$, so eventually $y_{\mathscr{N}}\leq c_{k}+\delta$.
We have
\[
 \begin{aligned}
 \frac{1-\mathscr{A}_{2}}{\mathscr{S}_{12}}&\geq\frac{k x_{\mathscr{N}}}{\mathscr{S}_{12}(y_{\mathscr{N}}+k x_{\mathscr{N}})}\\
 &\geq\frac{k(v_{k}-\delta)}{y_{\mathscr{N}}+k\mathscr{S}_{12}(v_{k}-\delta)}\\
 &\geq\frac{k(v_{k}-\delta)}{c_{k}+\delta+k\mathscr{S}_{12}(v_{k}-\delta)},
 \end{aligned}
\]
where the first step follows from the bound on $1-\mathscr{A}_{2}$ after dividing numerator and denominator by $\mathscr{N}$ and both sides by $\mathscr{S}_{12}$, the second step follows from the lower bound on $x_{\mathscr{N}}$ since $x/(y_{\mathscr{N}}+kx)$ is increasing for $x>0$, and the last step follows by replacing $y_{\mathscr{N}}$ by its upper bound in the positive denominator.

The final expression is independent of $\mathscr{N}$. Taking the lower limit as $\mathscr{N}\to\infty$ and then letting $\delta\downarrow0$ gives the lower bound $kv_{k}/(c_{k}+k\mathscr{S}_{12}v_{k})$. Letting $\mathscr{S}_{12}\downarrow0$ gives $kv_{k}/c_{k}$, which is the first bound of the lemma by the definitions of $v_{k}$ and $c_{k}$.

For every $k\geq1$, the radius-$t$ ball has volume $\mathscr W_k\cdot(t/\sqrt k)^k$. Hence polar integration and the substitution $u:=\sqrt{k}t$ give
\[
 \int_{\mathbb R^k}e^{-\sqrt k\|\mathbf x\|}\d\mathbf x
 =\frac{k\mathscr W_k}{k^k}\int_0^\infty u^{k-1}e^{-u}\d u
 =\frac{k!\mathscr W_k}{k^k},
\]
where the last step uses repeated integration by parts. Since $2\sqrt k\|\mathbf x\|\leq k+\|\mathbf x\|^2$, we have
\[
 \frac{k!\mathscr W_k}{k^k}
 \geq e^{-k/2}\int_{\mathbb R^k}e^{-\|\mathbf x\|^2/2}\d\mathbf x
 =(2\pi/e)^{k/2},
\]
where the equality is the Gaussian integral. Taking $k$th roots gives $(k!\mathscr W_k)^{1/k}\geq k\sqrt{2\pi/e}$, proving the last inequality.
\end{proof}

\subsection{Orders of vanishing of the pullbacks and compactness}\label{sec:charts}

\begin{lemma}\label{lem:charts}
For a finite list of nonzero Laurent polynomials $\mathscr{G}_{\mathscr{Y}_{13}}$, each compact subset of the torus admits a finite cover by images of closed polydisks contained in the open domains of the test charts. The charts can be taken in coordinates adapted to a resolution of the product divisor.
\end{lemma}
\begin{proof}
Multiplying a Laurent polynomial by a character does not affect zeros on the torus. Apply Lemma~\ref{lem:resolution} to the divisor of the product. In adapted coordinates, apply the construction from Lemma~\ref{lem:average} to obtain test charts for this map. Lemma~\ref{lem:resolution} supplies the Jacobian condition. If the derivative had full rank at two distinct points of one fiber, both inverse branches would be defined on a common open set off the divisor, where the map is an isomorphism. Thus each fiber has at most one regular point. The inverse image of the compact set is compact by properness. Cover it by finitely many closed polydisks contained in the open coordinate charts and take their images.
\end{proof}

\begin{lemma}\label{lem:chart_polynomials}
In neighborhoods of the closed polydisks chosen in Lemma~\ref{lem:charts}, each polynomial satisfies $\mathscr{G}_{\mathscr{Y}_{13}}\circ\phi=\mathscr{Z}_{3}^{(\mathscr{X}_{1})_{\mathscr{Y}_{13}}}\mathscr{V}_{\mathscr{Y}_{13}}$ with $(\mathscr{X}_{1})_{\mathscr{Y}_{13}}\in\mathbb Z_{\geq0}^{n}$ and $\mathscr{V}_{\mathscr{Y}_{13}}$ holomorphic and nowhere zero.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:resolution} the divisor of the pulled-back product is supported on the coordinate hyperplanes in each adapted chart. Each factor has zeros only there. Dividing by the coordinate powers of its vanishing multiplicities leaves a holomorphic unit. The characters used to clear Laurent powers are themselves units on the torus.
\end{proof}

\begin{lemma}\label{lem:chart_jacobian}
In neighborhoods of the same closed polydisks of Lemma~\ref{lem:charts}, the complex Jacobian satisfies $\det_{\mathbb C}D\phi=\mathscr{Z}_{3}^\kappa \mathscr{V}_{9}$ with $\kappa\in\mathbb Z_{\geq0}^{n}$ and $\mathscr{V}_{9}$ holomorphic and nowhere zero.
\end{lemma}
\begin{proof}
The resolution map is an isomorphism off the product divisor. Its Jacobian determinant can therefore vanish only on the coordinate hyperplanes of the adapted chart. The Jacobian assertion of Lemma~\ref{lem:resolution} gives the displayed factorization there.
\end{proof}

\begin{lemma}\label{lem:chart_exponents}
Fix the dimension and list length. Suppose the total degrees are bounded after multiplying each Laurent polynomial by a monomial to remove its negative powers. Then the charts of Lemma~\ref{lem:charts} can be chosen so that all exponents in Lemmas~\ref{lem:chart_polynomials} and~\ref{lem:chart_jacobian} are uniformly bounded.
\end{lemma}
\begin{proof}
For uniformity, parametrize the nonzero polynomials of bounded degrees by coefficients. On a smooth dense open part of each irreducible parameter component, apply Lemma~\ref{lem:resolution} to the universal divisor on the product with the torus. By Lemma~\ref{lem:generic}, after shrinking the parameter open set, parameter coordinates extend the crossing coordinates to part of a local coordinate system. The monomial exponents remain unchanged on each fiber. The parameter coordinates are unchanged, so the corresponding diagonal block of the derivative is the identity. Thus the Jacobian exponents also agree with those on the fiber. The resulting proper map on the fiber remains an isomorphism away from the divisor. The finite list of divisor multiplicities bounds all exponents on this open set. Repeat on the closed complement by induction on its dimension. This gives the uniform bound.
\end{proof}

\begin{lemma}\label{lem:integral}
For a finite nonempty set of rows $\mathscr{A}_{\mathscr{I}_{1}\mathscr{Y}_{13}}\geq0$ define
\[
 \mathscr{S}_{14}(\mathscr{Y}_{12}):=\sum_{\mathscr{I}_{1}}\prod_{\mathscr{Y}_{13}} |\mathscr{G}_{\mathscr{Y}_{13}}(\mathscr{Y}_{12})|^{2\mathscr{A}_{\mathscr{I}_{1}\mathscr{Y}_{13}}},
\]
omitting zero exponents. If a positive-cost test satisfies
\begin{equation}\label{eqn:integral_divergence_condition}
 \sum_{\mathscr{Y}_{13}} \mathscr{A}_{\mathscr{I}_{1}\mathscr{Y}_{13}}\nu(\mathscr{G}_{\mathscr{Y}_{13}})\geq \mathscr{C}_{2}(\nu)\quad\text{for all }\mathscr{I}_{1},
\end{equation}
then $1/\mathscr{S}_{14}$ is nonintegrable in every neighborhood of $\phi(0)$. Conversely every point of such divergence in the interior of a compact set covered by Lemma~\ref{lem:charts} is the image of a point on the coordinate face of a test of unit cost on one of those charts satisfying Eq.~\eqref{eqn:integral_divergence_condition}.
\end{lemma}
\begin{proof}
Define $r_i:=a\exp(-\mathscr{R}_{6}(\mathscr{W}_{4})_i)$ and take the product of the annuli $r_i<|(\mathscr{Z}_{3})_i|<2r_i$. Choose $a>0$ small enough that the product maps into the prescribed neighborhood. For well-spaced $\mathscr{R}_{6}\to\infty$ the products are disjoint, since some weight is positive. Absolute convergence of the Taylor expansions bounds $|\mathscr{G}_{\mathscr{Y}_{13}}\circ\phi|$ by a constant times $e^{-\mathscr{R}_{6}\nu(\mathscr{G}_{\mathscr{Y}_{13}})}$. Thus $\mathscr{S}_{14}\circ\phi\leq C e^{-2\mathscr{R}_{6}\mathscr{C}_{2}(\nu)}$ and the volume with Jacobian factor $|\det_{\mathbb C}D\phi|^2$ is comparable to $e^{-2\mathscr{R}_{6}\mathscr{C}_{2}(\nu)}$. Each product contributes a fixed positive amount to the pulled-back integral. Each fiber contains at most a fixed number of regular points, with the bound depending only on $\phi$. Lemma~\ref{lem:holomorphic} therefore gives divergence on the target.

Conversely at least one lift of the point has a divergent pulled-back integral. Otherwise finitely many integrable neighborhoods cover the compact set of lifts. The remaining compact set of the closed disks maps away from the point, giving integrability on a neighborhood by Lemma~\ref{lem:holomorphic}, since almost every point there has at least one regular lift. In a chart at a divergent lift let $J$ be the coordinates that vanish there. Use the monomial forms in Lemmas~\ref{lem:chart_polynomials} and~\ref{lem:chart_jacobian}. Other factors and the absolute values of the units are bounded above and bounded away from zero locally. Off the coordinate hyperplanes, define $\mathscr{R}_k:=\log(a/|(\mathscr{Z}_{3})_k|)$ for $k\in J$ and $\mathscr{R}_k:=0$ for $k\notin J$. After angular integration, the integrand in the logarithmic radii $\mathscr{R}_k$, including the Jacobian factor, is comparable to
\[
 \exp\{2\min_{\mathscr{I}_{1}}\sum_{\mathscr{Y}_{13}} \mathscr{A}_{\mathscr{I}_{1}\mathscr{Y}_{13}}\langle(\mathscr{X}_{1})_{\mathscr{Y}_{13}},\mathscr{R}\rangle
       -2\langle\kappa+\mathscr{E}_{5},\mathscr{R}\rangle\}.
\]
Here $\mathscr E_{5}$ is the vector of ones, from the planar radial area factors. There must be a vanishing coordinate, and the exponent cannot be strictly negative everywhere on the compact allowed simplex $\langle\kappa+\mathscr{E}_{5},\mathscr{R}\rangle=1$. Otherwise homogeneity gives exponential decay and a finite integral. The resulting weights are supported on $J$ and satisfy Eq.~\eqref{eqn:integral_divergence_condition}. Thus the lift belongs to the corresponding coordinate face.
\end{proof}

\begin{lemma}\label{lem:compact}
For each fixed sufficiently large $\mathscr{N}$, Eq.~\eqref{eqn:test_array_objective} attains its minimum.
\end{lemma}
\begin{proof}
Consider any family of lists of fixed length and bounded degree. Evaluate the entries of each list at a common test $\nu$ of unit cost to obtain the vector $(\nu(\mathscr{G}_{\mathscr{Y}_{13}}))_{\mathscr{Y}_{13}}$. A compact subset of these vectors dominates all of them coordinatewise. To see this, fix a list and a test of unit cost with $a_{\mathscr{Y}_{13}}:=\nu(\mathscr{G}_{\mathscr{Y}_{13}})$. If some $a_{\mathscr{Y}_{13}}>0$, use Lemma~\ref{lem:integral} on $\mathscr{S}_{14}:=\sum_{\mathscr{Y}_{13}:a_{\mathscr{Y}_{13}}>0}|\mathscr{G}_{\mathscr{Y}_{13}}|^{2/a_{\mathscr{Y}_{13}}}$. Its first direction gives divergence at the chart center's image. The converse gives a chart in which each pullback is a coordinate monomial times a holomorphic unit and the orders are at least $a_{\mathscr{Y}_{13}}$ for all $\mathscr{Y}_{13}$. If all orders vanish, any such chart from Lemma~\ref{lem:charts} suffices. For each exponent array that actually occurs, the vectors $(\langle\mathscr{W}_{4},(\mathscr{X}_{1})_{\mathscr{Y}_{13}}\rangle)_{\mathscr{Y}_{13}}$ with $\mathscr{W}_{4}\geq0$ and $\langle\kappa+\mathscr{E}_{5},\mathscr{W}_{4}\rangle=1$ form the continuous image of a compact simplex. Lemma~\ref{lem:chart_exponents} leaves finitely many arrays, proving the assertion.

Normalize $\max_{\mathscr{V}_{7}} \mathscr{T}_{i\mathscr{V}_{7}}=1$ for each $i$ by homogeneity. Then $(\mathscr{J}_{4})_\nu(\mathscr{T}_{i})\geq1$ by Lemmas~\ref{lem:rank_singleton} and~\ref{lem:rank_monotone}. Every term in Eq.~\eqref{eqn:test_array_objective} is nonnegative in this normalization. Comparing with the zero test and unit weights on each support gives the upper bound $B:=\frac{1}{l}\sum_{i=1}^l \log |\mathscr{S}_{i}|$ on the cost needed, and $\mathscr{T}_{i\mathscr{V}_{7}}\geq e^{-l B/\pi_{i\mathscr{V}_{7}}}$ on $\mathscr{S}_{i}$ on this sublevel set.

Fix a permutation of each support and impose the corresponding closed nonincreasing inequalities on the weights, allowing ties. Each integral is the sum of the prefix ranks multiplied by successive differences of the weights, with final next weight zero. Minimize also over a joint list of bases of all these prefixes, replacing each rank by its basis sum. The coefficients are nonnegative, so this preserves the infimum by Lemma~\ref{lem:rank}. Use the compact domination assertion for the family of joint lists, whose degrees are bounded at fixed $\mathscr{N}$. With cost held fixed, raising the orders cannot increase the objective. For a test of positive cost, divide all its weights by the cost to obtain a test of unit cost. Thus it suffices to scale the vectors in the compact set above by factors in $[0,B]$. Multiplying the weights of the common test by the same factor realizes each scaled vector for its list. At zero cost all orders are zero. The resulting function is continuous on compact data, with positive logarithm arguments, so it attains its minimum. Take the least value across the orderings.
\end{proof}

\begin{lemma}\label{lem:vanish}
Fix $\mathscr S_{8}>0$. Let $\mathscr{G}_1,\ldots,\mathscr{G}_{\mathscr{M}_{6}}$ be nonzero Laurent polynomials supported in $L\cap m_0K$ for a convex body $K$ and $m_0>0$. Suppose their span contains a character. If for some $\mathscr{W}^{(1)}_{\mathscr{Y}_{13}}>0$ the expression
\[
 \sum_{\mathscr{Y}_{13}} \mathscr{W}^{(1)}_{\mathscr{Y}_{13}} e^{-\mathscr{S}^{(1)}_{\mathscr{Y}_{13}}(\nu)},\qquad \mathscr{S}^{(1)}_{\mathscr{Y}_{13}}(\nu):=(\mathscr{S}_{8}/m_0)\nu(\mathscr{G}_{\mathscr{Y}_{13}})-\mathscr{C}_{2}(\nu)
\]
attains its minimum and all tests attaining it are zero-dimensional, then $L+\mathscr{S}_{8}K=\mathbb R^{n}$.
\end{lemma}
\begin{proof}
 At a minimizer $\nu_*$ define $\mathscr{Y}^{(1)}_{\mathscr{Y}_{13}}:=\mathscr{S}^{(1)}_{\mathscr{Y}_{13}}(\nu_*)$. The zero test is excluded, so the minimum is strictly below $\sum_{\mathscr{Y}_{13}} \mathscr{W}^{(1)}_{\mathscr{Y}_{13}}$, and some $\mathscr{Y}^{(1)}_{\mathscr{Y}_{13}}>0$. For every test at least one $\mathscr{G}_{\mathscr{Y}_{13}}$ has order zero since the span contains a character. Thus $\min_{\mathscr{Y}_{13}} \mathscr{S}^{(1)}_{\mathscr{Y}_{13}}(\nu)=-\mathscr{C}_{2}(\nu)$.

Form the polytope of probability vectors $\mathscr{P}_{1}$ with $\mathscr{P}_{1}\cdot \mathscr{Y}^{(1)}\geq0$. Denote its vertex set by $Q$. For any positive-cost test satisfying $\mathscr{P}_{1}\cdot \mathscr{S}^{(1)}(\nu)\geq0$ for all $\mathscr{P}_{1}\in Q$, one has $\mathscr{S}^{(1)}(\nu)\geq\mathscr{R}_{7} \mathscr{Y}^{(1)}$ coordinatewise for some $\mathscr{R}_{7}>0$. Indeed the inequalities extend to the whole polytope by the bounded case of Lemma~\ref{lem:recession}. Let $\mathscr{R}_{7}:=\min_{\mathscr{Y}^{(1)}_{\mathscr{Y}_{13}}>0}\mathscr{S}^{(1)}_{\mathscr{Y}_{13}}(\nu)/\mathscr{Y}^{(1)}_{\mathscr{Y}_{13}}$. The unit vectors with $\mathscr{Y}^{(1)}_{\mathscr{Y}_{13}}\geq0$ give nonnegativity on those indices. For $\mathscr{Y}^{(1)}_j<0$ obtain a probability vector by dividing $(-\mathscr{Y}^{(1)}_j)\mathbf e_{\mathscr{Y}_{13}}+\mathscr{Y}^{(1)}_{\mathscr{Y}_{13}} \mathbf e_j$ by the sum of its entries, with $\mathscr{Y}_{13}$ attaining the minimum. This proves the comparison, and $\min_{\mathscr{Y}_{13}} \mathscr{S}^{(1)}_{\mathscr{Y}_{13}}(\nu)<0$ forces $\mathscr{R}_{7}>0$. Hence $\nu/\mathscr{R}_{7}$ is a minimizer and $\nu$ has dimension zero.

Define
\[
 \mathscr{W}_{5}(\mathscr{Y}_{12}):=\log\sum_{\mathscr{P}_{1}\in Q}\prod_{\mathscr{Y}_{13}} |\mathscr{G}_{\mathscr{Y}_{13}}(\mathscr{Y}_{12})|^{2\mathscr{S}_{8}(\mathscr{P}_{1})_{\mathscr{Y}_{13}}/m_0}.
\]
The inequalities of Lemma~\ref{lem:integral} for this sum are exactly $\mathscr{P}_{1}\cdot \mathscr{S}^{(1)}(\nu)\geq0$. They hold for $\nu_*$, giving a point $(\mathscr{Y}_{12})_*$ of divergence of $e^{-\mathscr{W}_{5}}$. In a compact neighborhood the converse in that lemma puts every divergence point in the interior on the image of a coordinate face of a zero-dimensional test. Each chart is constant on each such face by vanishing of its differential along the face. There are finitely many charts and coordinate faces, hence only finitely many such points. Shrink the neighborhood to isolate $(\mathscr{Y}_{12})_*$.

For the lattice basis $\mathbf b_i$, define $\mathscr{T}_{11}$ by its real coordinates $\langle \mathbf b_i,\mathscr{T}_{11}\rangle:=\log|(\mathscr{Y}_{12})_i|$ and use the arguments of the $(\mathscr{Y}_{12})_i$ as angular coordinates. Flat volume $\d \mathscr{M}_{7}$ in these logarithmic coordinates is a fixed multiple of $\prod_i|(\mathscr{Y}_{12})_i|^{-2}$ times Euclidean volume. Define $s_{K}(\mathscr{T}_{11}):=\max_{\mathscr{Y}_{14}\in K}\langle \mathscr{Y}_{14},\mathscr{T}_{11}\rangle$. The supports and the probability weights imply
\begin{equation}\label{eqn:potential_growth_bound}
 \mathscr{W}_{5}(\mathscr{Y}_{12})\leq C+2\mathscr{S}_{8} s_{K}(\mathscr{T}_{11}).
\end{equation}
For $\mathscr{Y}_{15}\in\mathbb R^{n}$, $\epsilon>0$ define $\mathscr{W}_{6}:=\mathscr{W}_{5}+2\langle \mathscr{Y}_{15},\mathscr{T}_{11}\rangle+\epsilon\sqrt{1+\|\mathscr{T}_{11}\|^2}$. Choose a smooth cutoff $\mathscr{U}_{7}$ equal to one near $(\mathscr{Y}_{12})_*$ and compactly supported in the isolating neighborhood. We solve
\begin{equation}\label{eqn:dbar_solution_bound}
 \bar\partial \mathscr{H}_{5}=\bar\partial\mathscr{U}_{7},\qquad \int |\mathscr{H}_{5}|^2 e^{-\mathscr{W}_{6}}\d \mathscr{M}_{7}<\infty.
\end{equation}

For this, replace each $|\mathscr{G}_{\mathscr{Y}_{13}}|^2$ in $\mathscr{W}_{5}$ by $|\mathscr{G}_{\mathscr{Y}_{13}}|^2+\mathscr{E}_{6}$ for $\mathscr{E}_{6}>0$. Each $\log(|\mathscr{G}_{\mathscr{Y}_{13}}|^2+\mathscr{E}_{6})$ is plurisubharmonic since its complex Hessian in a direction $w$ is $\mathscr{E}_{6}|D\mathscr{G}_{\mathscr{Y}_{13}}(w)|^2/(|\mathscr{G}_{\mathscr{Y}_{13}}|^2+\mathscr{E}_{6})^2$. The logarithm of a sum of exponentials is increasing in each argument and has positive semidefinite Hessian, the covariance of the coordinate vectors with probabilities proportional to the exponentials. The chain rule therefore gives plurisubharmonicity of the regularized sum inside the weight after taking its logarithm. The term linear in $\mathscr{T}_{11}$ is pluriharmonic. The last term has positive definite complex Hessian in local logarithmic coordinates by strict positivity of the real Hessian of $\sqrt{1+\|\mathscr{T}_{11}\|^2}$. This gives a positive lower bound for the least complex Hessian eigenvalue on the compact support of $\bar\partial\mathscr{U}_{7}$, independent of $\mathscr{E}_{6}$. Add $\sum_i\log|(\mathscr{Y}_{12})_i|^2$ to the weight to use Euclidean volume, which leaves this Hessian unchanged. The torus $(\mathbb C^*)^n$ is a pseudoconvex domain in $\mathbb C^n$ by the strictly plurisubharmonic exhaustion $\sum_i(|(\mathscr{Y}_{12})_i|^2+|(\mathscr{Y}_{12})_i|^{-2})$. Apply Lemma~\ref{lem:hormander} to $g:=\bar\partial\mathscr{U}_{7}$ and the smooth strictly plurisubharmonic weights with $\mathscr{E}_{6}:=1/j$. They decrease to $\mathscr{W}_{6}+\sum_i\log|(\mathscr{Y}_{12})_i|^2$. The form is closed and its weighted squared norm is finite because $e^{-\mathscr{W}_{5}}$ is locally integrable on its compact support away from $(\mathscr{Y}_{12})_*$. This proves Eq.~\eqref{eqn:dbar_solution_bound}.

By Lemma~\ref{lem:angular}, $\mathscr{G}_{3}:=\mathscr{U}_{7}-\mathscr{H}_{5}$ is holomorphic and $\mathscr{H}_{5}$ is holomorphic near $(\mathscr{Y}_{12})_*$. The difference $\mathscr{W}_{6}-\mathscr{W}_{5}$ is locally bounded, so $e^{-\mathscr{W}_{6}}$ also has infinite integral near this point. Continuity and Eq.~\eqref{eqn:dbar_solution_bound} force $\mathscr{H}_{5}((\mathscr{Y}_{12})_*)=0$, so $\mathscr{G}_{3}((\mathscr{Y}_{12})_*)=1$. Apply the angular bound of Lemma~\ref{lem:angular} with $x_i:=\langle \mathbf b_i,\mathscr{T}_{11}\rangle$ and let $k\in\mathbb Z^n$ be the angular index supplied by that lemma. Define $v:=\sum_i k_i\mathbf b_i\in L$. For large $\|\mathscr{T}_{11}\|$ one has $\mathscr{G}_{3}=-\mathscr{H}_{5}$. The angular bound, Eq.~\eqref{eqn:potential_growth_bound} and Eq.~\eqref{eqn:dbar_solution_bound} imply
\[
 \int_{\|\mathscr{T}_{11}\|>R}
 e^{2\langle v-\mathscr{Y}_{15},\mathscr{T}_{11}\rangle-2\mathscr{S}_{8} s_{K}(\mathscr{T}_{11})-\epsilon\sqrt{1+\|\mathscr{T}_{11}\|^2}}\d \mathscr{T}_{11}<\infty .
\]
Thus $v-\mathscr{Y}_{15}\in \mathscr{S}_{8}K+(\epsilon/C_{10}) B_2^{n}$, since otherwise strict separation gives exponential growth on an open cone. Send $\epsilon$ to zero, retaining one of the finitely many possible lattice vectors along a subsequence. Since $K$ is closed, the retained vector satisfies $v-\mathscr{Y}_{15}\in \mathscr{S}_{8}K$. We have
\[
 -\mathscr{Y}_{15}=(-v)+(v-\mathscr{Y}_{15})\in L+\mathscr{S}_{8}K,
\]
where the first step follows by cancellation of $v$, and the last step follows from $-v\in L$ and $v-\mathscr{Y}_{15}\in \mathscr{S}_{8}K$. This holds for every $\mathscr{Y}_{15}$ without a symmetry requirement on $K$.
\end{proof}

\subsection{The cost of a chain of projections}\label{sec:projection_chain}

\begin{lemma}\label{lem:projection_chain_depth}
Let $K$ lie in an affine space of dimension $k$. Define $\mathscr{Y}_{\mathscr{M}_{8}}:=K$ and $\mathscr{R}_{\mathscr{M}_{8}}:=k$. Consider a chain of rational projections $\mathscr{Y}_{\mathscr{M}_{8}}\to\cdots\to \mathscr{Y}_0$ with ambient dimensions $\mathscr{R}_{\mathscr{M}_{8}}\geq\cdots\geq \mathscr{R}_0$. Each projection to a lower level factors through all intervening levels. At each step let $A$ be the linear part of the projection and $L$ the lattice of differences in its domain. Use $A(L)$ on the image and $L\cap\operatorname{kern}(A)$ on each fiber. Let $\mathscr{W}_0$ be the largest normalized section volume of $\mathscr{Y}_0$ and $\mathscr{W}_{\mathscr{I}_{2}}$ the supremum of that quantity over fibers of $\mathscr{Y}_{\mathscr{I}_{2}}\to \mathscr{Y}_{\mathscr{I}_{2}-1}$ for $\mathscr{I}_{2}>0$, as in Definition~\ref{def:potential}. Define
\[
 \mathscr{E}_{\mathscr{I}_{2}}:=C_1^{-\mathscr{I}_{2}},\qquad \mathscr{W}_{7}:=\prod_{\mathscr{I}_{2}=0}^{\mathscr{M}_{8}} \mathscr{W}_{\mathscr{I}_{2}}^{\mathscr{E}_{\mathscr{I}_{2}}},\qquad
 \mathscr{M}_{8}:=\min\{i\geq1:C_1^i\geq n\lceil\log_2(2\mathscr{S}_0)\rceil\}.
\]
Initially $K\subseteq \mathscr{S}_0 B_2^{n}$ with lattice $\mathbb Z^{n}$, $\mathscr{S}_0\geq1$, and each lower image is a point. Suppose the following rules hold with absolute constants $\mathscr{B}_{12},\mathscr{A}_{3},\mathscr{B}_{13}\geq1$, $\mathscr{A}_{4}>0$ and sufficiently large absolute $\mathscr{S}_{15}$.

Intersecting the section with a lattice hyperplane reduces $k$ and restricts each map to the new domain. A branch fixes all $\mathscr{S}_{16}:=\mathscr{R}_0>0$ bottom coordinates, giving at most $\mathscr{B}_{12}^{\mathscr{S}_{16}} \mathscr{W}_0$ children whose real sections are nonempty.

When $\mathscr{R}_0=0$, adjoin the selected directions from level $\mathscr{I}_{2}$ to the projection at level $\mathscr{I}_{2}-1$. This increases $\mathscr{R}_{\mathscr{I}_{2}-1}$ by $\mathscr{R}_{8}\geq1$ and preserves the other ranks. Define $\mathscr{S}_{\mathscr{I}_{2}}:=\mathscr{S}_{15}(\mathscr{I}_{2}+1)C_1^{\mathscr{I}_{2}}$ and $\mathscr{S}_{17}:=2^{\mathscr{K}_{9}} \mathscr{S}_{\mathscr{I}_{2}}$. There is at most one central child at $\mathscr{K}_{9}=0$ and at most $\mathscr{B}_{13}^{\mathscr{R}_{8}}$ children at each integer $\mathscr{K}_{9}\geq1$. The only changing upper bounds are
\[
 \mathscr{W}'_{\mathscr{I}_{2}-1}\leq(\mathscr{A}_{3}2^{\mathscr{I}_{2}}\mathscr{S}_{17})^{\mathscr{R}_{8}}\mathscr{W}_{\mathscr{I}_{2}-1},\qquad
 \mathscr{W}'_{\mathscr{I}_{2}}\leq \mathscr{W}_{\mathscr{I}_{2}}
 \begin{cases}
  1& \mathscr{K}_{9}=0,\\
  e^{-\mathscr{A}_{4}\mathscr{S}_{17}\mathscr{R}_{8}}& \mathscr{K}_{9}\geq1.
 \end{cases}
\]
All other factors are nonincreasing.

Then the depth is at most $(\mathscr{M}_{8}+1)n$.
\end{lemma}
\begin{proof}
Consider the nonnegative integer
\[
 k+\sum_{\mathscr{I}_{2}=1}^{\mathscr{M}_{8}}(k-\mathscr{R}_{\mathscr{I}_{2}-1}).
\]
Intersecting the section with a lattice hyperplane reduces $k$. Each gap is the dimension of a kernel and cannot increase under restriction. A branch decreases $k$ and each $\mathscr{R}_i$ by $\mathscr{S}_{16}$, preserving all gaps. Adding $\mathscr{R}_{8}$ directions at level $\mathscr{I}_{2}-1$ decreases the gap indexed by $\mathscr{I}_{2}$ by $\mathscr{R}_{8}$ and leaves all other terms fixed. Thus the integer decreases by at least one per edge. At the root it is at most $(\mathscr{M}_{8}+1)n$, proving the bound.
\end{proof}

\begin{lemma}\label{lem:projection_chain_weight}
Under the rules and initial conditions of Lemma~\ref{lem:projection_chain_depth}, the sum of $\mathscr{W}_{7}$ over nonempty nodes at each depth is $2^{O(n)}$.
\end{lemma}
\begin{proof}
Every nonempty node has $\mathscr{W}_{7}\geq1$ by point sections. At the root only $\mathscr{W}_{\mathscr{M}_{8}}$ can exceed one. A section in dimension $d$ fits in a cube of side $2\mathscr{S}_0$ in its affine span. If $W$ is the subspace parallel to the section, integrality gives $\det(\mathbb Z^n\cap W)\geq1$.
We have
\[
 \mathscr{W}_{7}\leq(2\mathscr{S}_0)^{n/C_1^{\mathscr{M}_{8}}}\leq e,
\]
where the first step follows from the cube bound with $d\leq n$ and $\mathscr{E}_{\mathscr{M}_{8}}=C_1^{-\mathscr{M}_{8}}$, and the last step follows from $n\log(2\mathscr{S}_0)\leq C_1^{\mathscr{M}_{8}}$ by the choice of $\mathscr{M}_{8}$ and $\log 2<1$.

After restriction to a layer, each new fiber lies in the corresponding old fiber. For the new and old lattices $L'$ and $L$ in these fibers, we have $L'\cap W\subseteq L\cap W$ whenever $W$ is parallel to a section of the new fiber. The normalized section volumes cannot increase. Each gap $k-\mathscr{R}_i$ is the dimension of a kernel, hence cannot increase. At a branch, every $\mathscr{R}_i$ falls by $\mathscr{S}_{16}$ and $\mathscr{W}'_0=1$. Let $\mathscr{W}_{7}'$ denote the potential of a child.
We have
\[
 \sum \mathscr{W}_{7}'\leq \mathscr{B}_{12}^{\mathscr{S}_{16}} \mathscr{W}_0 \mathscr{W}_{7}/\mathscr{W}_0=\mathscr{B}_{12}^{\mathscr{S}_{16}} \mathscr{W}_{7},
\]
where the first step follows by multiplying the branch bound in Lemma~\ref{lem:projection_chain_depth} by $\mathscr{W}_{7}/\mathscr{W}_0$, since $\mathscr{E}_0=1$ and the other factors cannot increase, and the last step follows by canceling $\mathscr{W}_0$, which is at least one at a nonempty node.

When the projection at level $\mathscr{I}_{2}-1$ gains directions from level $\mathscr{I}_{2}$, define
\begin{align*}
 L_{\mathscr{I}_{2}}&:=(\mathscr{A}_{3}2^{\mathscr{I}_{2}}\mathscr{S}_{\mathscr{I}_{2}})^{\mathscr{E}_{\mathscr{I}_{2}-1}},\\
 \mathscr{V}_{\mathscr{K}_{9}}&:=\mathscr{B}_{13}2^{\mathscr{K}_{9}\mathscr{E}_{\mathscr{I}_{2}-1}}e^{-\mathscr{A}_{4}\mathscr{S}_{15}(\mathscr{I}_{2}+1)2^{\mathscr{K}_{9}}}
\end{align*}
for $\mathscr{K}_{9}\geq1$. The central child contributes at most $L_{\mathscr{I}_{2}}^{\mathscr{R}_{8}}$. At $\mathscr{K}_{9}\geq1$, the factor from $\mathscr{W}_{\mathscr{I}_{2}-1}$ is at most $L_{\mathscr{I}_{2}}^{\mathscr{R}_{8}} 2^{\mathscr{K}_{9}\mathscr{R}_{8}\mathscr{E}_{\mathscr{I}_{2}-1}}$, and the factor from $\mathscr{W}_{\mathscr{I}_{2}}$ is at most $e^{-\mathscr{A}_{4}\mathscr{S}_{15}(\mathscr{I}_{2}+1)2^{\mathscr{K}_{9}} \mathscr{R}_{8}}$ since $\mathscr{E}_{\mathscr{I}_{2}}\mathscr{S}_{\mathscr{I}_{2}}=\mathscr{S}_{15}(\mathscr{I}_{2}+1)$. Multiplying by the count $\mathscr{B}_{13}^{\mathscr{R}_{8}}$ gives $L_{\mathscr{I}_{2}}^{\mathscr{R}_{8}} \mathscr{V}_{\mathscr{K}_{9}}^{\mathscr{R}_{8}}$.
We have
\[
 \frac{\sum \mathscr{W}_{7}'}{\mathscr{W}_{7}}\leq L_{\mathscr{I}_{2}}^{\mathscr{R}_{8}}(1+\sum_{\mathscr{K}_{9}\geq1}\mathscr{V}_{\mathscr{K}_{9}}^{\mathscr{R}_{8}})
 \leq L_{\mathscr{I}_{2}}^{\mathscr{R}_{8}}(1+\sum_{\mathscr{K}_{9}\geq1}\mathscr{V}_{\mathscr{K}_{9}})^{\mathscr{R}_{8}},
\]
where the first step follows by summing these contributions over the children in Lemma~\ref{lem:projection_chain_depth}, and the last step follows from the multinomial expansion for integer $\mathscr{R}_{8}\geq1$ and nonnegativity of all terms.

Let $x:=\mathscr{A}_{4}\mathscr{S}_{15}(\mathscr{I}_{2}+1)$. Choose $\mathscr{S}_{15}$ large enough that $x\geq\log 2$ and $\log \mathscr{B}_{13}+\mathscr{K}_{9}\mathscr{E}_{\mathscr{I}_{2}-1}\log2\leq x2^{\mathscr{K}_{9}-1}$ for all $\mathscr{K}_{9}\geq1$, possible since $\mathscr{E}_{\mathscr{I}_{2}-1}\leq1$ and $\mathscr{K}_{9}\leq2^{\mathscr{K}_{9}-1}$.
We have
\[
 \sum_{\mathscr{K}_{9}\geq1}\mathscr{V}_{\mathscr{K}_{9}}\leq\sum_{\mathscr{K}_{9}\geq1}e^{-x2^{\mathscr{K}_{9}-1}}
 \leq\sum_{\mathscr{K}_{9}\geq1}e^{-x\mathscr{K}_{9}}=\frac{e^{-x}}{1-e^{-x}}\leq2e^{-x},
\]
where the first step follows by absorbing the positive terms in $\log \mathscr{V}_{\mathscr{K}_{9}}$ into $(x2^{\mathscr{K}_{9}})/C_{10}$, the second step follows from $2^{\mathscr{K}_{9}-1}\geq \mathscr{K}_{9}$, the third step follows by summing the geometric series, and the last step follows from $e^{-x}\leq 1/C_{10}$.

Define $\mathscr{A}_{\mathscr{I}_{2}}:=\mathscr{E}_{\mathscr{I}_{2}-1}\log(\mathscr{A}_{3}2^{\mathscr{I}_{2}}\mathscr{S}_{\mathscr{I}_{2}})+2e^{-\mathscr{A}_{4}\mathscr{S}_{15}(\mathscr{I}_{2}+1)}$. The extra factor is at most $e^{\mathscr{R}_{8}\mathscr{A}_{\mathscr{I}_{2}}}$ by $1+2e^{-x}\leq\exp(2e^{-x})$ and $\log L_{\mathscr{I}_{2}}=\mathscr{E}_{\mathscr{I}_{2}-1}\log(\mathscr{A}_{3}2^{\mathscr{I}_{2}}\mathscr{S}_{\mathscr{I}_{2}})$. The sum of the $\mathscr{A}_{\mathscr{I}_{2}}$ over $\mathscr{I}_{2}\geq1$ is bounded by an absolute constant since the first term is $O((\mathscr{I}_{2}+1)C_1^{-\mathscr{I}_{2}})$ and the second decays geometrically. Thus the following weight at each node bounds the total weight of its children
\[
 \mathscr{B}_{12}^{k} \mathscr{W}_{7}\exp(\sum_{\mathscr{I}_{2}=1}^{\mathscr{M}_{8}}\mathscr{A}_{\mathscr{I}_{2}}(k-\mathscr{R}_{\mathscr{I}_{2}-1})).
\]
Indeed, increasing the rank at level $\mathscr{I}_{2}-1$ by $\mathscr{R}_{8}$ decreases just the gap indexed by $\mathscr{I}_{2}$ by the same amount. A branch preserves every gap. Intersecting with a lattice hyperplane increases neither $k$ nor any gap. The root weight is $2^{O(n)}$, since $\mathscr{W}_{7}\leq e$ there and $\sum_{\mathscr{I}_{2}}\mathscr{A}_{\mathscr{I}_{2}}$ is bounded. Induction on the depth bounds the sum of these weights at each depth by the root weight. Each weight is at least $\mathscr{W}_{7}$ since $\mathscr{B}_{12}\geq1$ and all $\mathscr{A}_{\mathscr{I}_{2}}$ are nonnegative.
\end{proof}

\begin{lemma}\label{lem:projection_chain_covering}
For the images and lattices of Lemma~\ref{lem:projection_chain_depth}, if $\mathscr{R}_0=0$ and one fiber at each level covers its kernel at scale $1/C_{10}^{\mathscr{I}_{2}}$, then $K$ meets every lattice shift.
\end{lemma}
\begin{proof}
Suppose a quotient covers at scale $\mathscr{S}_{18}$ and a fiber over $y$ covers its kernel at scale $\mathscr{S}_{19}$. Subtract $\mathscr{S}_{19}y$ from the projected target before using the quotient covering. Lift the resulting lattice and body terms, then use the fiber covering to correct the residual as in Lemma~\ref{lem:join}. By convexity the combined body term belongs to the body scaled by $\mathscr{S}_{18}+\mathscr{S}_{19}$. Starting with a point, lift one quotient at a time. The scale increases by $C_{10}^{-\mathscr{I}_{2}}$ at level $\mathscr{I}_{2}$. Thus the total scale is bounded by the sum of these increments.
We have
\[
 \sum_{\mathscr{I}_{2}=1}^{\mathscr{M}_{8}} \frac{1}{C_{10}^{\mathscr{I}_{2}}}=1-1/C_{10}^{\mathscr{M}_{8}}<1,
\]
where the first step follows by summing the finite geometric series with ratio $1/C_{10}$ and $C_{10}=2$, and the last step follows from $1/C_{10}^{\mathscr{M}_{8}}>0$. Translate $K$ to contain zero, increase the scale to one and translate back. This proves the claim.
\end{proof}

\subsection{Proofs of the main theorems}\label{sec:main_theorem}

\begin{theorem}[Lattice feasibility in single exponential time, formal version of Theorem~\ref{thm:integer_programming}]\label{thm:integer_programming_formal}
\samepage
Let $m\geq 0$ be an integer.
Let $R\geq 1$ be a known integer and let $M\in\mathbb Q^{m\times m}$ be nonsingular. Define $L:=M\mathbb Z^m$ and $\operatorname{enc}\langle M,R\rangle:=m+\lceil\log_2(2R)\rceil+\operatorname{enc}\langle M\rangle$. Let $K\subseteq R B_2^m$ be a compact convex set given by a strong separation oracle as in Definition~\ref{def:oracle} with input length $\operatorname{enc}\langle M,R\rangle$. The set $K$ may be empty or lower-dimensional. No lower bound on its inradius is required.

For every $0<F<1/C_{10}$, there is a randomized algorithm that uses
\[
 2^{O(m)}\operatorname{poly}(\operatorname{enc}\langle M,R\rangle,\log(1/F))
\]
oracle calls and bit operations. With probability at least $1-F$, it returns a point of $K\cap L$ or correctly reports that $K\cap L=\emptyset$. A zero-error algorithm solves the same problem using $2^{O(m)}\operatorname{poly}(\operatorname{enc}\langle M,R\rangle)$ oracle calls and bit operations in expectation.
\end{theorem}
\begin{proof}
If $m=0$, one oracle query determines whether the origin belongs to $K$. Assume $m\geq 1$.
Define $s:=\lceil\log_2(1/F)\rceil$. Apply Lemma~\ref{lem:oracle} with $n:=m$, $R_1:=R$, the same $K,M$ and failure parameter $1/C_{10}^s$. Then the input length is $\operatorname{enc}\langle M,R\rangle$, and $1/C_{10}^s\leq F$ with $s=O(\log(1/F))$. The zero-error guarantee follows from the same lemma. Since $m\leq\operatorname{enc}\langle M\rangle$, we have $\operatorname{enc}\langle M,R\rangle=O(\log(2R)+\operatorname{enc}\langle M\rangle)$.
\end{proof}

\begin{theorem}[Integer linear optimization in single exponential time via the zero-error version of Theorem~\ref{thm:integer_programming}]\label{thm:integer_linear_optimization}
Let $m\geq 0$ be an integer.
Let $A\in\mathbb Q^{q\times m}$, $\mathbf b\in\mathbb Q^q$ and $v\in\mathbb Q^m$ have total binary encoding length $\operatorname{enc}\langle A,\mathbf b,v\rangle$. In $2^{O(m)}\operatorname{poly}(\operatorname{enc}\langle A,\mathbf b,v\rangle)$ expected bit operations, a zero-error randomized algorithm returns an optimal solution to
\[
 \max\{\langle v,\mathbf x\rangle : A\mathbf x\leq \mathbf b, \mathbf x\in\mathbb Z^m\},
\]
reports infeasibility, or detects unboundedness.
\end{theorem}
\begin{proof}
If $m=0$, the empty vector is optimal when $0\leq \mathbf b$, and the problem is infeasible otherwise. Assume $m\geq 1$.
Apply the reduction in the proof of Lemma~\ref{lem:ilp} with $n:=m$. The box $[-B,B]^m$ constructed there preserves feasibility and any finite optimum. After finding a feasible integer point in the box, the reduction tests for an improving recession direction in the original polyhedron. If no such direction exists, it finds an optimum by binary search over integral objective thresholds after clearing denominators.

The reduction makes polynomially many bounded feasibility queries. The box lies in $R B_2^m$ for $R:=\max\{1,mB\}$, and $\log(2R)$ is polynomial in $\operatorname{enc}\langle A,\mathbf b,v\rangle$. Each query uses $M:=I_m$, and the rational inequalities give a strong separation oracle. By Theorem~\ref{thm:integer_programming_formal}, we can therefore answer each query with zero error in $2^{O(m)}\operatorname{poly}(\operatorname{enc}\langle A,\mathbf b,v\rangle)$ expected bit operations. Summing these expectations and including the polynomial work of the reduction gives the stated bound.
\end{proof}

\clearpage
\section{Nearly Linear Dependence on the Input Length}\label{sec:faster}

\subsection{Integer linear optimization with explicit inequalities}\label{sec:bit_result}

\begin{theorem}[Bit complexity of integer linear optimization]\label{thm:bit_optimization}
Let $A\in\mathbb Q^{q\times m}$, $\mathbf b\in\mathbb Q^q$ and $v\in\mathbb Q^m$ be given explicitly as in Theorem~\ref{thm:integer_linear_optimization}. Define $L:=\operatorname{enc}\langle A,\mathbf b,v\rangle$, $\ell(t):=\log_2(2+t)$ and let $b_A$ be the maximum bit length of an entry of $A$, with $b_A:=1$ if $A$ is empty. There is a zero-error randomized algorithm for
\[
 \max\{\langle v,\mathbf x\rangle:A\mathbf x\leq\mathbf b,\ \mathbf x\in\mathbb Z^m\}
\]
using
\[
 2^{O(m)}(L+1+(b_A+1)\ell(b_A))\ell(L)^{1/2+o(1)}
\]
expected bit operations. In particular the expected cost is $2^{O(m)}(L+1)\ell(L)^{3/2+o(1)}$. It returns an optimizer, reports infeasibility, or returns a feasible integer point and an integral improving recession direction.
\end{theorem}
\begin{proof}
For ILP given by explicit inequalities, the goal is to make the dependence on the input length in Theorem~\ref{thm:main_informal} nearly linear. One step is to reuse a reduced lattice basis as the objective threshold changes. In convex minimization with integer minima, Jiang, Lee, Song, and Zhang~\cite{jlsz24} bound the number of arithmetic operations needed to reduce the previous basis under a new norm. Here the analysis must also control the bit lengths of the numbers used in each update.

For $m=0$ return the empty vector if every right side is nonnegative and report infeasibility otherwise. For $m\geq1$ apply Lemma~\ref{lem:bit_box}. The box preserves feasibility and any finite optimum. Solve the boxed problem by Lemma~\ref{lem:bit_matrix}. Report infeasibility if the box is infeasible. If the integral objective $p^Tx$ exceeds the threshold $M_0$ of Lemma~\ref{lem:bit_box}, keep $x$ as a feasible point and apply Lemma~\ref{lem:bit_matrix} to the homogeneous inequalities in the ray box. The matrix is unchanged, the homogeneous array has length $O(L+1)$ and the ray objective has positive optimum. When $p^Tx\leq M_0$, return $x$ with its original objective value. All complete answers are exact. The algorithm uses a fixed number of tapes and unbiased random bits. In particular Lemma~\ref{lem:bit_change} charges each basis update according to the change in norm, and Lemma~\ref{lem:bit_cap} sums these charges over the objective search.

Write $s:=L+2$ and use the costs of Lemma~\ref{lem:bit_arithmetic}. The total expected cost for each fixed $0<\epsilon\leq1$ is at most
\[
 2^{O(m)}(M(s)+B(b_A))\operatorname{poly}(1+\log\ell(s)).
\]
The construction of the box and the output evaluation by a common denominator fit this bound. The algorithm is the same for all $\epsilon$. Scaling an operand length by $2^{O(m)}$ changes $M$ and $B$ by factors $2^{O(m)}$ uniformly for $\epsilon\leq1$. Thus the dimension constant is absolute. Since $\ell(b_A)\leq O(\ell(L))$ and the iterated logarithmic factor is $\ell(L)^{o(1)}$, letting $\epsilon$ decrease to zero in the exponent bound gives the first estimate. The second follows from $b_A\leq L+1$. Finite expectation gives almost sure termination.
\end{proof}

\begin{lemma}\label{lem:bit_arithmetic}
Fix $0<\epsilon\leq1$. Write $M(t):=(t+1)\ell(t)^{1/2+\epsilon}$ and $B(t):=M(t)\ell(t)$. On a fixed number of tapes multiplication and division with remainder on $t$-bit integers cost $O_\epsilon(M(t))$. Extended gcd and reduction of a rational planar Euclidean basis of length $t$ to a shortest first vector with a unimodular transformation cost $O_\epsilon(B(t))$. The algorithms are independent of $\epsilon$.
\end{lemma}
\begin{proof}
Use the uniform upper bound in OpenAI, \emph{The logarithmic exponent of integer multiplication on tapes}, the theorem entitled \emph{One multiplier for all lengths} and the division reduction in Section~1. Apply the half-gcd algorithm of Brent and Zimmermann, \emph{Modern Computer Arithmetic}, Section~1.6, and the planar reduction bound of Neumaier and Stehl\'e, \emph{Faster LLL-type reduction of lattice bases}, Section~2. Clear a common denominator in the planar case. The divide and conquer algorithms process a constant number of integers and transformation matrices per call. Sequential copying to and from the recursion stack costs linear time in their lengths. At each of $O(\ell(t))$ levels the operand lengths sum to $O(t+1)$, so arithmetic and copying cost $O_\epsilon(M(t))$ per level. One can also complete primitive shortest coordinates by extended gcd.
\end{proof}

\begin{lemma}\label{lem:bit_box}
Let $m\geq1$ and let $b$ be the maximum input entry length, including right sides and objective coefficients. The problem in Theorem~\ref{thm:bit_optimization} reduces to at most two integer boxes with integral objectives defining strict orders. Box endpoints and objectives have $\operatorname{poly}(m)(b+1)$ bits. With any fixed background rows, every minimal subset of additional rows determining the boxed answer has size at most $2^m$. Infeasibility counts as an answer.
\end{lemma}
\begin{proof}
Clear the objective to $p\in\mathbb Z^m$. Define
\[
 C:=2^{(m+1)b},\quad D_0:=(2m)!C^{2m},\quad D_1:=(2m+1)D_0,\quad
 M_0:=D_1\|p\|_1,\quad U:=D_1+(2M_0+1)D_0.
\]
Here $C$ bounds each cleared row including its right side. As in the proof of Lemma~\ref{lem:ilp}, splitting into positive and negative parts and applying Lemma~\ref{lem:recession} gives vertex and integral ray bounds $D_0$ by minors. Subtracting the integer parts of at most $2m$ ray coefficients preserves integrality and feasibility and cannot decrease a bounded objective. Thus feasibility and any finite optimum have witnesses in $[-D_1,D_1]^m$. Unboundedness gives an improving integral ray in $[-D_0,D_0]^m$. Adding $2M_0+1$ copies to a bounded witness gives a point in $[-U,U]^m$ of value greater than $M_0$. Conversely no finite optimum exceeds $M_0$. Solve in this last box and, if the value exceeds $M_0$, maximize $p^T y$ over $Ay\leq0$ in the ray box to supply the direction.

For box radius $u$ use
\[
 d^T x:=(2u+1)^m p^T x+\sum_{i=1}^m(2u+1)^{i-1}x_i.
\]
After translation the sum encodes the point injectively in base $2u+1$ and has range of width less than $(2u+1)^m$. Thus this order preserves strict preferences. Constructing the new data costs $\operatorname{poly}(m)M(b)$ by Lemma~\ref{lem:bit_arithmetic}, apart from scanning the input.

Keep the finite integer box fixed. In an infeasible family of integral inequalities relax each right side by $1/2$ and use strict inequalities. Increase thresholds one at a time until the first box point satisfying all other inequalities strictly meets the moving boundary. Drop the row if there is no such point. Strict feasibility remains impossible and each retained boundary witness stays strict on the other rows. Two witnesses of equal parity would have a strictly feasible integral midpoint. Hence at most $2^m$ rows remain and their original versions suffice. For a feasible answer $x$ append $d^T y\geq d^T x+1$ and apply the same argument. Restore all fixed rows and the appended demand. The selected variable rows force the answer since $x$ remains feasible without the demand. Applying this to any minimal determining set proves the assertion.
\end{proof}

\begin{lemma}\label{lem:bit_lp}
Call a number with $\operatorname{poly}(m)(b+1)$ bits long and one with $\operatorname{poly}(m)$ bits short, where $b\geq1$ is the precision parameter of the current problem. A rational linear program in $O(m)$ variables with a known long containing box and $2^{O(m)}$ long rows and long objective admits exact optimization at a vertex or infeasibility detection in $2^{O(m)}M(b)$ expected bit operations.
\end{lemma}
\begin{proof}
Translate to nonnegative coordinates. Minimize a nonnegative common violation first, then a translated objective coordinate with the appropriate sign, then all original coordinates in order. Keep the box and the objective equation fixed. A positive minimum violation certifies infeasibility. Bound the violation high enough that the origin of the translated box satisfies every relaxed row. Bounds on extra variables follow from absolute row and objective bounds on the box. All such subproblems are compact and feasible. Lemma~\ref{lem:bit_lp_type} gives $2^{O(m)}$ expected violation and basis operations. The final tie breaking gives an original vertex for a feasible problem.

Recompute from original rows by Cramer's rule. For a basis update consider the basis, one incoming row and the $O(m)$ fixed rows. Enumerate all independent tight subsets defining candidate vertices, test feasibility and compare their complete coordinate tuples. Deletion tests on this same collection give a minimal basis. Clear denominators row by row. All minors have long length by the determinant expansion and subset expansion computes them in $2^{O(m)}$ operations. Store each vertex with a common denominator and compare by cross multiplication. Even scanning the small instance per test fits the claimed cost by Lemma~\ref{lem:bit_arithmetic}.
\end{proof}

\subsection{Lattice computations at the input precision}\label{sec:bit_lattices}

\begin{lemma}\label{lem:bit_reduce}
For a long rational positive definite Gram matrix in dimension $d=O(m)$ one can compute a size-reduced unimodular basis with Gram--Schmidt lengths $s_i\leq 2^{12}s_{i+1}$ in $\operatorname{poly}(m)B(b)$ bit operations.
\end{lemma}
\begin{proof}
Clear a common denominator and keep the resulting integral Gram matrix $D$ fixed. For $d\leq1$ there is nothing to do. Write $p_i:=\sum_{j\leq i}\log_2 s_j$, let $a_i$ be the least logarithmic covolume in rank $i$, and define
\[
 \Psi:=\sum_{i=1}^d(p_i-a_i),\qquad
 \delta:=\max\{0,\max_{i<d}\log_2(s_i/s_{i+1})\}.
\]
Every rank-$i$ covolume is at least the product of the $i$ smallest $s_j$. Choose the lexicographically last increasing row set of a nonzero maximal minor of the integral coordinate matrix. Left multiplication by the upper triangular Gram--Schmidt matrix multiplies this minor by the corresponding diagonal product since all later minors vanish. Its absolute value is at most the covolume. Comparing each of the first $i$ indices with its counterpart in the minimizing set loses at most $d\delta$ in the logarithm. Hence $0\leq\Psi\leq d^3\delta$. The first step follows from the minimality of each $a_i$. The last step follows by summing the loss of at most $d\delta$ over at most $d$ indices in each of the $d$ prefixes.

Size-reduce each column by reverse nearest-integer subtractions, preserving all $p_i$. If $\delta>12$, take a maximizing pair by comparing squared ratios. Project off earlier columns and divide by $s_i$ to obtain $(1,0),(\mu,r)$ with $|\mu|\leq1/2$ and $r:=s_{i+1}/s_i$. Define $z:=\lceil\log_2(1/r)\rceil$. Replace $r$ by $2^{-z}$ and round $\mu$ within $2^{-z-4}$. The map back stretches vertically by at most two and shears by at most $1/16$, so has norm at most three. Planar reduction gives a first vector of length at most $(4/3)^{1/4}2^{-z/2}$ by the planar determinant bound. Apply its unimodular transformation to the original pair and size-reduce again. The new $s_i$ is at most $4\sqrt{s_i s_{i+1}}$ in terms of the old lengths. Only $p_i$ changes. Its decrease is at least $\delta/2-2\geq\delta/4$. The first bound follows by taking the base-two logarithm of the ratio of the old $s_i$ to $4\sqrt{s_i s_{i+1}}$. The last step follows from $\delta>12$.

Initially $\Psi\leq\operatorname{poly}(m)(b+1)$ by integrality of squared covolumes and the input minor bounds. Each update decreases it by at least three and at least $\Psi/(4d^3)$. There are $\operatorname{poly}(m)\ell(b)$ updates and $\sum z\leq\operatorname{poly}(m)(b+1)$. Thus the planar costs in Lemma~\ref{lem:bit_arithmetic} sum to $\operatorname{poly}(m)B(b)$.

Squared prefix covolumes stay between one and their initial upper bounds. Their ratios bound the $s_i^2$ in both directions. Size reduction bounds squared column lengths by $\sum_i s_i^2$, and the least eigenvalue of $D$ is at least $\max\{1,\tr[D]\}^{1-d}$ by its determinant. Hence all basis coordinates are long. The planar transformation needs $O(z+1)$ bits by the rounded inverse and extended gcd. During reverse subtraction the next coefficient is bounded by the initial maximum plus one plus half the sum of earlier absolute subtractions in that column. This adds only $O(d)$ bits. Recompute Gram--Schmidt fractions from integral minors by fraction-free elimination, dividing exactly by the preceding pivot by the bordered minor identity. Find $z$ by bit lengths and comparison with a power of four. The remaining work is $\operatorname{poly}(m)M(b)$ per update.
\end{proof}

\begin{lemma}\label{lem:bit_kernel}
For $O(m)$ long rational equations in $O(m)$ variables one can compute an integral kernel basis extended to a unimodular basis, and find an integral affine representative or certify inconsistency, in $\operatorname{poly}(m)B(b)$ bit operations.
\end{lemma}
\begin{proof}
Clear to an integral matrix $D$ with $d$ columns. A pivot minor supplies $k:=\dim\ker D$ independent integral kernel vectors of Euclidean lengths at most a long integer $H_0$ by clearing that minor. Apply Lemma~\ref{lem:bit_reduce} to
\[
 \|x\|^2+N^2\|Dx\|^2,\qquad N:=2^{20(d+1)}(1+H_0).
\]
For $i\leq k$ some such vector has last nonzero basis index $j\geq i$, so $s_j\leq H_0$. Hence $s_i\leq 2^{12d}H_0$ and each of the first $k$ basis vectors has length at most $\sqrt d 2^{12d}H_0<N$. The first bound follows by summing the squares of at most $d$ orthogonal components, each of length at most $2^{12d}H_0$ by size reduction. The strict inequality follows from the choice of $N$. Since $Dx$ is integral for integral $x$, a vector outside the kernel has length at least $N$ in this norm. Thus these vectors lie in the kernel and form a primitive prefix of full kernel rank. For $Dx=c$ compute the kernel of $(D,-c)$. Its last coordinates generate $\mathbb Z$ exactly when a representative exists. Extended gcd gives a combination with last coordinate one. Its coefficients have bit length at most the sum of the input coordinate lengths plus $O(d)$ by successive B\'ezout combinations. Lemma~\ref{lem:bit_arithmetic} gives the cost. Using lattice coordinates gives intersections and quotient bases by the same construction.
\end{proof}

\begin{lemma}\label{lem:bit_block}
For a lattice $L$ of rank at most $m$ given by long rational Gram data and a long rational $t\geq1$, a $L$-rational space $P$ satisfying
\begin{equation}\label{eqn:bit_block}
 \rho(\pi_{P^\perp}L)\geq t,\qquad
 \rho((L\cap P)^*)\geq 1/(A_0t),\qquad
 \rho(M):=\min_{0\ne M'\subseteq M}\det(M')^{1/\rank(M')}
\end{equation}
can be found with failure probability at most $\alpha\in(0,1/2)$ in $2^{O(m)}B(b)\operatorname{poly}(1+\log(1/\alpha))$ bit operations. Here $A_0$ is absolute and $\rho(0):=+\infty$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:bit_reduce} and measure lengths in units of $t$. Include the prefix ending at the last $s_i<2^{-20d}$, empty if absent, where $d$ is the rank. Exclude the suffix starting at the first later $s_j>2^{20d}$, empty if absent. All prefix lengths are at most one and all suffix lengths at least one by the adjacent bound. The reversed dual basis has reciprocal lengths in reverse order. The minor argument of Lemma~\ref{lem:bit_reduce} gives $\rho\geq1$ for the prefix dual and projected suffix.

In the intervening projected lattice size reduction bounds the Gram norm by $2^{O(d)}$ and the determinant gives least eigenvalue at least $2^{-O(d^2)}$. Dyadic rounding to short data can thus preserve lengths within factors $1/2$ and $2$. Apply Lemma~\ref{lem:block} there at threshold two, skipping an empty middle. Quotient lengths are infima over representatives and satisfy the same comparison. Back in the exact metric the unselected quotient has $\rho\geq1$ and every nonzero quotient of the selected middle has root determinant at most $4\mathscr B_{5}$.

Take the preimage of the selected middle inside the second prefix. In the remaining quotient the unselected middle is followed by the projected suffix. In the selected dual the middle dual is followed by the prefix dual by Lemmas~\ref{lem:projection_dual} and~\ref{lem:intersection_dual}. Lemma~\ref{lem:sublattice_det} passes each lower bound to the extension. Restore the scale to obtain Eq.~\eqref{eqn:bit_block} with $A_0:=\max\{1,4\mathscr B_{5}\}$. Minors and Lemma~\ref{lem:bit_kernel} implement the exact projections and lifts. For columns $V$ and Gram form $D$ the projector is $V(V^TDV)^{-1}V^TD$, so the hidden metric needs no matrix square root. Only short data enter Lemma~\ref{lem:block}.
\end{proof}

\begin{lemma}\label{lem:bit_balls}
Let a rational affine lattice and center in Euclidean dimension $d\leq m$ have long data. Suppose every ball of radius $4\sqrt d$ contains at most $G_0\leq2^{O(m)}$ points of any translate. One can list all points in the ball of radius $\sqrt d$ in $2^{O(m)}B(b)$ operations. A bound violation may stop the procedure without an answer.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:bit_reduce}. While the last remaining Gram--Schmidt length exceeds $2\sqrt d$, at most one integer coefficient fits. Test the nearest integer exactly, subtract its contribution and project to the preceding span. Use the original radius as an upper bound, checking the initial ball at the end. Triangular substitution adds at most the bit lengths of the basis minors per step to the coefficient lengths. Rank zero is immediate.

In the remaining rank $k>0$ all lengths are at most $2^{O(d)}$ by the adjacent bound. Averaging the prefix lattice count over a fundamental region gives the $k$-volume of the radius-$4\sqrt d$ ball divided by the prefix covolume. The volume is at least one by the unit cube and the count at most $G_0$ by inclusion. Thus the prefix basis $D$ has norm at most $2^{O(d)}$ by size reduction and inverse norm at most $2^{\operatorname{poly}(m)}$ on its span by the product of singular values. Reduce the projected target $y$ into the fundamental parallelotope. Round to short dyadics $D',y'$ with
\[
 \|(D'-D)D^{-1}\|_{\rm op}\leq1/8,\qquad
 \|y'-D'D^{-1}y\|\leq1/8.
\]
The preceding bounds give a sufficient mesh. Check the inequalities by rational quadratic forms, abandoning on failure. The rounded radius-$2\sqrt d$ ball includes all required coefficient vectors, and its candidates lift within $4\sqrt d$ of $y$.

Use Lemma~\ref{lem:cvp} on short data for a closest point and shortest representatives modulo twice the lattice. From the closest point if inside, search within the rounded ball by both signs of these representatives. For distinct points $\mathbf x,y_0$ there, let $w$ represent $\mathbf x-y_0$. Unless $w=\pm(\mathbf x-y_0)$, both lattice points $(\mathbf x+y_0\pm w)/2$ are strictly closer to each endpoint than the endpoints are to each other, by the triangle inequality and its equality case. At least one lies inside by summing squared distances to the center and using $\|w\|\leq\|\mathbf x-y_0\|$. Induction on the finite set of distances proves connectivity. Filter in the original coordinates. Even pairwise duplicate checks cost only $2^{O(m)}B(b)$.
\end{proof}

\subsection{Moments and enumeration by linear programming}\label{sec:bit_moments}

\begin{lemma}\label{lem:bit_round}
Let $P$ be a full-dimensional $d$-dimensional projection of a bounded system as in Lemma~\ref{lem:bit_lp}, $d>0$. In $2^{O(m)}M(b)$ expected bit operations one can find a basis $D$ of differences $p_i-q_i$ of points in $P$ such that, for $c:=\sum_i(p_i+q_i)/(2d)$,
\[
 D^{-1}(P-P)\subseteq[-2,2]^d,\qquad
 c+D[-1/(2d),1/(2d)]^d\subseteq P.
\]
For differences in $(\Theta-\Theta)\cap Q$, where $Q:=\operatorname{kern}(\Gamma)$, the second inclusion holds in a single fiber of $\Theta$.
\end{lemma}
\begin{proof}
Use two copies of the lifted system, requiring equal visible projections in the fiber case. In the orthogonal complement of the chosen columns use an orthogonal rational basis scaled by powers of two to lengths in $[1,2]$. Optimize each signed direction and keep a vertex lift maximizing the largest value. If the new residual length is $r_i$, every candidate residual has length at most $2\sqrt d r_i$ by expansion in these directions. Hence every candidate determinant is at most $(2d)^d|\det D|$ by the row norm bound in Gram--Schmidt coordinates. If an absolute coordinate of $D^{-1}v$ exceeds two for an allowed difference $v$, replace that column by an optimizing lift. This more than doubles the determinant, giving $O(d\ell(d))$ replacements. All vertices are from one fixed system. Recompute projections by minors of those columns and independent coordinate vectors, so the objectives remain long. Lemma~\ref{lem:bit_lp} gives the cost. Averages of independently chosen points on the segments from $q_i$ to $p_i$ give the inner parallelotope. In the fiber case their visible coordinate is fixed.
\end{proof}

\begin{lemma}\label{lem:bit_walk}
Suppose $[-1,1]^d\subseteq P\subseteq[-R,R]^d$ in Lemma~\ref{lem:bit_round}, with $R=\operatorname{poly}(m)$. For fixed $c_0>0$, uniform first and second moments, also multiplied by $e^{-\lambda}$ for a long affine $0\leq\lambda\leq O(m)$ on $P$, can be estimated to additive error $2^{-c_0m}$ with failure at most $\alpha$. The expected cost is $2^{O(m)}B(b)\operatorname{poly}(1+\log(1/\alpha))$.
\end{lemma}
\begin{proof}
Use closed cubes of dyadic side $h=2^{-C m}$ centered at $h\mathbb Z^d$, with $C$ sufficiently large. Keep those meeting $P$ by exact lifted linear tests. From zero propose each signed coordinate step with probability $2^{-\lceil\log_2(4d)\rceil}$, staying on rejection or otherwise unused probability. The walk is symmetric and lazy.

For each retained cube take $p$ in its intersection with $P$ and follow the segment to $(1-2h)p$, changing one coordinate at a time at grid ties. All visited cubes meet $P$. The endpoint cube lies in $P$ by the inner cube. At most $K_0:=2^{O(d)}\operatorname{poly}(R,d)$ starting cubes can visit any given center $y$. Indeed $y$ is within $h$ in maximum norm of $(1-t)p$ for some $0\leq t\leq2h$. Rounding $t$ down at spacing $h/(R+1)$ puts the starting center within $5h$ of $y/(1-t_{\rm rounded})$ for $h<1/8$. There are $O(1+R)$ choices and at most $11^d$ centers per choice.

Let a cut have smaller cardinality $a$ and $e_0$ crossing faces. If $e_0<a/(2K_0)$, at least $a/2$ starts of each color reach an interior cube of their color without crossing. Each color thus contains at least $a/(2K_0)$ whole cubes. Let $A$ be the closure of the smaller volume part of $P$, ignoring null faces. By Lemma~\ref{lem:brunn},
\[
 \operatorname{vol}((1-t)A+tP)\geq
 \operatorname{vol}(A)(1+t((\operatorname{vol}(P)/\operatorname{vol}(A))^{1/d}-1))^d .
\]
The right derivative of the bound at zero is at least $\operatorname{vol}(A)\ln 2$. Added points lie within $t\operatorname{diam}(P)$ of a crossing face by following interior segments and taking limits at grid ties. The added volume is at most $2t\operatorname{diam}(P)e_0h^{d-1}+O(t^2)$ by the face neighborhoods. Since $\operatorname{vol}(A)\geq ah^d/(2K_0)$, both cases give conductance at least $h2^{-O(d)}/\operatorname{poly}(R,d)$.

There are at most $(3+2R/h)^d$ states. Lemma~\ref{lem:cheeger} gives variation error at most $h$ in $2^{O(m)}$ steps. Adding uniform cell noise at stationarity gives uniform volume on a set between $P$ and $(1+h)P$. The relative excess is $O(dh)$ and displacement at most $\sqrt d h$. The inner cube bounds the affine coefficients by $O(m)$. Clamp $\lambda$ to its range before exponentiating. Thus all moment errors are $\operatorname{poly}(m)h$. Round the affine value before Taylor evaluation to use short arithmetic for the exponential with error $O(h)$. Independent walks, Lemma~\ref{lem:hoeffding} and common dyadic denominators give the required accuracy and confidence. Each step uses Lemma~\ref{lem:bit_lp} with only $O(m)$ additional inequalities.
\end{proof}

\begin{lemma}\label{lem:bit_moments}
Use Definitions~\ref{def:node} and~\ref{def:potential} for a full-dimensional relative section $\Theta$ given as in Lemma~\ref{lem:bit_round} with long splitting and metric data. Let $H$ denote the visible coordinate $\bar{\mathbf x}$. Set $Q:=\operatorname{kern}(\Gamma)$ and $F:=\mathcal F$. For $1/\eta=\operatorname{poly}(m)$ one can put the visible covariance between $\mathrm{Id}/2$ and $2\mathrm{Id}$ and estimate $R$ in Lemma~\ref{lem:residual_matrix_bounds} to operator error $\eta$, with failure at most $\alpha$ and expected cost $2^{O(m)}B(b)\operatorname{poly}(1+\log(1/\alpha))$.
\end{lemma}
\begin{proof}
First round by Lemma~\ref{lem:bit_round}. For the tilted law in Lemma~\ref{lem:bit_walk} with $0\leq\lambda\leq H_0$ and $H_0=O(m)$, divide by the mean weight. This mean is at least $e^{-H_0}$ since $\lambda\leq H_0$. The directional variances are at least $e^{-H_0}/(8d^2)$ in rounded dimension $d$. Indeed the two copies $(1-1/(2d))P\pm u/(2d)$ for unit $u$ lie in $P$ and each has volume fraction at least $1/2$. Average their integrals of squared deviation in direction $u$ about an arbitrary scalar and use the opposite shifts. Weighting loses at most $e^{H_0}$. Thus Lemma~\ref{lem:bit_walk} gives inverse polynomial relative covariance accuracy and mean error in units of standard deviation, also after undoing the affine map.

For $D_H:=F\Theta_H$ and unit $u$, let $0<a\leq1/2$. Let $g_j$ denote a common scalar for $1\leq j\leq13$. For $0\leq g_1\leq a$ define
\[
 B_{g_1}:=\pi\min_{z\in D_H}(S-z)^T(\mathrm{Id}-g_1uu^T)^{-1}(S-z),\qquad
 Z(g_2):=\int e^{-B_{g_2}}\d H\d S.
\]
Let $Y$ be as in Lemma~\ref{lem:residual_matrix_bounds} and let $r:=u^TY$. On each nonempty fiber we have $\pi g_2 r^2\leq B_{g_3}-B_0\leq\pi g_3 r^2/(1-g_3)$. For the first step, let $v:=u^T(z-(S-Y))$. The projection inequality gives $\|S-z\|^2\geq\|Y\|^2+v^2$. The inverse in $B_{g_4}$ adds $g_4(r-v)^2/(1-g_4)$ to the squared distance. The minimum of $v^2+g_5(r-v)^2/(1-g_5)$ is $g_5r^2$, attained at $v=g_6r$. The last step follows by taking $z=S-Y$ in $B_{g_6}$.

By Lemmas~\ref{lem:residual_matrix_bounds} and~\ref{lem:residual_fourth}, $\E[r^2]\leq1/(2\pi)$ and $\E[r^4]\leq3/(4\pi^2)$. Let $g_6$ have density proportional to $Z(g_7)$ on $[0,a]$.
We have
\[
 \frac{Z(g_7)}{Z(0)}=1-\frac{1-u^TRu}{2}g_7+O(g_8^2),\qquad
 \E[g_8/a]=\frac12-\frac{a(1-u^TRu)}{24}+O(a^2),
\]
where the first equation follows by expanding $\E[e^{-(B_{g_8}-B_0)}]$ under the law at $g_9=0$. The bounds on $B_{g_9}-B_0$ give a linear term $-\pi g_9\E[r^2]$, and $|e^{-v}-1+v|\leq v^2/2$ for $v\geq0$ bounds the remainder by $O(g_{10}^2)$ using the fourth moment. Lemma~\ref{lem:residual_matrix_bounds} gives $2\pi\E[r^2]=1-u^TRu$. For the second equation, let $b:=(1-u^TRu)/2$. Integrating the first expansion against $g_{10}/a$ and against $1$ on $[0,a]$ and dividing both integrals by $a$ gives $1/2-ba/3+O(a^2)$ and $1-ba/2+O(a^2)$, respectively. Their ratio is $1/2-ba/12+O(a^2)$.

Use metric-orthogonal rational axes of squared lengths $w_i\in[1,4]$, the first parallel to $u$. Write $\xi_i:=S_i-z_i$, $y_1:=1-g_{10}$ and $y_i:=1$ otherwise. The cost before minimization is $\pi\sum_i w_i\xi_i^2/y_i$. Set $\delta:=c_1a^2$ for small absolute $c_1$ and $H_0:=\lceil C(m+\ell(1/\delta))\rceil$ for large absolute $C$. Impose $z\in D_H$, $|\xi_i|\leq4H_0$ and a variable $0\leq\lambda\leq H_0$ above the approximated cost. For each term use a nonnegative variable above all $2v\xi_i-v^2 y_i$ on a rational grid in $[-8H_0,8H_0]$ including zero with mesh at most $\delta/(100m)$. Round $\pi$ down within $\delta/(1000mH_0^2)$ by the arctangent series. The identity
\[
 \xi_i^2/y_i-2v\xi_i+v^2y_i=y_i(v-\xi_i/y_i)^2
\]
bounds the total underestimate by $\delta$. Every true minimizer of cost at most $H_0$ fits the box. Project out $z$ and the auxiliaries before sampling $(H,S,g_{11},\lambda)$ with weight $e^{-\lambda}$. This projected polytope has interior by taking an interior body point, $S=z$ and positive slack, with interior $g_{11}$. For visible moments omit $g_{11}$ and fix it at zero.

Integrating in $\lambda$ gives at most $e^\delta e^{-B_{g_{12}}}$ and at least $(1-e^{-H_0/2})e^{-B_{g_{12}}}$ for $B_{g_{12}}\leq H_0/2$. At fixed $H,g_{13}$ the remaining relative tail is at most $e^{-H_0/4}2^{m/2}$ since dilating about any fiber point by $\sqrt2$ increases distance by at least $\sqrt2$ by convexity. Thus integration in $S$ gives relative error $O(\delta)$ uniformly. Empty fibers stay empty. Minimizing second moments over centers transfers this comparison to covariance.

Take $a$ a sufficiently small rational multiple of $\eta/m$. Estimating $\E[g_{13}/a]$ within $O(\delta)$ gives error $O(a)$ in each directional value. Test rational orthogonal axes and their pair sums, multiplying back by squared lengths before polarization. Entry errors $O(a)$ give operator error at most $\eta$. Relative covariance error below $1/10$ and rational diagonalization with inverse square roots within relative error $1/10$ give the required visible bounds. Powers of two and a fixed number of leading bits suffice for these scalings. When $Q=0$ use uniform visible moments alone. Divide the failure allowance among the calls. The lifted systems use $O(m)$ variables and only polynomially many new rows, proving the cost.
\end{proof}

\begin{lemma}\label{lem:bit_list}
For $P$ as in Lemma~\ref{lem:bit_round} of dimension $k\leq m$ suppose every translate of a long lattice has at most $2^{O(m)}$ points in $P$. A specified translate can be listed in $P$ with the cost and failure allowance of Lemma~\ref{lem:bit_moments}. Every completed list is exhaustive regardless of moment errors.
\end{lemma}
\begin{proof}
Normalize uniform covariance as above, checking invertibility and transforming the lattice as well. For true centroid $c$ define $A:=P\cap(c+2\sqrt k B_2^k)$. On accuracy the mean squared distance to $c$ is at most $2k$ by the covariance trace bound. Thus $\operatorname{vol}(A)\geq\operatorname{vol}(P)/2\geq c_0^k$ for an absolute $c_0>0$. The first step follows from Markov's inequality at squared distance $4k$. The last step follows from Lemma~\ref{lem:density}, which bounds the uniform density $1/\operatorname{vol}(P)$ by $\mathscr{B}_{6}^k$. We may take $c_0:=1/(2\mathscr{B}_{6})$.

Search unit cubes meeting $P$ by face neighbors from a feasible point by Lemma~\ref{lem:bit_lp}. Segments give connectivity as in Lemma~\ref{lem:bit_walk}. A maximal $4\sqrt k$-separated subset of $P$ has size at most $2^{k+1}$ since the translates of $A-c$ about its points have disjoint interiors in $2P-c$. Thus the cubes lie in that many radius-$6\sqrt k$ balls, each of volume $2^{O(k)}$ by Gaussian integration.

Each lattice point in any radius-$4\sqrt k$ ball belongs to $y+A-c$ for shifts $y$ of volume $\operatorname{vol}(A)$ inside the concentric radius-$6\sqrt k$ ball. Multiplicity is at most $2^{O(m)}$ by hypothesis. Integration gives the counting bound of Lemma~\ref{lem:bit_balls}. Apply it about each cube center and filter exactly. Failed comparisons or overruns give no answer. Exhaustion depends only on invertibility, exact cube tests and the checked ball inclusions.
\end{proof}

\subsection{A decision procedure with certified negative answers}\label{sec:bit_decision}

\begin{lemma}\label{lem:bit_refresh}
At a node of Lemma~\ref{lem:bit_moments} set $W:=(N_{11})_{L^{(1)}}(f_0)$, $\mathcal R:=G\cap Q$ and $\mathcal T:=(F\mathcal R)^*$. For $d:=\dim Q>0$ take $D$ from Lemma~\ref{lem:bit_round} on $(\Theta-\Theta)\cap Q$. Define
\[
 J:=(8m)^{-1}D^{-1},\qquad \widetilde F^T\widetilde F:=F^TF+J^TJ.
\]
This change multiplies $W$ by at most $e$. Some transformed fiber contains a ball of radius $r:=1/(16m^2)$, also after subsequent expansions on $Q$.
\end{lemma}
\begin{proof}
Embed by $k\mapsto(Fk,Jk)$. Integrating out the orthogonal complement gives Gaussian integral one. The graph over each fiber is contained in the product of its old image and a translate of $[-1/(4m),1/(4m)]^d$ by Lemma~\ref{lem:bit_round}. By monotonicity, the extra factor on each section is at most the weight of this cube. Product integration and Lemma~\ref{lem:interval_weight} give a factor $(1+1/(2m))^d$, since each interval has length $1/(2m)$. This is at most $e$ since $d\ln(1+1/(2m))\leq d/(2m)$ and $d\leq m$. The common fiber in Lemma~\ref{lem:bit_round} has $J$-image containing a translated ball of radius $1/(16md)$. Since the new norm dominates $\|Jk\|$, the centered inverse image of a radius-$r$ ball fits in that fiber after translation. Every expansion preserves this inclusion.
\end{proof}

\begin{lemma}\label{lem:bit_cover}
Use Lemma~\ref{lem:bit_refresh} at the beginning of a stage with fixed body and splitting. Let $T_*$ be a sufficiently large absolute visible threshold. Choose an integer $D_*>2A_0+100$ and set
\[
 t_w:=t_0D_*^w,\qquad h_w:=2^{-\lceil C_4\log_2(w+1)\rceil},\qquad
 N:=\min\{w\geq1:t_w\geq 2^{20m}(m+1)^2/r\}.
\]
Take an absolute integer $t_0\geq2$ so large that $\sum_{w\geq1}17.1/(t_{w-1}h_w^{3/2})\leq1/16$. Suppose the visible covariance is between $\mathrm{Id}/2$ and $2\mathrm{Id}$ and $\rho((L^{(1)})^*)\geq T_*$. For $0\leq w\leq N$ let $P_w$ satisfy Eq.~\eqref{eqn:bit_block} for $\mathcal T$ at $t_w$. If $P_0=0$ and $\pi_{P_w}R\pi_{P_w}\succeq h_w\pi_{P_w}$ for all $w\geq1$ through $N$, then $G+\Theta/4=C$. For $Q=0$ only the visible hypotheses are needed. Here and below the covariance condition is vacuous in visible dimension zero.
\end{lemma}
\begin{proof}
The series converges by geometric growth, $N=O(m+1)$ and $1/h_N=\operatorname{poly}(m)$. The dyadic exponents are found by integer comparisons since $C_4=23/10$. By Lemmas~\ref{lem:kls}, \ref{lem:iso} and~\ref{lem:image_covering} choose $T_*$ so that $L^{(1)}+V/8=\Gamma(C)$, using the log-concavity in the proof of Lemma~\ref{lem:image_covering}. This suffices for $Q=0$. The $P_w$ are nested. A nonzero projection of $\mathcal T\cap P_w$ off $P_{w+1}$ would have root determinant at most $A_0t_w$, contradicting the lower bound $t_{w+1}$. Indeed the projection factors through the lattice quotient by its kernel followed by an injective contraction.

Let $b_2:=\E[H]$, $D_*':=F\Theta_{b_2}-\E[S-Y]$ in the joint law of Lemma~\ref{lem:residual_matrix_bounds}. For a strict inclusion define $E:=P_w\cap P_{w-1}^\perp$. The projection onto $E$ of $F\mathcal R\cap P_{w-1}^\perp$ has dual $E\cap\pi_{P_{w-1}^\perp}\mathcal T$ by Lemmas~\ref{lem:projection_dual} and~\ref{lem:intersection_dual}, hence dual minimum root determinant at least $t_{w-1}$.

Project the body to $(H,\pi_{P_w}Fk)$. Its random point $(H,\pi_{P_w}(S-Y))$ has interior mean since the law gives positive mass to every interior open set. Compress the fiber projection derivative to $J_w$ on $P_w$. Applying Lemma~\ref{lem:projection_ibp} to projected test functions gives the identity of Lemma~\ref{lem:smooth} with operator $J_w$ and score $2\pi\pi_{P_w}Y$. By Lemma~\ref{lem:projection_derivative}, $0\preceq J_w\preceq\mathrm{Id}$. The first step follows by compressing the positive semidefinite derivative to $P_w$. The last step follows because orthogonal compression preserves the upper bound by the identity.
We have
\[
 \E[(\mathrm{Id}-J_w)^2]\preceq(1-h_w)\mathrm{Id},\qquad
 \E[(2\pi\pi_{P_w}Y)(2\pi\pi_{P_w}Y)^T]\preceq2\pi\mathrm{Id}.
\]
For the first inequality, each eigenvalue $x$ of $\mathrm{Id}-J_w$ satisfies $x^2\leq x$. By Lemma~\ref{lem:projection_expectation}, $\E[J_w]$ is the compression of $R$, bounded below by $h_w\mathrm{Id}$ by hypothesis. The second inequality follows by compressing $2\pi\E[YY^T]=\mathrm{Id}-R$ from Lemma~\ref{lem:residual_matrix_bounds} and using $R\succeq0$.

Apply Lemma~\ref{lem:smooth} with $h=(1-h_w)^{1/3}$. The section in $E$ is $\pi_E(D_*'\cap P_{w-1}^\perp)$. It covers modulo the projected lattice at scale at most $17.1/(t_{w-1}h_w^{3/2})$ since $1-h\geq h_w/3$ and $\sqrt{2\pi}3^{3/2}<17.1$. Lift the terms in increasing order of $w$. Each correction vanishes on the previous directions. Convexity and the scale sum give coverage on $P_N$ using the projected mean fiber at scale $1/16$.

In $P_N^\perp$ the remaining kernel lattice has dual $\pi_{P_N^\perp}\mathcal T$ with shortest length at least $t_N$. By Lemma~\ref{lem:bit_reduce} its dual reduction has all Gram--Schmidt lengths at least $2^{-12m}t_N$. Reverse and dualize. Nearest-integer rounding from the last coordinate gives covering radius at most $\sqrt m 2^{12m}/(2t_N)\leq r/16$. The first bound follows by adding the squared rounding errors in at most $m$ orthogonal directions, each error at most $2^{12m}/(2t_N)$. The last step follows from $t_N\geq2^{20m}(m+1)^2/r$. The ball of Lemma~\ref{lem:bit_refresh} gives a section parallel to this kernel at its own center. Zero-dimensional steps are omitted.

If a quotient is covered at scale $a$ and a fiber over $\bar{\mathbf x}$ covers the kernel at scale $b'$, subtract $b'\bar{\mathbf x}$ from the quotient target, lift the quotient terms and correct in that fiber. Convexity combines the two body terms at scale $a+b'$ as in Lemma~\ref{lem:join}. First combine the visible covering and the mean fiber in the quotient with coordinates $(H,\pi_{P_N}Fk)$. Then use the ball section in the remaining kernel. These fibers need not have the same visible coordinate. The total scale is $1/8+1/16+1/16=1/4$. Translations preserve coverage, so one can enlarge any smaller scale by first translating the body to contain zero.
\end{proof}

\begin{lemma}\label{lem:bit_tree}
For a boxed system of $2^{O(m)}$ long integral inequalities there is a recursion with sound negative answers and correct positive answers on accurate calls. On such calls its depth is $\operatorname{poly}(m)$, its size is $2^{O(m)}$ and $W\leq2^{O(m)}$ at completed nodes. The size estimates also hold with a further long half-integral cut with integral normal before the initial metric change at the root or after a branch, repeating the slack test.
\end{lemma}
\begin{proof}
Increase every integral right side, including box endpoints in inequality form, by $1/2$. This preserves integer points. Let $S_0\geq1$ bound the enlarged box radius and $H_0\geq1$ all row norms including possible cuts. Write each added cut with integral normal and right side in $\mathbb Z+1/2$ without further relaxation. In a rational layer test its affine lattice by Lemma~\ref{lem:bit_kernel} and simultaneous slack $1/4$ by Lemma~\ref{lem:bit_lp}. Every feasible integer point has slack at least $1/2$. Passing gives a relative ball of radius $\delta_0:=1/(4H_0)$. Test a point layer directly. At a branch compute the affine representative by Lemma~\ref{lem:bit_kernel} and use equalities for the layer separately from the slack constraints.

Initially hide all coordinates and take $F:=\psi\mathrm{Id}$ with $\psi:=1/(10mS_0)$. Start each stage with Lemma~\ref{lem:bit_refresh} when $Q\ne0$ and immediately test $P_0$ by Lemma~\ref{lem:bit_block}. For nonzero $P_0$ adjoin $\pi_{P_0}Fk$ to the visible coordinates, restricting the metric to the new kernel, and start another stage. This revelation fixes no value. Otherwise normalize by Lemma~\ref{lem:bit_moments} and select a block for $(L^{(1)})^*$ at $T_*$. For a nonzero block of rank $k$ list all projected affine lattice points in the projected visible body by Lemma~\ref{lem:bit_list}. Branch on their exact layers, starting a new stage in each. Reject only after all children reject, including an empty list.

For a zero visible block accept tentatively if $Q=0$. Otherwise recompute $P_0,\ldots,P_N$ by Lemma~\ref{lem:bit_block}, revealing nonzero $P_0$ as above. For $P_0=0$ estimate $R$ to error $h_N/10$ and test its estimate against $(3/2)h_w\mathrm{Id}$ on each $P_w$. Passing gives Lemma~\ref{lem:bit_cover} on accurate calls and hence tentative acceptance. On failure stretch along a violating unit $u\in P_w$ by $1+\sigma$, where $\sigma:=h_N/100$ and $f:=\ln(1+\sigma)$. Resume at visible normalization. Round every metric addition and stretch outwards by at most $1+\sigma^2/m$ in quadratic form as in Lemma~\ref{lem:bit_height}. Check ranks, rationality and the exact enumeration conditions. Interruption is inconclusive. A negative answer uses only exact exclusions and exhaustion. On accuracy a covering implies intersection with the required translate by Lemma~\ref{lem:join}.

To count nodes define
\[
 l_j:=\ln(C_{22}A_0t_j),\qquad K_j:=\max_{M'\subseteq\mathcal T}\{\rank(M')l_j-\ln\det M'\},
 \qquad \kappa:=\sum_{j=1}^N\beta_jK_j,
\]
where the maximum includes the zero sublattice, $\beta_N:=h_N$ and $\beta_j:=h_j-h_{j+1}$ for $j<N$. The maxima exist by discreteness of exterior powers. At completed nodes $\rho(\mathcal T)\geq1$. This holds at the root, visible branching preserves the hidden lattice, and a metric addition and its immediate quotient count as one transition with residual bound $t_0$. Before stretching $\rho\geq t_0$ and the dual contracts lengths by at most a factor two. The zero sublattice gives $K_j\geq0$, while $\rho(\mathcal T)\geq1$ gives $K_j\leq ml_j$. Let $C_*:=h_1l_1+\ln(D_*)\sum_{j\geq2}h_j$. This series converges since $h_j\leq(j+1)^{-2.3}$.
We have
\[
 0\leq\kappa\leq m\sum_{j=1}^N\beta_jl_j=m(h_1l_1+\ln(D_*)\sum_{j=2}^Nh_j)\leq mC_*,
\]
where the first step follows from $\beta_jK_j\geq0$, and the second step follows from $K_j\leq ml_j$ since $\beta_j\geq0$. The third step follows by summation by parts with $l_j-l_{j-1}=\ln D_*$. The last step follows by extending the nonnegative sum to infinity.

A revelation of rank $k$, even after expansion, loses at most $kC_*$ in $\kappa$. Map each old maximizer through the dual contraction and quotient. Its intersection with the rational kernel has determinant at least one by the old invariant. By Lemma~\ref{lem:sublattice_det} and contraction after quotienting, the image determinant is at most the old one. The rank loss is at most $k$. At a stretch every maximizing lattice is primitive by saturation and the quotient by it has $\rho\geq C_{22}A_0t_j$, since otherwise adjoining the preimage of a denser sublattice increases $K_j$. As in Lemma~\ref{lem:bit_cover}, its span contains $P_j$. For $j\geq w$ it contains $u$, so its dual covolume contracts by $e^{-f}$ before rounding. All other terms are nondecreasing. Thus $\kappa$ gains at least $f\sum_{j=w}^N\beta_j=fh_w$. The bound counts the gain $f$ for each $j\geq w$ with weight $\beta_j$. The equality follows by telescoping with $\beta_N=h_N$.

By Lemmas~\ref{lem:full_potential} and~\ref{lem:proper_section} the full integral attains $W$ before stretching and each proper section contributes at most $W/C_{12}$. The pointwise factor is between one and $\exp(f+\sigma^2/2)<2$ by Lemmas~\ref{lem:pointwise_expansion} and~\ref{lem:basic_expansion}, so the full integral still attains the new potential $W'$. Let $W_1$ denote the full integral divided by the lattice determinant after the stretch and before rounding. The failed test gives an estimated quadratic form below $3h_w/2$ in direction $u$. Its error is at most $h_N/10$, so $u^TRu\leq2h_w$.
We have
\[
 \begin{aligned}
 \ln(W'/W)&\leq\ln(W_1/W)+\sigma^2/2\\
 &\leq fu^TRu+3f^2+\sigma^2/2\\
 &\leq2fh_w+3f^2+\sigma^2/2\leq2fh_w+5f^2\leq4fh_w,
 \end{aligned}
\]
where the first step follows from the rounding factor in Lemma~\ref{lem:bit_height}. The second step follows from Lemma~\ref{lem:integrated_expansion}. The third step uses $u^TRu\leq2h_w$. The fourth step uses $\sigma\leq2f$ since $f=\ln(1+\sigma)$ and $0<\sigma<1$. The last step follows from $f\leq h_w/100$.

The proofs of Lemmas~\ref{lem:branch}, \ref{lem:projection_extension} and~\ref{lem:extension_potential} apply with the absolute quotient factor $A_0$ in place of $\mathscr B_{5}$. They use only the two bounds in Eq.~\eqref{eqn:bit_block}. Thus the branching sum costs $\mathcal U^k$ for absolute $\mathcal U$, and revelation costs $(A_0t_0)^k$. Let $a,\lambda,j_0$ count revealed rank, fixed rank and metric additions. For $U_0:=\max\{1,\mathcal U,A_0t_0\}\exp(4C_*)$ use the weight
\[
 X:=W\exp(-4\kappa-2j_0)U_0^{-(a+\lambda)}.
\]
The preceding bounds and Lemma~\ref{lem:bit_refresh} give a child sum at most the parent weight, including rounding. Cuts can only decrease $W$. At the root $W\leq(1+2\psi S_0)^m\leq2$. The first step follows by comparing the scaled body with $[-\psi S_0,\psi S_0]^m$ and using Lemma~\ref{lem:interval_weight} in each coordinate. The last step uses $2\psi S_0=1/(5m)$, which bounds the power by $e^{1/5}<2$.

At each nonempty node $X\geq2^{-O(m)}W\geq2^{-O(m)}$. The first step follows by substituting $\kappa\leq mC_*$, $a,\lambda\leq m$ and $j_0\leq2m+1$ into the definition of $X$. The last step follows from Lemma~\ref{lem:normalization} on a nonempty fiber, taking a zero-dimensional visible section. Sum at each depth. Total stretch gain is at most $2mC_*$ on a path, with gain at least $h_N^2/200$ per stretch. All other stages consume rank or terminate. Finally for any translate every occupied layer contributes at least one, so Lemma~\ref{lem:branch} bounds the list by $\mathcal U^kW$, including children failing the slack test. This supplies the hypothesis of Lemma~\ref{lem:bit_list} and proves the bounds.
\end{proof}

\begin{lemma}\label{lem:bit_height}
In Lemma~\ref{lem:bit_tree} stored bases, representatives and metric coefficients have long length on accurate runs. With individual failure allowance $\alpha$, a transition has expected cost
\[
 2^{O(m)}B(b)\operatorname{poly}(1+\log(1/\alpha)).
\]
\end{lemma}
\begin{proof}
Use original integer coordinates. At completed nodes $\rho(\mathcal T)\geq1$ gives $|\det F|\det\mathcal R\leq1$. The least singular value of $F$ is at least $\psi$ under expansion and restriction. Since $\mathcal R$ is integral, both $\det\mathcal R$ and the largest singular value are at most $\psi^{-m}$.

Identify each rank-$k$ branch quotient with its orthogonal coordinates in the current direction space. Its body contains a ball of radius $\delta_0$ and its lattice $\Lambda$ has at most $2^{O(m)}$ points there in every translate, a coordinate-invariant assertion by Lemma~\ref{lem:bit_tree}. Averaging over a fundamental region gives $\det\Lambda\geq2^{-O(m)}(\delta_0/\sqrt m)^k$ by the inscribed cube. The new direction lattice has determinant $\det G/\det\Lambda$ by Lemma~\ref{lem:identities}. At most $m$ branches occur on a path. Thus both integral section covolumes have long logarithmic bounds.

Every maximal minor of an integral basis is at most its covolume in absolute value. Normalize an invertible row block by Cramer's rule and recompute primitive bases from the resulting long equations by Lemma~\ref{lem:bit_kernel}. Reduce an affine representative into their parallelotope about a real section point. Its norm is at most $S_0$ plus the sum of basis lengths. Store the visible quotient as the orthogonal complement of $Q$ in $C$. Other visible coordinates are temporary by Lemmas~\ref{lem:image_coordinate_invariance} and~\ref{lem:splitting_invariance}.

Represent $D_F:=F^TF$ on the ambient space by zero extension. Symmetric elimination gives a violating rational direction $v$ with $u=Fv/\|Fv\|$. The stretched form is
\[
 D_F+((1+\sigma)^2-1)\frac{D_Fvv^TD_F}{v^TD_Fv}.
\]
For this form or $D_F+J^TJ$ round symmetrically to the largest dyadic mesh $p_1\leq\sigma^2\psi^2/(4m^2)$, add $mp_1\mathrm{Id}$ and restrict to $Q$. The entry error has norm at most $mp_1$ before the addition. Thus the result dominates the exact form and is at most $1+\sigma^2/m$ times it on $Q$. This costs at most $\exp(\sigma^2/2)$ in volume. Store the last rounded ambient form restricted to the current kernel, collapsing successive restrictions. Its entries are long by the mesh and norm bounds. An intermediate addition uses one application of Lemma~\ref{lem:bit_round} before the immediate quotient.

These estimates restart from the original height bounds at each node. Use minors and fresh equations for temporary projections, with auxiliary boxes bounded by the original box and the maps or by vertex minors. Lemmas~\ref{lem:bit_lp}, \ref{lem:bit_kernel}, \ref{lem:bit_block}, \ref{lem:bit_moments} and~\ref{lem:bit_list} give the cost. Algorithms with an unspecified polynomial dependence on precision are used only on short data.
\end{proof}

\begin{lemma}\label{lem:bit_decide}
For a boxed long system with $2^{O(m)}$ rows a single run gives a certified negative, a tentative positive or an inconclusive outcome. For $0<\alpha<1/2$ the probability of an incorrect positive or an inconclusive outcome is at most $\alpha$. The expected cost is $2^{O(m)}B(b)\operatorname{poly}(1+\log(1/\alpha))$.
\end{lemma}
\begin{proof}
Clear each row separately. Cap node counts, sizes, walk lengths and lists at the bounds of Lemmas~\ref{lem:bit_tree} and~\ref{lem:bit_height}. Check all exact inclusion and representation conditions, in particular those of Lemma~\ref{lem:bit_balls}. Treat any overrun or invalid representation as inconclusive. Allow exact randomized linear programs on checked inputs to finish. Divide $\alpha$ among the at most $2^{O(m)}$ randomized estimates using fresh coins. Conditional bounds through the first failure and a union bound give the assertion. The caps bound expected work also after a failure. Every completed rejection is sound by Lemma~\ref{lem:bit_tree}.
\end{proof}

\subsection{Optimization across objective scales}\label{sec:bit_caps}

\begin{lemma}\label{lem:bit_change}
Call a size-reduced basis reduced if $s_i\leq2^{14}s_{i+1}$. Suppose two long Gram forms on one lattice of rank $d\leq m$ give norms within a known factor $F_0\geq1$ of each other in both directions, with $F_0$ a power of two. Given a reduced basis for the first, one for the second costs
\[
 \operatorname{poly}(m)(M(b)+B(1+\log_2 F_0))
\]
bit operations. Stored basis coordinates stay long for a sequence of such changes with a common height bound on the forms in fixed lattice coordinates.
\end{lemma}
\begin{proof}
Distances to preceding spans change by at most $F_0$ in either direction. Thus the new lengths of the old columns satisfy $s_i\leq C_0s_j$ for $i\leq j$, where $C_0:=2^{14m}F_0^2$. Size-reduce and split at every $s_{i+1}>C_0^2s_i$. Every earlier length is smaller than every later one across a split.

For a block beginning at $h$, project off preceding columns and divide its Gram form by $s_h^2$. The normalized lengths are between $C_0^{-1}$ and $C_0^{2m}$. The norm of the form is at most $m^2C_0^{4m}$ and its determinant at least $C_0^{-2m}$. Round symmetrically at mesh finer than $C_0^{-2m}(m^2C_0^{4m})^{-m}/(4m)$. This preserves lengths and distances to spans within factors $1/2$ and two. Apply Lemma~\ref{lem:bit_reduce} on the rounded block and lift the integral transformation. The true adjacent ratio within a block is at most $4\cdot2^{12}$. The first new length is at least the least old length in the projected block by the last nonzero coefficient argument. The last new length is at most the greatest old length by the same argument on the reversed dual. Hence the split boundaries also satisfy the ratio bound. Earlier blocks preserve the spans projected off in later ones. Finish with exact size reduction.

In fixed coordinates clearing each original form gives a minimum nonzero length at least $2^{-\operatorname{poly}(m)(b+1)}$. The first length has this bound and the others lose at most $2^{14m}$. Their product is the covolume, bounded above by minors. Thus size reduction and the determinant and trace bounds on the original eigenvalues give long integral coordinates afresh. One can cap $F_0$ by the power-of-two comparison from these eigenvalue bounds. Exact projections and size reductions use polynomially many long operations as in Lemma~\ref{lem:bit_reduce}, with no extended gcd. The rounded blocks use $\operatorname{poly}(m)(1+\log_2 F_0)$ bits per entry, giving the other term.
\end{proof}

\begin{lemma}\label{lem:bit_gap}
Suppose $[-1,1]^d\subseteq P\subseteq[-4d,4d]^d$, $1\leq d\leq m$, with $2^{O(m)}$ long rational rows. Let $\xi+L$ have a long reduced Euclidean basis and long shift. With probability at least $1-\alpha$ the following test returns a positive implying $P\cap(\xi+L)\ne\emptyset$ or a negative implying $L+3P/4\ne\mathbb R^d$. Its expected cost is $2^{O(m)}(M(b)+\operatorname{poly}(1+\log(1/\alpha)))$.
\end{lemma}
\begin{proof}
If $s_d>16d^2$, the last normal spacing exceeds the diameter of $P$, giving a negative. Otherwise all lengths are at most $2^{14d}16d^2$. Define $\tau:=2^{-40m}$. Multiply each column with $s_i<\tau$ by the least power of two giving length at least $\tau$ in Gram--Schmidt coordinates. This gives a sublattice $L'$. Through the last changed index all lengths before and after the change are at most $2^{14d}\tau$. Keeping the later coefficients and rounding in that prefix moves each affine lattice point into $\xi+L'$ by at most $\sqrt d 2^{14d}\tau/2<1/16$. The first bound follows by summing squared errors of at most $(2^{14d}\tau/2)^2$ in each of at most $d$ orthogonal directions. The strict inequality follows by substituting $\tau=2^{-40m}$ and using $d\leq m$. If no column changes the movement is zero.

Size-reduce the new basis $D$ and reduce the shift to $\xi'$ in its parallelotope. Define $H:=d2^{14d}16d^2$. Then $\|D\|_{\rm op}\leq H$, $\det L'\geq\tau^d$ and $\|D^{-1}\|_{\rm op}\leq H^{d-1}/\tau^d$. For $y:=\xi'+Dz\in P$, the outer cube gives $\|y\|\leq4d^2$. The reduced shift satisfies $\|\xi'\|\leq\sqrt d H$ since its basis coefficients lie in $[0,1]$. Thus $\|y-\xi'\|\leq4d^2+dH$ by the triangle inequality. Let $Z_0:=\lceil H^{d-1}(4d^2+dH)/\tau^d\rceil$.
We have
\[
 \begin{aligned}
 \|z\|_\infty&\leq\|z\|_2\leq\|D^{-1}\|_{\rm op}\|y-\xi'\|\leq\frac{H^{d-1}}{\tau^d}\|y-\xi'\|\\
 &\leq\frac{H^{d-1}}{\tau^d}(4d^2+dH)\leq Z_0,
 \end{aligned}
\]
where the first step follows by comparing the maximum and Euclidean norms. The second step uses $z=D^{-1}(y-\xi')$. The third step uses the inverse norm bound, and the fourth step uses $\|y-\xi'\|\leq4d^2+dH$. The last step follows from the definition of $Z_0$.

Normalize each nonconstant row to $v^Ty\leq1$, so $\|v\|_1\leq1$ by the inner cube. Round the coefficients and constant of $v^T(\xi'+Dz)$ to a dyadic mesh at most $1/(32(1+dZ_0))$. Their magnitudes are at most $1+dH$ and the total error is at most $1/32$ on the box. Test the rounded rows at threshold $7/8$ in this integer box by Lemma~\ref{lem:bit_decide}, passing through any inconclusive outcome.

A true positive yields a point in $P$ since $7/8+1/32<1$. If $L+3P/4$ covers, there is a point of $\xi+L$ in $3P/4$. After movement each row is at most $3/4+1/16$, so the point lies in $P$ and its coefficients fit the box. Rounding increases the row value by at most $1/32$. The resulting bound $3/4+1/16+1/32$ is $27/32$, strictly below $7/8$. This proves the second implication. The preprocessing uses only long minors, products and divisions. All data passed to the decision are short.
\end{proof}

\begin{lemma}\label{lem:bit_cap}
Let $K$ be a positive-dimensional section passing the lattice and slack tests of Lemma~\ref{lem:bit_tree}. Let $p$ be a long integral objective nonconstant there. With probability at least $1-\alpha$ one can retain $K$ or add one cut $p^Tx\geq h-1/2$ with long integer $h$, retaining every integer maximizer while excluding quarter-scale coverage modulo the direction lattice. The expected cost is
\[
 2^{O(m)}B(b)\operatorname{poly}(1+\log(1/\alpha)+\log\ell(b)).
\]
\end{lemma}
\begin{proof}
Find a real maximizer $x_0$ by Lemma~\ref{lem:bit_lp} and write $M_0:=p^Tx_0$. For integers $j\geq0$ set $K_j:=K\cap\{x:p^Tx\geq M_0-2^j\}$. Choose $J\leq\operatorname{poly}(m)(b+1)$ with $2^J$ exceeding the objective range on the enlarged box. Thus $K_J=K$. Each cap contains a small homothetic copy of $K$ about $x_0$. In fixed affine coordinates of dimension $d$, let $D$ and $c_j$ be the difference basis and center from Lemma~\ref{lem:bit_round} for $K_j$, and let $T_j:=2dD^{-1}$.
We have
\[
 [-1,1]^d\subseteq T_j(K_j-c_j)\subseteq[-4d,4d]^d.
\]
The first inclusion follows by applying $T_j$ to the inner parallelotope in Lemma~\ref{lem:bit_round} after subtracting $c_j$. For the last inclusion, $c_j\in K_j$ gives $K_j-c_j\subseteq K_j-K_j$. Lemma~\ref{lem:bit_round} bounds each coordinate of $D^{-1}(K_j-K_j)$ in absolute value by two, and $T_j$ multiplies these coordinates by $2d$.

Transform the affine lattice accordingly and test by Lemma~\ref{lem:bit_gap}. Abort on an inconclusive answer. On accuracy, a positive certifies an integer point and a negative excludes three-quarter coverage.

Test $J$ first. For a negative keep $K$. Otherwise bisect from lower endpoint $-1$ to upper endpoint $J$, moving the lower endpoint on negatives and the upper on positives. Stop at consecutive endpoints $j-1,j$. Only their implications are needed, independently of monotonicity. Define $h:=\lceil M_0-2^j\rceil$ and $K':=K\cap\{x:p^Tx\geq h-1/2\}$. The positive answer and integrality imply that every integer maximizer survives. For $j=0$ the width in direction $p$ is at most $3/2$, whereas $p^TG$ has spacing at least one. Thus quarter coverage fails. For $j\geq1$ let $\lambda:=2^{j-1}/(2^j+1/2)$. Dividing by $2^{j-1}$ gives a denominator $2+2^{-j}$ of at most $5/2$, so $\lambda\geq2/5$. Convexity gives $x_0+\lambda(K'-x_0)\subseteq K_{j-1}$. Since $3\lambda/4>1/4$, quarter coverage would imply three-quarter coverage at the negative endpoint, a contradiction.

Initially reduce the full direction lattice by Lemma~\ref{lem:bit_reduce}. Keep this full lattice for each update, using the sublattice of Lemma~\ref{lem:bit_gap} only temporarily. For $i\leq j$, the threshold $M_0-2^i$ is at least $M_0-2^j$.
We have
\[
 K_i-K_i\subseteq K_j-K_j\subseteq2^{j-i}(K_i-K_i),
\]
where the first step follows from $K_i\subseteq K_j$. For the last step, the map $x\mapsto x_0+2^{i-j}(x-x_0)$ sends $K_j$ into $K_i$ since it multiplies the objective deficit by $2^{i-j}$. Applying it to both endpoints multiplies their difference by the same factor.

The normalized difference bodies contain the unit ball and lie in the ball of radius $8d^{3/2}$. Hence the two norms compare in both directions within $8d^{3/2}2^{j-i}$. At successive query distance $u$ use Lemma~\ref{lem:bit_change} with $\log_2 F_0=u+\lceil\log_2(8d^2)\rceil$. There are $O(1+\ell(J))$ queries and their distances sum to $O(1+J)$ by bisection. Thus $\sum B(1+\log_2 F_0)\leq\operatorname{poly}(m)B(b)$ by summing the linear factors and bounding logarithms by the largest one. The full-precision work per query is $2^{O(m)}M(b)$ in expectation. Recompute each cap from the original rows, $M_0$ and one threshold, so all forms are long in the same fixed basis. Splitting $\alpha$ among the tests gives the stated cost.
\end{proof}

\begin{lemma}\label{lem:bit_small}
A boxed problem of $2^{O(m)}$ long rows with a long integral objective admits zero-error optimization in expected $2^{O(m)}B(b)\operatorname{poly}(1+\log\ell(b))$ bit operations.
\end{lemma}
\begin{proof}
Begin each attempt with Lemma~\ref{lem:bit_decide} on the full boxed instance. Report infeasibility only on a certified negative. Run Lemma~\ref{lem:bit_tree} retaining the metric and visible projection through branches. At the root and just after branching, run the lattice and slack tests, checking point layers directly. In positive dimension use Lemma~\ref{lem:bit_cap} before the metric addition. Use the original objective when nonconstant and otherwise a nonconstant coordinate. In the latter case every integer point ties for the original objective. Thus on accuracy each integer-feasible section keeps at least one original maximizer of that section. Include these normals in the initial norm bound and repeat the slack test after cutting.

The obstruction to quarter coverage persists under revelations and stretches since neither changes the body or direction lattice. Thus a tentative covering answer in positive dimension aborts the attempt and cannot occur on accuracy. Explore every child and keep the best actual point in dimension zero. Every surviving integer point belongs to one listed layer. Induction on the recursion gives an optimizer on an accurate feasible run.

Check the candidate against all original rows and the box. Invoke Lemma~\ref{lem:bit_decide} on the original boxed problem demanding at least one more integral unit of the objective. Return the point only on a certified negative. Otherwise restart, also restarting if no answer was certified. An incorrect cut cannot certify an answer. A certified negative in this final check always refers to the original boxed instance with the improvement constraint, independently of the search cuts. Use the structural caps of Lemma~\ref{lem:bit_decide} and divide failure probability $1/4$ among the two decisions, estimates and cap calls. Conditional on preceding accuracy the union bound applies. Lemma~\ref{lem:bit_cap} bounds bisection costs for every answer sequence. Hence the expected cost of one attempt has the asserted bound. Fresh randomness gives at most $4/3$ attempts in expectation.

For unspecified absolute thresholds enumerate integer choices. In round $j$ start independent runs for choices $i\leq j$ with budgets $2^{j-i}$, keeping all exact validity, exhaustion and final checks for every choice. Enforce budgets by sequential tape counters with amortized constant cost per step. Once a correct choice has four times its expected running time, the conditional chance of a further round is at most $1/4$ by Markov's inequality. Summing the resulting geometric series preserves the bound.
\end{proof}

\subsection{Arbitrary numbers of inequalities}\label{sec:bit_rows}

\begin{lemma}\label{lem:bit_signs}
Let $w\in\mathbb Z^d$ have long entries, $d=O(m)$, and $N\geq2$ be a long integer. In $\operatorname{poly}(m)B(b)$ bit operations one can find at most $d$ integer vectors of entry lengths $O(d^2+d\log_2 N)$ such that for every $z\in\mathbb Z^d$ with $\|z\|_1<N$ the sign of $w^Tz$ is the first nonzero dot product sign in the list, or zero when all vanish.
\end{lemma}
\begin{proof}
Following Frank and Tardos, \emph{An application of simultaneous Diophantine approximation in combinatorial optimization}, project $w$ off the span $W$ of the preceding vectors. Stop for zero projection and otherwise divide by its maximum norm to obtain $\mathbf x$. Use the lattice
\[
 \{(n\mathbf x-u,cn):n\in\mathbb Z,\ u\in\mathbb Z^d\},\qquad
 c:=(2^{20(d+1)}N)^{-(d+1)}.
\]
Its determinant is $c$. The first reduced length is at most $2^{12(d+1)}c^{1/(d+1)}<1/(2N)$. The first bound follows from Lemma~\ref{lem:bit_reduce} since the first length is at most $2^{12d}$ times each Gram--Schmidt length and their geometric mean is $c^{1/(d+1)}$. The strict inequality follows by substituting $c$, which gives $2^{-8(d+1)}/N$. Hence $n\ne0$ and we choose $n>0$. Since $n\mathbf x$ has distance at least one from $W$, append $u\notin W$. Its entries satisfy the size bound by $n\leq1/c$. For $z\perp W$, $n\mathbf x^Tz$ has the desired sign and differs from $u^Tz$ by less than $1/2$. Thus every nonzero integer dot product decides the sign. Only zeros continue. Recompute projections by minors of the stored vectors and the original $w$. The dimension increases each time, giving the bound.
\end{proof}

\begin{lemma}\label{lem:bit_scan}
For original rows of total length at most $L$ and maximum entry length $b$, a long integer candidate can be checked against all rows in $\operatorname{poly}(m)(M(L)+B(b))$ bit operations.
\end{lemma}
\begin{proof}
Use $w:=(x,1)$ and powers of two $a$ from one through the first at least the longest encoded row length. Take $N_a:=(m+1)2^{2a+2}$. Start with Lemma~\ref{lem:bit_signs} at the largest scale. From $2a$ to $a$ replace each preceding vector by its list at $N_a$ in order. Discard each vector in the span of its predecessors. A discarded vector cannot be the first with nonzero product. Since $N_a\leq N_{2a}$ this preserves all signs required at scale $a$, with at most $m+1$ vectors. Each transition costs $\operatorname{poly}(m)B(a)$ by the preceding entry bound and minor tests. The initial call and geometric sum cost $\operatorname{poly}(m)B(b)$.

Store lists in increasing order. For a row of length $l$ clear denominators with negated right side to get $z$ of absolute entries at most $2^l$. Use the first $a\geq l$. Since $a<2l$, reading and rewinding through this list costs $\operatorname{poly}(m)l$ by geometric summation. Products omitting one denominator and all dot products cost $\operatorname{poly}(m)M(l)$ by Lemma~\ref{lem:bit_arithmetic}. Sum using $\sum l\leq L$.
\end{proof}

\begin{lemma}\label{lem:bit_weighted}
For either boxed problem of Lemma~\ref{lem:bit_box} with $q$ variable rows the answer can be found with zero error in expected
\[
 2^{O(m)}\ell(q)(B(b)\operatorname{poly}(1+\log\ell(b))+M(L)+(L+1)\ell(q))
\]
bit operations.
\end{lemma}
\begin{proof}
Use Clarkson's weighted sampling method in \emph{Las Vegas algorithms for linear and integer programming when the dimension is small}, Section~4, with the boxed integer order. For $q=0$ solve the box directly. Call a minimal determining set a basis and define $h:=2^m$. Initialize each row weight to one. At total weight $W_0$ take $r:=8h^2$ independent draws with replacement proportional to weight. Solve the sample by Lemma~\ref{lem:bit_small}. Infeasibility proves full infeasibility. Otherwise use Lemma~\ref{lem:bit_scan}. An unviolated candidate solves the full problem by relaxation. If violated weight $V$ is positive and at most $W_0/(2h)$, double each violated weight. Otherwise leave the weights unchanged and resample.

Given the weights, in $r+1$ draws mark positions whose deletion yields a candidate violating the deleted row. Infeasible deletions mark nothing. Each mark belongs to every basis, hence at most $h$ positions are marked by Lemma~\ref{lem:bit_box}. Let $J$ be the number of marked positions, and take $V=0$ for an infeasible sample of size $r$.
We have
\[
 \E[V/W_0]=\Pr[\text{position }r+1\text{ is marked}]=\frac{\E[J]}{r+1}\leq\frac{h}{r+1}\leq\frac{1}{8h},
\]
where the first step follows by conditioning on the first $r$ draws, since the last draw hits a violated row with probability $V/W_0$. The second step follows by exchangeability of the $r+1$ draws. The third step uses $J\leq h$. The last step follows from $r=8h^2$.

By Markov's inequality, the probability that $V/W_0>1/(2h)$ is at most $1/4$. Thus a trial terminates or doubles weights with conditional probability at least $3/4$.

Each nonterminal candidate violates a member of a fixed full basis, since satisfying it would force the full answer by nesting and the strict order. If the basis is empty every trial terminates. After $j$ updates some row of this basis has been doubled at least $j/h$ times by the pigeonhole principle.
We have
\[
 2^{j/h}\leq W_0\leq q(1+1/(2h))^j\leq q\exp(j/(2h)),
\]
where the first step follows by counting the weight of this row alone. The second step follows because an update adds at most $W_0/(2h)$ to the current total, which starts at $q$. The last step follows from $1+x\leq e^x$ with $x=1/(2h)$.

Since $\ln 2>1/2$, there are $O(h\ell(q))$ updates and as many trials in expectation. Weights and totals have $O(\ell(q))$ bits. Uniform binary rejection below $W_0$ and cumulative scans implement the draws. Record movement, sampling and updates cost $2^{O(m)}(L+1)\ell(q)$ per trial in expectation. The sample needs only the rows. Unit increments of a local binary counter have constant amortized cost by summing the changes of successive bits. Adding the scan and solve costs and summing over trials proves the bound. In particular for total input length $L$ this gives $2^{O(m)}(L+1)\ell(L)^{5/2+o(1)}$ expected bit operations since $b,q\leq L+1$. The same proof applies to a prescribed long box and any long objective defining a strict order there, charging their lengths in $b$. For feasibility alone choose the radix order in Lemma~\ref{lem:bit_box}.
\end{proof}

\subsection{Sign tests at different precisions}\label{sec:bit_precision}

\begin{lemma}\label{lem:bit_truncate}
For $w\in\mathbb Z^D$ with $t$-bit entries and $N\geq2$ with $u$ bits, the list of Lemma~\ref{lem:bit_signs} can be computed in $\operatorname{poly}(D)(M(t)+B(u))$ bit operations. Its entries have $O(D^2+Du)$ bits. This holds also for $D=2^{O(m)}$.
\end{lemma}
\begin{proof}
At each step project the original $w$ off the span $W$ of the preceding outputs and stop if the projection is zero. Otherwise normalize it to obtain $\mathbf x$ as in Lemma~\ref{lem:bit_signs}. Define
\[
 c:=(2^{20(D+1)}N)^{-(D+1)},\qquad
 \|\widetilde{\mathbf x}-\mathbf x\|_\infty\leq c/(16DN)
\]
by dyadic division. Reduce the lattice of $(n\widetilde{\mathbf x}-u',cn)$ with $n\in\mathbb Z$, $u'\in\mathbb Z^D$. Its first reduced length is less than $1/(4N)$ by Lemma~\ref{lem:bit_reduce} in dimension $D+1$ and the determinant $c$. If $n=0$, the first vector would be a nonzero integral vector of length at least one. Choose the sign so that $n>0$. Its last coordinate $cn$ has absolute value less than one, so $n\leq1/c$. The rounding precision then gives $n\|\widetilde{\mathbf x}-\mathbf x\|_\infty\leq1/(16DN)$.
We have
\[
 \begin{aligned}
 \|n\mathbf x-u'\|_\infty&\leq\|n\widetilde{\mathbf x}-u'\|_\infty+n\|\widetilde{\mathbf x}-\mathbf x\|_\infty\\
 &\leq1/(4N)+n\|\widetilde{\mathbf x}-\mathbf x\|_\infty\leq1/(4N)+1/(16DN)<1/(2N),
 \end{aligned}
\]
where the first step follows from the triangle inequality. The second step uses the length bound on the first reduced vector. The third step uses the rounding error bound for $n\widetilde{\mathbf x}$. The last step follows from $D\geq1$, since $1/4+1/16<1/2$.

In Euclidean norm the rounding error increases by a factor of at most $\sqrt D$, while the reduced vector still has length below $1/(4N)$. Hence the Euclidean error is at most $1/(4N)+\sqrt D/(16DN)<1$, where the strict inequality uses $D\geq1$ and $N\geq2$. Thus $u'\notin W$ since $n\mathbf x$ has distance at least one from $W$. The sign and output bounds follow as in Lemma~\ref{lem:bit_signs}. Recompute each projector by minors of previous outputs. Fraction-free elimination uses polynomially many operations in $D$ on $\operatorname{poly}(D)(t+u+1)$-bit data. Only the reduction incurs the additional logarithm and its input has $\operatorname{poly}(D)(u+1)$ bits per entry. There are at most $D$ steps.
\end{proof}

\begin{lemma}\label{lem:bit_batch}
For $s\geq2$ set
\[
 H:=2+\lceil\log_2 s\rceil,\qquad a:=\lceil s/H^8\rceil,\qquad r:=H^4,\qquad P(s):=1+\log_2 H.
\]
For $D=\operatorname{poly}(m)$ let $w\in\mathbb Z^D$ have $\operatorname{poly}(m)s$ bits per entry. For integer test vectors $z_i$ of lengths $l_i\geq1$ with $\sum_i l_i\leq\operatorname{poly}(m)s$, all signs of $w^Tz_i$ cost $\operatorname{poly}(m)M(s)P(s)$ bit operations. With $2^{O(m)}$ additional tests of $\operatorname{poly}(m)s$ bits each the cost is $2^{O(m)}M(s)P(s)$.
\end{lemma}
\begin{proof}
Test the additional rows directly. For $l_i\leq a$ use Lemma~\ref{lem:bit_truncate} at the least power of two $a'\geq a$ with $N:=D2^{a'+2}+2$. Compress downwards as in Lemma~\ref{lem:bit_scan}. The cost is $\operatorname{poly}(m)(M(s)+B(a)+\sum_i M(l_i))$, within the bound since $B(a)=O(M(s))$.

Group the remaining lengths by $v/2<l_i\leq v$ for powers of two $v$. There are $O(P(s)+\ell(m))$ relevant scales since the length ratio is at most $\operatorname{poly}(m)H^8$. At one scale let $W$ be the span of the undecided tests, ignoring zero vectors. Obtain a basis by rank tests and project $w$ onto $W$. A zero projection decides all remaining signs in this class as zero. Otherwise normalize the projection to $v_0$ of maximum norm one. For $j:=\dim W$ take
\[
 R_0:=D2^v,\qquad \delta:=1/(8D^2R_0^{D+1}),\qquad
 \|\widetilde v_0-v_0\|_\infty\leq\delta/(2R_0)
\]
by dyadic division. Decide the sign whenever $|\widetilde v_0^T z_i|>\delta$. This is exact since $\|z_i\|_1\leq R_0$. Every remaining vector satisfies $|v_0^Tz_i|\leq2\delta$.

If these vectors still span $W$, take $j$ independent ones as the rows of $Z$. The product of nonzero singular values is at least one by an integral nonzero minor. The largest singular value is at most the Frobenius norm. In $\|Z\|_F\leq\sqrt{jD}2^v\leq R_0$, the first step bounds each of the $jD$ entries in absolute value by $2^v$, and the last step uses $j\leq D$ and $R_0=D2^v$. Thus the least nonzero singular value is at least $R_0^{1-j}$, since the other $j-1$ singular values have product at most $R_0^{j-1}$.
We have
\[
 R_0^{1-j}\leq R_0^{1-j}\|v_0\|_2\leq\|Zv_0\|_2\leq2\sqrt j\delta,
\]
where the first step follows from $\|v_0\|_\infty=1$. The second step uses the least nonzero singular value since $v_0$ belongs to the row span $W$. The last step follows by summing the squares of the $j$ remaining dot products, each of magnitude at most $2\delta$.

This contradicts the choice of $\delta$. The dimension therefore drops in each of at most $D$ rounds.

Keep the original records, flags and a basis on separate sequential tapes. Each round costs $\operatorname{poly}(m)M(s)$ for the projection and truncation and $\operatorname{poly}(m)M(v)$ per test in the class by minors of original rows. Full passes preserve input order. Compute local lengths by amortized unit increments and compare binary lengths by scanning to the end of the shorter representation first. This charges no long counter scan to a short record. Sum using $v<2l_i$ in the class and the bound on the number of scales.
\end{proof}

\begin{lemma}\label{lem:bit_quotients}
For the test records of Lemma~\ref{lem:bit_batch} let $u,v$ be common rational vectors of $\operatorname{poly}(m)s$ bits per entry. If $v^Tz_i>0$ and $|u^Tz_i/(v^Tz_i)|\leq2^p$ for $p=\operatorname{poly}(m)$, one can round all ratios on a dyadic grid to error $2^{-p}$ in $2^{O(m)}M(s)P(s)$ bit operations.
\end{lemma}
\begin{proof}
Bisect simultaneously on the grid. A comparison to $c_i/2^p$ uses the sign of $2^pu^Tz_i-c_iv^Tz_i$. Clear the common positive denominator of $(u,v)$ and apply Lemma~\ref{lem:bit_batch} to $(2^pz_i,-c_iz_i)$. Each threshold has $O(p+1)$ bits. Store them in input order on a separate tape. Forming the new records costs only polynomial dimension overhead per pass and there are $O(p+1)$ passes.
\end{proof}

\begin{lemma}\label{lem:bit_sample}
Suppose that with fixed background constraints every subset of the variable constraints has a unique best solution in a common order or is infeasible. Suppose every minimal determining subset of every subproblem has size at most $h\geq1$. For $q'>0$ variable constraints one can solve with samples of size at most $8h^2$ in $O(h\ell(q'))$ expected trials. Alternatively assign integral lengths $1\leq l_i\leq a$ of sum $W_0$. With $r$ as in Lemma~\ref{lem:bit_batch} one can solve on subsystems of variable length at most
\[
 ra+4h^2W_0/r
\]
in $O(h+1)$ expected trials. Both methods test each feasible trial answer on the full collection. For $h\leq2^{O(m)}$ and $W_0\leq\operatorname{poly}(m)s$, sample preparation and updates in the second method cost $2^{O(m)}s$ expected operations per trial, excluding solves and tests.
\end{lemma}
\begin{proof}
For the first assertion repeat Lemma~\ref{lem:bit_weighted} with the fixed constraints always present. Its counting argument uses only the order, nesting and the basis bound. For the second start with an empty retained set. Solve on this set together with $r$ independent draws of probabilities $l_i/W_0$. Infeasibility or a fully feasible answer terminates. If violated length exceeds $4hW_0/r$ resample without change. Otherwise retain all violated rows and repeat.

Conditional on the retained set, the deletion argument in Lemma~\ref{lem:bit_weighted} gives expected violated length at most $hW_0/(r+1)$. Thus the probability of resampling without progress is below $1/4$. Each addition includes a new member of a fixed full basis since a candidate satisfying that basis would solve the full instance. There are at most $h$ additions, proving both bounds.

Draw uniform offsets in the $W_0$ record positions by rejection. Sort them with repeats and form successive differences. Elementary sequential sorting and generation cost $O(r^2\ell(W_0))$ in expectation, within $2^{O(m)}s$ since any fixed power of $H$ is $O(s)$. Traverse the records by decrementing the differences. Total counter cost is linear in $W_0$ plus the bit lengths of the differences by amortization. Copy a selected record once using a local tape. Maintain retained flags in input order and count violated length by unit increments.
\end{proof}

\subsection{Linear programming in total input length}\label{sec:bit_linear}

\begin{lemma}\label{lem:bit_lp_type}
Consider lexicographic minimization in dimension $d$ with a complete coordinate order and a compact, nonempty feasible set for every subset of variable rows, retaining all fixed rows. The combinatorial dimension is at most $d$. For $n$ variable rows the optimum can be found in $O(2^d(n+1))$ expected violation tests and basis computations, given the answer for the fixed rows. Basis computations require at most $d+1$ variable rows at a time.
\end{lemma}
\begin{proof}
Write $x$ for the optimum of a minimal determining subset. For each of its rows $i$ choose a lexicographically smaller feasible point $x_i$ after deleting that row. The vectors $x_i-x$ are independent. Indeed every positive combination of them is lexicographically negative. A dependence would equate two nonempty positive combinations with disjoint supports. The common vector is a feasible direction for each tight row since at least one expression omits its index. A sufficiently small positive step preserves all slack rows and improves $x$, a contradiction. This proves the dimension bound, also with arbitrary fixed rows.

Adding constraints cannot decrease the minimum. When two nested problems have the same optimum, a new row increases either value exactly when that point violates the row. Thus monotonicity and locality hold, and the empty variable basis is available. The primitive bound follows from Matou\v{s}ek, Sharir and Welzl, \emph{A subexponential bound for linear programming}, Section~5, the argument preceding Axiom~3. It uses only these two properties. A primitive adjoins one row to a basis. Repeatedly testing deletion on this set gives a minimal basis if the primitive is implemented by optimization.
\end{proof}

\begin{lemma}\label{lem:bit_fixed_lp}
Use $s,H,a,r,P(s)$ of Lemma~\ref{lem:bit_batch}. In the setting of Lemma~\ref{lem:bit_lp_type} let $d=O(m)$ and take $O(m)$ fixed integral rows of $\operatorname{poly}(m)s$ bits each, including a containing box. Let the other integral rows have lengths at most $a$ and total length at most $\operatorname{poly}(m)s$. One can return the minimizing vertex with zero error in $2^{O(m)}M(s)P(s)$ expected bit operations.
\end{lemma}
\begin{proof}
Include any objective coordinates with their defining equalities among the fixed rows. Let $\mu$ list the square minors of the fixed matrix augmented by its right sides, including the empty minor one. Form
\[
 w:=(\mu,(\mu_i\mu_j)_{i,j}).
\]
There are $2^{O(m)}$ entries of $\operatorname{poly}(m)s$ bits each, computed by subset expansion and multiplication in $2^{O(m)}M(s)$ work.

Represent a vertex by $d$ independent tight rows. Write $D$ for their coefficient determinant and $D_j$ for its Cramer numerators. Expansion along the fixed rows expresses each as an integral linear combination of $\mu$ whose coefficients are signed ordinary minors or sums of at most $2^{O(m)}$ of them. This also tests singular trial sets. For an ordinary row $z^Tx\leq z_0$ use the signs of $D$ and $\sum_j z_j D_j-z_0D$. For a fixed row the entries are themselves minors, so the product coordinates of $w$ suffice. Comparisons of vertices use $D_jD'-D'_jD$ and the denominator signs.

Each test is linear in $w$. Its integral coefficient vector has one-norm below $N:=2^{\operatorname{poly}(m)(a+1)}$ for a sufficiently large fixed polynomial. Indeed each ordinary minor is at most $(d+1)!2^{(d+1)a}$ in absolute value. Squaring this bound, allowing a further ordinary entry and summing $2^{O(m)}$ terms suffices. Use Lemma~\ref{lem:bit_truncate} once on $w$ with this $N$. The cost is $2^{O(m)}(M(s)+B(a))$. The list has at most $2^{O(m)}$ vectors with $2^{O(m)}(a+1)$ bits per entry. Each individual test now costs $2^{O(m)}M(a)$ by subset expansion for ordinary minors and polynomial work in the dimension of $w$.

At a trial vertex substitute the minor entries of each list vector for $\mu$ in $(D_1,\ldots,D_d,D)$. This gives a list of integral vectors in dimension $d+1$. The first nonzero product with $(z,-z_0)$ gives the numerator sign exactly by the sign guarantee for the original coefficient vector. Handle the denominator separately. For ordinary rows of total length $W'$ the successive compression of Lemma~\ref{lem:bit_scan} on these substitute vectors costs
\[
 2^{O(m)}(B(a)+M(W')).
\]
Indeed the first compression has $2^{O(m)}(a+1)$-bit entries and subsequent lengths decrease geometrically up to polynomial factors in $m$. Keep a flag for the first nonzero sign in input order. No ratios of substitutes are used.

Apply the length reduction of Lemma~\ref{lem:bit_sample} with $h:=\max\{1,d\}$. Let $W_0$ be the total ordinary length and $W'$ the ordinary length of one trial. Since $a=\lceil s/H^8\rceil$ and $H^8=O(s)$, we have $a=O(s/H^8)$.
We have
\[
 W'\leq ra+4h^2W_0/r=H^4a+4h^2W_0/H^4\leq\operatorname{poly}(m)s/H^4,
\]
where the first step follows from the second sampling bound in Lemma~\ref{lem:bit_sample}. The second step substitutes $r=H^4$. For the last step, $a=O(s/H^8)$ bounds the first summand by $O(s/H^4)$, and $W_0\leq\operatorname{poly}(m)s$ bounds the second by $\operatorname{poly}(m)s/H^4$ since $h=O(m+1)$.

Solve this trial by the first reduction of Lemma~\ref{lem:bit_sample} with the fixed rows present. There are $O(\operatorname{poly}(m)H)$ expected inner trials with $O(d^2)$ sampled rows. For each sample use Lemma~\ref{lem:bit_lp_type}. On at most $d+1$ variable rows, enumerate all candidate tight subsets including the $O(m)$ fixed rows. Test and compare by the compressed signs, using deletion to obtain a basis. This takes $2^{O(m)}M(a)$ expected work per sample, including the empty variable problem. The returned basis identifies tight rows for the vertex. Keep the original long records and uncompressed minors off the tapes traversed in these trials.

In addition to solves and sign scans the inner weight scans cost $2^{O(m)}(W'+1)(H+\ell(m))$ in expectation per trial by Lemma~\ref{lem:bit_weighted}. Recall the costs $M$ and $B$ from Lemma~\ref{lem:bit_arithmetic}.
We have
\[
 HB(a)=O(M(s)),\qquad HM(W')\leq\operatorname{poly}(m)M(s),\qquad
 H^2(W'+1)\leq\operatorname{poly}(m)s,
\]
where the first estimate follows from $M(a)=O(M(s)/H^8)$ and $B(a)=M(a)\ell(a)$ with $\ell(a)=O(H)$. For the second estimate, the trial length bound gives $W'+1\leq\operatorname{poly}(m)s/H^4$, and $\ell(W')\leq\ell(s)+O(\ell(m))$ bounds the logarithmic factor in $M(W')$. The third estimate follows by multiplying the bound on $W'+1$ by $H^2$.

Thus all inner work fits $2^{O(m)}M(s)$ per outer trial in expectation. Check the candidate on the full ordinary collection by the same substitute scan. There are $O(m+1)$ expected outer trials. Recover the accepted vertex once by the original minors. All comparisons were exact. In these small calls the basis, sampled rows and recursion stack have $2^{O(m)}$ records of the current precision. Sequential scans of these records per primitive preserve the bound. The full array is traversed only in the stated sampling and testing passes.
\end{proof}

\begin{lemma}\label{lem:bit_total_lp}
For a bounded rational linear program in $O(m)$ variables suppose that the original constraints have total length at most $\operatorname{poly}(m)s$, apart from at most $2^{O(m)}$ additional rows of $\operatorname{poly}(m)s$ bits each. Let the objective have at most $\operatorname{poly}(m)s$ bits. Exact optimization at a vertex or infeasibility detection has expected cost $2^{O(m)}M(s)\operatorname{poly}(P(s))$.
\end{lemma}
\begin{proof}
Clear rows separately with polynomial dimension overhead by Lemma~\ref{lem:bit_arithmetic}. Add a box containing the bounded feasible set if nonempty, using a power of two of $\operatorname{poly}(m)s$ bits by vertex minors. Subtract a common nonnegative slack from the left sides of all original and additional inequalities. Bound the slack high enough to permit the origin by the largest absolute right side. Minimize slack first, the negative of the maximization objective next and all original coordinates in order. Introduce a boxed coordinate for the objective with its defining equality. The mandatory constraints number $O(m)$, and all subsets with them are compact and feasible. Positive minimum slack certifies infeasibility. At zero slack the chosen point is an original vertex, since any convex decomposition must agree on every successive minimizing coordinate.

Set aside the additional rows and all other nonmandatory rows longer than $a$ after these changes. Their number $q_1$ is at most $2^{O(m)}+\operatorname{poly}(m)H^8$. Apply the first reduction of Lemma~\ref{lem:bit_sample} on them with all ordinary and mandatory rows fixed. By Lemma~\ref{lem:bit_lp_type} the dimension bound is $d=O(m)$. Solve each sample of $O(d^2)$ set-aside rows by that lemma. Each primitive needs only $d+1$ of the set-aside rows, hence Lemma~\ref{lem:bit_fixed_lp} applies with these and the mandatory constraints as the fixed family. Deletion tests suffice for basis recovery. With no set-aside rows use Lemma~\ref{lem:bit_fixed_lp} directly.

Use homogeneous integer vertex coordinates and Lemma~\ref{lem:bit_batch} to check all set-aside constraints, reserving its extra allowance for the additional rows. The weight scans cost $2^{O(m)}sP(s)$ in expectation per trial since $\ell(q_1)=O(m+P(s))$. There are $O(d\ell(q_1))$ expected trials and $2^{O(m)}$ expected primitives per sample. Conditioning on the inputs to each call proves the estimate.
\end{proof}

\subsection{The dependence on matrix entry length}\label{sec:bit_matrix}

\begin{lemma}\label{lem:bit_total}
For an integer optimization problem in a fixed integer box suppose the input constraints satisfy the lengths in Lemma~\ref{lem:bit_total_lp}. Let the box and integral objective have $\operatorname{poly}(m)s$ bits per entry. There is a zero-error algorithm with expected cost $2^{O(m)}B(s)\operatorname{poly}(P(s))$.
\end{lemma}
\begin{proof}
Use Lemmas~\ref{lem:bit_tree} through~\ref{lem:bit_small} at precision $s$. Solve the linear programs by Lemma~\ref{lem:bit_total_lp}. Retain the original coordinates of every copy of the input. A layer adds equations and a change of visible coordinates changes only the map equations. A difference optimization keeps two original points with the prescribed equalities. A projected cube test adds bounds on a lifted point. The epigraph of Lemma~\ref{lem:bit_moments} retains an original point with its visible coordinates and hidden image. Rounding the projected epigraph duplicates this description only once. Thus every program has $O(1)$ copies of the array, cleared separately with any half-unit or quarter-unit adjustments. The other $2^{O(m)}$ rows have $\operatorname{poly}(m)s$ bits each and there are $O(m)$ variables. No long transformation is written into every input row.

The height bounds of Lemma~\ref{lem:bit_height} use maximum lengths and ranks. The node count of Lemma~\ref{lem:bit_tree} is unchanged. Use Lemma~\ref{lem:bit_batch} for direct checks. Thus the expected cost of one decision is
\[
 2^{O(m)}B(s)\operatorname{poly}(P(s)+\log(1/\alpha)).
\]

For the rounding in Lemma~\ref{lem:bit_gap} write the original point as $x=c+Ty$ in the normalized cap, with $y=\xi'+Dz$. For a row $u^Tx\leq v$ the constant and coefficient of $z_j$ to be rounded are
\[
 \frac{u^TT\xi'}{v-u^Tc},\qquad \frac{u^TTDe_j}{v-u^Tc}.
\]
The denominator is nonnegative by feasibility of $c$. Detect zeros by Lemma~\ref{lem:bit_batch} and drop these rows since the unit cube forces $u^TT=0$. For positive denominators the normalized normal has one-norm at most one. By Lemma~\ref{lem:bit_gap} the ratios have magnitudes at most $2^{\operatorname{poly}(m)}$ and the required error $1/(32(1+dZ_0))$ needs only polynomially many bits in $m$. Each numerator and denominator is a common linear form in $(u,v)$. Apply Lemma~\ref{lem:bit_quotients} for each column in $2^{O(m)}M(s)P(s)$ work.

Clear and pad these rounded rows to $p=\operatorname{poly}(m)$ bits each. Sort by $p$ stable binary partitions on tapes, starting with the least significant bit, and remove duplicates. Each pass uses sequential partition and concatenation. Total cost is $2^{O(m)}s$. The distinct count $q'$ is at most both $2^p$ and $\operatorname{poly}(m)s+2^{O(m)}$. Thus the rounded system has length at most $\operatorname{poly}(m)(1+q')$ with logarithm $\operatorname{poly}(m)$. Apply Lemma~\ref{lem:bit_weighted} with the prescribed box and zero original objective. It decides the rounded problem exactly in expected $2^{O(m)}s$ work. That lemma uses only the small system procedure of Lemma~\ref{lem:bit_small}, so there is no recursive appeal to the present result.

The two implications of Lemma~\ref{lem:bit_gap} now use an exact decision. Apart from basis updates a cap query costs $2^{O(m)}M(s)\operatorname{poly}(P(s))$ in expectation. Lemmas~\ref{lem:bit_change} and~\ref{lem:bit_cap} sum the basis changes and full-precision work within the claimed bound. Keep the caps and failure allowances of Lemma~\ref{lem:bit_small}. Exact linear programs and rounded decisions require no failure allowance and their expectations apply conditionally on the checked inputs. The final feasibility and better-objective tests there give zero error.
\end{proof}

\begin{lemma}\label{lem:bit_local}
Let $2\leq t\leq2^{O(m)}s$ and $m\geq1$. Consider a boxed integer problem with integral rows. Its ordinary rows have total length at most $\operatorname{poly}(m)t$ and there are at most $2^{O(m)}$ additional rows of $\operatorname{poly}(m)s$ bits each. All left side entries have $\operatorname{poly}(m)t$ bits. The box and integral objective may have $\operatorname{poly}(m)s$ bits per entry. Exact optimization with infeasibility detection has zero error and expected cost
\[
 2^{O(m)}(M(s)+B(t))\operatorname{poly}(P(s)).
\]
\end{lemma}
\begin{proof}
For $t\geq s$ apply Lemma~\ref{lem:bit_total} with $t$ since $P(t)=O(m+P(s))$. Assume $t<s$. Include the box among the additional rows, write the objective as $d^Tx$, and take a power of two $C\geq1$ bounding the absolute left side coefficients with $\log_2 C\leq\operatorname{poly}(m)t$. Optimize the linear relaxation by Lemma~\ref{lem:bit_total_lp}, reporting infeasibility if necessary. For an optimal vertex $x^*$ define
\[
 z:=\lfloor x^*\rfloor,\qquad R_0:=1+m m! C^m,\qquad T:=mCR_0.
\]
Every absolute square minor of the left side matrix is at most $m!C^m$. If an integer point exists, the proximity theorem of Cook, Gerards, Schrijver and Tardos, \emph{Sensitivity theorems in integer linear programming}, Theorem~1(i), supplies an integer optimizer within maximum distance $m m!C^m$ of this particular $x^*$. The matrix is integral and the box ensures a finite optimum. Thus restricting to $z+[-R_0,R_0]^m$ preserves feasibility and the optimal value. The entries of $z$ have $\operatorname{poly}(m)s$ bits by vertex minors and $R_0,T$ have $\operatorname{poly}(m)t$ bits.

For each row $u^Tx\leq v$ define $f:=v-u^Tz$. Since $|u^T(x-z)|\leq T$ in the neighborhood, discard the row for $f>T$ and return infeasibility for $f<-T$. Use Lemma~\ref{lem:bit_batch} for both comparisons with records $(u,v,1)$ and common vectors containing $z$ and the signed thresholds. The additional rows can be checked directly.

Find a maximal independent set $u_1,\ldots,u_k$ of retained ordinary normals. Compute an integral basis of directions spanning the orthogonal complement of the current span by clearing pivot minors. For each such direction use Lemma~\ref{lem:bit_batch} to find a nonorthogonal retained normal if present. At most $m$ extensions occur. Recomputing from original rows keeps the minors at $\operatorname{poly}(m)t$ bits. Compute the exact values $u_i^Tz$ only for these $k$ ordinary rows. Each has $\operatorname{poly}(m)t$ bits since it differs from its ordinary right side by at most $T$. Apply Lemma~\ref{lem:bit_kernel} to find an integral $z_0$ of this length with
\[
 u_i^Tz_0=u_i^Tz,\qquad 1\leq i\leq k.
\]
Consistency follows from $z$. For $k=0$ take $z_0=0$. Linear dependence gives the same equality on every retained ordinary row.

Translate by $y:=x-z+z_0$. The new box is $z_0+[-R_0,R_0]^m$. All retained ordinary inequalities keep their original right sides and coefficients. For each retained additional row compute $f+u^Tz_0$, now of $\operatorname{poly}(m)t$ bits. This includes any necessary original box constraints. All comparisons and translations together cost $2^{O(m)}(M(s)P(s)+B(t))$.

For integer $y,y'$ in the new box, $\|y-y'\|_1\leq2mR_0$. Use Lemma~\ref{lem:bit_truncate} on $d$ with $N:=2mR_0+2$. For its list $w_1,\ldots,w_j$ take objective zero if empty and otherwise define
\[
 D:=1+2mR_0\max_i\|w_i\|_\infty,\qquad d':=\sum_{i=1}^j D^{j-i}w_i.
\]
Every digit $w_i^T(y-y')$ has absolute value at most $D-1$. After the first nonzero digit the total lower contribution is strictly less than its place value by geometric summation. Hence $d'$ gives exactly the same order including ties, and has $\operatorname{poly}(m)t$ bits since $j\leq m$. Apply Lemma~\ref{lem:bit_total} with parameter $t$ and invert the translation. The neighborhood contains an optimizer whenever the original integer problem is feasible, proving both correctness and the bound.
\end{proof}

\begin{lemma}\label{lem:bit_matrix}
For either boxed problem in Lemma~\ref{lem:bit_box}, define $s:=L+2$ and use $b_A$ from Theorem~\ref{thm:bit_optimization}. There is a zero-error algorithm of expected bit cost
\[
 2^{O(m)}(M(s)+B(b_A))\operatorname{poly}(P(s)).
\]
\end{lemma}
\begin{proof}
Keep the full box and strict order in every subproblem. By Lemma~\ref{lem:bit_box} the basis bound is $h:=2^m$ even with arbitrary fixed rows. Measure row lengths before clearing denominators. With $H,a,r$ from Lemma~\ref{lem:bit_batch} set aside all rows longer than $a$. There are at most $H^8$ such rows since each has length greater than $s/H^8$ and their total length is at most $s$. For $u^Tx\leq v$ let $D$ be the product of denominators of $u$ alone. On integer points the row is equivalent to
\[
 (Du)^T x\leq\lfloor Dv\rfloor .
\]
The equivalence holds because $D>0$ and $(Du)^T x$ is integral. Each entry of $Du$ is a numerator multiplied by at most $m-1$ other denominators from $u$. Thus each left side entry has $\operatorname{poly}(m)(b_A+1)$ bits even for a long right side. Clearing increases each record length by only a polynomial factor in $m$ and costs $\operatorname{poly}(m)M(s)$ in total by Lemma~\ref{lem:bit_arithmetic}. Keep cleared and raw records in parallel.

Use the first reduction of Lemma~\ref{lem:bit_sample} on the set-aside collection, retaining all ordinary rows. For each sample of at most $8h^2$ set-aside rows keep them fixed and apply the second reduction to the ordinary rows with sampling probabilities proportional to their lengths. Empty variable collections use the fixed solve.

Let $W'$ denote the total length of the ordinary rows in one inner trial. Each of the $r$ draws contributes at most $a$ to this length. By the proof of Lemma~\ref{lem:bit_sample}, the retained set grows at most $h$ times. Each addition has length at most $4hs/r$ since the ordinary rows have total length at most $s$. Discarding repeated draws cannot increase the total. Since $H^8=O(s)$, the ceiling in $a=\lceil s/H^8\rceil$ gives $a=O(s/H^8)$.
We have
\[
 W'\leq ra+4h^2s/r=H^4a+4h^2s/H^4\leq C_0(1+h^2)s/H^4
\]
for an absolute $C_0$. The first step adds the bound $ra$ for the draws to the bound $h(4hs/r)$ for the retained rows. The second step substitutes $r=H^4$. The last step uses $H^4a=O(s/H^4)$ for the first summand and absorbs the coefficient four of the second into $C_0$.

Apply Lemma~\ref{lem:bit_local} with the original $s$ and
\[
 t:=2+\lceil C_0(1+h^2)s/H^4\rceil+b_A.
\]
The cleared ordinary length is at most $\operatorname{poly}(m)t$. The sampled set-aside rows qualify as additional rows. The neighborhood is computed separately for each solve and preserves its exact answer. Test candidates on the required rows by Lemma~\ref{lem:bit_batch} with vector $(x,1)$, using the height bound of the fixed box.

The inner preparation uses the offset procedure of Lemma~\ref{lem:bit_sample}. The outer weights have $O(P(s))$ bits since the set-aside count is at most $H^8$. Thus the remaining scans and sampling cost $2^{O(m)}M(s)\operatorname{poly}(P(s))$ per trial in expectation. The expected outer count is $O(hP(s))$ and the conditional expected inner count is $O(h+1)$.

Let $u:=1+\lceil s/H^4\rceil$ and $v_*:=\max\{b_A+1,u\}$. The choice of $t$ gives $t\leq2^{O(m)}v_*$ since $h=2^m$. Thus $\ell(t)\leq\ell(v_*)+O(m)$. Also $M(u)=O(M(s)/H^4)$ since $H^4=O(s)$ and $\ell(u)=O(\ell(s))$.
We have
\[
 B(t)\leq2^{O(m)}B(v_*)\leq2^{O(m)}(B(b_A+1)+B(u))\leq2^{O(m)}(B(b_A)+M(s)),
\]
where the first step follows by applying the bounds on $t$ and $\ell(t)$ to $B(t)=(t+1)\ell(t)^{3/2+\epsilon}$ from Lemma~\ref{lem:bit_arithmetic}. The second step bounds the larger of the two nonnegative costs by their sum. For the last step, $B(b_A+1)=O(B(b_A))$ since $b_A\geq1$. Also $B(u)=O(M(s))$ since $M(u)=O(M(s)/H^4)$ and $\ell(u)=O(H)$.

Conditioning on each sample and summing costs proves the estimate. Each accepted answer is a certified infeasibility or a feasible optimum of a relaxation, giving zero error.
\end{proof}

\bibliographystyle{alpha}
\bibliography{ref}

\section*{AI Disclosure and Acknowledgements}
The authors would like to thank Josh Alman, Eleanor M. Song, and Lichen Zhang for very helpful discussions.

The authors started heavily working on this problem around the time that authors proved KLS conjecture (around September 2026) \cite{sz26_kls}. Since then, the authors started to work on a series of related problems, including the affine Banach--Mazur distance \cite{sz26_bm}, the modified log-sobolev inequality \cite{sz26_mls}, Poincar\'e constants, and the subspace flatness conjecture \cite{sz26_kl}. This work can be viewed as a direct application of combined the ideas from those papers. The authors obtained this result on November 27, 2026. 

The authors used Codex (GPT-6.0 Astra) and Claude Code (Fable 5.1) to help generate proofs under human guidance and to assist with the writing of this paper. All of the proofs have been completely rewritten by the authors. All of the proofs have been verified by the authors and AI models.

\section*{Independent and Concurrent Work}
After the authors obtained the result in November 2026, the authors have been working on understanding the proofs and figuring out how to use such techniques to solve other problems. Recently, we became aware that Letwin, Reis, and Rothvoss~\cite{lrr26b} had posted their manuscript, so we decided to release our draft now. Both their result and ours have running times that are singly exponential in the dimension. The major difference is that their paper pays a factor of $\operatorname{poly}(N)$ in running time, where $N$ is the bit length, and our paper pays only a nearly linear factor in $N$.

\end{document}